%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,enumitem,booktabs}
\usepackage[margin=30mm,top=28mm,bottom=29mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{182F45}
\definecolor{link}{HTML}{145855}
\definecolor{accent}{HTML}{8F4426}
\usepackage[unicode,colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,pdftitle={Masur-Veech volumes and area Siegel-Veech constants of quadratic strata in large genus},pdfauthor={Chengdong Zhao}]{hyperref}
\renewcommand{\subsectionmark}[1]{}

\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\cA}{c_{\mathrm{area}}}
\newcommand{\Cb}{c_{\mathrm b}}
\newcommand{\NN}{\mathcal N}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\DD}{\mathcal D}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\aut}{\operatorname{Aut}}
\newcommand{\slt}{\mathrm{SL}_2}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ud}{\,\mathrm d}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\rd}{\mathrm{d}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\e}{\mathrm e}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ii}{\mathrm i}
\newcommand{\CC}{\mathbb C}
\newcommand{\op}{\operatorname{op}}
\newcommand{\starw}{W_{\rm full}}
\newcommand{\MN}{\mathfrak S}
\title{\vspace{-14mm}\bfseries Masur--Veech volumes and area Siegel--Veech\\[2pt]constants of quadratic strata in large genus}
\author{Promoted by Chengdong Zhao\\[1pt]\small Generated by GPT-6.3 Astra}
\date{\vspace{-4mm}}
\begin{document}
\maketitle
\vspace{-9mm}
\input{introduction}
\input{diagrams}
\input{examples}
\input{model}
\input{profiles}
\input{discrepancy}
\input{local}
\input{exposure}
\input{comparison}
\input{truncation}
\input{characters}
\input{differences}
\input{volume}
\input{evendepth}
\input{odddepth}
\input{orders}

\input{highest}

\input{oneedge}

\input{pole}
\input{fourth}

\input{quartic}
\input{correction}

\input{deletion}
\input{threepoles}
\input{omission}
\input{principal}
\input{density}
\input{markings}
\input{references}
\end{document}

%% file: introduction.tex
\begin{abstract}
We study labelled strata of non-square quadratic differentials in
large genus. For arbitrary orders of the zeros and a subpolynomial
number of simple poles, we prove the volume and area conjectures
of Aggarwal, Delecroix, Goujard, Zograf and Zorich. We compute the
contribution of the two families of cylinders in their third
conjecture and describe how it changes when regular marked points
are retained as endpoints.

The normalized volume admits an expansion to every fixed order.
We compute its first two corrections and express the terms of
highest weight at each subsequent order through volumes in bounded
dimension. For the area Siegel--Veech constant we find the first
correction and the cubic term in the number of poles at the next
order. The cubic coefficient is negative. It receives contributions
from pockets and from separating cylinders with a boundary loop at
a simple zero enclosing a genus-zero piece with three interior poles.
On the non-hyperelliptic part of holomorphic strata the sharp
asymptotic bounds for $D(c_{\rm area}-1/4)$ are $3/8$ and
$3/8+\pi^2/192$, where $D$ is the dimension before marking.
For principal strata we give an expansion to every fixed order
whose coefficients are analytic in the ratio of the number of
poles to the genus near zero.
\end{abstract}

\section{Introduction}

Aggarwal, Delecroix, Goujard, Zograf and Zorich \cite{AD} proposed
three asymptotic formulae for quadratic differentials in large genus.
The first assigns a factor to each singularity in the volume of a
stratum. The second predicts a common limit for the area
Siegel--Veech constant. The third describes the cylinders responsible
for that limit. We prove all three predictions after forgetting
regular marked points. We also determine how the third depends on
the convention for those points.

The two limits conceal a difference in the role of the poles.
A pair of simple poles can form the folded end of a cylinder.
These cylinders give a quadratic term in the first correction to
the area constant. In the volume the analogous contribution from
pairs of poles cancels. The first relative correction depends only
on the dimension. At the next order we find a polynomial of degree
three in the number of poles.

A double zero illustrates a difficulty in the count.
In the stratum $\QQ_g(2,1^{4g-6+p},-1^p)$ a component of the
horizontal saddle connection graph can consist of one vertex of
valency four and two loops. The three boundary lengths of a planar
neighbourhood of this graph are $x,y,x+y$, where $x$ and $y$ are
the loop lengths. They satisfy a relation before one has
attached the cylinders. We pair the boundary curves first. Suppose
the diagram is connected and its perimeter equations admit a
strictly positive solution. The equations are independent precisely
when the resulting differential is not a global square. We can thus use the same count for zeros of either parity.

\subsection{The volume and the area constant}
Let $\mu=(d_1,\ldots,d_\ell)$, where $d_i\ge-1$ and $\sum_i d_i=4g-4$. Write $\QQ(\mu)$ for the stratum of quadratic differentials with labelled singularities of orders $d_i$, excluding global squares. Write $\ell(\lambda)$ for the number of entries in a signature $\lambda$.
Each zero entry represents a regular marked point. Removing all $k$
zero entries from $\mu$ gives $\mu^*$. Put
\[
 p=\#\{i:d_i=-1\},\qquad
 D=2g-2+\ell(\mu^*),\qquad \kappa_i=d_i+2,\qquad
 M(\mu)=\frac4\pi\prod_i\frac{2^{\kappa_i}}{\kappa_i}.
\]
Thus $p$ counts the simple poles. We use $D$ for the dimension
before marking throughout. The full complex dimension of $\QQ(\mu)$
is $D+k$. In particular, the number of horizontal germs at the
singularities of $\mu^*$ is $n=2D$, independent of $k$.

For $g\ge5$ the unlabelled stratum of signature $\mu^*$ has a
unique non-hyperelliptic component by Lanneau \cite[Theorem~1.1]{Lan}.
We write $\NN(\mu)$ for its full preimage under the map that forgets
the regular points and the labels. Adding regular points does not
split a component, since the ordered configuration space of a
punctured connected surface is connected. The Siegel--Veech constant of a union of components is the mean of their constants weighted by volume. Relabelling acts transitively on the lifts of a connected component, so the constants considered here agree on all its lifts.

Fix a function $P_0(g)\ge1$ such that $\log P_0(g)=o(\log g)$. Unless a different range is specified, our estimates hold uniformly for $p\le P_0(g)$ as $g\to\infty$, without any restriction on the parity of the orders.

We use the area-$1/2$ slice, the lattice of periods integral on anti-invariant integral relative cycles, and labelled singularities \cite[Conventions~1--3]{Gou}. We weight each surface by the reciprocal of its stabilizer order.
For the effect of symmetry on a hyperelliptic component, see
\cite[Remark~3]{Gou}. In this normalization each singularity contributes one factor to the leading term.

Let $N_s$ be the number of zeros of order $s>0$, and put
$x_s=N_s/D$. We use the polynomial
\begin{equation}\label{eq:Fsecond}
 \mathcal P(p,x,y)=
 \frac{\pi^2}{96}(-p^3+9p^2-24p+12)+\frac{\pi^4}{1152}
 -(p-2)\left(\frac{9\pi^4}{512}x^2+\frac{\pi^2}{12}y\right).
\end{equation}

\begin{theorem}\label{th:volume}
For $\mathcal C=\QQ$ or $\NN$ we have
\begin{equation}\label{eq:mainvol}
 \frac{\Vol\mathcal C(\mu)}{M(\mu)}
 =1-\frac{\pi^2}{24D}+\frac{\mathcal P(p,x_1,x_2)}{D^2}
       +O\left(\frac{(1+p)^4}{D^3}\right).
\end{equation}
\end{theorem}

Give $p$ weight one and $x_s$ weight $s$.
For odd orders, Zhang and Zhao \cite[Theorem~1.1]{ZZ} obtained
$\mathcal P(p,x_1,0)$ in the range $p=O(\log D)$. We use their
theorem at $p=0,1$ to identify five coefficients of weight
at most two.
The coefficient of $x_2$ comes from two cycle types,
$(4)$ and $(4,1)$. Both the simple-zero and double-zero
terms vanish for $p=2$. In the absence of double zeros the same
polynomial as in the odd case applies even if there are zeros of
higher even orders.

The leading dependence of the error in \eqref{eq:mainvol} on $p$
involves only simple zeros. If $E(\mu)$ is the left side minus the
three explicit terms, Corollary~\ref{cor:quartic} gives
\[
 E(\mu)=-\frac{3\pi^4 p^4 x_1}{2048D^3}
            +O\left(\frac{(1+p)^3}{D^3}\right).
\]
In particular, as $p\to\infty$ on principal strata,
$D^3 E(\mu)/p^4\to-\pi^4/1024$. The fourth power in
\eqref{eq:mainvol} is therefore sharp.

Proposition~\ref{lem:weight32} gives the volume expansion to every
fixed order. At order $D^{-j}$, $j\ge2$, the terms of weight $2j-1$
are determined by volumes in bounded dimension
(Proposition~\ref{prop:highest} and Corollary~\ref{cor:support}).
The expansion, the first correction and the two highest powers
of $p$ in the second correction are obtained independently of
the odd-stratum asymptotic. Section~\ref{sec:ratio32} gives the
volume ratios needed for cutting cylinders. Corollary~\ref{cor:ratiosame}
explains which zero counts must be controlled for the more precise
comparison at order $D^{-3}$.

In the example with a double zero,
the leading term is $\frac4\pi\,4(8/3)^{4g-6+p}2^p$.
At the other extreme, $\QQ_g(4g-4)$ has just one zero, and the
leading term is $\frac4\pi\,2^{4g-2}/(4g-2)$.

Distinguishing one cylinder in the volume count leads to the area Siegel--Veech constant $\cA$. We measure circumferences at area one and count each maximal unoriented cylinder once, with weight equal to its fraction of the total area.

\begin{theorem}\label{th:area}
On the non-hyperelliptic part we have
\begin{equation}\label{eq:areamain32}
 \cA(\NN(\mu))=\frac14+\frac{p^2-9p+12}{32D}
 +\frac{N_2}{16D^2}+\frac{3\pi^2N_1(N_1-1)}{256D^3}
 +E_{\rm area}(\mu),
\end{equation}
where $E_{\rm area}=O((1+p)^3/D^2)$. More precisely,
\begin{equation}\label{eq:areacubic}
 E_{\rm area}(\mu)=\frac{(\pi^2 x_1-8)p^3}{512D^2}
                  +O\left(\frac{(1+p)^2}{D^2}\right).
\end{equation}
\end{theorem}

Two terms in the diagram sum give the cubic coefficient. The
negative term comes from expanding the pocket contribution.
The term in $x_1$ comes from the trace in Section~\ref{sec:threepoles},
where a loop based at a simple zero bounds the genus-zero side,
whose only interior singularities are three poles. Corollary~\ref{cor:threepoles}
identifies this trace with the volume-weighted contribution of
the separating cylinders on the full stratum. Since
$3x_1\le2$, the nonnegative cubic coefficient $\pi^2x_1/512$
is strictly smaller than the magnitude $1/64$ of the pocket
coefficient.
In particular, along every sequence with $p\to\infty$,
\[
 -\frac1{64}\le\liminf\frac{D^2 E_{\rm area}}{p^3}
 \le\limsup\frac{D^2 E_{\rm area}}{p^3}
 \le\frac{\pi^2-12}{768}<0 .
\]
The two endpoints occur for $\QQ_g(4g-4+p,-1^p)$ and
$\QQ_g(1^{4g-4+p},-1^p)$, respectively. Thus the power three
in the bound for $E_{\rm area}$ is necessary even on families
without simple zeros. For bounded $p$ the error in \eqref{eq:areamain32}
is $O(D^{-2})$.

On the non-hyperelliptic part of holomorphic strata,
\eqref{eq:arealower} gives the sharp bounds
\[
 \frac38\le\liminf D(\cA-1/4)
      \le\limsup D(\cA-1/4)\le\frac38+\frac{\pi^2}{192}.
\]
The lower endpoint is attained by the strata with a single zero,
the upper endpoint by the principal strata. In between, the strata
$\QQ_g(2^{2g-2})$ give $3/8+1/32$.
Corollary~\ref{cor:sharp32} characterizes convergence to either
endpoint in terms of the densities $x_1,x_2$. If $p\to\infty$,
then $\cA-1/4\sim p^2/(32D)$.

On principal strata the splitting formula gives the full
coefficient of $D^{-2}$ in Proposition~\ref{prop:principal-varying}.
There is also a uniform expansion when the number of poles is a
small fraction of the genus. Put $u=p/g$ and write $c_{g,p}$ for
the area constant on $\QQ_g(1^{4g-4+p},-1^p)$. We use the
asymptotics of the Hodge polynomial of Zhang and Zhao
\cite[Theorem~1.4]{ZZ} to prove in Theorem~\ref{th:density} that
\[
 \frac{c_{g,p}}g=\sum_{k=0}^J\frac{\mathcal A_k(u)}{g^k}
                     +O_J(g^{-J-1})\qquad(0\le u\le\delta).
\]
The functions $\mathcal A_k$ are analytic on a common neighbourhood
of this interval. The same $\delta>0$ works at every order.
The leading function is the positive-density limit of
\cite[Proposition~11.7]{ZZ}. Taylor expansion at zero gives
\[
 c_{g,p}=\sum_{j=0}^J\frac{c_j(p)}{g^j}
         +O_J\left(\frac{(1+p)^{J+2}}{g^{J+1}}\right)
              \qquad(0\le p\le\delta g)
\]
with the fixed-pole polynomials of \cite[Theorem~1.6]{ZZ}.
Corollary~\ref{cor:principal-uniform-all} gives the leading
error when $p\to\infty$ and $p=o(g)$. At positive
density one keeps the analytic functions intact. On these same
strata Corollary~\ref{cor:refined-density} shows that, after a possible
decrease in $\delta$, the error bound in \eqref{eq:areacubic}
persists precisely for $p=O(\sqrt D)$. For one positive limiting
value of $p/\sqrt D$ the two leading errors cancel.
Corollary~\ref{cor:critical-window} determines the pole count
to within $O(D^{-1/2})$ when the residual error is $O(D^{-2})$
and $p\to\infty$. If instead we fix the genus and round the
predicted pole count to the nearest integer, the error is usually
of order $D^{-3/2}$. Corollary~\ref{cor:rounding} gives its
limiting distribution. For every fixed $C>0$ the same corollary
gives an asymptotic count, proportional to $C\sqrt X$, of the genera
up to $X$ for which rounding gives an error at most $C D^{-2}$.

Theorems~\ref{th:volume} and~\ref{th:area} prove Conjectures~1 and~2 of Aggarwal, Delecroix, Goujard, Zograf and Zorich \cite{AD}, stated for $p\le\log g$. For bounded $p$, Zhang and Zhao
raised the volume problem for a single double zero in
\cite[Section~12.2]{ZZ} and the area problem for odd strata in
\cite[Section~12.1]{ZZ}.

\subsection{The two families of cylinders}
Conjecture~3 of \cite[p.~157]{AD} specifies two families of cylinders that should account for the limit in Theorem~\ref{th:area}. In both families a maximal collection of homologous saddle connections cuts the surface into a single thin cylinder and a connected quadratic piece with nontrivial linear holonomy. Each end of the cylinder consists of a single saddle loop.

In the first family the two loops are based at distinct zeros of positive order. In the second they meet at a single zero of order $d_i$. The complementary angles there are $(a_1+1)\pi$ and $(a_2+1)\pi$, where $a_1,a_2\ge0$ and $a_1+a_2=d_i-2\ge3$. We use the threshold $d_i\ge5$ of the published conjecture. The calculation in \cite[p.~158]{AD} also includes orders three and four. We compute their contribution separately in Section~\ref{sec:loss}.

Write $\Cb$ for the contribution of these two families to $\cA$.
The signatures in \cite[p.~151]{AD} allow entries of order zero.
In proving their Corollary~2, the authors first forget these entries,
using the invariance of the total area constant under marking.
For individual configurations the distinction matters.
A point marked in the interior of a cylinder divides it into two
cylinders of the same circumference. Their areas add up to the
original area, but each has a new boundary loop at the marked point.
Masur and Zorich \cite[p.~30]{MZ} discuss the regular point that
arises when two cylinders are adjacent.

We therefore give both statements. In $\mu^*$ the regular points
are forgotten before the configurations are determined. In $\mu$
they are retained as possible endpoints of saddle connections, and
we still require both loops of a selected cylinder to be based at
zeros of positive order.

To describe the error, consider a cylinder folded at one end onto
a segment joining two simple poles. The other end is a saddle loop
at a zero. As for the two families above, we require a connected
complement with nontrivial linear holonomy and a maximal collection
consisting of these two saddle connections. We call such a cylinder
a \emph{pocket} and denote the contribution of pockets by
$c_{\mathrm{poc}}$. Figure~\ref{fig:ends} shows the difference
between the boundary words.

\begin{center}
\begin{minipage}{.94\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \a in {0,6.1}{
  \begin{scope}[shift={(\a,0)}]
   \fill[link!6] (0,0) rectangle (4.5,1.16);
   \foreach \x in {0,4.5}{
    \draw[ink!65,dashed] (\x,0)--(\x,1.16);
    \draw[ink,-{Stealth[length=4pt]}] (\x,.34)--(\x,.77);
    \fill[ink] (\x,1.16) circle(1.6pt) node[above=1pt] {$Z$};
   }
   \draw[ink,thick] (0,1.16)--node[above=1pt]{$w$}(4.5,1.16);
  \end{scope}
 }
 \foreach \x in {0,4.5}{
   \fill[link] (\x,0) circle(1.6pt) node[below=1pt] {$Z'$};
 }
 \draw[link,thick] (0,0)--node[below=1pt]{$w$}(4.5,0);
 \begin{scope}[shift={(6.1,0)}]
  \draw[accent,thick] (0,0)--(4.5,0);
  \foreach \x/\name in {0/P,2.25/Q,4.5/P}{
   \fill[accent] (\x,0) circle(1.6pt) node[below=1pt] {$\name$};
  }
  \foreach \x/\y in {0/2.25,4.5/2.25}{
   \draw[accent,thick,-{Stealth[length=5pt]}] (\x,0)--($(\x,0)!.53!(\y,0)$);
   \node[below=1pt] at ($(\x,0)!.5!(\y,0)$) {$w/2$};
  }
 \end{scope}
\end{tikzpicture}\par\smallskip
\raggedright\small\refstepcounter{figure}\label{fig:ends}\textbf{Figure \thefigure.}
Identify the vertical sides of each cylinder. On the left the
two saddle loops are based at zeros $Z,Z'$ which may coincide.
On the right the two arrows describe the same segment from $P$
to $Q$. Each pole has angle $\pi$.
\end{minipage}
\end{center}

\newpage
\begin{theorem}\label{th:config}
On $\NN(\mu^*)$ we have
\begin{align*}
 \Cb&=\frac14-\frac{p}{4D}+O(D^{-1}),\\
 c_{\mathrm{poc}}&=\frac{p(p-1)(2D-p)}{64(D-1)(D-2)}
                \left(1+O\left(\frac{(1+p)^2}{D^2}\right)\right),\\
 \cA-\Cb-c_{\mathrm{poc}}
 &=\frac{5N_2+10N_3+18N_4}{16D^2}
 +\frac{3\pi^2 N_1(N_1-1)}{256D^3}\\
 &\qquad +\frac{\pi^2 x_1 p^3}{512D^2}
 +O\left(\frac{(1+p)^2}{D^2}\right).
\end{align*}
With all marked points retained,
\begin{equation}\label{eq:regintro}
 \frac{\Cb(\NN(\mu))}{\cA(\NN(\mu))}
 =\frac{(D-1)(D-2)}{(D+k-1)(D+k-2)}
  \frac{\Cb(\NN(\mu^*))}{\cA(\NN(\mu^*))}.
\end{equation}
\end{theorem}

The terms in $N_3,N_4$ come from the order-five threshold.
In the diagram sum the double-zero term comes from two cylinders
whose circumferences
are in the ratio one to two. The term in $N_1(N_1-1)$ comes from a
cylinder adjacent to a slit torus. These two identifications
refer to the diagram sum. For the term in $x_1p^3$,
Corollary~\ref{cor:threepoles} also identifies the geometric
contribution. The remainder after the two
families and the pockets is $O(D^{-1})$, with sharp limiting
upper coefficient $3/8$ on $\NN(4^{g-1})$. In the holomorphic
principal stratum cylinders adjacent to a slit torus account
for the leading term in $\cA-\Cb$, as we also verify in
\eqref{eq:principalrest}.

The sharper expression for $\Cb$ in \eqref{eq:bbracket}
also records the effect of zeros of orders two, three and four.
For the total contribution outside the two families we obtain
\[
 (\cA-\Cb)(\NN(\mu^*))
 =\frac{p(p-1)(2D-p)}{64(D-1)(D-2)}+O(D^{-1}).
\]
This gives Conjecture~3 of \cite{AD} when regular points are
forgotten. With marked endpoints the proportion tends to
one if and only if $k=o(D)$. More generally, if $k/D\to c\ge0$,
the proportion tends to $(1+c)^{-2}$, and it tends to zero if
$k/D\to\infty$. For example, on $\QQ_g(1^{4g-4},0^{6g-6})$ we have
$k=D$. The total constant tends to $1/4$ and the two families
contribute $1/16$ in the limit. Thus the assertion cannot hold
without a restriction on $k$ if the marks are retained as endpoints.

There is a smaller range of markings in which the error estimate
itself is preserved.

\begin{corollary}\label{cor:marksrate}
With regular points retained as endpoints,
\[
 \cA(\NN(\mu))-\Cb(\NN(\mu))=O\bigl((1+p)^2/D\bigr)
 \quad\Longleftrightarrow\quad
 k=O\bigl((1+p)^2\bigr).
\]
In this range,
\[
 (\cA-\Cb)(\NN(\mu))
 =\frac{p(p-1)+16k}{32D}+O(D^{-1}).
\]
For $1\le k=o(D)$ the decrease in $\Cb$ due to marking is
asymptotic to $k/(2D)$.
\end{corollary}
\begin{proof}
Write $C_0=\Cb(\NN(\mu^*))$ and $C_k=\Cb(\NN(\mu))$.
By Proposition~\ref{prop:ordinary}, marking leaves the total constant unchanged. Thus \eqref{eq:regintro}
gives
\[
 C_0-C_k=C_0\,\frac{k(2D+k-3)}{(D+k-1)(D+k-2)}.
\]
The omitted contribution is the sum of the unmarked omission
and this loss. Both are nonnegative. Since $C_0\to1/4$, the loss
is comparable to $k/(D+k)$ uniformly in $k$. As $(1+p)^2=o(D)$,
the equivalence follows. For $k=o(D)$ the fraction is
$2k/D+O(k(k+1)/D^2)$. Since $C_0=1/4+O((1+p)/D)$, the loss is
asymptotic to $k/(2D)$ when $k\ge1$. For $k=O((1+p)^2)$ it is
$k/(2D)+O((1+p)^4/D^2)$. Adding the unmarked omission gives
the formula.
\end{proof}

\subsection{Earlier work}
For principal strata, Delecroix, Goujard, Zograf and Zorich \cite{DGZZ} expressed the volumes in terms of stable graphs and intersection numbers. They conjectured the product asymptotic in the holomorphic case \cite[Conjecture~1.9]{DGZZ}. Aggarwal \cite[Theorems~1.7 and~1.8]{Agg} proved the volume asymptotic for $20p\le\log g$ and the limit of the area constant for fixed $p$.
For fixed $p$, Yang, Zagier and Zhang \cite[Conjectures~1 and~2]{YZZ20}
proposed expansions to higher orders for both quantities in the
principal stratum. Here $D=6g-6+2p$. Since $x_1=2/3+O_p(1/D)$ in this case,
Theorem~\ref{th:area} gives the coefficient
$(p^2-9p+12+\pi^2/6)/192$ of $1/g$, in agreement with
Zhang and Zhao \cite[(10.9)]{ZZ}. As Zhang and Zhao explain in \cite[Section~10.3]{ZZ},
the coefficients of $g^{-1},g^{-2},g^{-3}$ in the additive
expansion of Yang, Zagier and Zhang are each one quarter of
the corresponding value printed after (91) in the revised manuscript \cite[p.~15]{YZZ20}.

For general strata, the prediction in \cite{AD} for the two boundary families rests on the classification of homologous saddle connections by Masur and Zorich \cite{MZ} and the formulae of Goujard \cite{Gou}. Rafi and Zorich \cite[Sections~6 and~7.1]{RZ} computed
the contributions of these two surgeries and of pockets in their
study of the limit with fixed genus and many simple poles.
We use the corresponding volume sums in large genus. Their dumbbell formula \cite[Proposition~5.1]{RZ} also gives
the coefficient in \eqref{eq:threepoles} under its hypotheses.
The uniform estimate for the remaining configurations requires
a separate argument.

For strata with odd orders, Chen, M\"oller and Sauvaget \cite{CMS} gave an intersection formula for volumes, and Chen, Goujard and M\"oller \cite[Corollary~1.3]{CGM} gave one for area constants. Duryev, Goujard and Yakovlev \cite{DGY} developed a graph expansion for completed volumes. M\"oller and Prado \cite{MPDR} expressed these completed volumes as
intersection numbers on the double ramification cycle. In
\cite[Theorems~1.3 and~1.5]{MP} they identified the KdV structure
of the completed series. They proved the leading asymptotic for both ordinary and completed volumes of odd strata for $p\le D^{1/3}$, with error $O(D^{-2/3})$.

For Abelian differentials, Sauvaget \cite[Theorem~1.1]{Sau19}
obtained an expansion under a lower bound on the entries of the
profile that depends on the order of the expansion. In our setting
the dependence on small orders appears explicitly in the coefficients.
For comparison, in the Abelian case Aggarwal
\cite[Theorem~1.3]{AggA} obtained an $O(1/g)$ error for the area
constant on connected strata. Chen, M\"oller, Sauvaget and Zagier
\cite[Theorem~1.5]{CMSZ} identified the first corrections for
volume and area on strata with positive orders.

\subsection{A common model for the two counts}
In the horizontal diagrams of \cite[Section~2]{ZZ}, one matching identifies the two occurrences of each saddle connection and another pairs boundary words into cylinders. We impose the perimeter equations on the positive length cone of the whole diagram. This avoids polynomial continuation of individual perimeter densities. The area weight gives a uniform bound on the cylinder
transform in each fixed stratum. In Section~\ref{sec:diag} we use
the identities of Eskin, Kontsevich and Zorich \cite{EKZ} to
pass to the limit in its integral.

In Section~\ref{sec:model} we give the two occurrences of each saddle connection independent exponential lengths of mean one. A word of $a$ letters then has a gamma-distributed perimeter. For words of $a$ and $b$ letters, the product of the two densities at the common perimeter $t$ contains the factor $\e^{-2t}$.
The sum over heights and twists supplies $g_0(t)=t/(1-\e^{-t})$.
The resulting exponential series starts at rate two, giving
\[
 U(a,b)=\frac{\Gamma(a+b)}{\Gamma(a)\Gamma(b)}\bigl(\zeta(a+b)-1\bigr).
\]
For the distinguished cylinder in the area count we take the limit of the product of the densities as the common perimeter decreases to zero. In the model this limit vanishes unless $a=b=1$. This accounts for the single loop at each end of the cylinder. The topology of the complement requires a separate argument.

The boundary permutation is the product of a permutation of prescribed type and a random matching, as in the polygon gluings studied by Gamburd \cite{Gamburd}, Chmutov and Pittel \cite[Theorem~2.2]{CP}, and Budzinski, Curien and Petri \cite{BCP}. For polygon degrees at least three, Chmutov and Pittel control bounded tests of the product after random conjugation. Here the sum over cylinder pairings is unbounded, and its weight depends on which letters share edges.

For the uniform permutation model each pair of cycles forms a row.
A row with $m$ letters contributes
$(2^m-2)(\zeta(m)-1)/(2m)$ after summing over the two cycle lengths
and accounting for rotations and the interchange of the two ends. This is
asymptotic to $1/(2m)$. Exponentiating the row series gives
$\sqrt{\Gamma(2-2z)}/\Gamma(2-z)$. Distinguishing two singleton
cycles multiplies the series by $\zeta(2)z^2/2$. The ratio of
coefficients therefore tends to $\zeta(2)/2$, which gives $1/4$
after multiplication by the arithmetic factor $3/\pi^2$.

Propositions~\ref{a:volprop} and~\ref{prop:areaformula}
express the two geometric quantities as sums of integrals.
Sections~\ref{sec:profile} and~\ref{sec:high} control the types of
the boundary permutation and the contribution of diagrams with many
cylinders. In Section~\ref{sec:local} a local Gaussian approximation
applies to long rows. We integrate the short rows exactly and treat
the diagrams in which two short cycles share an edge separately
in Section~\ref{sec:expose}. This gives both limits in
Section~\ref{sec:put}.

The two error estimates use different features of the comparison.
For the volume we must estimate the effect of identifying lengths.
Starting with \eqref{eq:raw}, Proposition~\ref{finite}
reduces the calculation to finitely many differences, one for
each edge whose two lengths are identified.
The possible poles of the resulting series have a simple feature.
Each monomial contributing to a pole omits at least one of the
lengths being identified. The two choices for its edge then cancel.
Proposition~\ref{mero} makes this argument precise.

The second cancellation, in Section~\ref{sec:end}, takes place after the character average. At even depth $2r$, where the depth is the number of
boxes below the first row, the leading operator is a sum over
matchings of $2r$ positions. For a fixed matching, specifying
any subset of its edges gives the same power $n^{-r}$.
The coefficients add up to a weight on a diagram with no free
end, which vanishes by the convention of
Section~\ref{sec:finite}. Proposition~\ref{prop:even}
proves this cancellation at every fixed positive even depth.
At odd depth the matching has one free position. A second term
of the same order comes from leaving one prescribed letter out
of the tuple. Summing the possible gaps between this letter and
its partner gives the density in Proposition~\ref{prop:odd32}.
This leads to the degree bounds of Proposition~\ref{lem:weight32}
and the volume interpretation in Section~\ref{sec:highest}.
In Section~\ref{sec:coeff32} the four-cycle in Lemma~\ref{lem:four32}
and the identity in Lemma~\ref{lem:evenidentityextra}
require the next term after the even-depth cancellation.
Proposition~\ref{lem:quarticpure} evaluates the identity
contribution to the highest powers of $p$.

For the area constant we start with \eqref{eq:areaformula}.
Deleting a cylinder gives the volume sums in \eqref{eq:surg}
for the two main families.
There are two normalizations. The width of a pocket must be
even on the integral grid, whereas the two families of loops
have width step one. Proposition~\ref{prop:pocket} gives the
resulting pocket formula. In Section~\ref{sec:loss} we isolate the
short rows where the deletion argument might fail. We begin with the long rows and
adjoin any row whose two sides both meet rows already present.
An unaccounted trace must occur among the remaining rows.
At the critical order every such row has a side of length at most
twelve in letters. The estimate for unequal word lengths in
\eqref{eq:tiltedmark} then allows us to sum over the opposite
side without a logarithmic loss. This is the main step in
Proposition~\ref{prop:exclusion32}. Proposition~\ref{prop:sharp}
then evaluates the contribution outside the two families and
the pockets.

For principal strata we sum the boundary terms by the genus and
pole count of the smaller side. To reach positive pole densities
we work instead with the quotient of two coefficients in the Hodge
series. The identity \eqref{eq:density-division} evaluates this
quotient recursively, including at $p=0$.
Finally Section~\ref{sec:marks}
derives \eqref{eq:regintro} from the area distribution of the
selected cylinders.

There is a shorter route to the three limits. Lemma~\ref{a:rough}
and Corollary~\ref{cor:upper} give the first two. For the third,
use the same lemma on each residual stratum in \eqref{eq:surg}.
All summands are nonnegative, so the uniform relative error is
preserved. The first sum evaluated in Section~\ref{sec:loss}
then gives \eqref{eq:bbracket} with relative error $o(1)$,
which suffices since $p=o(D)$. The hyperelliptic contribution
is negligible by the proof of Corollary~\ref{cor:upper}.
Proposition~\ref{prop:ordinary} treats regular markings.
The higher order volume estimates enter when we compare
the correction terms.

\subsection{Notation for the count}
We collect the notation used in both parts of the proof.
A letter is a horizontal germ at a singularity. An edge pairs
letters, and a row pairs the two boundary words of a cylinder.
After forgetting regular points the cycle counts are
$m_1(\sigma)=p$, $m_2(\sigma)=0$ and $m_{s+2}(\sigma)=N_s$ for $s\ge1$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
$D,\ D+k$ & dimensions before and after adding the regular marks\\
$n=2D$ & number of letters after forgetting the marks\\
$p,\ k,\ N_j,\ x_j$ & pole and mark counts, number of order-$j$ zeros and $N_j/D$\\
$\sigma,\ \alpha,\ \beta=\sigma\alpha$ & cyclic orders, edge matching and boundary permutation\\
$m_s(\sigma),\ m_s(\beta)$ & counts of cycles of length $s$ in the indicated permutation\\
$\varpi,\ K$ & pairing of the cycles of $\beta$ and number of rows\\
$m_i^+,m_i^-,m_i$ & lengths in letters of the sides of row $i$ and their sum\\
$q,\ \mathcal A$ & number and set of prescribed edges in the differences\\
$q_i$ & step of the integral width lattice of row $i$\\
$H,\ H_0,\ H_1$ & row cutoff $H$ and cycle cutoffs $H_0=H$, $H_1=H^3$\\
$t_j$ & number of edges with both ends in cycles of length at most $H_j$\\
$\starw,\ W(B)$ & geometric weight $I/2$ and auxiliary weight with shared pairs $B$\\
\bottomrule
\end{tabular}
\end{center}

%% file: diagrams.tex
\section{Diagrams in arbitrary parity}\label{sec:diag}

We first express the volume and the area constant as sums over horizontal diagrams. The formulae in this section hold at fixed signature with at least one singularity. The large-genus estimates begin in Section~\ref{sec:model}.

For now we omit regular marked points, so $\mu=\mu^*$. The number of horizontal germs is $n=\sum_i\kappa_i=2D$. Since at most $4g-4+p$ entries of $\mu$ are positive, we have $n\asymp g$ uniformly in the range of Theorem~\ref{th:volume}. We shall use
\begin{equation}\label{eq:err}
 L=1+\log n+p=n^{o(1)},\qquad \varepsilon_n=n^{-1/100}.
\end{equation}
In particular, any fixed power of $L$ times $n^{-1/80}$ is $O(\varepsilon_n)$.

\subsection{Two matchings}
Label the $\kappa_i$ outgoing horizontal germs at a singularity of angle $\kappa_i\pi$ in positive cyclic order. These cyclic orders define a permutation $\sigma$ on $n$ letters with labelled cycles of lengths $\kappa_i$. It has $p$ fixed points and no $2$-cycles.

Choose a perfect matching $\alpha$ of the letters uniformly at random and regard it as an involution. The permutation $\beta=\sigma\alpha$ is even, since $n-\ell(\mu^*)+D$ is even. As $n$ is even, so is the number of cycles of $\beta$. Denote this number by $2K$ and let $\varpi$ be any perfect matching of the cycles. We call the pairs of $\alpha$ \emph{edges} and the pairs of $\varpi$ \emph{rows} or \emph{cylinders}. The triple $\DD=(\sigma,\alpha,\varpi)$ is a diagram.

Give the two cycles of row $i$ opposite signs, $+$ and $-$. Each letter $u$ now belongs to a row $i(u)$ and carries a sign $\epsilon_u$. The edge $e=\{u,v\}$ gives the column
\[
 A_{\cdot e}=\epsilon_u \mathbf e_{i(u)}+\epsilon_v\mathbf e_{i(v)}
\]
of a $K$ by $D$ integer matrix $A$. Measure the edge lengths $x_e$ in units of the tile side length $1/2$. Let $e(u)$ be the edge containing $u$ and let $B_i x$ be the sum of the lengths on the positive side of row $i$, counted with multiplicity. Put
\[
 w_i(x)=\tfrac12\sum_{u:\,i(u)=i}x_{e(u)},\qquad
 E=\ker A,\quad \Lambda=E\cap\Z^D,\quad P=E\cap\R_{>0}^D.
\]
The two sides of each row have equal perimeter precisely when $Ax=0$. On $E$ their common perimeter in row $i$ is $w_i=B_ix$. The identity $\sum_i w_i=\sum_e x_e$ holds for every $x$.

Let $G$ be the multigraph with one vertex per row and an edge from $i(u)$ to $i(v)$ for each pair $\{u,v\}$ of $\alpha$. Loops are allowed. We call $G$ the \emph{row graph}. It records how
the cylinders meet, and the signs in $A$ record the linear part of
each gluing. The horizontal saddle connections give another graph
on the same edges. Its vertices are the singularities, and its
components are the orbits of $\langle\sigma,\alpha\rangle$ on the
letters. These are the horizontal singular leaves. The connectivity
test below concerns $G$ alone. In particular $G$ differs from the
cylinder graph of \cite{ZZ}.
The rank criterion below is the signed incidence criterion
of Zaslavsky \cite[Theorem~3.6]{Zas13}. We include its short proof to keep track of the
integer image as well.

\begin{lemma}\label{lem:index}
A diagram contributes to the count of connected non-square surfaces if and only if $G$ is connected, $\rank A=K$, and $P\ne\varnothing$. For such a diagram
\[
 A\Z^D=\{z\in\Z^K:\textstyle\sum_i z_i\equiv0\pmod2\},\qquad
 \ud\lambda_\Lambda=\frac{2}{\sqrt{\det(AA^t)}}\,\ud\mathcal H^{D-K}\big|_E,
\]
where $\lambda_\Lambda$ gives $\Lambda$ covolume one.
\end{lemma}
\begin{proof}
A step along the boundary of a regular neighbourhood of the horizontal graph crosses an edge by $\alpha$ and takes the next germ by $\sigma$. The boundary words are therefore the cycles of $\beta$. Insert a cylinder between each pair of words, reading its ends with opposite boundary orientations. Glue the two occurrences of each edge by the isometry reversing the induced boundary orientations. The permutation $\beta\alpha=\sigma$ describes the endpoint identifications. Each vertex has angle $\kappa_i\pi$ and is a singularity, so the cylinders are maximal. The graph of saddle connections has $\ell(\mu^*)$ vertices and $D$ edges. Attaching annuli leaves its Euler characteristic $\ell(\mu^*)-D=2-2g$ unchanged. Since paths can avoid the finitely many vertices, the surface is connected exactly when $G$ is connected.

This construction requires positive lengths with equal perimeters at the two ends of each cylinder, that is, $P\ne\varnothing$. Since $E$ is rational, approximation by rational vectors and scaling then give positive integral lengths.

An edge joining ends of opposite signs is glued by a translation. For equal signs the gluing is a half-turn followed by a translation. Reversing both coordinates on a cylinder switches the sign of its row. A choice of signs making every gluing a translation gives a consistent square root on the cylinders and across the edges. In particular the linear holonomy $(-1)^{d_i}$ around each vertex is trivial. All $d_i$ are then even and nonnegative, so the root extends over every vertex. Conversely, a global square root determines such a choice.

For connected $G$ these signs exist precisely when the rows of $A$ satisfy a nonzero linear relation. The signs themselves give a relation. Conversely, the two coefficients at the ends of each edge in a row relation have the same absolute value. By connectedness this value is constant, and the signs of the coefficients give the required switches.

Switch signs along a spanning tree so that its columns are signed differences. They generate the integer vectors of sum zero. If $A$ has full row rank, some remaining column has sum $\pm2$. This proves the image formula, since switching signs preserves the parity of the sum. The argument includes $K=1$.

Lift a basis of the image to $\Z^D$ and project the lifts orthogonally onto $E^\perp$. The projected lattice has covolume $2/\sqrt{\det(AA^t)}$. The original lifts together with a basis of $\Lambda$ give a unimodular basis of $\Z^D$. The two covolumes thus multiply to one, giving the stated density of $\lambda_\Lambda$.
\end{proof}

We call a diagram satisfying the three conditions of Lemma~\ref{lem:index} \emph{admissible}.

\subsection{Period lattice and counting}

Counting pillowcase covers gives a lattice count for quadratic
differentials \cite{EO06}. For a diagram description on the sphere
see \cite{AEZ14}. We specify the lattice here because its index
enters both counts. When all orders are even, the orientation cover
is unramified. We describe the period lattice in a way that also covers this case. Let $(\widehat S,\omega)$ be the connected orientation cover with involution $\iota$, and let $\widehat\Sigma$ be the inverse image of the singularities.

The lifts of simple poles are regular points fixed by $\iota$. Including them in the relative set leaves the anti-invariant integral subgroup unchanged. In the relative homology exact sequence the boundary coefficient at each added point must equal its own negative in a free abelian group, hence is zero. On a sphere with only poles we start with absolute homology. Write $H=H_1(\widehat S,\widehat\Sigma;\Z)$ and let $H^-$ be its anti-invariant subgroup. We claim that
\begin{equation}\label{eq:chain}
 H^-=(1-\iota_*)H.
\end{equation}
Lift a topological triangulation of the surface whose vertices are the singularities and marked points. We allow repeated vertices and sides. Open faces and open edges in the cover occur in pairs. For a relative $1$-chain $c$ representing an anti-invariant class, write $(1+\iota)c=\partial F$. Then $(1-\iota)F$ is an anti-invariant $2$-cycle. The fundamental class is invariant and there are no $3$-cells, so this cycle vanishes as a chain. Pairing faces gives $F=(1+\iota)F'$ over the integers. The chain $c-\partial F'$ is now anti-invariant. Pairing edges expresses it as $(1-\iota)c'$, and every edge is a relative cycle. This proves \eqref{eq:chain}, since the reverse inclusion follows from $\iota^2=1$. The argument of \cite[Lemma 2.1]{ZZ} thus applies even when $\iota$ exchanges the two lifts of a vertex.

It is important to keep the lifts of the poles on the right of
\eqref{eq:chain}. Adjoining these fixed points can enlarge the
image of $1-\iota_*$ even though it leaves $H^-$ unchanged. For instance, on the orientation torus
of $\QQ_0(-1^4)$, the image of this map on absolute homology is twice
the absolute homology group.

For the period functional $\ell_\omega$ on $H$, equation~\eqref{eq:chain} gives
\[
 \ell_\omega(H^-)=2\ell_\omega(H).
\]
Thus integrality on $H^-$ is equivalent to half-integrality on $H$ with respect to $\Z+\mathrm i\Z$. Integrating $\omega$ from any marked lift gives a map to the half-unit square torus. All marked lifts map to zero, so the map is independent of the base lift and intertwines $\iota$ with negation. It branches only over zero. The lifted grid thus has all branch points at vertices. If $\iota$ preserved an open square or an open side, its centre or midpoint would be a fixed point outside $\widehat\Sigma$. This is impossible. The grid descends to a square tiling of the original surface. Conversely, in the lift of such a tiling every relative class is represented by a chain of grid edges. This gives the period criterion and recovers the same grid by integration.

The surface decomposes into cylinders in either grid direction. For instance, a generic horizontal trajectory meets successive vertical sides at one of two complementary heights. The side, height and direction take only finitely many values, and the return rule is invertible. A horizontal ray from a singularity follows a similar finite rule until it reaches a singularity. It cannot enter a regular periodic trajectory, by uniqueness of backwards continuation.

For each diagram the discrete data consist of $x\in\Lambda\cap P$, heights $h_i\in\Z_{>0}$ and twists $r_i\in\Z/w_i(x)\Z$. The edges and crossing arcs have half-integral periods. Conversely these data realize the grid. A fixed rule on the letter labels chooses the starting germ in each word and hence the origin for the twist. This choice introduces no multiplicity. Interchanging the positive and negative ends merely changes the parametrization of the cylinder and its twist. The number of tiles is $N_{\rm tile}(S)=\sum_i h_iw_i(x)$ and the area is $N_{\rm tile}(S)/4$.

A fixed admissible diagram stays in one labelled component.
Indeed, allow real lengths in the convex positive cone, positive
heights and twists modulo one after division by the widths.
This parameter space is connected. The gluing varies continuously
and the rank test is unchanged. Thus the diagram sums below can
be restricted to a component before passing to the limit.

With the vertex labels fixed, the relabellings preserving $\sigma$ are independent rotations of its cycles. They form a group of order $\prod_i\kappa_i$. Its stabilizer at a set of metric data with twists is the label-preserving automorphism group of the surface. Indeed, each relabelling preserving the data extends over the cylinders, and an automorphism fixing one outgoing germ is the identity.
In fact it fixes an initial segment pointwise and preserves orientation,
so it is the identity on an open flat disc. Thus summing over $\alpha,\varpi$ and the metric data and dividing by $\prod_i\kappa_i$ gives the orbifold weights, as in \cite[Section 2.2]{ZZ}.

\subsection{The volume integral}
For a matrix $C$ of full row rank with $D$ columns we write
\[
 \int_{x>0}\delta(Cx-y)F(x)\ud x
 =\frac1{\sqrt{\det(CC^t)}}\int_{\{Cx=y,\ x>0\}}F(x)\,\ud\mathcal H^{D-\rank C}(x)
\]
and use the same convention in other dimensions. The inequalities $x_e>0$ are strict. In particular, a slice contained in a coordinate wall has integral zero. The sums over heights and twists give rise to the functions
\[
 f(w)=w/(\e^w-1),\qquad g_0(w)=\e^w f(w)=w/(1-\e^{-w}),\qquad f(0)=g_0(0)=1.
\]
For admissible diagrams define
\begin{equation}\label{eq:I}
 I(\DD)=2\int_{x>0}\delta(Ax)\,\e^{-\sum_e x_e}\prod_i g_0(w_i)\ud x.
\end{equation}
Since $\sum_iw_i=\sum_e x_e$, the weight in \eqref{eq:I} is $\prod_i f(w_i)$. Set $I=0$ for inadmissible diagrams. Two constants enter the normalization. The first comes from the radial integral and the second also accounts for the number of edge matchings. Write
\[
 \mathfrak a_D=\frac{\Gamma(D)}{2^{D+1}},\qquad
 \mathfrak b_D=\frac{\pi(2D-1)!!}{2^{D+1}\Gamma(D)}
 =\frac{\sqrt\pi}{2}\frac{\Gamma(D+1/2)}{\Gamma(D)}.
\]
To obtain the volume we average over edge matchings $\alpha$ and sum over all cylinder pairings $\varpi$.

\begin{proposition}\label{a:volprop}
For a fixed signature the normalized volume satisfies
\begin{equation}\label{eq:volformula}
 \frac{\Vol\QQ(\mu)}{M(\mu)}
 =\mathfrak b_D\,\E_\alpha\sum_{\varpi} I(\DD).
\end{equation}
\end{proposition}
\begin{proof}
We evaluate the same sum in period coordinates and in diagram coordinates. In period coordinates we have
\begin{equation}\label{eq:radial}
 \lim_{s\downarrow0}s^D\sum_{S\ {\rm integral}}\frac{\e^{-sN_{\rm tile}(S)}}{|\aut S|}
 =\mathfrak a_D\,\Vol\QQ(\mu).
\end{equation}
Insert a compactly supported continuous test function of $\sqrt s\,S$.
In a period chart the resulting expression is a lattice Riemann sum
with cell volume $s^D$. In a finite quotient chart one sums upstairs
and divides by the group order, which gives precisely the indicated
stabilizer weights. At $\sqrt s\,S=rS_0$ with $\mathrm{Area}(S_0)=1/2$
we have $sN_{\rm tile}(S)=2r^2$. Thus the radial integral, once the test
function is removed, is
$\int_0^\infty r^{2D-1}\e^{-2r^2}\ud r=\mathfrak a_D$.

To remove the compact support restriction we follow \cite[Section 2.2.1]{ZZ}. For a surface with at most $X$ tiles we have $\sum x_e\le X$. Projecting onto independent coordinates gives at most $X^{D-K}$ integral length vectors per diagram. If we prescribe $x_e=m$, we can take this coordinate first in a basis of the dual of $E$ and complete it with other coordinate restrictions, since $x_e$ is nonzero on $E$. This saves a factor of $X$. For row $i$ there are at most $\lfloor X/w_i\rfloor w_i$ choices of height and twist, hence at most $X^K$ choices for the diagram.

The total count is therefore $O_\mu(X^D)$, or $O_\mu(X^{D-1})$ with a prescribed horizontal saddle connection length. The first bound gives scaled mass $O_\mu(\eta^D)$ for $sN_{\rm tile}\le\eta$. For $sN_{\rm tile}\ge R$ with $R\ge2$ an integer, summing over unit intervals gives $O_\mu(\sum_{j\ge R-1}(1+j)^D\e^{-j})$.

It remains to control short saddle connections. One of scaled length $<\varepsilon$ has original vector $\pm v/2$ with $0<|v|<2\varepsilon/\sqrt s$ and $v\in\Z^2$. For each $v$, an element of $\mathrm{SL}_2(\Z)$ sends the vector to a horizontal vector of prescribed length and preserves the count. There are $O(\varepsilon^2/s)$ choices for $v$. Summing the second bound over them gives scaled mass $O_{\mu,R}(\varepsilon^2)$ for surfaces with $sN_{\rm tile}(S)\le R$ and a short saddle connection. On a compact interval of positive areas the locus with shortest saddle connection of length at least $\varepsilon$ is compact in a fixed stratum \cite[p.~4 and proof of Lemma~7.4]{EMR}. This proves \eqref{eq:radial}. These estimates apply to all valencies.

In diagram coordinates, summing over twists and heights gives $\prod_i s^{-1}f(sw_i)$. The remaining Riemann sum has factor $s^{D-K}$ and tends to $\int_P\prod f(w_i)\ud\lambda_\Lambda=I(\DD)$ by Lemma~\ref{lem:index}. The boundary of the cone lies in finitely many hyperplanes, and a polynomial times $\e^{-\sum x_e}$ bounds the integrand. Dividing by the order of the rotation group gives
\begin{equation}\label{eq:raw}
 \mathfrak a_D\Vol\QQ(\mu)
   =\frac{1}{\prod_i\kappa_i}\sum_{\alpha,\varpi}I(\DD).
\end{equation}
There are $(2D-1)!!$ choices of $\alpha$. Dividing by $\mathfrak a_DM(\mu)$ and replacing the sum over $\alpha$ by its average gives \eqref{eq:volformula}.
\end{proof}

\smallskip
\noindent\emph{Marked vertices.}
In Section~\ref{sec:geometry} deletion may turn a
zero into a regular marked point. Formula~\eqref{eq:raw} applies
with the marks retained. To see this, start with a stratum of
dimension $d$ having at least one singularity. Add $r$ labelled
regular points and count cylinders relative to them. Each new
vertex has two germs. A closed leaf through one or more marks
becomes a boundary made up of the arcs between successive marks.
The diagram now has $d+r$ edges.
Both lifts of each mark enter \eqref{eq:chain}, so the period condition
requires precisely that the marks be grid vertices. The twist count is unchanged, and
the rotation group acquires a factor of two per new vertex.

On forgetting the marks the grid stays the same. A surface with $N$
tiles has $2N$ grid edges and $N+2-2g$ vertices by Euler's formula,
hence $N-d$ regular vertices. By orbit--stabilizer the total weight
above this grid is its old weight times $\fall{N-d}{r}$. Thus the
marked radial sum is obtained by inserting $s^r\fall{N-d}{r}$ into
the unmarked sum. The leading term $(sN)^r$ multiplies the limit
in \eqref{eq:radial} by $\Gamma(d+r)/\Gamma(d)$, by the same radial
integral. The exponential tail bound there applies also with this
fixed polynomial weight, and the lower terms tend to zero.
Each mark doubles the volume, as follows from the fibre measure
in the proof of Lemma~\ref{a:rough} below. That calculation uses
only \eqref{eq:chain} and the radial normalization. Thus the new
limit is $\mathfrak a_d\Gamma(d+r)/\Gamma(d)$ times the unmarked
volume, or $\mathfrak a_{d+r}$ times the marked volume. On the
diagram side the same Riemann sum now uses $d+r$ in place of $d$.
This proves the assertion. We still remove the regular marks
before applying any asymptotic estimate for permutations.

\smallskip
\noindent\emph{One cylinder.} We check the lattice normalization
in the absence of regular marks.
Suppose $a$ edges occur once on each side and $m,r\ge1$ edges
occur twice on the first and second sides respectively. Then
$D=a+m+r$. The factor two in \eqref{eq:I} cancels the divisor two
in the equation equating the two sums of repeated lengths.
Let $t$ be their common sum and $s$ the sum of the $a$ shared
lengths. The perimeter is $s+2t$. For $a>0$ the measure on these
two sums is
\[
 \frac{s^{a-1}t^{m+r-2}\ud s\ud t}
 {(a-1)!(m-1)!(r-1)!}.
\]
For $a=0$ take unit mass at $s=0$ in the first factor. Integrating
$f(s+2t)$ first at fixed perimeter and then over the perimeter gives
\[
 \frac{I(\DD)}{\mathfrak a_D}=2^{a+2}\binom{m+r-2}{m-1}
                  \frac{\zeta(D)}{(D-2)!}.
\]
Grouping the labelled diagrams in \eqref{eq:raw} by their
unlabelled ribbon graph recovers
\cite[Proposition~2.3]{DGZZone}.

For the comparison with independent lengths it is convenient to
remove the lattice index from the integral. Put
\begin{equation}\label{Z}
 \starw=\tfrac12 I(\DD),\qquad
 Z_\sigma=\E_\alpha\sum_\varpi \starw .
\end{equation}
In particular $\Vol\QQ(\mu)/M(\mu)=2\mathfrak b_D Z_\sigma$.

\subsection{The area constant and the limit at zero width}

The square-tiled count with weight $\sum_i h_i/w_i$,
summed up to a bound on the number of tiles, gives the area
constant. Delecroix, Goujard, Zograf and Zorich
\cite[(2.10)]{DGZZ} give the formula for quadratic
differentials and attribute it to Chen and Eskin. Chen's
account \cite[Appendix~A]{Chen} treats Abelian differentials.
For the related weighted count of pillowcase covers see
Goujard and M\"oller \cite[Proposition~8.3]{GM}.
We need a formula for each diagram with an exponential weight,
including the lattice spacing of the distinguished width.
In Section~\ref{sec:geometry} we will also restrict the lengths
of the other parallel saddle connections.

In this count, a cylinder of width $w$ and height $h$ has weight $h/w$. The $w$ possible twists cancel the denominator. After scaling, the sum over heights gives a weight of order $w^{-2}$ for each fixed width. We must therefore keep track of the integer widths in a diagram.

For an admissible $\DD$ let $q_i$ be the positive generator of $B_i\Lambda\subset\Z$. A positive rational point of $E$, multiplied by a common denominator, gives an element of $\Lambda$ with positive width. Thus $q_i$ exists and $B_i$ is independent of the rows of $A$. Define
\begin{align}
 I_i(\DD)&=\frac{2\zeta(2)}{q_i}\lim_{t\downarrow0}
 \int_{x>0}\delta(Ax)\delta(B_ix-t)\,
     \e^{-\sum x_e}\prod_{j\ne i}g_0(w_j)\ud x,\label{eq:mark}\\
 I_\bullet(\DD)&=\sum_{i=1}^K I_i(\DD).\nonumber
\end{align}
Set both weights to zero for inadmissible diagrams. The limit from positive widths in \eqref{eq:mark} is essential. A coordinate may vanish identically on the limiting slice, in which case substituting $t=0$ would give an empty intersection with the strict positive orthant. The examples below exhibit this phenomenon.

Summing over the choice of cylinder gives the numerator of the volume-weighted area constant. For an empty stratum both sums below vanish. We use the area constant only on nonempty components.

\begin{proposition}\label{prop:areaformula}
The limits in \eqref{eq:mark} exist. If $\mathcal C$ ranges over all components with their labelled volumes, then
\begin{equation}\label{eq:areaformula}
 \frac{1}{M(\mu)}\sum_{\mathcal C}\cA(\mathcal C)\Vol\mathcal C
 =\frac3{\pi^2}\mathfrak b_D\,\E_\alpha\sum_{\varpi}I_\bullet(\DD).
\end{equation}
\end{proposition}
\begin{proof}
We first compute the arithmetic sum at each fixed width. We then
identify the limit of the full area integral by weak convergence.
Unfolding relates these two calculations. For later use we keep
a bounded weight on each cylinder in the unfolding step.

\smallskip
\noindent\emph{The width slice.} Weight the sum in \eqref{eq:radial} by $m(S)=\sum_i h_i/w_i$. Fix a diagram and distinguish its $i$th cylinder. After summing over twists, the height of this cylinder carries an extra factor $h_i$.

Put $d=D-K$, $E_0=E\cap\ker B_i$ and $\Lambda_0=E_0\cap\Z^D$. Choose $v\in P$ with $B_iv=1$. Extend a basis of $\Lambda_0$ to a basis of $\Lambda$ by a vector of width $q_i$. This vector differs from $q_i v$ by an element of $E_0$, so replacing it by $q_i v$ is a shear. In the coordinates $x=tv+y$ the normalized measure on $E$ is $q_i^{-1}\ud t\,\ud\lambda_{\Lambda_0}(y)$.

Write $G_i(x)=\prod_{j\ne i} f(w_j(x))$ on the cone and extend it by zero outside. Before division by the rotation group, the scaled sum for this choice of $i$ is
\[
 \sum_{r\in q_i\Z_{>0}}\frac{s^2\e^{-sr}}{(1-\e^{-sr})^2}
 T_s(r),\qquad
 T_s(r)=s^{d-1}\!\!\sum_{\substack{x\in\Lambda\cap P\\B_i x=r}} G_i(sx).
\]
For fixed $r$, the vector $sx-srv$ ranges over a translate of $s\Lambda_0$ subject to positivity of $sx$. Each coordinate that vanishes identically on $E_0$ becomes positive upon adding $tv$ for $t>0$. The remaining coordinates cut out proper hyperplanes in $E_0$. Away from these hyperplanes the cone indicators converge locally uniformly as $t\downarrow0$. On a fixed ball in $E_0$, cells meeting the $\eta$-neighbourhood of one such hyperplane lie within distance $\eta+O_{\DD}(s)$ of it. Their total normalized volume is $O_{\DD,\mathrm{ball}}(\eta+s)$, independently of the translate. Thus, subject to the tail estimate below,
\[
 T_s(r)\longrightarrow
 J_i:=\lim_{t\downarrow0}\int_{E_0}\one_P(tv+y)G_i(tv+y)\ud\lambda_{\Lambda_0}(y).
\]
In dimension zero we use counting measure. To estimate the tails, put $u=\sum_{j\ne i}w_j(sx)$, so that $\|sx\|_1=sr+u$. For $0<s\le1$, in the region $j\le u<j+1$ a packing bound gives scaled grid mass $O_\DD((1+sr+j)^{d-1})$, while $G_i(sx)\le(1+u)^{K-1}\e^{-u}$. The same bounds hold for the corresponding integral. Summation gives $T_s(r)\ll_\DD(1+sr)^{d-1}$. Since $z^2\e^{-z}(1+z)^{d-1}/(1-\e^{-z})^2$ is bounded on $(0,\infty)$, the summands in the width sum are $O_\DD(r^{-2})$.

For fixed $r$ the height factor tends to $r^{-2}$. Summing over the positive multiples of $q_i$ gives $\zeta(2)J_i/q_i^2$. To compare this expression with \eqref{eq:mark}, disintegrate the measure in Lemma~\ref{lem:index} using $x=tv+y$. For $t>0$ this gives
\[
 2\int_{x>0}\delta(Ax)\delta(B_i x-t)G_i(x)\ud x
 =\frac{1}{q_i}\int_{E_0}\one_P(tv+y)G_i(tv+y)\ud\lambda_{\Lambda_0}(y).
\]
The exponential weight in \eqref{eq:mark} supplies a further factor $\e^{-t}$, which tends to one. Thus $I_i=\zeta(2)J_i/q_i^2$. One factor $q_i^{-1}$ comes from slicing the lattice and one from the prefactor in \eqref{eq:mark}.

\smallskip
\noindent\emph{Passage to invariant measures.} To identify the sum just computed with an area constant, we average over the space of unimodular lattices. Let $\mathcal X$ be the full stratum or any union of its components. Write $\nu$ for the unnormalized slice measure on $\mathcal X$ and put
\[
 \rho_s=s^D\!\!\sum_{S\in\mathcal X\ {\rm integral}}
       \frac{\e^{-sN_{\rm tile}(S)}}{|\aut S|}\,\delta_{S_0},
 \qquad
 \bar\rho_s=\int_{\slt(\R)/\slt(\Z)} A'_*\rho_s\,\rd A',
\]
where $S_0$ denotes $S$ rescaled to area $1/2$ and the Haar measure has mass one. The second expression is well defined by $\slt(\Z)$-invariance of $\rho_s$. The radial projection to area $1/2$ is continuous away from the origin. The tightness estimates in the proof of \eqref{eq:radial} give weak convergence $\rho_s\to \mathfrak a_D\nu$ against bounded continuous functions. Bounded convergence and invariance of $\nu$ then give $\bar\rho_s\to \mathfrak a_D\nu$.

At each tile count the $\slt(\Z)$-orbits are finite. Averaging the
uniform probability on such an orbit gives the invariant probability
on its arithmetic Teichm\"uller curve. Indeed for the stabilizer
$\Gamma$ of an orbit point in $\slt(\Z)$ this average is the image
of normalized Haar measure on $\slt(\R)/\Gamma$.
This orbit is closed. To see this, take a sequence $A_j$ escaping
compact sets modulo $\Gamma$. Since $\Gamma$ has finite index in
$\slt(\Z)$, the shortest nonzero vector $A_jv_j$ of $A_j\Z^2$
tends to zero in length by the compactness criterion for lattices.
On the fixed grid surface, every primitive direction $v_j$ has a
saddle connection of vector $a_jv_j$ with $a_j$ uniformly bounded.
Indeed, send $v_j$ to the horizontal unit vector by an integral
unimodular matrix and use the finiteness of the grid orbit.
Hence the shortest saddle connection on the transformed surface
tends to zero. The orbit map is therefore proper.
It follows that
$\bar\rho_s$ is a countable positive combination of these probabilities.

\smallskip
\noindent\emph{Measurability of the cylinder count.}
Use a countable atlas of flat
triangulations with vertices at the singularities. In a chart, a
saddle connection is an edge or has a finite itinerary through
triangles. Finiteness follows by using sectors at its endpoints and
regular discs on the remaining compact segment. For each itinerary,
developing the triangles gives a straight segment between specified
vertices. Crossing the indicated open sides in order is a finite
Borel test in the periods. For a proposed pair of boundary words,
cut along the union of their segments. Their incidences and cyclic
orders, and hence the components of the cut surface, are determined
by subdividing the triangles along these segments. The test for an
annulus with the prescribed boundary sides, no interior singularities
and angle $\pi$ at every boundary corner is again Borel. Such an
annulus is a maximal cylinder, as one sees by doubling it to a flat
torus. Its area and circumference are Borel by the same subdivision.
Recording the sides of the boundary words distinguishes the annuli.
Choosing the first description of each annulus in a fixed enumeration
removes repetitions. This gives countable Borel sums in each chart,
which descend under the finite chart groups.

Let $\varphi$ be a nonnegative continuous radial function of compact
support on $\R^2$ with integral one. For a maximal cylinder $Z$ on
$S$, denote by $v_Z$ its circumference vector up to sign after
rescaling $S$ to area one. Write
\[
 u_Z=\frac{\mathrm{Area}(Z)}{\mathrm{Area}(S)},\qquad
 \Phi_b(S)=\sum_Z u_Z\,b(S,Z)\,\varphi(v_Z),\qquad \Phi=\Phi_1 .
\]
The sum counts each unoriented cylinder once. Here $b$ is an
additional bounded nonnegative Borel factor. Radial symmetry removes
the choice of sign.

\smallskip
\noindent\emph{The integral of the area transform.}
For a fixed stratum the area weight gives a uniform bound.
We adapt the angular separation argument of Marchese, Trevi\~no
and Weil \cite[Lemma~4.3 and Proposition~4.4]{MTW}.
Take $R\ge1$ with $\operatorname{supp}\varphi\subseteq B_R(0)$.
On a surface of area one, write $w_Z$ and $\theta_Z$ for the
circumference and direction modulo $\pi$ of $Z$. Consider only
cylinders with $w_Z\le R$.
Two distinct such cylinders with intersecting interiors are transverse.
A closed leaf of $Z'$ meeting $Z$ must cross the full height of $Z$
in at most one period, since its height in $Z$ is strictly monotone
during a crossing. Interchanging the cylinders gives
\[
 R^2|\sin(\theta_Z-\theta_{Z'})|
 \ge w_Zw_{Z'}|\sin(\theta_Z-\theta_{Z'})|
 \ge \max(u_Z,u_{Z'}).
\]
Give each $Z$ the open interval of radius $u_Z/(2R^2)$ about
$\theta_Z$ in $\R/\pi\Z$. Cylinders whose intervals contain a common
direction have pairwise disjoint interiors. There are at most $D$
of them, since each boundary component uses at least one sector
of angle $\pi$ at a singularity. These sectors have disjoint interiors,
even at a repeated vertex, and the total angle is $2\pi D$.
Integrating the multiplicity of any finite family of intervals gives
\[
 \sum_{w_Z\le R}u_Z\le \pi D R^2,\qquad
 0\le\Phi\le\pi D R^2\|\varphi\|_\infty .
\]

If $0\le b\le B$, then $\Phi_b\le B\Phi$. In particular the
same bound holds for $\Phi_b$ when $b\le1$. The factor $u_Z$ is
essential. For example, join a square torus of area $a$ to a sphere
with four simple poles of area $1-a$ along matching slits of length
$a^2$ with regular endpoints. This gives a surface in
$\QQ_1(2,2,-1^4)$. As $a\downarrow0$ there are $\asymp a^{-1/2}$
vectors $\sqrt a\,(j,1)$, $j\in\Z_{>0}$, of lengths in $[1/2,1]$.
Each is primitive, and its closed leaves on the torus have transverse
period at least $a$. Some leaves therefore avoid the slit and give a
cylinder of that circumference. For a test function positive throughout
this annulus the unweighted sum is unbounded.

Boundedness alone does not justify passage to the limit under weak convergence.
We use the argument of Eskin recorded by Matheus, M\"oller and
Yoccoz \cite[Remark~1.10]{MMY15} for sums of Lyapunov exponents.
Dozier \cite[Theorem~1.1 and Remark~1.1]{Doz19} proves continuity
of Siegel--Veech constants for converging ergodic probabilities in
the Abelian setting and discusses the holomorphic quadratic case.
Here we have a mixture of orbit measures and allow simple poles.
We replace $\Phi$ under the integral by a bounded continuous function
common to all measures in the mixture and to the limit.

For this step we may forget the labels. On each component the
labelling map is a finite orbifold covering. The sum of the local
degrees is constant, so normalized volume projects to normalized
volume. On a closed orbit Haar probability projects to Haar
probability. The transform $\Phi$ is unchanged. On an unlabelled
component we use the Masur--Veech theorem. The original work of
Masur and Veech \cite{Mas82,Vee82} concerns interval exchanges.
For general quadratic strata see Veech \cite[Theorem~0.2]{Vee86}
for ergodicity and
\cite{Vee90} for finiteness, as explained in the published version
of Lanneau \cite[Remark~1.3]{Lan}. On a closed orbit ergodicity
follows from transitivity.

We check regularity in the sense of Eskin, Kontsevich and Zorich
\cite[Definition~1 and the subsequent remarks]{EKZ}. This condition
concerns the \emph{image} under the orientation cover construction.
The cover doubles the area, so the area-$1/2$ slice maps
to unit-area Abelian differentials. This map is continuous and
equivariant. The choices $\omega$ and $-\omega$ give isomorphic
pairs by the deck involution. Thus the image probability is again
invariant and ergodic. We first check the local linearity and
measure requirements (i) and (ii) in \cite[Section~1.5]{EKZ},
then the thin-cylinder estimate (iii).

Suppose first that the cover has genus at least two. We explain why
no extra branches arise in the closure of the image. A preimage of
$(Y,\omega)$ is specified by an involution $\tau$ with
$\tau^*\omega=-\omega$ and the prescribed quotient data. There are
only finitely many such involutions. Locally they can all be tested
in a single orbifold chart. Indeed, lift the underlying pointed curves to
Teichm\"uller space, allowing permutations of zeros of the same order.
By proper discontinuity, after shrinking the chart, only elements
of the finite stabilizer of the central pointed curve can fix a
point in it. By continuity we may discard elements that
fail the sign condition at the centre. In a period chart centred at $(Y,\omega)$ the
condition for each remaining candidate is $\tau^*z=-z$, with
$z$ the full period vector. This follows from
local injectivity of periods applied to the action of $\tau$ followed
by change of sign. On this locus the quotient varies continuously
with constant topological type. In particular, the zeros fixed or
exchanged by $\tau$ are prescribed, and its remaining fixed points
give the simple poles. The latter vary locally as distinct sections
since the derivative of the involution there is $-1$. Consequently
a convergent sequence of covers has, on a subsequence, convergent
quotients of the same type. Both a component and a closed orbit
therefore have closed image.

On each resulting branch the cone over the component has periods
open in the anti-invariant subspace. Forgetting the regular lifts
of poles does not change this subspace. The kernel of the map
forgetting them in relative cohomology is invariant pointwise,
since each lift is fixed and the zero set is nonempty.
For an orbit the cone is locally open in the complex span of the
real and imaginary parts of the period vector, as these vary by a
real matrix of positive determinant. Both spaces are defined over
the reals. The image measures are the area disintegrations of
Lebesgue measure on these branches, up to normalization. This is
the period-coordinate definition for a component and follows from
invariance and transitivity for an orbit. Finite chart multiplicities
give constant factors on each sheet. Coincident branches
give the sum of these densities, and distinct linear branches
of the same dimension intersect in lower dimension.

For the same covers, two nonparallel cylinders of circumference
less than $\eta$ give nonparallel saddle connections of length
less than $\eta$ on their boundaries. Indeed each boundary contains
at least one zero, as the cover has genus at least two. By \cite[Theorem~1.3]{AMY} this event has
probability $o(\eta^2)$, even without a lower bound for the moduli.
If the cover is a torus, the only quotient here is the sphere with
four simple poles. The image is the space of unit-area tori with
Haar probability, and two nonparallel periods span area at least one.
This proves regularity in all cases.

For each of the two types of probability, the Siegel--Veech formula
\cite{Veech,EM} identifies the integral of $\Phi$ with the area
constant. By \cite[Theorem~2(a), (3.7), (3.10)]{EKZ} it is also the
integral of
\begin{equation}\label{eq:curvature}
 \frac3{\pi^2}\left(\Lambda_+(S)-\frac1{24}\sum_i\frac{d_i(d_i+4)}{d_i+2}\right).
\end{equation}
Here $\Lambda_+$ is the curvature function denoted by $\Lambda$ in
\cite[(3.5)]{EKZ}. Its mean is the sum of the largest $g$
Lyapunov exponents on the invariant part of absolute cohomology. In a local chart the Hodge metric is smooth, and
the Teichm\"uller disc varies smoothly in period coordinates.
The leafwise curvature therefore depends continuously on $S$,
and $|\Lambda_+|\le g$. For $g=0$ the invariant part has rank
zero and we take $\Lambda_+=0$. Thus
\eqref{eq:curvature} is bounded and continuous, also after pullback
to the labelled space. Both integrands are bounded for the fixed signature, so we obtain the same equality of integrals for the whole mixture. Applying weak convergence to
\eqref{eq:curvature} yields
\begin{equation}\label{eq:convarea}
 \int\Phi\,\rd\bar\rho_s\longrightarrow \mathfrak a_D\int\Phi\,\rd\nu<\infty .
\end{equation}

\smallskip
\noindent\emph{Unfolding.} To isolate the configurations of
Section~\ref{sec:geometry}, assume that the factor $b(S,Z)$ is
invariant under the simultaneous $\slt(\R)$ action on the surface
and the cylinder, and under uniform scaling. With this factor,
the arithmetic formula of \cite[Theorem~4]{EKZ} becomes
\begin{equation}\label{eq:unfold}
 \int\Phi_b\,\rd\bar\rho_s=
 \frac3{\pi^2}s^D\sum_{S\in\mathcal X\ {\rm integral}}
 \frac{\e^{-sN_{\rm tile}(S)}}{|\aut S|}\sum_{Z\ {\rm horizontal}} b(S,Z)\frac{h_Z}{w_Z}.
\end{equation}
Indeed, the cylinder boundaries consist of grid saddle connections, so all cylinder directions are rational. We index the directions by primitive vectors $v\in\Z^2$ modulo sign. The exponential and stabilizer weights are constant on each finite $\slt(\Z)$-orbit. For each $v$ choose an integral unimodular matrix carrying the horizontal unit vector to $v$. This matrix permutes the surfaces in the orbit and preserves the cylinder weights $b$. Thus, after averaging over the orbit, we may use the horizontal cylinders for direction $v$, with vectors $w_Zv/\sqrt{N_{\rm tile}(S)}$ on the surface of area one. Siegel's mean value formula \cite{Siegel45}, restricted to primitive vectors by M\"obius inversion and with opposite vectors identified, gives
\[
 \int\sum_{v\ {\rm primitive}/\pm}\varphi(A'v\,w_Z/\sqrt{N_{\rm tile}(S)})\,\rd A'
   =\frac{N_{\rm tile}(S)}{2\zeta(2)w_Z^2}.
\]
For completeness, write the columns of $A'$ as $v_0,v_0(u+\mathrm i y)$
in $\mathbb C$, where $v_0=y^{-1/2}\e^{\mathrm i\theta}$. Haar
measure is proportional to $\ud\theta\,\ud u\,\ud y/y^2$.
The modular domain has hyperbolic area $\pi/3$, and $0\le\theta<\pi$
accounts for the central sign. Thus the probability normalization is
$3/\pi^2$. Unfolding the primitive sum replaces the modular domain
by $0\le u<1$, $y>0$, since the stabilizer of the first column up
to sign consists of integral shears and their negatives. With
$R=y^{-1/2}$ the radial measure becomes $2R\ud R$, so the half-circle
integral is the full plane integral of the even test function.
This gives the stated factor since $3/\pi^2=1/(2\zeta(2))$.

Multiplying by $b(S,Z)w_Zh_Z/N_{\rm tile}(S)$ proves \eqref{eq:unfold}. All summands are nonnegative, so the same computation applies to the countable mixture. For $b=1$, equation~\eqref{eq:convarea} and the width limit give
\[
 \mathfrak a_D\sum_{\mathcal C\subset\mathcal X}\cA(\mathcal C)\Vol\mathcal C
 =\frac{3}{\pi^2\prod_l\kappa_l}
   \sum_{\alpha,\varpi:\,\DD\text{ in }\mathcal X} I_\bullet(\DD).
\]
For the full stratum the conversion from sums to expectations is the same as in \eqref{eq:raw}, giving \eqref{eq:areaformula}.
\end{proof}

To restrict the area formula to a family of cylinders, we consider the family and its complement together.

\begin{remark}\label{rem:testing}
Suppose $0\le b\le1$ and $F=\Phi_b$ and $H=\Phi_{1-b}$ are
lower semicontinuous at $\nu$-almost every surface, with respect
to all approaching surfaces. Then \eqref{eq:convarea} holds for
$F$. Indeed, in any compatible metric take the lower envelope
$F_*(S)=\lim_{r\downarrow0}\inf_{d(S,T)<r}F(T)$. It is nonnegative,
lower semicontinuous and equal to $F$ almost everywhere for $\nu$.
Since $F_*\le F\le\Phi$, the angular bound makes $F_*$ bounded.
The portmanteau theorem gives
\[
 \liminf_{s\downarrow0}\int F\,\rd\bar\rho_s
 \ge \mathfrak a_D\int F\,\rd\nu .
\]
Repeating
the argument for $H$ gives the reverse bound since $F+H=\Phi$ and
\eqref{eq:convarea} has a finite limit. In particular we need no
almost-everywhere assertion for the arithmetic measures. The
identity \eqref{eq:unfold} holds for every bounded nonnegative
invariant Borel weight. For convergence we will check the two
semicontinuity conditions in Lemma~\ref{lem:selector}.
\end{remark}

%% file: examples.tex
\subsection{The width lattice and the support of a trace}

Both the width step and the possible vanishing of the right limit can
be read off before evaluating any integral. Split the vertex $i$ of
$G$ into two vertices $i^+,i^-$. Attach each end of each edge to the
vertex corresponding to the sign of its letter at $i$. An edge with
one letter on each side becomes an edge from $i^+$ to $i^-$.
Write $G_i^{\rm sp}$ for this graph. Put
\[
 E_i^0=\ker A\cap\ker B_i,\qquad
 F_i=\{e:y_e=0\text{ for all }y\in E_i^0\}.
\]

\begin{lemma}\label{lem:widthtest}
In an admissible diagram $q_i=1$ if the split graph is connected
and $q_i=2$ otherwise. Moreover $I_i>0$ if and only if some
$y\in E_i^0$ satisfies $y_e>0$ for all $e\notin F_i$.
In that case every edge incident to $i$ lies in $F_i$.
\end{lemma}
\begin{proof}
Replace row $A_i$ by the two rows $B_i$ and $A_i-B_i$. The resulting
signed incidence matrix has full row rank, since a positive vector
in $\ker A$ has nonzero width. Each connected component therefore
has full row rank on its own columns. The spanning tree argument of
Lemma~\ref{lem:index} identifies the integer image by one even-sum
condition per component. Width $r\in\Z$ occurs on $\Lambda$ precisely
when $r(\mathbf e_{i^+}-\mathbf e_{i^-})$ belongs to that image.
Every component contains a split vertex, since $G$ was connected.
This proves the assertion about $q_i$.

In the coordinates $x=tv+y$ of Proposition~\ref{prop:areaformula},
the coordinates in $F_i$ are positive for every $t>0$. The other
coordinate walls have measure zero in $E_i^0$. Thus the limiting
integral $J_i$ is the integral of $\prod_{j\ne i}f(w_j(y))$ over
the relatively open set given by the stated strict inequalities.
The integrand is positive there, including at vanishing perimeters.
For $E_i^0=\{0\}$ the set is a single point of mass one, since
then $F_i$ consists of all edges.
Finally both side sums at $i$ vanish on $E_i^0$. At a nonnegative
point satisfying the strict inequalities, every summand in either
sum must therefore belong to $F_i$.
\end{proof}

\subsection{Two examples}

The index in Lemma~\ref{lem:index} is always two. The width step in Lemma~\ref{lem:widthtest} can vary even within one diagram.

\paragraph{Four simple poles on the sphere.}
For $\QQ_0(-1^4)$ the permutation $\sigma$ is the identity. Each of the three matchings gives two boundary words of length two, hence one cylinder. If $u,v$ are the edge lengths, then
\[
 A=(2,-2),\qquad B_1=(2,0),\qquad u=v,\qquad w=2u.
\]
The image of $A$ has index two. The lattice of lengths has free coordinate $u$, so the common width runs through the positive even integers. The volume integral and the marked sum are therefore
\[
 I=\int_0^\infty f(2u)\ud u=\tfrac12\zeta(2),\qquad
 I_\bullet=\sum_{r\in 2\Z_{>0}}\frac1{r^2}
 =\tfrac14\zeta(2).
\]
The second identity also follows from \eqref{eq:mark}, since the matrix with rows $A$ and $B_1$ has determinant of absolute value $4$. At width zero the positive slice is empty, although the limit from positive widths is nonzero. Summing over the three matchings gives $\Vol\QQ_0(-1^4)=2\pi^2$ and $\cA=3/(2\pi^2)$.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[ink!4] (0,0) rectangle (5,1.36);
\draw[dashed,ink] (0,0)--(0,1.36) (5,0)--(5,1.36);
\foreach \y/\col/\lab in {0/accent/u,1.36/link/v}{
\draw[\col,line width=1.1pt] (0,\y)--(5,\y);
\draw[\col,line width=1.1pt,-{Stealth[length=5pt]}] (.4,\y)--(1.6,\y);
\draw[\col,line width=1.1pt,-{Stealth[length=5pt]}] (4.6,\y)--(3.4,\y);
\foreach \x in {0,2.5,5}{\fill[ink] (\x,\y) circle (1.8pt);}
}
\foreach \x/\l/\u in {0/P/R,2.5/Q/S,5/P/R}{
\node[below] at (\x,0) {$\l$};
\node[above] at (\x,1.36) {$\u$};}
\foreach \x in {1.25,3.75}{\node[above,text=link] at (\x,1.36) {$v$};\node[below,text=accent] at (\x,0) {$u$};}
\node at (2.5,.68) {$w=2u=2v$};
\draw[-{Stealth[length=5pt]},ink] (5.55,.68)--(6.45,.68);
\draw[accent,line width=1.1pt] (7.25,.68).. controls (5.92,2.27) and (9.78,2.27)..(8.45,.68);
\draw[link,line width=1.1pt] (7.25,.68).. controls (5.92,-.91) and (9.78,-.91)..(8.45,.68);
\fill[ink!7,draw=ink] (7.85,.68) circle (.62);
\node at (7.85,.68) {$1$};
\node[right,text=accent] at (8.65,1.48) {$+2u$};
\node[right,text=link] at (8.65,-.12) {$-2v$};
\end{tikzpicture}\par\smallskip
\parbox{.91\linewidth}{\small\refstepcounter{figure}\label{fig:sphere}\textbf{Figure \thefigure.} Identify the dashed sides to form a cylinder. Fold each horizontal boundary along the indicated arrows. The four labelled points are simple poles. In the signed graph on the right each loop contributes twice to the same row.}
\end{minipage}\end{center}

\paragraph{A double zero on a torus.}
In $\mathcal Q_1(2,-1,-1)$ two cylinders in the same diagram can have different width steps.
Write $\sigma=(1\,2\,3\,4)(5)(6)$, keeping
the two poles distinct. We count the fifteen edge matchings
before dividing by the four rotations at the zero.

Suppose first that $5$ is paired with $6$. If the remaining pairs
are $(1\,3),(2\,4)$, the boundary words are $(1\,4\,3\,2)$ and
$(5\,6)$. The common perimeter is $2(u+v)$, where $u,v$ are the
lengths of the first two edges. Either of the other two matchings
is equivalent by rotation to $(1\,2)(3\,4)(5\,6)$. Its words are
$(1\,3),(2),(4),(5\,6)$. Pairing $(1\,3)$ with a singleton
would force a zero length. Pairing it with $(5\,6)$ gives
\[
 A=\begin{pmatrix}1&1&-2\\1&-1&0\end{pmatrix},\qquad
 \Lambda=\mathbb Z(1,1,1),\qquad (w_1,w_2)=(2u,u).
\]
In Figure~\ref{fig:torus} splitting the first row separates the loop
at the two poles from the other edges. Splitting the second row
leaves both new vertices attached to the first. Thus the two width
steps on the same ray are $2$ and $1$, as the lattice also shows.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \l/\r in {0/4,5.4/7.4}{
  \fill[black!4] (\l,0) rectangle (\r,1.12);
  \draw[densely dashed] (\l,0)--(\l,1.12) (\r,0)--(\r,1.12);
  \draw[thick] (\l,0)--(\r,0) (\l,1.12)--(\r,1.12);
 }
 \foreach \x/\y/\s in {0/0/Z,2/0/Z,4/0/Z,5.4/0/Z,7.4/0/Z}{
  \fill (\x,\y) circle (1.45pt) node[below=1pt] {$\s$};
 }
 \foreach \x/\s in {0/P,2/Q,4/P,5.4/Z,7.4/Z}{
  \fill (\x,1.12) circle (1.45pt) node[above=1pt] {$\s$};
 }
 \foreach \x/\s in {1/1,3/3,6.4/2}{
  \node[below=1pt] at (\x,0) {$\s$};
 }
 \foreach \x/\s in {1/5,3/6,6.4/4}{
  \node[above=1pt] at (\x,1.12) {$\s$};
 }
 \node at (2,.56) {$w_1=2u$};
 \node at (6.4,.56) {$w_2=u$};
\end{tikzpicture}\par\smallskip
\parbox{.91\linewidth}{\small\refstepcounter{figure}\label{fig:torus}\textbf{Figure \thefigure.} Pair the horizontal segments labelled $1,2$, $3,4$ and $5,6$, reversing the induced boundary orientations. Identify the vertical sides of each rectangle.
$Z$ is the double zero, $P,Q$ the poles. Each segment has length $u$.}
\end{minipage}\end{center}

If the poles are not paired, one edge joins two letters at the zero.
If these letters are adjacent, the two words have lengths one and five.
The longer word contains the partner of the singleton, so its perimeter is strictly larger. This
excludes eight matchings. For opposite letters there are four matchings.
For example, $(1\,3)(2\,5)(4\,6)$ gives $(1\,4\,6),(2\,5\,3)$.
The two edges incident to the poles have the same length $v$,
so the common width is $u+2v$ with $u$ the length of the opposite pair.

The three admissible cases thus have multiplicities $1,2,4$ before division by rotations. In the first case the edge joining the poles has length $u+v$. In the last case the perimeter equation is twice the difference of the lengths of the two edges at the poles. In each case the free variables give integral coordinates on the length lattice.

For a single cylinder of width $au+bv$, integrating first at fixed width gives
\[
 \int_{u,v>0} f(au+bv)\ud u\ud v
 =\frac1{ab}\int_0^\infty t f(t)\ud t
 =\frac{2\zeta(3)}{ab}.
\]
Thus the density against $\ud t$ is $t/(ab)$. The width step
is $\gcd(a,b)$, so the mass in the slice lattice is
$\gcd(a,b)t/(ab)$. Both tend to zero with $t$.

For the two-cylinder diagram we have
\[
 \int_0^\infty f(2u)f(u)\ud u
 =4\sum_{m\ge1}\frac{\lfloor(m-1)/2\rfloor}{m^3}
 =2\zeta(2)-\tfrac94\zeta(3).
\]
Expanding both factors of $f$ gives one term for each representation $m=2r+s$ with $r,s\ge1$. For even $m$ the numerator $4\lfloor(m-1)/2\rfloor$ is $2m-4$,
and for odd $m$ it is $2m-2$. The two corrections to $2\zeta(2)$
therefore sum to $-(4/8+2\cdot7/8)\zeta(3)$. On the ray the
zero-width kernel is trivial for either row, hence $J_1=J_2=1$.
The two width steps give marked contributions $\zeta(2)/4$
and $\zeta(2)$.
Summing over matchings before division by rotations, we obtain
\[
 \sum I=\frac{\zeta(3)}2+4\zeta(3)
       +2\left(2\zeta(2)-\frac94\zeta(3)\right)=4\zeta(2),
 \qquad \sum I_\bullet=\frac52\zeta(2).
\]
The terms in $\zeta(3)$ cancel. Since $\mathfrak a_3=1/8$,
\[
 \operatorname{Vol}\mathcal Q_1(2,-1,-1)
 =\frac{4\zeta(2)}{4\mathfrak a_3}=\frac{4\pi^2}{3},\qquad
 c_{\mathrm{area}}
 =\frac{3}{\pi^2}\,\frac{5\zeta(2)/2}{4\zeta(2)}
 =\frac{15}{8\pi^2}.
\]
Both values agree with Goujard \cite[(29) and Figure~14]{Gou}.

For further checks in small dimensions one can compare the volumes
with \cite[Appendix~A]{GouVol} and the area constants with
\cite[Remark~3, Table~4 and Section~6]{Gou} and, in genus zero,
\cite[(2.3)]{EKZ}.

%% file: model.tex
\section{A comparison for paired cycles}\label{sec:model}

The sphere in Figure~\ref{fig:sphere} shows why we compare the
integrals after averaging over diagrams. If the two occurrences of
each edge had independent lengths, both boundary words would have
perimeter density $t\e^{-t}$. Their product tends to zero as
$t\downarrow0$, whereas the actual trace is $\zeta(2)/4$.

Let $m_i^+$ and $m_i^-$ count the letters in the two cycles of row $i$. Write
\[
 m_i=m_i^+ + m_i^-,\qquad \Delta_i=m_i^+ - m_i^-,\qquad
 U_i=U(m_i^+,m_i^-).
\]
In the independent model the two perimeters of a row with $a,b$ letters are sums of $a$ and $b$ independent exponential variables of rate one. Integrating the product of their densities at a common perimeter with weight $g_0$ gives
\begin{equation}\label{eq:U}
 U(a,b)=\int_0^\infty \frac{t^{a+b-2}\e^{-2t}}{\Gamma(a)\Gamma(b)}g_0(t)\ud t
 =\frac{\Gamma(a+b)(\zeta(a+b)-1)}{\Gamma(a)\Gamma(b)}.
\end{equation}
Indeed, $g_0(t)=t\sum_{k\ge0}\e^{-kt}$, so termwise integration gives the sum over $k+2\ge2$. For a distinguished row we omit $g_0$ and take the right limit at zero. The product of the two densities is $t^{a+b-2}\e^{-2t}/(\Gamma(a)\Gamma(b))$, with limit $\one_{a=b=1}$. This gives two weights defined on \emph{all} pairings, including those for which the original diagram is inadmissible. We set
\[
 U(\DD)=\prod_i U_i,\qquad
 U_\bullet(\DD)=\sum_i\zeta(2)\one_{m_i^+=m_i^-=1}\prod_{j\ne i}U_j .
\]
We compare these weights with the integrals of Section~\ref{sec:diag}. The factor $2$ below is the lattice index in Lemma~\ref{lem:index}. A second factor $2$ will arise from the parity of the boundary permutation.

\begin{proposition}\label{prop:comparison}
Under the hypotheses of Theorem~\ref{th:volume}, the following estimates hold uniformly after removal of the regular markings.
\begin{align}
 \E_\alpha\sum_\varpi |I-2U|&=O(\varepsilon_n n^{-1/2}),\label{eq:compare1}\\
 \E_\alpha\sum_\varpi |I_\bullet-2U_\bullet|&=O(\varepsilon_n n^{-1/2}).\label{eq:compare2}
\end{align}
\end{proposition}

We prove Proposition~\ref{prop:comparison} in Section~\ref{sec:put}. We first compute the model sums for a uniform permutation. Their order of magnitude explains the factor $n^{-1/2}$ in both error estimates.

\subsection{The generating series}
For a permutation type $\rho\vdash n$ with $r_j$ cycles of length $j$,
put $z_\rho=\prod_j j^{r_j}r_j!$. A uniform permutation has type
$\rho$ with probability $1/z_\rho$. For any symmetric nonnegative
row weight $V(a,b)$ we sum over all types with $2K$ cycles and all
pairings of their cycles to obtain
\begin{equation}\label{eq:cyc}
 \sum_{\rho:\,\ell(\rho)=2K}\frac1{z_\rho}
      \sum_{\varpi}\prod_i V(m_i^+,m_i^-)
 = [z^n]\frac1{2^KK!}
       \left(\sum_{a,b\ge1}\frac{V(a,b)}{ab}z^{a+b}\right)^K.
\end{equation}
Ordering the pairs and choosing a positive end for each counts
every pairing $2^K K!$ times. For a given ordered list of lengths,
the $\prod_j r_j!$ assignments of the distinct cycles cancel the
factorials in $z_\rho$. Taking $V=U$ and summing over $K\ge0$
gives the generating function
\begin{align}
 F(z)&=\exp\left(\sum_{m\ge2}\frac{(2^m-2)(\zeta(m)-1)}{2m}z^m\right)
 =\frac{\sqrt{\Gamma(2-2z)}}{\Gamma(2-z)}.\label{eq:F}
\end{align}
For the first equality, sum $\Gamma(m)/(a!b!)=\binom ma/m$ over $a+b=m$ with both indices positive. For the second, use the expansion
\[
 \log\Gamma(2-z)=(\gamma_{\rm E}-1)z+
        \sum_{m\ge2}\frac{\zeta(m)-1}{m}z^m
 \quad (|z|<2),
\]
where $\gamma_{\rm E}$ is Euler's constant. The linear terms in $\tfrac12\log\Gamma(2-2z)-\log\Gamma(2-z)$ cancel. In the marked series we distinguish a pair of singleton cycles. This contributes a factor $\zeta(2)z^2/2$, leaving the other pairs unrestricted. The generating function for $U_\bullet$ is therefore $\zeta(2)z^2F(z)/2$.

Since $(2^m-2)(\zeta(m)-1)=1+O((2/3)^m)$, the series for $\log F(z)+\tfrac12\log(1-z)$ has radius of convergence at least $3/2$. The gamma quotient in \eqref{eq:F} gives the value $1/\sqrt2$ of $\sqrt{1-z}F(z)$ at $z=1$ by continuity. Hence $\sqrt{1-z}F(z)=1/\sqrt2+(1-z)B_0(z)$ with $B_0$ analytic for $|z|<3/2$. Convolving the exponentially decaying coefficients of $B_0$ with those of $(1-z)^{1/2}$ gives an $O(n^{-3/2})$ error. The binomial formula yields
\begin{equation}\label{eq:Fn}
 F_n=[z^n]F(z)=\frac1{\sqrt{2\pi n}}\bigl(1+O(1/n)\bigr),\qquad
 F_j\ll (1+j)^{-1/2}.
\end{equation}

The ratio of marked to unmarked coefficients thus tends to $\zeta(2)/2$. Multiplication by the arithmetic factor $3/\pi^2$ in \eqref{eq:areaformula} gives $1/4$. It remains to justify the use of the uniform permutation law and to control the dependence caused by using each edge length twice in the original diagram.

\subsection{A weight for each row}
A factor $u$ per row records the number of maximal horizontal
cylinders, irrespective of their heights. For integer surfaces
with a prescribed diagram and height vector in the orientation
cover locus, see
\cite[Theorem~4.23 and Corollary~4.24]{DGZZmeanders}.
Delecroix, Goujard, Zograf and Zorich \cite[Theorem~1.12 and Conjecture~2]{DGZZ22}
study the corresponding probability generating function for square-tiled
surfaces. They prove mod-Poisson convergence in the holomorphic principal
stratum and conjecture it for general non-hyperelliptic holomorphic
strata. We use the factor $\sqrt{\pi}/\Gamma(t/2)$ obtained by
normalizing \cite[Theorem~5.1]{DGZZ22} at $t=1$. Duryev, Goujard and Yakovlev \cite[Conjecture~8.1]{DGY}
allow a bounded number of poles. They also ask whether, with
probability tending to one, the singularities lie on a single
horizontal singular leaf and on a single vertical singular leaf.
For odd orders and bounded pole count, Zhang and Zhao
\cite[Theorem~1.3]{ZZ} prove both assertions. The companion paper
\emph{Cylinder counts and singular leaves in quadratic strata}
treats both assertions for zeros of either parity. Its estimate for
singular leaves uses Sections~\ref{sec:diag}--\ref{sec:put} below.
For the cylinder law it also uses the expansion through Section~12.1.
The first correction to that law uses the local calculations
of Sections~12.2--13.1.

Here we use positive real $u$ in the independent model to
bound exceptional diagrams. Write $F_N(u)=[z^N]F(z)^u$, so that $F_N=F_N(1)$.
By \eqref{eq:cyc},
\begin{equation}\label{F}
 F(z)^u
 =\exp\left(\frac u2\sum_{a,b\ge1}\frac{U(a,b)}{ab}z^{a+b}\right)
 =(1-z)^{-u/2}\exp(uB(z)),
\end{equation}
where $B(z)=\log F(z)+\tfrac12\log(1-z)$ is analytic on $|z|<3/2$
and $B(1)=-\tfrac12\log 2$. For fixed $T>0$, uniformly in $0<u\le T$,
\begin{equation}\label{a:coeff}
 F_N(u)=2^{-u/2}\frac{N^{u/2-1}}{\Gamma(u/2)}
         +O_T\big(u N^{u/2-2}\big)
 \qquad (N\to\infty).
\end{equation}
Indeed, write $\exp(uB(z))=\exp(uB(1))+(1-z)B_u(z)$.
On each closed disc of radius less than $3/2$ centred at zero
we have $B_u=O_T(u)$, with a constant depending also on the radius.
For $-1\le a\le T/2$ and $j\ge2$ the binomial formula gives
\[
 [z^j](1-z)^{-a}
 =\frac{\Gamma(j+a)}{\Gamma(j+1)}\frac1{\Gamma(a)}
 =j^{a-1}\bigl(1+O_T(j^{-1})\bigr)\frac1{\Gamma(a)}.
\]
The reciprocal gamma function vanishes at $a=0,-1$, so this
estimate also covers the polynomial cases. With $a=u/2-1$,
convolve these coefficients with those of $B_u$. The terms of
degree at most $N/2$ in $B_u$ cost $O_T(u N^{u/2-2})$ and the
rest cost $O_T(u\e^{-cN})$. For the constant $\exp(uB(1))$ use
$a=u/2$ and $1/\Gamma(u/2)=O_T(u)$. This proves \eqref{a:coeff}
with the factor $u$ uniform down to zero.

%% file: profiles.tex
\section{Cycle types of the boundary permutation}\label{sec:profile}

For fixed $\sigma$, the product $\sigma\alpha$ takes only $(n-1)!!$
values. We compare the probability of each \emph{cycle type} with its
probability under a uniform permutation of the prescribed sign. Since
the sum of the row weights over pairings can be large, we need a
relative error bound for each type with few cycles. For types with
many cycles an upper bound suffices. We choose the exponent $0.45$
strictly below $1/2$ so that the factorial in the pairing formula
dominates this bound.

Deleting letters in Section~\ref{sec:expose} can create fixed points
and transpositions in the first factor. We allow a small number of
letters in these cycles.

\begin{lemma}\label{lem:profile}
Let $N\ge2$ be even and let $\sigma_0$ be a permutation of $N$ letters with
at most $N^{1/30}$ letters in cycles of length at most two. For a uniform
perfect matching $\alpha_0$, write $P(\rho)$ for the probability that
$\sigma_0\alpha_0$ has type $\rho\vdash N$. Uniformly in $\sigma_0$
and all $\rho$ with $r$ parts,
\begin{equation}\label{eq:coarseprof}
 P(\rho)\le \frac{(C_0r)^{0.45r}}{z_\rho}.
\end{equation}
If $r\le N^{1/200}$ and $(-1)^{N-r}=\sgn(\sigma_0)(-1)^{N/2}$, then
\begin{equation}\label{eq:sharppr}
 P(\rho)=\frac{2+O(N^{-1/20})}{z_\rho}.
\end{equation}
Types of the opposite sign have probability zero.
\end{lemma}

\begin{proof}
Let $\chi^\lambda$ be the ordinary irreducible character of the symmetric
group indexed by $\lambda\vdash N$, and let $f^\lambda=\chi^\lambda(1)$.
The matching law is invariant under conjugation. We may therefore
conjugate $\sigma_0$ by an independent uniform permutation without
changing $P(\rho)$. The two factors are then independent and uniform
on their conjugacy classes. The class multiplication formula gives
\begin{equation}\label{eq:chars}
 z_\rho P(\rho)=
 \sum_{\lambda\vdash N}
 \frac{\chi^\lambda(\sigma_0)\chi^\lambda(2^{N/2})\chi^\lambda(\rho)}
 {f^\lambda}.
\end{equation}
Indeed, the average of an irreducible representation over a conjugacy
class is the scalar $\chi^\lambda/f^\lambda$ on that class times the
identity. To obtain \eqref{eq:chars}, multiply the two scalars, apply
character inversion and sum over the $N!/z_\rho$ elements of the resulting class.

\smallskip
\noindent\emph{Dimensions.}
Put $d=N-\max(\lambda_1,\lambda'_1)$. To estimate the character sum
we need two bounds on the degrees. We claim that
\begin{equation}\label{eq:witten}
 f^\lambda\ge c\e^{cd},\qquad
 \sum_{\lambda\vdash N}(f^\lambda)^{-s}=2+o_s(1)
 \quad\text{for every fixed }s>0.
\end{equation}
A partition and its transpose index representations that differ
by tensoring with the sign representation. We may therefore take the
first row to have length $l=N-d$. For $d\le l$, fix a standard order on the boxes below the
first row. Interleave them with the first row so that each prefix
contains at least as many first-row boxes as lower boxes. This gives
a standard tableau. Indeed, the $k$th lower box lies in a column of
index at most $k$, so the box above it is already present. The ballot
count gives
\[
 f^\lambda\ge \binom Nd-\binom N{d-1}
 \ge \frac1{d+1}\binom Nd\ge\frac{2^d}{d+1},
\]
with the second binomial coefficient taken to be zero for $d=0$.
If $d>l\ge N/(4\e)$, take a subdiagram of size $2l$ with the same
first row. Every standard tableau on it extends to $\lambda$, so we
can use the preceding bound with $d$ replaced by $l$. Finally, if
$l<N/(4\e)$, every hook length is at most $2l$, and the hook length
formula gives $f^\lambda\ge N!/(2l)^N\ge 2^N$.

For fixed $d$ the number of shapes is at most twice the number of
partitions of $d$. For $d>0$ this is $\exp(O(\sqrt d))$. Indeed, with
$x=1/\sqrt d$ the partition number is at most
\[
 \e^{dx}\prod_{j\ge1}(1-\e^{-jx})^{-1}
 =\exp\left(dx+\sum_{k\ge1}\frac{1}{k(\e^{kx}-1)}\right)
 \le \exp\big(dx+\zeta(2)/x\big).
\]
Together with the first estimate in \eqref{eq:witten}, this gives
a summable majorant in $d$. For each fixed $d>0$ the ballot bound
tends to infinity. By dominated convergence only the two
one-dimensional representations contribute to the limit. We also
obtain $f^\lambda\gg N$ for $d>0$ by using
$\binom Nd\ge\binom N2$ when $2\le d\le N/2$.

\smallskip
\noindent\emph{Types with few cycles.}
For a permutation $\gamma$ with $m_j(\gamma)$ cycles of length $j$, define
\[
 \sum_{i=1}^j e_i=\log_N\max\left(1,\sum_{i=1}^j i\,m_i(\gamma)\right),
 \qquad E(\gamma)=\sum_{i\ge1}\frac{e_i}{i}.
\]
The $e_i$ are nonnegative and sum to one. We use the estimate
of Larsen and Shalev \cite[Theorem~1.1(a)]{LS} in the quantitative
form of Teyssier and Th\'evenin \cite[(1.2), Theorems~1.3 and~1.6]{TT}.
Their $\mathrm{ch}^\lambda$ is our ordinary character $\chi^\lambda$.
For an absolute $C$ and every $N\ge2$,
\[
 |\chi^\lambda(\gamma)|\le
 (f^\lambda)^{(1+C/\log N)E(\gamma)}.
\]
In particular the error in the exponent is uniform in both the
permutation and the representation. The restriction
on short cycles in the first factor and the cycle type of the matching
give
\[
 E(\sigma_0)\le \frac13+\frac23\cdot\frac1{30}=\frac{16}{45},
 \qquad E(2^{N/2})=\frac12 .
\]
Since $1-16/45-1/2=13/90>0.14$, the product of the first two
characters in \eqref{eq:chars}, divided by $f^\lambda$, has absolute
value at most $(f^\lambda)^{-0.14}$ for large $N$.

We recall the cycle count bound of Teyssier and Th\'evenin
\cite[Proposition~5.1, (5.3)]{TT}. If the shortest cycle has
length $k$, put $s_i=\sum_{j\le i}j m_j$ for all $i\ge k$.
Summation by parts gives
\[
 E(\rho)\log N=\sum_{i\ge k}\frac{\log s_i}{i(i+1)},\qquad
 \sum_{i\ge k}\frac{s_i}{i(i+1)}=r.
\]
The second equality counts each cycle once. Jensen's inequality
with weights $k/(i(i+1))$ gives
$E(\rho)\le k^{-1}\log_N(kr)\le\log_N\max(r,2)$, since
$k\le2^{k-1}$. Thus $E(\rho)\le1/200$ for $r\le N^{1/200}$
and sufficiently large $N$.
Applying the same character estimate to $\rho$ now bounds each
summand in \eqref{eq:chars} by $(f^\lambda)^{-0.12}$ in absolute value. The sum over $d>0$ is
$O(N^{-0.06})$ by the bound $f^\lambda\gg N$ and
\eqref{eq:witten} with $s=0.06$. For compatible signs the trivial
and sign characters each contribute one, proving \eqref{eq:sharppr}.

\smallskip
\noindent\emph{Arbitrary types.}
For the third character we now use the Murnaghan--Nakayama rule.
We again transpose the initial diagram if necessary so that its
first row has length $N-d$. At each step there are at most
$1+\sqrt{2d}$ ways to remove a rim hook of a prescribed size.
To see this, recall that removable rim
hooks of size $h$ correspond to boxes of hook length $h$. For a diagram
$\nu$ with $k$ rows, mark the positions $\nu_i+k-i$ on the nonnegative
integers. The hook lengths in row $i$ are the differences between
$\nu_i+k-i$ and the unmarked positions below it. Moving a mark down
by $h$ to an unmarked position removes a rim hook of size $h$.

Boxes of the same hook length lie in distinct rows and columns.
If $u$ of them lie below the first row, their rows contain at least
$1+\cdots+u$ boxes in all. Keeping the original orientation of the
diagram during the removals, we can only decrease the number of
boxes below the first row. After $r$ removals the rule gives the bound
$|\chi^\lambda(\rho)|\le (1+\sqrt{2d})^r$.

We also have $|\chi^\lambda(\rho)|\le f^\lambda$ by unitarity.
Taking the weighted geometric mean of the rim hook bound and this
last bound with weights $0.9$ and $0.1$, and using the exponent
$-0.14$ from the first two characters, gives
\[
 z_\rho P(\rho)
 \le\sum_{\lambda\vdash N}(f^\lambda)^{-0.04}(1+\sqrt{2d})^{0.9r}
 \le C\sup_{d\ge0}\e^{-c'd}(1+\sqrt{2d})^{0.9r}.
\]
For the last inequality we split the power of the degree into two
factors of exponent $-0.02$ and apply one bound in \eqref{eq:witten}
to each. Since $(1+\sqrt{2d})^2\le C(1+d)$, the supremum is at most
$(C_0r)^{0.45r}$ after increasing $C_0$.
Increasing $C_0$ once more covers the finitely many smaller $N$ for
which the exponent $-0.14$ was not used. This proves \eqref{eq:coarseprof}.
\end{proof}

%% file: discrepancy.tex
\section{Discrepancy, metric bounds, and many cylinders}\label{sec:high}

The cycle lengths determine the model weights once the cycles have
been paired. The actual weights also depend on which cycles share edges.
A bound on the number of edges between unions of cycles will give a lower
bound on the determinant in the coarea formula. This will allow us to
sum the contributions of diagrams with many cylinders.

\subsection{An entropy bound for all unions of cycles}

For sets of letters $U,V$ put
\[
 N(U,V)=\#\{u\in U:\alpha u\in V\}.
\]
The count is directed, so an edge internal to $U$ contributes twice
to $N(U,U)$. We need this count for unions of cycles of
$\beta=\sigma\alpha$. Since the sets themselves depend on the matching,
we estimate the discrepancy for all such unions at once.

\begin{lemma}\label{lem:disc}
For $n$ sufficiently large and $T\ge L^2$, with probability at
least $1-\e^{-T}$, all unions $U,V$ of cycles of $\beta$ simultaneously
satisfy
\begin{equation}\label{eq:disc}
 \left|N(U,V)-\frac{|U||V|}{n}\right|
 \le C\left(\sqrt{\frac{T|U||V|}{n}}+T\right).
\end{equation}
\end{lemma}

\begin{proof}
Four colors record the four possible memberships of a letter in $U$
and $V$. We count colorings before sampling the matching. For each
coloring $c$ form the transition table
\[
 P_{ij}=\frac1n\#\{u:c(u)=i,\ c(\sigma u)=j\}.
\]
Both marginals of $P$ equal the empirical color distribution $x$.
A coloring is constant on the boundary cycles precisely when
$c(\beta u)=c(u)$ for every $u$. Replacing $u$ by $\alpha u$ gives
the equivalent condition $c(\sigma u)=c(\alpha u)$. Thus $\alpha$
must pair transitions $i\to j$ with transitions $j\to i$. This requires
$P$ to be symmetric and each $nP_{ii}$ to be even.

Write $H$ for entropy with natural logarithms and put
$\mathcal J=2H(x)-H(P)=\KL(P\|x\otimes x)$. We claim that the number
of colorings with table $P$ is at most
\begin{equation}\label{eq:entropy}
 \exp\{nH(x)-\tfrac23 n\mathcal J+O(p)\}.
\end{equation}
Choose a coloring uniformly among those with this table, assuming
that at least one exists. The logarithm of the count is the joint
entropy of the colors, at most the sum of the entropies on the cycles
of $\sigma$. On a cycle of length $l\ge3$, reveal the colors in cyclic
order. In the entropy chain rule we obtain an upper bound by conditioning
each color after the first only on its predecessor. After averaging over
the $l$ choices of starting point, the contribution at $v=\sigma u$ is
\[
 l^{-1}H(c(v))+(1-l^{-1})H(c(v)\mid c(u)).
\]
Replacing $l^{-1}$ by $1/3$ can only increase the bound, since
conditioning reduces entropy. There are no $2$-cycles. The same bound
holds with an error of at most $\log4$ for each of the $p$ fixed
points. Since the table is fixed, averaging the laws of
$(c(u),c(\sigma u))$ over $u$ gives $P$. Concavity of entropy and conditional
entropy now bounds the sum by
\[
 \frac n3 H(x)+\frac{2n}3\big(H(P)-H(x)\big)+O(p),
\]
which proves \eqref{eq:entropy}.

Fix a coloring whose table satisfies the symmetry and parity
conditions. The probability that $\alpha$ pairs opposite transitions is
\[
 \frac{\prod_i(nP_{ii}-1)!!\prod_{i<j}(nP_{ij})!}{(n-1)!!}
 =\exp\{-nH(P)/2+O(\log n)\}.
\]
We match each diagonal class internally and
choose a bijection between each pair of opposite off-diagonal classes,
with the convention $(-1)!!=1$. Stirling's estimate is uniform
since the table has bounded size. If either condition on the
table fails, the probability is zero.
The gain in the exponent comes from
$H(x)-\tfrac23\mathcal J-\tfrac12H(P)=-\mathcal J/6$.
Thus \eqref{eq:entropy} bounds the expected number of compatible
colorings with this table by $\exp(-n\mathcal J/6+O(L))$.
There are at most $(n+1)^{16}$ tables. Hence the probability that
some compatible coloring has $n\mathcal J>12T$ is at most
$\exp(-2T+O(L))\le\e^{-T}$ for large $n$.

For a compatible coloring let $a=N(U,V)$ and $b=|U||V|/n$.
Consider pairs of colors in which the first records membership in $U$
and the second records membership in $V$. The probabilities of this
event are $a/n$ and $b/n$ under $P$ and $x\otimes x$, respectively,
since $c(\sigma u)=c(\alpha u)$. Passing to the indicator of the event
cannot increase relative entropy. For Bernoulli parameters $s,t$ we
have $\KL(s\|t)\ge(s-t)^2/(2\max(s,t))$ when $\max(s,t)>0$,
by integrating the second derivative in $s$.
Thus whenever $n\mathcal J\le12T$,
\[
 (a-b)^2\le 24T\max(a,b)\le24T(b+|a-b|).
\]
The case $a=b=0$ is immediate. Solving the quadratic inequality gives
\eqref{eq:disc}.
\end{proof}

\subsection{Uniform bounds for slices}

The volume integral and the integral at a prescribed cylinder width
both involve an exponential density on an affine slice of the positive
orthant. A bound uniform in the position of the slice will also hold
as the width decreases to zero.

\begin{lemma}\label{lem:BL}
Let $C$ be an $r$ by $D$ matrix of full row rank, and let
$1/2\le\lambda_e\le2$. For every $y\in\R^r$,
\begin{equation}\label{eq:BL}
 \int_{x>0}\delta(Cx-y)\e^{-\sum_e\lambda_e x_e}\ud x
 \le \frac{2^r}{\sqrt{\det(CC^t)}}\prod_e\lambda_e^{-1}.
\end{equation}
\end{lemma}

\begin{proof}
Parametrize the affine space by $x=c+z$ with $Cc=y$ and $z\in\ker C$.
Let $p_e$ be the squared norm of the projection of the $e$th coordinate
vector onto $\ker C$. For $p_e>0$ write this projection as
$\sqrt{p_e}u_e$ where $\|u_e\|=1$. Then
\[
 0\le p_e\le1,\qquad
 \sum_{p_e>0}p_eu_eu_e^t=\id_{\ker C},\qquad
 \sum_e(1-p_e)=r.
\]
A constant coordinate contributes at most one, even if it makes the
positive slice empty. For the remaining coordinates we use the rank-one
geometric Brascamp--Lieb inequality of Ball \cite[Lemma~5]{Ball91}.
See also \cite[pp.~2--3]{BL}. On $\ker C$ we take weights $p_e$ and functions
\[
 t\longmapsto
 \one_{c_e+\sqrt{p_e}t>0}
 \exp\{-\lambda_e(c_e+\sqrt{p_e}t)/p_e\}.
\]
Their integrals are $\sqrt{p_e}/\lambda_e$, so the integral with
respect to the induced Euclidean measure is at most
\[
 \prod_{p_e>0}(\sqrt{p_e}/\lambda_e)^{p_e}
 \le \prod_e\lambda_e^{-p_e}
 \le 2^r\prod_e\lambda_e^{-1}.
\]
The empty product covers the zero-dimensional case. Dividing by the
coarea factor proves \eqref{eq:BL}.
\end{proof}

Take $C=A$ for $I$. For $I_i$ augment $A$ by the integer
row $B_i$. We use the
symmetric expression for $w_i$ in the integrand and the positive
side $B_i$ in the constraint. On $Ax=0$ they agree, while the
integer coefficients of $B_i$ will be useful for bounding minors.
For either weight $Y=I$ or $Y=I_i$ on an admissible diagram we obtain
\begin{equation}\label{eq:univ}
 Y\le \frac{C_1^K}{\sqrt{\det(CC^t)}}
 \left(\prod_i m_i\right)
 \exp\left\{-c\sum_i\Delta_i^2/m_i\right\}.
\end{equation}
To obtain the decay in the imbalances, fix a sufficiently small
absolute constant $\eta>0$. Use
$g_0(w_i)\le1+w_i\le C_\eta m_i\exp(\eta w_i/m_i)$.
The right side also bounds the factor one at a marked row.
For each edge $e$ put
\[
 \lambda_e=1+\sum_{u\in e}
 \left(\eta\epsilon_u\frac{\Delta_{i(u)}}{m_{i(u)}}-
       \frac{\eta}{2m_{i(u)}}\right).
\]
The signed part of the change of rates contributes
$\eta\sum_i(\Delta_i/m_i)(Ax)_i=0$ on the slice. The remaining change
introduces the factor $\exp(\eta\sum_i w_i/m_i)$ in the integrand.
Summing over the two endpoints of each edge gives
\[
 \sum_e(\lambda_e-1)=\eta\sum_i\frac{\Delta_i^2}{m_i}-\frac{\eta K}2,
 \qquad
 \sum_e(\lambda_e-1)^2\ll
 \eta^2\left(\sum_i\frac{\Delta_i^2}{m_i}+K\right).
\]
All the rates lie in $[1/2,2]$. Expanding $-\log\lambda_e$ gives
\[
 \prod_e\lambda_e^{-1}
 \le \exp\left\{O(\eta K)-(\eta-O(\eta^2))\sum_i\Delta_i^2/m_i\right\}.
\]
Choose $\eta$ small and apply \eqref{eq:BL}. For the marked trace,
the bound holds uniformly on the slices $B_i x=t>0$. Taking the
right limit in \eqref{eq:mark} and using $q_i\ge1$ proves
\eqref{eq:univ} in this case as well.

For the independent model the corresponding bound is
\begin{equation}\label{eq:Ubound}
 U(a,b)\le C\sqrt m\,\e^{-c(a-b)^2/m},\qquad m=a+b.
\end{equation}
Indeed, $\zeta(m)-1\ll2^{-m}$ and
$\Gamma(m)/(\Gamma(a)\Gamma(b))=(ab/m)\binom ma$.
Stirling's inequalities give a prefactor $O(\sqrt{ab/m})$,
and the binomial entropy bound gives the exponential in \eqref{eq:Ubound}.
A contributing mark changes a $(1,1)$ factor by the fixed ratio
$\zeta(2)/(\zeta(2)-1)$.

For fixed $\alpha$ with $2K$ boundary cycles, summing any of
$I,I_\bullet,U,U_\bullet$ over the pairings gives at most $n^{C_2K}$.
Indeed, $\det(CC^t)$ in \eqref{eq:univ} is a positive integer, each
$m_i\le n$, and there are $(2K-1)!!$ pairings and at most $K$ choices
of a mark. For the model weights the same bound follows from
\eqref{eq:Ubound} for any cycle type.

To sum over diagrams with many cylinders, we need each row to
contribute only the square root of its length, as in the model.
The discrepancy bound gives the required lower bound on the coarea
determinant after we omit rows of small total length.

\begin{lemma}\label{lem:signed}
On the event of \eqref{eq:disc}, every pairing has a subset $J$ of rows
such that
\[
 \sum_{i\notin J}m_i\le C'T,\qquad
 A_J A_J^t\ge\frac1{128}\diag(m_i:i\in J).
\]
Here $A_J$ retains all columns. For an admissible diagram and either
matrix $C$ in \eqref{eq:univ},
\begin{equation}\label{eq:detextend}
 \det(CC^t)\ge c_1^{K+1}\prod_{i\in J}m_i .
\end{equation}
\end{lemma}

\begin{proof}
We first test $A^t$ on vectors $z\in\{0,\pm1\}^K$. Call an endpoint
active if its row has a nonzero coefficient. Write
$M_z=\sum_i m_i|z_i|$ for the number of active endpoints and let
$b(z)$ count edges $e$ with $(A^tz)_e\ne0$. Split the active endpoints
into $U_+$ and $U_-$ according to the sign of $\epsilon_u z_{i(u)}$.
Both sets are unions of boundary cycles. The two endpoint contributions
cancel on exactly $N(U_+,U_-)$ edges with active endpoints.
If $M_z\ge C'T$, then \eqref{eq:disc} gives
\[
 N(U_+,U_-)\le \frac{M_z^2}{4n}
   +C\left(M_z\sqrt{T/n}+T\right)\le\frac{3M_z}{8}
\]
by taking $C'$ large, since $n\ge M_z$. At least $M_z/4$ active
endpoints remain, so $b(z)\ge M_z/8$.

Start with all rows. Whenever a vector supported on the remaining
rows satisfies $b(z)<M_z/8$, remove its support. At each step we put
zeros on the removed rows and use the full matrix. The chosen vectors
have disjoint supports. If any rows were removed, the sum $z$ of the
chosen vectors $z^{(j)}$ satisfies
\[
 b(z)\le\sum_j b(z^{(j)})<\frac18\sum_j M_{z^{(j)}}=\frac18 M_z .
\]
The total length $M_z$ of the removed rows is therefore less than $C'T$.
For every signed vector supported on the remaining rows $J$ we have
$b(z)\ge M_z/8$.

We pass to real vectors by the level-set argument for signed Cheeger
inequalities, as in \cite[Lemmas~4.1--4.2]{AL}. We give the details
to include loops and edges incident to removed rows. Let $y$ vanish
off $J$, put $S=\sum_i m_i y_i^2$, and set
$z_i(t)=\sgn(y_i)\one_{|y_i|^2>t}$. Then
\[
 \frac S8\le\int_0^\infty b(z(t))\ud t
 \le\sum_{e=\{u,v\}} |(A^ty)_e|
       \big(|y_{i(u)}|+|y_{i(v)}|\big)
 \le\|A^ty\|\sqrt{2S}.
\]
Indeed, the integral for one edge is the absolute difference of the
two squared magnitudes when the endpoint contributions have opposite
signs, and their maximum otherwise. The final inequality counts both
endpoints even for a loop. Squaring gives the asserted matrix bound.

Put $j=|J|$. By Cauchy--Binet the sum of the squared maximal minors
of $A_J$ is at least $128^{-j}\prod_{i\in J}m_i$. By the column norm bound,
each minor has absolute value at most $2^j$. Thus at least $512^{-j}\prod_{i\in J}m_i$ sets of $j$ columns
are independent in $A_J$. Each set remains independent in $C$ and
extends to a column basis since $C$ has full row rank. Each basis
contains at most $\binom{\rank C}{j}\le 2^{K+1}$ such sets, and its determinant is a
nonzero integer. Applying Cauchy--Binet to $C$ gives
\[
 \det(CC^t)\ge 2^{-(K+1)}512^{-j}\prod_{i\in J}m_i ,
\]
which proves \eqref{eq:detextend} with $c_1=1/1024$, also when
$J=\varnothing$.
\end{proof}

\subsection{Many cylinders and large imbalances}

Our standard choice of scales is
\begin{equation}\label{eq:scales}
 K_0=L^{100},\qquad \tau=L^{104},\qquad R=L^{106},\qquad H=n^{1/40}.
\end{equation}
The powers of $L$ separate the successive error estimates.
At $H=n^{1/40}$, \eqref{eq:err} gives $L^C/\sqrt H=O(\varepsilon_n)$ for every fixed $C$.
Only $H$ will vary, and it does not enter any of the three
conditions below. We call a pairing balanced in length if
\begin{equation}\label{eq:balance}
 |\Delta_i|\le\sqrt{\tau m_i}\qquad\text{for every }i.
\end{equation}
This condition refers only to the numbers of letters on the two sides
of each row. We can now restrict all four sums to balanced pairings with few
cylinders for which the discrepancy bound holds. The estimates remain valid with a bounded positive weight $u$ per
cylinder. Keeping the factor $u$ will also give a bound for the
remaining cylinders after some cycles are removed.

\begin{lemma}\label{lem:many}
Let $Y$ be any of $I,I_\bullet,U,U_\bullet$ and fix $T_0\ge1$.
Uniformly for $0<u\le T_0$, the contribution to
$\E_\alpha\sum_\varpi u^K Y$ from the failure of any of the conditions
\begin{equation}\label{eq:typ}
 K\le K_0,\qquad \eqref{eq:balance},\qquad
 \eqref{eq:disc}\text{ with }T=\tau
\end{equation}
is $O_{A,T_0}(u n^{-A})$ for every fixed $A>0$.
For $U,U_\bullet$ the same estimate for $K>K_0$ holds under the
uniform permutation weights $1/z_\rho$, with no contribution from
types with an odd number of cycles.
\end{lemma}

\begin{proof}
Since $K\ge1$ whenever there is a pairing, $u^K\le u T_0^{K-1}$.
For each $K>K_0$ apply Lemma~\ref{lem:disc} with $T=C_3KL$, where
$C_3>C_2+10+\log T_0$. This choice of threshold is at least $L^2$.
When the discrepancy bound fails, the expected contribution at this
$K$ is at most $u T_0^{K-1}n^{C_2K}\e^{-C_3KL}$ by the crude
estimate on the sum over pairings. We bound the probability of
failure without conditioning on the number of cycles. Summing
over $K>K_0$ gives $O_{A,T_0}(u n^{-A})$.

When the discrepancy bound holds, take the set of rows given by
Lemma~\ref{lem:signed}. Applying the
arithmetic--geometric mean inequality to $K$ numbers, with ones on $J$
and $m_i$ on the other rows, gives
\[
 \prod_{i\notin J}\sqrt{m_i}
 \le (1+CT/K)^{K/2}\le (C\sqrt L)^K .
\]
Consequently \eqref{eq:univ} and \eqref{eq:detextend} bound each true
weight by
\begin{equation}\label{eq:many}
 (C\sqrt L)^K\prod_i\left(\sqrt{m_i}\,\e^{-c\Delta_i^2/m_i}\right).
\end{equation}
The cost of summing over a mark is absorbed in $C^K$.
For the model weights \eqref{eq:many} follows directly from
\eqref{eq:Ubound} for every cycle type.

The right side of \eqref{eq:many} depends only on the paired cycle
lengths. For a single pair of total length $m$,
\[
 \sum_{a+b=m}\frac{\sqrt m}{ab}\e^{-c(a-b)^2/m}\ll \frac1m .
\]
In the range $a,b\ge m/4$ the prefactor is $O(m^{-3/2})$ and the
Gaussian sum is $O(\sqrt m)$. Outside this range the exponential is at
most $\e^{-cm/4}$ and the sum of the prefactors is
$O(m^{-1/2}\log(2m))$. Summing over $2\le m\le n$ costs $O(L)$.

In summing this upper bound we may include all matchings, even those
for which the discrepancy bound fails.
The original permutation has $p\le n^{1/30}$ fixed points and no
two-cycles for large $n$. Apply \eqref{eq:coarseprof} with $r=2K$
and then the pairing identity
\eqref{eq:cyc}. Retaining $m_i\le n$ for each row and dropping the
constraint on their sum gives a contribution for this $K$ of at most
\[
 u\,\frac{(CK)^{0.90K}}{2^K K!}(CT_0 L^{3/2})^K
 \le u\left(\frac{C_{T_0}L^{3/2}}{K^{1/10}}\right)^K
 \le u(C_{T_0}L^{-17/2})^K.
\]
Summing over $K>K_0$ gives $O_{A,T_0}(u n^{-A})$. Under the uniform permutation
law we may omit the factor $(CK)^{0.90K}$.

For $K\le K_0$, failure of \eqref{eq:disc} with $T=\tau$ costs at most
$u\e^{-\tau}n^{O_{T_0}(K_0)}$ in expectation. Failure of \eqref{eq:balance}
costs at most $u\e^{-c\tau}n^{O_{T_0}(K_0)}$ by \eqref{eq:univ}
and \eqref{eq:Ubound}. Both bounds are $O_{A,T_0}(u n^{-A})$, since
$K_0\log n\le L^{101}$ and $\tau=L^{104}$.
\end{proof}

%% file: local.tex
\section{Local comparison for few cylinders}\label{sec:local}

The length at which we separate short and long rows plays two
different roles. To estimate the volume we need a small relative
error on the long rows. For the area bound we need only positivity
of their density and an upper bound for the integral. We can then
take a much smaller cutoff, so fewer edges join short cycles.

Throughout this section and Section~\ref{sec:expose} we allow
\begin{equation}\label{eq:rangeH}
 L^{4000}\le H\le n^{1/40},\qquad
 \epsilon_H=\frac{L^{1000}}{\sqrt H}.
\end{equation}
All constants are uniform in this interval. It is nonempty for
large $n$ by \eqref{eq:err}. We have $\epsilon_H\le L^{-1000}$
throughout, and $\epsilon_H=O(\varepsilon_n)$ at the upper endpoint.
The other scales in \eqref{eq:scales} stay fixed.

Assume for now that the diagram satisfies \eqref{eq:typ}.
Call row $i$ \emph{short} if $m_i\le H$ and \emph{long} otherwise.
For $a,b\in\{\mathrm s,\mathrm l\}$ let $\mathcal E_{ab}$ consist of
edges whose ends lie in rows of the indicated sizes, short or long,
in either order. Set
\[
 \mathcal E_{\rm s}=\mathcal E_{\rm ss}\cup\mathcal E_{\rm sl},
 \qquad
 J_0=\{i:\text{row }i\text{ meets an edge of }\mathcal E_{\rm ss}\}.
\]
We call the edges in $\mathcal E_{\rm ss}$ internal. They may be loops.
At most $KH=o(n)$ letters belong to short rows, so there is at least
one long row.

Fix the lengths in $\mathcal E_{\rm s}$ and integrate over those in
$\mathcal E_{\rm ll}$. The long equations then have an approximately
Gaussian density. The short equations can be treated exactly, even
as a distinguished width tends to zero. Only the rows of $J_0$ can
share a variable with another short row or use it twice.

\subsection{A density estimate}

The long equations may prescribe a value many standard deviations
from the mean. To estimate the density there with small relative
error, we change the exponential rates to bring the mean close to
the prescribed value. We use the Euclidean norm and its induced
operator norm. Put $\delta_n=L^{500}/\sqrt H$. Thus
$L^{500}\delta_n=\epsilon_H$.

\begin{lemma}\label{lem:LLT}
Let $V$ be a real matrix with $r\le K_0$ rows and columns $v_e$ of
norm at most $2/\sqrt H$. Suppose that $\|VV^t-\id\|\le\delta_n$.
For $y\in\R^r$ put $b=\sum_e v_e-y$. Uniformly for $\|b\|\le L^{103}$,
\begin{equation}\label{eq:LLT}
 \int_{x>0}\delta(Vx-y)\e^{-\sum_e x_e}\ud x
 =(1+O(\epsilon_H))(2\pi)^{-r/2}\e^{-\|b\|^2/2}.
\end{equation}
\end{lemma}

\begin{proof}
Set $G=VV^t$, $\theta=G^{-1}b$, $u_e=\theta^tv_e$ and
$\lambda_e=1+u_e$. For large $n$,
\[
 \|\theta\|\le 2L^{103},\qquad
 \max_e|u_e|\le 4L^{103}/\sqrt H,\qquad
 \sum_e u_e^2=b^tG^{-1}b=O(L^{206}).
\]
In particular, $1/2\le\lambda_e\le2$. Replace the unit rates of the
independent exponentials by $\lambda_e$. On $Vx=y$ the original joint
density divided by the new one is constant, with logarithm
\begin{align*}
 \theta^ty-\sum_e\log(1+u_e)
 &=-\theta^tb+\tfrac12\theta^tG\theta+
     O\bigl(\max_e|u_e|\textstyle\sum_e u_e^2\bigr)\\
 &=-\tfrac12\|b\|^2+O\bigl(L^{206}\delta_n+L^{309}/\sqrt H\bigr).
\end{align*}
To evaluate the density of $Vx$ at $y$ under the new rates,
denote its mean and covariance by $\mu_\theta$ and $G_\theta$.
Since
$\sum_e v_e u_e=G\theta=b$, we have
\[
 \mu_\theta-y=\sum_e\frac{v_e u_e^2}{\lambda_e},\qquad
 G_\theta=\sum_e\frac{v_e v_e^t}{\lambda_e^2}.
\]
The first expression has norm $O(L^{206}/\sqrt H)\le\delta_n$.
Since $|\lambda_e^{-2}-1|\le C|u_e|$, comparison of the quadratic
forms gives $\|G_\theta-G\|\le C\max_e|u_e|\,\|G\|$, so
$\|G_\theta-\id\|\le 2\delta_n$ for large $n$.

To use Fourier inversion at the prescribed level, we first check
continuity of the density. Choose a basis of $r$ columns. Removing
these columns changes $G$ by at most $4r/H$ in norm, so the remaining
columns contain a second, disjoint basis. The contribution of the first basis
has a bounded density. The remaining columns also give a density,
since they contain the second basis. Solving for the coordinates of
the first basis identifies the affine integral at every level with
the convolution of these two densities. This convolution is continuous
by continuity of translation in $L^1$. The argument applies to either
choice of rates.

For the new rates the characteristic function multiplied by
$\e^{-\mathrm i\xi^t y}$ is
\[
 \e^{-\mathrm i\xi^ty}\prod_e(1-\mathrm i\xi^tv_e/\lambda_e)^{-1}.
\]
On $\|\xi\|\le L^{110}$ the quantities $|\xi^tv_e/\lambda_e|$ are
uniformly $O(\|\xi\|/\sqrt H)$, and their squares sum to $O(\|\xi\|^2)$.
Expanding the logarithm of each factor, we obtain
\[
 \exp\left\{\mathrm i\xi^t(\mu_\theta-y)
       -\tfrac12\xi^tG_\theta\xi+O(\|\xi\|^3/\sqrt H)\right\}
 =(1+O(\epsilon_H))\e^{-\|\xi\|^2/2}.
\]
The bounds for the mean and covariance give a total error in the exponent of
$O(L^{220}\delta_n+L^{330}/\sqrt H)$.

To bound the tail, put $s_e=(\xi^tv_e/\lambda_e)^2$ and
$B=C\|\xi\|^2/H$, so that $s_e\le B$. Concavity gives
$\log(1+s_e)\ge (s_e/B)\log(1+B)$ for $B>0$. Using the lower covariance
bound, we obtain
\[
 \prod_e(1+s_e)^{-1/2}\le (1+C\|\xi\|^2/H)^{-cH}.
\]
Outside the ball, half the exponent gives a factor of at most
$\exp(-c'L^{220})$, since $L^{220}=o(H)$. Polar integration
with the remaining half of the exponent gives
\[
 \int_{\R^r}\left(1+\frac{C\|\xi\|^2}{H}\right)^{-cH/2}\ud\xi
 =(\pi H/C)^{r/2}\,
   \frac{\Gamma(cH/2-r/2)}{\Gamma(cH/2)}
 \le C_4^r .
\]
Indeed, Stirling's formula bounds the gamma quotient by
$(cH/2)^{-r/2}\exp(O(r^2/H))$, and $r^2=o(H)$.
For the Gaussian, splitting the exponent in half gives the bound
$(4\pi)^{r/2}\exp(-L^{220}/4)$ outside the same ball.
Both tails are $O_A(n^{-A})$ for every fixed $A$, since
$r\le L^{100}$ and $\log n\le L$.
Fourier inversion gives $(1+O(\epsilon_H))(2\pi)^{-r/2}$ at $y$.
Restoring the density ratio proves \eqref{eq:LLT}.
\end{proof}

We divide each long equation by the square root of its row length.
The Gaussian factor in the resulting density agrees with the one
in the independent model. Section~\ref{sec:loss} will also use
the density estimate when some fixed lengths vanish.

\begin{lemma}\label{lem:long}
Let $A_{\rm long}$ consist of the long rows of $A$. The graph induced
by these rows is connected, and $A_{\rm long}$ has full row rank
on $\mathcal E_{\rm ll}$. Uniformly for $0\le x_e\le R$ on $\mathcal E_{\rm s}$,
\begin{equation}\label{eq:long}
 \int_{x_{\mathcal E_{\rm ll}}>0}\delta(A_{\rm long}x)\e^{-\sum_{e\in\mathcal E_{\rm ll}}x_e}\ud x_{\mathcal E_{\rm ll}}
 =(1+O(\epsilon_H))
 \prod_{i\ {\rm long}}\frac{\e^{-\Delta_i^2/(2m_i)}}{\sqrt{2\pi m_i}} .
\end{equation}
The integral is over the lengths in $\mathcal E_{\rm ll}$ alone. For each long row,
\begin{equation}\label{eq:ustir}
 U_i=\bigl(1+O(\epsilon_H/K_0)\bigr)
       \sqrt{\frac{m_i}{8\pi}}\,\e^{-\Delta_i^2/(2m_i)} .
\end{equation}
\end{lemma}

\begin{proof}
If the induced graph were disconnected, some component would
have a set $U$ of letters with $H<m=|U|\le n/2$. Let $V_{\rm s}$
be the union of the short rows. By \eqref{eq:disc},
\[
 N(U,U)\le m/2+O(m\sqrt{\tau/n}+\tau),\qquad
 N(U,V_{\rm s})\ll mK_0H/n+\tau .
\]
For the second bound use $|V_{\rm s}|\le K_0H$ and
$2\sqrt{ab}\le a+b$. Since $\tau=o(H)$ and $K_0H=o(n)$, the sum is
strictly less than $m$. Yet each letter of $U$ must be matched to
$U$ or $V_{\rm s}$. This proves connectedness.

Let $R_i^\pm$ be the two boundary cycles of row $i$.
The two endpoints of each edge contribute two diagonal terms
and two cross terms to the Gram matrix. Counting the latter as
directed incidences gives
\[
 (AA^t)_{ij}=\delta_{ij}m_i+
   \sum_{s,t\in\{\pm1\}}st\,N(R_i^s,R_j^t).
\]
For example, a loop contributes $2+2$ or $2-2$ to the corresponding
diagonal entry. By \eqref{eq:disc} the sum on the right is
$\Delta_i\Delta_j/n+O(\sqrt{\tau m_i m_j/n}+\tau)$.
For a long row $i$ let $r_i$ count its letters matched to short rows.
Applying \eqref{eq:disc} to the union of the short rows gives
\[
 r_i\ll m_i KH/n+\sqrt{\tau m_i KH/n}+\tau\ll m_i KH/n+\tau .
\]
Each discarded edge has at most one endpoint in a long row.
Thus deleting the columns in $\mathcal E_{\rm s}$ subtracts $\diag(r_i)$ from the long block of $AA^t$.

Restrict the long rows to $\mathcal E_{\rm ll}$ and divide row $i$ by $\sqrt{m_i}$.
The resulting matrix $V$ has columns of norm at most $2/\sqrt H$.
The entrywise bounds and \eqref{eq:balance} give
\[
 \|VV^t-\id\|\ll K(\tau/n+\sqrt{\tau/n}+\tau/H)+KH/n\le\delta_n .
\]
In particular, these rows have full rank already on $\mathcal E_{\rm ll}$.
Move the terms in $x_{\mathcal E_{\rm s}}$ to the right of the scaled equations to
obtain the target $y$. The original row sum is $\Delta_i$.
After scaling, the difference between the mean displacement and
$\Delta_i/\sqrt{m_i}$ comes only from the $r_i$ deleted letters.
Indeed, it is $\sum_{e\in\mathcal E_{\rm s}}A_{ie}(x_e-1)/\sqrt{m_i}$. Hence
\[
 \left|\left(\sum_{e\in\mathcal E_{\rm ll}} v_e-y\right)_i-
              \frac{\Delta_i}{\sqrt{m_i}}\right|
 \le \frac{(R+1)r_i}{\sqrt{m_i}}
 \ll (R+1)\left(\frac{KH}{\sqrt n}+\frac{\tau}{\sqrt H}\right)
 \le\delta_n .
\]
Here we used $H^3\le n$ and \eqref{eq:scales}.
Thus $\|b\|\le\sqrt{K\tau}+\sqrt K\,\delta_n\le L^{103}$ and
$\|b\|^2$ differs from $\sum_{i\ {\rm long}}\Delta_i^2/m_i$ by
$O(K\sqrt\tau\,\delta_n+K\delta_n^2)=O(\epsilon_H)$.
Lemma~\ref{lem:LLT} now gives \eqref{eq:long} after undoing the row scaling.

For the model estimate \eqref{eq:ustir}, write $m=a+b$ and $u=(a-b)/m$.
In \eqref{eq:U} use $\zeta(m)-1=2^{-m}(1+O((2/3)^m))$ and
$\Gamma(m)/(\Gamma(a)\Gamma(b))=(ab/m)\binom ma$.
Stirling's formula gives, for $|u|\le1/2$,
\[
 U(a,b)=\sqrt{\frac{m}{8\pi}}\sqrt{1-u^2}\,
 \e^{-mJ(u)}\bigl(1+O(m^{-1}+(2/3)^m)\bigr),
\]
where $2J(u)=(1+u)\log(1+u)+(1-u)\log(1-u)$.
Since $u^2\le\tau/m$ and $J(u)=u^2/2+O(u^4)$, the relative error in
\eqref{eq:ustir} is $O((1+\tau^2)/m+(2/3)^m)=O(\epsilon_H/K_0)$.
\end{proof}

\subsection{Keeping the short equations exact}

We can now evaluate each short row separately unless it meets an
internal edge. For the rows incident to such edges we use an upper
bound and estimate their total contribution in the next section.

Write $\mathcal E_n$ for a nonnegative error bounded by
$\exp(-cR+C K_0 L)$, with absolute constants that may change at each
occurrence. This bound absorbs factors $n^{O(K_0)}$. The total error
is $O_A(n^{-A})$ for every fixed $A$, even after summation over all
pairings of the cycles of any fixed $\beta$ with $K\le K_0$.

\begin{lemma}\label{lem:short}
Under \eqref{eq:typ}, put
\[
 V_0(\DD)=\prod_{i\notin J_0}U_i\prod_{i\in J_0}(C m_i)
\]
for a sufficiently large absolute constant $C$. Then
\begin{equation}\label{eq:shortrough}
 I+I_\bullet+U+U_\bullet\le C(K+1)V_0(\DD)+\mathcal E_n .
\end{equation}
When $J_0\ne\varnothing$, let $Y$ denote either the unmarked
integral $I$ or the trace $I_i$ for a single $i\in J_0$. Then
\begin{equation}\label{eq:tiltedmark}
 Y\le C\prod_{j\notin J_0} U_j
          \prod_{j\in J_0}\bigl(C m_j\,\e^{-c\Delta_j^2/m_j}\bigr)
            +\mathcal E_n.
\end{equation}
If $J_0=\varnothing$, the diagram is admissible and
\begin{align}
 |I-2U|&\le C\epsilon_H U+\mathcal E_n,\label{eq:shorttrue}\\
 |I_\bullet-2U_\bullet|&\le C\epsilon_H U_\bullet+\mathcal E_n .
 \label{eq:shortmark}
\end{align}
In this case only rows with two one-letter words can have a nonzero
marked trace. Each such row has width step one.
\end{lemma}

\begin{proof}
\emph{Admissibility.}
Suppose first that $J_0=\varnothing$. The long rows have full rank
on $\mathcal E_{\rm ll}$ by Lemma~\ref{lem:long}. The short rows have disjoint nonempty
supports in $\mathcal E_{\rm s}$, so all the rows of the full matrix are independent.
For each short row assign length $1/m_i^+$ on the positive side and
$1/m_i^-$ on the negative side. Both perimeters are then one, so
all short equations hold. The integral in \eqref{eq:long} is positive,
giving a strictly positive completion on $\mathcal E_{\rm ll}$.

Every short row attaches to the connected graph of long rows from
Lemma~\ref{lem:long}. This proves admissibility.

\emph{The width step.}
Continue to assume $J_0=\varnothing$ and take a row $i$ with
$m_i^+=m_i^-=1$. Temporarily remove that row and its two distinct incident
edges. This leaves the connected graph of long rows intact, and
every other short row still attaches to it. Each of the two new
vertices of the split graph also attaches to this connected remainder. Thus $q_i=1$ by Lemma~\ref{lem:widthtest}.

\emph{Vanishing of marked traces.}
Let $J_0$ be arbitrary and suppose the diagram is admissible.
If $I_i>0$, Lemma~\ref{lem:widthtest} puts all coordinates incident
to $i$ in $F_i$. There are at most $K+1$ such coordinates since
$E_i^0$ has codimension $K+1$. A long row has at least
$m_i/2>K+1$ distinct incident edges and so has zero trace.

For a short row with $m_i>2$ the trace also vanishes
when $J_0=\varnothing$. Choose two letters on the same side. Their edges
are distinct and meet no other short row. Give these two coordinates
increments $1,-1$, leaving the other coordinates in $\mathcal E_{\rm s}$ unchanged.
This preserves every short equation and $B_i$. The long block has full
row rank on $\mathcal E_{\rm ll}$, so we can complete the increments
on $\mathcal E_{\rm ll}$ to a vector in $E_i^0=\ker A\cap\ker B_i$.
The first chosen edge therefore lies outside $F_i$, contradicting
Lemma~\ref{lem:widthtest} if $I_i>0$.

\emph{Replacing the long perimeter factors.}
We next restrict $x_{\mathcal E_{\rm s}}$ to the box $x_e\le R$ and replace $g_0(w_i)$
by $m_i/2$ on each long row. We bound the error for the unmarked
integral and, uniformly over positive widths, for a mark on a short
row. We make the replacement before taking the right limit at a marked
width. All tail bounds below hold for either integrand.

For every factor still present use
$g_0(w_i)\le C_\eta m_i\exp(\eta w_i/m_i)$ with fixed small $\eta>0$.
Write the product of the exponential factors as
$\exp(\sum_e a_e^*x_e)$. The symmetric extension of $w_i$ in
Section~\ref{sec:diag} gives
$0\le a_e^*\le\eta/2$ and $\sum_e a_e^*\le\eta K/2$ since each
occurrence on row $j$ contributes at most $\eta/(2m_j)$, and $m_j\ge2$.
On the region $x_f>R$ insert the factor $\exp((x_f-R)/4)\ge 1$.
The rates $\lambda_e=1-a_e^*-\one_{e=f}/4$ stay in $[1/2,2]$ and
$\prod_e\lambda_e^{-1}\le\exp(O(K))$, since
$-\log\lambda_e\le 2(1-\lambda_e)$. Lemma~\ref{lem:BL}, with Gram
determinant at least one by integrality, bounds the resulting
integral by $n^{O(K)}\e^{-R/4}$. Here the width constraint, if
present, uses the integer row $B_i$ even though the exponential
bound uses the symmetric perimeter. Summing over the edges costs at
most $\mathcal E_n$.

For a long row write $w_i=\sum_e c_e x_e$, where
$0\le c_e\le1$ and $\sum_e c_e=m_i/2$. On either tail
$\pm(w_i-m_i/2)>R\sqrt{m_i}$ insert
\[
 \exp\{\pm u(w_i-m_i/2)-uR\sqrt{m_i}\},\qquad u=c_0R/\sqrt{m_i}.
\]
Since $u\le c_0R/\sqrt H=o(1)$, the resulting rates
$1-a_e^*\mp u c_e$ lie in $[1/2,2]$. In Lemma~\ref{lem:BL}
the logarithm of the product of their reciprocals is
\[
 -\sum_e\log(1-a_e^*\mp u c_e)
 =\pm um_i/2+O(K+u^2m_i),
\]
since $\sum_e c_e^2\le m_i/2$. The leading term cancels the centering
term of the inserted exponential. Choosing $c_0$ sufficiently small
gives the bound $n^{O(K)}\exp(-cR^2)$ for the sum of the tails over
all long rows. On the remaining region $w_i\ge m_i/4$ on each long
row since $R=o(\sqrt H)$. Hence
\[
 \prod_{i\ {\rm long}}g_0(w_i)
 =\bigl(1+O(KR/\sqrt H+K\e^{-H/4})\bigr)
     \prod_{i\ {\rm long}}\frac{m_i}{2}.
\]
The relative error is $O(\epsilon_H)$. The same tail estimates
then allow us to remove the restrictions on the long perimeters.

\emph{Disintegration.}
All short equations, including the width equation for a short mark,
involve only $\mathcal E_{\rm s}$. The long rows have full rank on $\mathcal E_{\rm ll}$, so we can
choose their pivot columns there. For the true integral we are considering only admissible diagrams.
Thus the short equations, including the width equation when present,
are independent by the argument preceding \eqref{eq:mark}. They have
pivot columns in $\mathcal E_{\rm s}$. In this order the pivot matrix is
block triangular and its absolute determinant is the product of
the absolute determinants of the diagonal blocks. We may therefore
integrate over $\mathcal E_{\rm ll}$ first, even at a prescribed positive marked width.
Write $J_{\rm s}$ for the integral on the short block in the box, taking
$J_{\rm s}=1$ when $\mathcal E_{\rm s}=\varnothing$. It uses
the exponential factor $\exp(-\sum_{e\in\mathcal E_{\rm s}}x_e)$ and the short
perimeter factors, omitting the marked factor if present. The
matrix of the short block includes the marked width equation in
that case. By \eqref{eq:long} and \eqref{eq:ustir}, the full integral
before multiplication by the lattice and marking constants is
\[
 \big(1+O(\epsilon_H)\big)\,J_{\rm s}
       \prod_{i\ {\rm long}}U_i+O(\mathcal E_n).
\]
The error in the long density is uniform over the short coordinates.
Consequently, in the unmarked integral or at any fixed positive
marked width, we may impose the same measurable restriction on $x_{\mathcal E_{\rm s}}$
on both sides. We never divide by the short integral, which may vanish.

\emph{The remaining integrals.}
Every short row outside $J_0$ uses its own set of lengths, each
exactly once. Its unmarked integral over the full orthant is $U_i$
by \eqref{eq:U}. On a marked row the two equations set both
perimeters equal to $t$ with absolute Jacobian one. Omitting $g_0$
on that row leaves
\[
 \frac{t^{m_i-2}\e^{-2t}}{\Gamma(m_i^+)\Gamma(m_i^-)}
 \longrightarrow \one_{m_i^+=m_i^-=1}\qquad(t\downarrow0).
\]
The full trace carries a factor $2\zeta(2)/q_i$ by \eqref{eq:mark}.
If $J_0=\varnothing$, we proved that $q_i=1$ on every contributing
row. In general we use only $\zeta(2)/q_i\le\zeta(2)$ after
factoring out the common lattice index $2$.

Extending the box to the full orthant gives an upper bound.
When $J_0=\varnothing$, the first tail estimate applied to the
short block bounds the truncation error by $\mathcal E_n$, even
after multiplication by $\prod_{\rm long}U_i\le n^{O(K)}$.
On a contributing marked row both lengths equal $t<R$ near the
limit. Including the lattice factor $2$ once for the whole diagram
gives \eqref{eq:shorttrue} and \eqref{eq:shortmark}.

The rows in $J_0$ form a block with support disjoint from all other
short rows. If the mark belongs to this block, include its width
equation. Any dependence among the block equations would extend by
zeros to one among the rows of $A$ and the width equation, contrary
to admissibility and the independence proved before \eqref{eq:mark}.
The block matrix is integral, so its Gram determinant is at least
one. To retain the decay in the imbalances use the tilt of
\eqref{eq:univ}, counting only letters of this block. For each
variable add to its rate the sum, over its one or two occurrences
$u$ in the block, of
\[
 \eta\epsilon_u\frac{\Delta_{j}}{m_{j}}-\frac{\eta}{2m_{j}},
 \qquad j=i(u).
\]
The signed terms in the exponent sum to zero on the row equations,
also at a fixed positive width. The other terms absorb the
exponentials in the bounds for $g_0$. With
$Q_0=\sum_{j\in J_0}\Delta_j^2/m_j$, the rate changes sum to
$\eta Q_0-\eta|J_0|/2$ and their squares sum to
$O(\eta^2(Q_0+|J_0|))$. For small fixed $\eta>0$ the rates are in
$[1/2,2]$. Lemma~\ref{lem:BL} now gives the block bound
$\e^{-cQ_0}\prod_{j\in J_0}(C m_j)$ uniformly in the prescribed
width. Without a mark the same argument omits the width equation
and keeps every factor $g_0$. The row constraints alone still have
full rank and the same rate changes apply. The disintegration
therefore gives \eqref{eq:tiltedmark} directly for $I$ and, using
$q_i\ge1$ and the right limit, for $I_i$.
For the model, \eqref{eq:Ubound} gives the same bound. A mark outside
the block costs at most the fixed factor $\zeta(2)/(\zeta(2)-1)$
on taking the right limit. For the upper bound we take a limit
superior of the product, using the uniform bound on the block
throughout. This does not require a separate trace theorem for the
block. Summing over the possible marks gives
\eqref{eq:shortrough}.
\end{proof}

%% file: exposure.tex
\section{Short cycles sharing edges}\label{sec:expose}

The model sum in Proposition~\ref{prop:comparison} has order $n^{-1/2}$.
An estimate for the probability of $J_0\ne\varnothing$ alone would lose
this factor. We expose a set of short cycles containing all ends of internal edges and
recover the factor $n^{-1/2}$ by summing over the remaining cycles.

We now measure the lengths of individual cycles before pairing them
into rows. Put $H_0=H$ and $H_1=H^3$ with $H$ as in \eqref{eq:rangeH}. Let $t_j$ count
edges whose two letters both lie in $\beta$-cycles of length at most
$H_j$, possibly in the same cycle. Every edge between short rows is
counted by the first cutoff, so $J_0\ne\varnothing$ implies $t_0\ge1$.
For example, two words of length $\lfloor H\rfloor$ on different long rows can
contribute an edge to $t_0$ without contributing to
$|\mathcal E_{\rm ss}|$. The larger cutoff lets us use $t_1$ to
bound the changes in length of the unexposed cycles.

\begin{lemma}\label{lem:cost}
Fix $j\in\{0,1\}$ and $t\ge1$. The event $K\le K_0$, $t_j=t$
is covered by a family of partial matchings for which the sum of
the probabilities of the individual specifications is at most
\begin{equation}\label{eq:cost}
 n^{-\lceil t/3\rceil}H_j^{4t}L^{O(t)}\le
 \begin{cases}
 n^{-t/5},& j=0,\\
 n^{-t/40},& j=1 .
 \end{cases}
\end{equation}
Each specification fixes the cycles meeting the $t$ edges and all the
partners of letters in these cycles. Conditional on the specified pairs
alone, the remaining matching is uniform. More precisely, for
fixed cycle lengths and internal positions the construction below
has total probability at most $2n^{-t+q}(1+p)^l$, where $q$ counts
arrow cycles of length at least three and $l$ counts loops.
\end{lemma}

\begin{proof}
For a matching in the event, let $E_*$ be the union of the cycles
meeting the $t$ edges.
It consists of $h\le\min(2t,2K_0)$ cycles on $s\le hH_j$ letters.
Exactly $t$ edges have both endpoints in $E_*$. Choose an ordered list
of the cycle lengths and let $\gamma$ be a fixed permutation with these
cycles on $s$ positions. Choose the $t$ internal pairs of positions in
at most $s^{2t}$ ways. Since
$\sum_{h=1}^{2t}H_j^h\le2H_j^{2t}$ and $s\le 2K_0H_j$,
the number of choices so far is at most $H_j^{4t}L^{O(t)}$.

Let $\psi$ map the positions injectively to letters. Each internal pair
$\{u,v\}$ forces
\[
 \sigma\psi(u)=\psi(\gamma v),\qquad
 \sigma\psi(v)=\psi(\gamma u).
\]
On the $s$ positions draw the arrows $u\to\gamma v$ and
$v\to\gamma u$. This directed graph records the constraints on
$\psi$. Its vertices are positions in the exposed words. Its sources
are distinct because the pairs are disjoint. The targets are also
distinct since $\gamma$ is a permutation. Thus every vertex has
indegree and outdegree at most one. Its components
are paths and directed cycles. Counting isolated vertices as paths gives
$s-2t$ paths, since each path has one more vertex than edge. On each path the image
of the first position determines all the others and has at most $n$
choices. A directed loop must map to one of the $p$ fixed points. A directed two-cycle
is impossible because $\psi$ is injective and $\sigma$ has no two-cycles.
There are at most $\lfloor 2t/3\rfloor$ longer cycles, each with at most $n$ choices
for the image of one specified position. Once this image is chosen,
all the others in the cycle are forced. If there are $l$ loops and
$q$ cycles of length at least three, the number of injections is at most
\[
 n^{s-2t+q}(1+p)^l
 \le n^{s-2t+\lfloor 2t/3\rfloor}(1+p)^{2t}.
\]
In the first bound the factor involving $p$ is absent when $l=0$.

At each position $u$ outside the internal pairs the external
partner must be
$\sigma^{-1}\psi(\gamma u)$. Discard inconsistent specifications,
including those with extra internal pairs. The remaining specifications
each fix $s-t$ pairs and hence have probability
\[
 \prod_{a=0}^{s-t-1}(n-2a-1)^{-1}
 =n^{-s+t}\exp(O(s^2/n))\le2n^{-s+t},
\]
as $s\le 2K_0n^{3/40}=o(\sqrt n)$. Thus, for fixed cycle lengths
and internal positions, summing over injections costs at most
\[
 2n^{-t+q}(1+p)^l .
\]
Keeping $q$ here distinguishes the possible small orbits of
$\langle\sigma,\alpha\rangle$. For the uniform bound, sum over the
lists and positions and use $q\le\lfloor 2t/3\rfloor$. This gives the first bound
in \eqref{eq:cost}, since $t-\lfloor2t/3\rfloor=\lceil t/3\rceil$.
In particular, each of $t=1,2,3$ costs a full factor $n^{-1}$
before the factors in $H_j$ and $L$. For the second bound, $1/3-4/40=7/30$,
$1/3-12/40=1/30$ and $L=n^{o(1)}$.
An actual matching supplies at least one such injection, by ordering
the exposed cycles and choosing an origin on each. Overlaps between
specifications only increase the bound. Once the pairs in a
specification are fixed, each completion is equally likely.
In particular the specification does not impose an upper bound on
the number of short cycles in the remaining matching.
\end{proof}

A small example illustrates the conditioning. Take
$\sigma=(1\,2\,\dots\,10)$ and use a cutoff of two letters.
The matching
\[
 (1\,2)(3\,4)(5\,6)(7\,10)(8\,9)
\]
gives the cycles $(1\,3\,5\,7),(2),(4),(6),(8\,10),(9)$ of $\beta$.
Only the edge $\{8,9\}$ joins two short cycles. Exposing these cycles
fixes $(7\,10)$ and $(8\,9)$. Replacing $(3\,4)(5\,6)$ by
$(3\,6)(4\,5)$ respects these two pairs, yet the new cycles
$(4\,6)$ and $(5)$ give a second such edge. Requiring exactly one
would exclude this completion.

To apply the cycle type estimate to the remaining matching, we
must identify the permutation it multiplies. Deleting the exposed
letters may create new fixed points or two-cycles in this permutation.

\begin{lemma}\label{lem:delete}
Suppose we specify a union $E_*$ of cycles of $\beta$, their
cyclic orders and all partners of the $s$ letters in these cycles.
Let $t$ pairs lie wholly in $E_*$, let $T_*$ be the set of external
partners and put $U_*=[n]\setminus(E_*\cup T_*)$. Then
$|U_*|=N=n-2s+2t$. Erase the cycles in $E_*$ and delete the positions
in $T_*$ from all other cycles, discarding any cycles that disappear.
The resulting permutation on $U_*$ is $\sigma'\alpha'$, where
$\alpha'$ is the remaining matching and $\sigma'$ is determined by the
specification. At most $p+2|T_*|$ letters lie in cycles of length one or
two of $\sigma'$.
\end{lemma}

\begin{proof}
There are $s-2t$ external partners, giving $|U_*|=n-2s+2t$.
The permutation $\beta$ preserves $E_*$ and its complement.
Its values on $T_*$ are fixed, and on $U_*$ it agrees with $\sigma\alpha'$.
For $r\in U_*$, start at $\sigma(r)$ and follow the specified arrows of
$\beta$ as long as the path stays in $T_*$. In every completion the
starting point has predecessor $\alpha'(r)\in U_*$ under $\beta$.
It therefore lies outside $E_*$. As $\beta$ is a permutation, the
path cannot enter a cycle contained in $T_*$ and must
reach $U_*$. Call the first point reached there $\sigma'(r)$.
It is determined without knowing $\alpha'$. The first return of
$\beta$ to $U_*$ sends $x$ to $\sigma'(\alpha'(x))$, so $\sigma'$
is a permutation.
Whenever $\sigma(r)\in U_*$ we have
$\sigma'(r)=\sigma(r)$. Each new cycle of length at most two must contain
one of the at most $|T_*|$ changed sources. There were only $p$ fixed
points and no two-cycles in $\sigma$.
\end{proof}

The possibility of losing an entire cycle explains the second
cutoff. For example, take a short-cycle cutoff of two and put
\[
 \sigma=(1)(2)(3\,4\,5)(6\,7\,8\,9\,10\,11\,12),\qquad
 \alpha=(1\,2)(3\,6)(4\,8)(5\,7)(9\,12)(10\,11).
\]
The only cycle of $\sigma\alpha$ of length greater than two is
$(4\,9\,6)$. All three of its letters are external partners, so the
cycle disappears. In the proof below we bound the number of letters
that can be lost from cycles of intermediate length.

We call a diagram \emph{typical} if it satisfies \eqref{eq:typ}.
For the area constant we need to bound the weight of typical
diagrams with $t_0\ge1$. The volume estimate also requires a
bound that decays with the number of these edges. We give the bound for each
fixed lower threshold $v$ on $t_0$.
The estimate allows a weight $u$ per row and an extra factor
$n^{1/100}$ per such edge. This factor will cover the cost of
expanding in shared edges.

The unweighted estimate gives the first comparison for the area
constant. In Section~\ref{sec:loss} we shall return to its proof and
keep track of the loops in the arrow graph. The volume calculation
uses the estimate with the extra factor at $u=v=1$.

\begin{proposition}\label{prop:exception}
Fix $T>0$. Uniformly for $0<u\le T$,
\[
 \E_\alpha\sum_\varpi u^K(I+I_\bullet+U+U_\bullet)
                  \one_{\rm typical}\one_{t_0\ge1}
 \ll_T u n^{u/2-1-1/8}.
\]
At $u=1$ we have the more precise bound, for an absolute $C$,
\begin{equation}\label{eq:unweighted}
 \E_\alpha\sum_\varpi (I+I_\bullet+U+U_\bullet)
       \one_{\rm typical}\one_{t_0\ge1}
 \ll n^{-3/2}H^{18} L^C .
\end{equation}
With $V_0$ as in Lemma~\ref{lem:short}, for every fixed integer $v\ge1$,
\begin{equation}\label{eq:weightedexception}
 \E_\alpha\sum_\varpi u^K(K+1)V_0\,n^{t_0/100}
                  \one_{\rm typical}\one_{t_0\ge v}
 \ll_{T,v} u n^{u/2-1-v/8}.
\end{equation}
The constant in $V_0$ may be any sufficiently large fixed constant.
The threshold for $n$ may depend on this choice.
\end{proposition}

\begin{proof}
We prove \eqref{eq:weightedexception} first. For $t_1\ge L^{110}$,
use $t_0\le t_1$ and $u^K\le u(1+T)^K$. By \eqref{eq:Ubound}
and $K\le K_0$, the sum over pairings of $(1+T)^K(K+1)V_0$
is at most $n^{O_T(K_0)}$. Lemma~\ref{lem:cost} at cutoff $H^3$
bounds this part of \eqref{eq:weightedexception} by
\[
 u n^{O_T(K_0)}\sum_{b\ge L^{110}} n^{-b/40+b/100}
       =O_{A,T}(u n^{-A})
\]
for every fixed $A>0$. We are left with
\begin{equation}\label{eq:slow}
 t=t_0\ge v,\qquad t_1<L^{110}.
\end{equation}

For each $t$ we sum over the covering family in Lemma~\ref{lem:cost}
at cutoff $H$. Fix any one of its specifications. It forces the $t$
indicated edges to be counted by $t_0$, but further such edges may
appear in a completion. We first bound the sum over typical pairings
on completions satisfying \eqref{eq:slow}, in particular $t_0=t$.
On any other completion we set this restricted sum to zero.
The bound we derive will depend only on the residual cycle type.
We can then average that bound over all completions, keeping
the remaining matching uniform.

\emph{Lengths after deletion.}
Consider a completion satisfying \eqref{eq:slow}. A cycle outside
$E_*$ that loses a position in $T_*$ must have had length greater
than $H$. Otherwise the pair joining it to $E_*$ would give an
additional edge counted by $t_0$, contradicting $t_0=t$.
Among the affected cycles outside the exposed set, consider first
those of original length at most $H^3$. Each deleted position
accounts for a distinct edge counted by $t_1$. Fewer than $L^{110}$
positions are thus lost on these cycles. Longer cycles lose at most
$s\le 2K_0H$ positions in total. For sufficiently large genus each
bound is smaller than the minimum length in its range, since
$L^{110}=o(H)$ and $2K_0H=o(H^3)$ even at the lower endpoint
of \eqref{eq:rangeH}. Thus every cycle outside $E_*$ survives.

Call a row exceptional if it contains an exposed cycle. Every row
in $J_0$ is exceptional, and at most $2t$ rows are exceptional.
Both cycles in each such row have length at most $2H$. Indeed, if $a\le H$ and $b>2H$ then
$(a-b)^2/(a+b)>b/6>\tau$ for large $n$, contrary to
\eqref{eq:balance}. By \eqref{eq:Ubound} the exceptional rows contribute at
most $(CH)^{2t}$ to the product $V_0$ of Lemma~\ref{lem:short}.
Here we use $m_i\le H$ on $J_0$ and $m_i\le 3H$ on every exceptional row.

Each row containing no exposed cycle survives as a pair.
If its cycle lengths are
$a,b$ before deletion and $a',b'$ afterwards, then uniformly over
these pairs
\begin{equation}\label{eq:stability}
 U(a,b)\le (1+o(1/K_0))\,U(a',b').
\end{equation}
It suffices to consider a pair that loses at least one letter.
Put $m=a+b$ and $d=m-a'-b'$. Then $m>H$.
The two deletion bounds give
\[
 \frac{d}{\sqrt m}\le
 \frac{L^{110}}{\sqrt H}+\frac{2K_0H}{\sqrt{H^3}}
 \le \frac{3L^{110}}{\sqrt H}.
\]
Writing $\Delta=a-b$ and $\Delta'=a'-b'$, we have
$|\Delta'-\Delta|\le d$ and $m-d\ge m/2$ for large $n$. Thus
\[
 \left|\frac{(\Delta')^2}{m-d}-\frac{\Delta^2}m\right|
 \ll d\sqrt{\tau/m}+d^2/m+\tau d/m=o(1/K_0).
\]
Indeed $K_0\sqrt{\tau}\,L^{110}/\sqrt H\le L^{262-2000}$ and
$K_0\tau L^{110}/H\le L^{314-4000}$. In particular
$(\Delta')^2\le4\tau(m-d)$. The Stirling estimate
in the proof of \eqref{eq:ustir} applies with $m-d\ge H/2$ and
$4\tau$ in place of $\tau$. Since $d/m=o(1/K_0)$, this proves
\eqref{eq:stability}. Multiplying over all the surviving pairs
introduces a factor of at most $1+o(1)$.

\emph{A bound in terms of the residual type.}
Let $\rho'$ be the residual type, with its cycles treated as distinct.
For each completion satisfying \eqref{eq:slow}, first return identifies
the unexposed cycles with the residual cycles, even when several
cycles have the same length. Let $P'$ consist of the residual cycles whose original partners were
exposed. It contains at most $2t$ cycles, each of length at most
$2H$. Once we fix $P'$ and a pairing of its complement, only the cycles
in $P'$ and the exposed cycles remain to be paired. For fixed $P'$
there are at most $(2K_0)^{O(t)}$ choices since this involves at most
$4t$ cycles. The completion already determines the changes in length.

Keep $u$ on every nonexceptional row. The other row factors $u$
cost at most $(1+T)^{2t}$ in all. Absorb these, the factor $K+1$
and the number of ways to finish the pairing into $L^{O_T(t)}$.
Using \eqref{eq:stability}, we bound the restricted sum of
$u^K(K+1)V_0$ by
\begin{equation}\label{eq:pointwise}
 H^{2t} L^{O_T(t)}\one_{\ell(\rho')\le 2K_0}
 \sum_{\substack{P'\subset\text{cycles of }\rho'\\
                  |P'|\le 2t,\ \ell_c\le 2H\ (c\in P')}}
 \ \sum_{\varpi'\ \text{on the complement of }P'}
       \ \prod_{\{c,d\}\in\varpi'}\big(u\,U(\ell_c,\ell_d)\big),
\end{equation}
where $\ell_c$ denotes the length of cycle $c$. A complement of
odd cardinality contributes zero. On a completion failing the original
restrictions the restricted sum is zero. Thus this nonnegative bound,
which depends only on $\rho'$ for the given specification, holds for
every completion.

\emph{Summing over the residual type.}
For this step the exposed cycles have length at most $H$.
The larger cutoff $H^3$ was used to control the discarded tail
and the change of lengths. We now condition only on the specified pairs, so $\alpha'$ is uniform.
By Lemma~\ref{lem:delete}, $N=n-O(K_0H)$ and
$p+2|T_*|\le p+4K_0H<N^{1/30}$ for large $n$.
Also $2K_0<N^{1/200}$. Lemma~\ref{lem:profile} therefore bounds the
residual type probability in \eqref{eq:pointwise} by $3/z_{\rho'}$.

Only now do we drop the cutoff on the number of residual cycles.
With weights $1/z_{\rho'}$, choosing $a$ cycles for $P'$ multiplies
the series for the remaining pairs by
\[
 \frac1{a!}\left(\sum_{l\le 2H}\frac{z^l}{l}\right)^a .
\]
Indeed $\binom{r_j}{a_j}/r_j!=1/(a_j!(r_j-a_j)!)$ for $a_j$ selected
among $r_j$ cycles of length $j$. In the selected cycles we place
no factor $u$. Every surviving pair in their complement contributes
one such factor. By \eqref{eq:cyc} and \eqref{F}, the expectation
of the double sum in \eqref{eq:pointwise} with its cutoff is at most
\[
 3\sum_{a=0}^{2t}\frac1{a!}
   \sum_{1\le l_1,\ldots,l_a\le 2H}
      \frac{F_{N-\sum_j l_j}(u)}{l_1\cdots l_a}
 \ll_T u n^{u/2-1} L^{O(t)} .
\]
In fact $4Ht\le4H L^{110}=o(n)$ by \eqref{eq:slow}, so each index
of $F$ is $n-o(n)$. In particular the selected cycles cannot exhaust
the remaining letters. Formula \eqref{a:coeff} and
$1/\Gamma(u/2)=O_T(u)$ give the factor $u$ even as $u$ tends to
zero. The harmonic sum costs $O(L)$ per selected cycle.

For each $t$ the sum of the probabilities of the specifications is
at most $n^{-t/5}$ by \eqref{eq:cost}. On the restricted completions
the extra weight is exactly $n^{t/100}$. The total contribution in
\eqref{eq:slow} is therefore bounded by a constant times
\[
 u n^{u/2-1}\sum_{t\ge v}
      \big(n^{-1/5} H^2 n^{1/100} L^{O_T(1)}\big)^t
 \ll_{T,v} u n^{u/2-1-v/8}.
\]
Here $1/5-2/40-1/100=7/50>1/8$, and $L=n^{o(1)}$.
This proves \eqref{eq:weightedexception}.

\emph{The unweighted estimate.}
For $u=1$ omit the extra weight $n^{t/100}$ and keep the
integer exponent in \eqref{eq:cost}. The tail with $t_1\ge L^{110}$
is still smaller than any inverse power of $n$. On the remaining
part the conditional bound for $(K+1)V_0$, after summing
\eqref{eq:pointwise} over residual types, is
$O(n^{-1/2}H^{2t}L^{C_1t})$ per specification. Hence the contribution
is bounded, for an absolute $C_2$, by a constant times
\begin{align*}
 n^{-1/2}\sum_{t\ge1} n^{-\lceil t/3\rceil}H^{6t}L^{C_2t}
 &\le 3n^{-1/2}\sum_{m\ge1}
       \left(\frac{H^{18}L^{3C_2}}n\right)^m\\
 &\ll n^{-3/2}H^{18}L^{3C_2}.
\end{align*}
Here we grouped $t=3m-2,3m-1,3m$. The ratio is at most
$n^{-11/20}L^{3C_2}=o(1)$ throughout \eqref{eq:rangeH}.
This proves \eqref{eq:unweighted} by \eqref{eq:shortrough},
up to the additive error considered next.

For the first assertion apply \eqref{eq:shortrough} and use
\eqref{eq:weightedexception} with $v=1$, dropping the extra weight.
The additive errors $\mathcal E_n$ of Lemma~\ref{lem:short} are
summed over the original pairings, without the extra weight or any
multiplicity from the specifications. Their total is
$O_{A,T}(u n^{-A})$ by $u^K\le u(1+T)^K$ and $K\le K_0$.
\end{proof}

%% file: comparison.tex
\section{Extraction of the main terms}\label{sec:put}

In this section and through Section~\ref{sec:gf} we return to
$H=n^{1/40}$. In particular $\epsilon_H=O(\varepsilon_n)$.

\begin{proof}[Proof of Proposition~\ref{prop:comparison}]
The model weights depend only on the cycle lengths and their pairing.
Lemma~\ref{lem:many} allows us to discard $K>K_0$ both under the law of
$\sigma\alpha$ and under the uniform permutation law.
We have $2K_0\le n^{1/200}$ and $p\le n^{1/30}$ for large $n$.
Every remaining type with a pairing has sign $(-1)^{n-2K}=1$.
This agrees with $\operatorname{sgn}(\sigma)(-1)^D$ since
$D-\ell(\mu^*)=2g-2$. We can therefore apply \eqref{eq:sharppr} to each
such type. The two generating series in Section~\ref{sec:model} give
\begin{equation}\label{eq:modelsums}
 \E_\alpha\sum_\varpi U=(2+O(n^{-1/20}))F_n,\qquad
 \E_\alpha\sum_\varpi U_\bullet=(2+O(n^{-1/20}))\frac{\zeta(2)}2 F_{n-2}.
\end{equation}
Both expressions are $O(n^{-1/2})$ by \eqref{eq:Fn}.

Diagrams failing \eqref{eq:typ} or satisfying $t_0\ge1$ contribute
$O(\varepsilon_n n^{-1/2})$ to the sums of absolute differences.
This follows from Lemma~\ref{lem:many} and Proposition~\ref{prop:exception}
by nonnegativity of the four weights. On every other diagram
$J_0=\varnothing$. Summing \eqref{eq:shorttrue} and \eqref{eq:shortmark}
and applying \eqref{eq:modelsums} proves both comparisons.
\end{proof}

The comparison gives a first estimate for the volume. To obtain
the error in Theorem~\ref{th:volume} we shall later expand the
difference between the two models.

\begin{lemma}\label{a:rough}
For either $\mathcal C=\QQ(\mu)$ or $\mathcal C=\NN(\mu)$ we have
$\Vol\mathcal C/M(\mu)=1+O(\varepsilon_n)$.
Removing the hyperelliptic part changes this ratio by at most
$3(2\pi)^D/(D!\,M(\mu^*))$. Adding regular markings preserves
the ratio exactly.
\end{lemma}
\begin{proof}
Suppose first that $\mu=\mu^*$. Combining \eqref{eq:volformula},
\eqref{eq:compare1} and \eqref{eq:modelsums} yields
\[
 \frac{\Vol\QQ(\mu)}{M(\mu)}
 =(4+O(\varepsilon_n))\,\mathfrak b_D F_{2D}
 =(4+O(\varepsilon_n))\,\frac{\sqrt{\pi D}}2
                          \frac1{\sqrt{4\pi D}}
 =1+O(\varepsilon_n).
\]
Here we used Stirling's formula for $\mathfrak b_D$ and \eqref{eq:Fn}.
One factor of $2$ comes from the index of the image of the perimeter
matrix. The other comes from the parity of the boundary permutation.

By Lanneau's classification \cite[Theorem~1.1]{Lan}, in genus $g\ge5$
only a hyperelliptic component can occur alongside the non-hyperelliptic
one in the unlabelled stratum. Its signature has
two, three or four singularities, so $2g\le D\le 2g+2$.
Divide the labelled volumes in \cite[Proposition~6, (24)--(27)]{Gou}
by $(2\pi)^D/D!$. Since $k!!/(k+1)!!\le1$ for $k\ge-1$,
the four expressions are bounded respectively by $1$, $3$,
$1/\pi$ and $2/\pi^2$. Weighting by reciprocal stabilizers can
only decrease the last expression \cite[Remark~3]{Gou}.
The hyperelliptic volume is thus at most $3(2\pi)^D/D!$.
Moreover $M(\mu)=(4/\pi)2^{2D}/\prod_i\kappa_i\gg16^g/g^4$
on these signatures, since there are at most four factors
$\kappa_i=O(g)$.
Thus removing the hyperelliptic component changes the normalized
volume by $O_A(g^{-A})$ for every fixed $A$.

Each additional labelled regular point doubles the volume
\cite[Remark~2.2]{RZ}. By \eqref{eq:chain} the new relative period
in local flat coordinates has the half-unit lattice. The lattice of old periods
is unchanged. Indeed, adjoin an arc from a lift of an old
singularity to one lift of the new point, together with the image of this
arc under the involution. By the exact sequence for the enlarged
relative set these two arcs freely generate the quotient of the
new relative homology by the old. Their periods may thus be any
pair $z,-z$ on the half-unit grid, independently of the old periods.
Thus the fibre measure is four times Euclidean area and has mass
two on the area-$1/2$ slice. This computation is local in an
orbifold chart. Dividing the total space and the base by the same
finite group gives the formula with reciprocal stabilizer weights.
For a stratum of dimension $d$ before this addition, the multiplier for the new
slice volume is therefore
\[
  2(d+1)\int_0^1 2r^2 r^{2d-1}\,\ud r=2.
\]
Here $2r^2$ is the fibre mass at radius $r$.
This computation applies to each component. Collisions
have measure zero, so conditional on the unmarked surface the new
points are independent with the normalized area distribution.
Since an entry of order zero also doubles $M$, the estimates hold
for any number of regular markings.
\end{proof}

We use the marked comparison to compute the area numerator with
the same volume normalization.

\begin{corollary}\label{cor:upper}
Uniformly for $\mu=\mu^*$ in Theorem~\ref{th:volume},
\[
 \cA(\NN(\mu))\frac{\Vol\NN(\mu)}{M(\mu)}
 =\frac14+O(\varepsilon_n).
\]
\end{corollary}

\begin{proof}
By \eqref{eq:areaformula}, \eqref{eq:compare2} and \eqref{eq:modelsums},
the normalized area numerator summed over all components is
\[
 \frac3{\pi^2}
 \left((4+O(\varepsilon_n))\mathfrak b_D\,\frac{\zeta(2)}2 F_{2D-2}
                   +O(\varepsilon_n)\right)
 =\frac14+O(\varepsilon_n),
\]
since $F_{2D-2}/F_{2D}=1+O(D^{-1})$ and
$3\zeta(2)/(2\pi^2)=1/4$.
In the order sum in \eqref{eq:curvature}, each simple pole contributes
$-1/8$ after including the factor $1/24$. All positive orders contribute
nonnegatively. It follows that $\cA\le (3/\pi^2)(g+p/8)$ on each
component. Together with the hyperelliptic volume bound in the
proof of Lemma~\ref{a:rough}, this makes the hyperelliptic contribution to the
normalized numerator negligible.
\end{proof}

Dividing by the volume ratio gives the total area limit in the
absence of regular markings. We identify the cylinders that
account for this limit in Sections~\ref{sec:geometry} and~\ref{sec:loss}.

%% file: truncation.tex
\section{A finite expansion in shared edges}\label{sec:finite}

To refine the volume estimate in Section~\ref{sec:put}, we follow
the change in the integral as pairs of independent lengths are
identified. We show that a fixed number of differences suffices
to determine the volume ratio up to any prescribed inverse power of $n$.
Section~\ref{sec:char} averages the resulting finite sum.
Throughout this section $H=n^{1/40}$.

Equations \eqref{eq:I} and \eqref{Z} give the weight
\[
 \starw=\int_{x>0}\delta(Ax)\,\e^{-\sum_e x_e}
                   \prod_i g_0(w_i)\ud x
\]
on admissible diagrams. Elsewhere we keep the convention
$\starw=0$. With separate lengths the weight is $\prod_i U_i$.

\subsection{Edges between short rows}

Recall that a typical diagram satisfies \eqref{eq:typ}. In
particular, the discrepancy bound \eqref{eq:disc} holds with parameter
$\tau$.
As in Section~\ref{sec:local}, write the edge set as
$\mathcal E=\mathcal E_{\rm ss}\sqcup\mathcal E_{\rm sl}\sqcup
\mathcal E_{\rm ll}$ according to the sizes of the incident rows.
Put $s_{\rm ss}=|\mathcal E_{\rm ss}|$ and recall that $J_0$ consists of the
rows incident to these $s_{\rm ss}$ edges. We use the majorant of
Lemma~\ref{lem:short} and a radius $\rho_n$ given by
\[
 V_0=\prod_{i\notin J_0}U_i\prod_{i\in J_0}C_0m_i,
 \qquad \rho_n=n^{1/200},
\]
where $C_0$ is a sufficiently large absolute constant.
We apply Cauchy's estimate on a circle of radius $\rho_n$.
The following estimate controls the contribution of the short
rows on that circle.

\begin{lemma}\label{input}
For each $A_0>0$ the contribution of atypical diagrams to
$\E_\alpha\sum_\varpi\starw$ is $O_{A_0}(n^{-A_0})$. Moreover,
\begin{equation}\label{expocost}
 \E_\alpha\sum_\varpi V_0(1+2\rho_n)^{s_{\rm ss}}
       \one_{\rm typical}\ll n^{-1/2}.
\end{equation}
\end{lemma}
\begin{proof}
The first assertion follows from Lemma~\ref{lem:many} at $u=1$,
since $\starw=I/2$. Recall that $t_0$ counts edges between cycles
of length at most $H$, so that $s_{\rm ss}\le t_0$. If $t_0=0$ we have
$V_0=\prod_i U_i$. A type $\lambda$ with at most $2K_0$ cycles has
probability at most $3/z_\lambda$ by Lemma~\ref{lem:profile}.
Thus this part contributes at most $3F_n\ll n^{-1/2}$ by
\eqref{eq:Fn}. If $t_0\ge1$, then $(1+2\rho_n)^{s_{\rm ss}}\le n^{t_0/100}$
for sufficiently large $n$. Apply \eqref{eq:weightedexception}
with $u=v=1$.
\end{proof}

\subsection{Finite differences}

The following auxiliary weights need only a permutation with paired
cycles and a set $B$ of disjoint pairs of its letters. The other
letters need not be paired, and the total number of letters may be
odd. This generality will be useful in Section~\ref{sec:gf}.
Give the two letters in each pair of $B$ a common variable and all
other letters separate variables.
Use one rate-one exponential per variable. In the graph on the rows,
retain the edges of $B$ and attach a free end for each letter with a
separate variable. Call a component \emph{closed} if it has no
free end. Set $W(B)=0$ whenever there is a closed component.
Otherwise let $W(B)$ be the integral displayed at the beginning
of this section with the new variables and the corresponding signed
sums and half-perimeters. The equations have full row rank.
Indeed, in any row relation a free end forces its row coefficient
to vanish. The same then holds along each path from that row.
The integral factors over components and vanishes if there is no
strictly positive solution.

In particular $W(\varnothing)=\prod_i U_i$, including the empty
product on the empty diagram. On a nonempty diagram with a full
matching $\mathcal E$, the rule for components without free ends
gives $W(\mathcal E)=0$. We reserve $\starw=I(\DD)/2$ for the
geometric weight. Only proper subsets of $\mathcal E$ occur in
the truncation below.

We take a finite difference for any set $\mathcal A$ of disjoint
pairs of letters. Given a matching $\mathcal E$, we sum the differences
over its subsets up to order $h$. Thus
\begin{equation}\label{trunc}
 \nabla_{\mathcal A} W=\sum_{B\subseteq \mathcal A}(-1)^{|\mathcal A|-|B|}W(B),\qquad
 S_h=\sum_{\substack{\mathcal A\subseteq\mathcal E\\ |\mathcal A|\le h}}\nabla_{\mathcal A} W,\qquad 2h<n.
\end{equation}
For example,
$S_0=\prod_i U_i$ and $S_1-S_0$ is the sum of
$W(\{e\})-W(\varnothing)$ over all edges $e$. The order
$q=|\mathcal A|$ counts the prescribed pairs, including the
pairs of $\mathcal A\setminus B$ whose lengths are separate in
$W(B)$. We sum at each order before taking absolute values.

For typical diagrams the proof introduces a third weight
$\widetilde W(B)$ by restricting the Fourier integral for the long
rows. For $|B|\le h$ it approximates $W(B)$. At the full matching
$\widetilde W(\mathcal E)$ approximates the geometric weight
$\starw=I/2$, while $W(\mathcal E)=0$ by the closed component
rule. We need no approximation at intermediate orders.

\begin{proposition}\label{finite}
For each fixed nonnegative integer $h$,
\begin{equation}\label{truncerror}
 \E_\alpha\sum_\varpi |\starw-S_h|=O_h(n^{-1/2-(h+1)/200}).
\end{equation}
In particular, for $h=600$ the error is $O(n^{-701/200})$.
In the normalized volume $2\mathfrak b_D Z_\sigma$ the corresponding
error is $O(n^{-601/200})$.
\end{proposition}

For each typical diagram we construct a polynomial $\mathcal T$
with $\mathcal T(1)=\widetilde W(\mathcal E)$. Its coefficient
of $y^q$ is the sum of $\nabla_{\mathcal A}\widetilde W$ over
$|\mathcal A|=q$. We integrate the short equations exactly and
restrict Fourier inversion on the long rows to a ball. This gives
a polynomial even when an intermediate choice of shared lengths
would make the equations dependent. On $|y|=\rho_n$ only the
linear term in the logarithm of the Fourier product requires
cancellation. We control it in Section~\ref{sec:four} by the signed
incidence counts in \eqref{eq:disc}. Cauchy's estimate then gives
the factor $\rho_n^{-h-1}=n^{-(h+1)/200}$ in the Taylor remainder
at one.

\subsection{Atypical diagrams}

We first bound the individual summands of \eqref{trunc}. The same
estimate will be used later for a uniform permutation, with arbitrary
disjoint pairs of letters specified in advance.

For $|B|\le h$ at most $2h$ rows are incident to $B$. The
other rows give $U_i$. Consider the $r_B$ incident rows of a
nonzero integral and let $C$ be their matrix of equations. Its Gram determinant is a positive integer.
For a small fixed $\eta>0$ use
$g_0(w_i)\le C_\eta m_i\exp(\eta w_i/m_i)$ and assign to a column $f$
the rate
\[
 \lambda_f=1+\sum_{u\in f}
   \left(\eta\epsilon_u\frac{\Delta_{i(u)}}{m_{i(u)}}
                      -\frac{\eta}{2m_{i(u)}}\right).
\]
The sum is over the one or two letters using this variable.
The signed term in the exponent vanishes on the slice and the other
term absorbs the exponential in the bound on $g_0$. With
$Q=\sum_i\Delta_i^2/m_i$ over these $r_B$ rows we have
\[
 \sum_f(\lambda_f-1)=\eta Q-\eta r_B/2,\qquad
 \sum_f(\lambda_f-1)^2\ll\eta^2(Q+r_B).
\]
For rates in $[1/2,2]$ the exponential integral on any affine slice
with matrix $C$ is bounded by
$2^{r_B}\det(CC^t)^{-1/2}\prod_f\lambda_f^{-1}$
by Lemma~\ref{lem:BL}. Expanding $-\log\lambda_f$ and taking $\eta$
small gives a bound $C_1^{r_B}\e^{-cQ}\prod_i m_i$ on the incident rows.
On the other rows \eqref{eq:Ubound} gives
$U_i\ll\sqrt{m_i}\exp(-c\Delta_i^2/m_i)$. Consequently
\begin{equation}\label{roughtr}
 \sum_{|\mathcal A|\le h}\sum_{B\subseteq \mathcal A} W(B)
 \le n^{O_h(1)}
      \prod_i \left(C_2\sqrt{m_i}\,\e^{-c\Delta_i^2/m_i}\right).
\end{equation}
Here the polynomial can be taken to be $O_h(n^{3h})$. The extra
square roots on the at most $2h$ incident rows cost at most $n^h$.
Even if we allow all sets of at most $h$ disjoint pairs of letters
in the outer sum, there are only $O_h(n^{2h})$ choices of $\mathcal A$
and at most $2^h$ choices of $B$ for each $\mathcal A$.

For a single row,
\[
 \sum_{a+b=m}\frac{\sqrt m}{ab}\,\e^{-c(a-b)^2/m}\ll\frac1m .
\]
Indeed the Gaussian sum is $O(\sqrt m)$ when $a,b\ge m/4$,
and the remaining terms have exponential decay in $m$.
Under the uniform permutation law the expected sum over pairings of
the right side of \eqref{roughtr} is polynomial in $n$.
Dropping the total size constraint and keeping $m\le n$ on each row
gives, apart from the polynomial already present, at most
$\exp(C\sum_{m\le n}1/m)$.
For $\beta=\sigma\alpha$ the type estimate \eqref{eq:coarseprof} costs at
most $(C K)^{0.90K}$ for $2K$ cycles. Including $1/(2^K K!)$ from
ordering the cycles, either law gives for $K>K_0$ a total of at most
\[
 n^{O_h(1)}\sum_{K>K_0}
       \left(\frac{C L}{K^{1/10}}\right)^K .
\]
This is $O_{h,A_0}(n^{-A_0})$ for every $A_0>0$.
When $K\le K_0$, a failed balance condition gives a factor
$\e^{-c\tau}$ in \eqref{roughtr}. In the matching model the
probability of failure of \eqref{eq:disc} is at most $\e^{-\tau}$
by Lemma~\ref{lem:disc}. In either case the remaining cost is
$n^{O_{h}(K_0)}$, including all pairings. Together with
Lemma~\ref{input} this disposes of the atypical diagrams in
\eqref{truncerror}.

\subsection{Separating the short equations}

Until the end of this section fix a typical diagram. Since $K_0H=o(n)$
there is at least one long row. Fix $B_{\rm s}\subseteq\mathcal E_{\rm ss}$.
Use shared variables on $B_{\rm s}$, separate ones on $\mathcal E_{\rm ss}\setminus B_{\rm s}$ and one variable $x_e$
at the short end of each $e\in\mathcal E_{\rm sl}$.

Let $\ud\nu_{B_{\rm s}}$ be the measure on the short equations with these
variables, their exponential densities and the factors $g_0$ of the
short rows. Treat the short ends of $\mathcal E_{\rm sl}$ as free ends for now.
Set $\nu_{B_{\rm s}}=0$ if a component of the resulting short graph has no
free end. Otherwise the short equations have full rank and we use
linear coarea as before. With no short rows the integral over the
short variables is evaluation on the empty tuple. In all cases
\begin{equation}\label{shortmass}
 \int\ud\nu_{B_{\rm s}}
 \le \prod_{\substack{i\ {\rm short}\\ i\notin J_0}}U_i
               \prod_{i\in J_0} C_0m_i .
\end{equation}
The short rows outside $J_0$ have separate variables and the rate estimate
used for \eqref{roughtr} applies to all the rows in $J_0$.

We shall need two choices of sharing on the other edges. Let
$B_{\rm l}\subseteq\mathcal E_{\rm sl}\cup\mathcal E_{\rm ll}$ be the shared edges there, with
either $|B_{\rm l}|\le h$ or $B_{\rm l}=\mathcal E_{\rm sl}\cup\mathcal E_{\rm ll}$. In the first case
every long row has a free end for $H>2h$. A component without a free
end in the combined graph is therefore exactly a component of the
short graph without a free end.

For full sharing take $B_{\rm s}=\mathcal E_{\rm ss}$ as well. By
Lemma~\ref{lem:long} the long rows induce a connected graph. In the
short graph the only free ends now come from $\mathcal E_{\rm sl}$,
so a short component without a free end is precisely a component
disjoint from the long rows in the original graph. This explains
the zero convention for $\nu_{B_{\rm s}}$.

Fix the short variables. A shared edge $e\in\mathcal E_{\rm sl}$ now gives
the constant $x_e$ at its long end, with no further exponential
weight. The free variables on the long rows retain their rate-one
densities. Write $\mathcal I_{\rm l}$ for the set of long rows and
$r=|\mathcal I_{\rm l}|$ for their number. Scale their
equations by $m_i^{-1/2}$. Write $v_f$ for the column of a free
variable in these scaled equations. In both cases
\begin{equation}\label{gram}
 \max_f\|v_f\|\le 2/\sqrt H,\qquad
 \left\|\sum_f v_fv_f^t-\id\right\|
      \ll_h L^{O(1)}(H^{-1}+n^{-1/2})=o(1).
\end{equation}
Indeed, separate long variables give the identity, and each change
in the first case costs $O(1/H)$ in operator norm.

For the second case let $R_i^\pm$ be the two cycles of row $i$, and
$h_i^*$ the number of its letters matched to short rows. Applying
\eqref{eq:disc} with $V$ the set of all short letters gives
\begin{equation}\label{cross}
 h_i^*\ll m_iK_0H/n+\tau,\qquad
 h_i^*/\sqrt{m_i}\ll K_0H/\sqrt n+\tau/\sqrt H .
\end{equation}
The difference from the identity is $M-\diag(h_i^*/m_i)$, where
\[
 M_{ij}=\sum_{\epsilon,\epsilon'=\pm1}
  \epsilon\epsilon'
  \frac{\#\{u\in R_i^\epsilon:\alpha u\in R_j^{\epsilon'}\}}
       {\sqrt{m_im_j}} .
\]
The directed count includes both cross terms from a loop. By
\eqref{eq:disc} and balance,
\[
 M_{ij}=\frac{\Delta_i\Delta_j}{n\sqrt{m_i m_j}}
          +O\left(\sqrt{\tau/n}+\frac{\tau}{\sqrt{m_im_j}}\right),
 \qquad \|M\|\ll L^{O(1)}(H^{-1}+n^{-1/2}).
\]
Together with \eqref{cross} this proves \eqref{gram}. In particular
the free long columns span all long equations. Whenever the short
graph has no closed component we can choose pivot columns for the
short equations and then free long columns for the long equations.
This gives a block triangular minor whose determinant is the product
of the two diagonal determinants. Successive integration therefore
recovers the exact coarea integral in the unscaled equations.
If no strictly positive solution exists, both integrals vanish.

For $|B|\le h$ this computes $W(B)$, with zero assigned in the
closed case. Under full sharing it computes $\starw$. Indeed, if
the short graph has no closed component, the full matrix has rank
$K$ and every short component is joined to the connected graph of
long rows. If it has a closed component, the full graph is
disconnected and $\nu_{B_{\rm s}}=0$.

\subsection{Length and perimeter tails}

For full sharing and for every $B$ with $|B|\le h$ we may restrict
the short variables to $x_f\le R$ and replace $g_0(w_i)$ by $w_i$
on all long rows. The absolute cost per integral is at most
\begin{equation}\label{err}
 \mathcal E_n=\exp(-cR+O_h(K_0L)).
\end{equation}
We give the bounds before conditioning, using the integer matrix of
all unscaled equations. Zero integrals need no estimate. For other
integrals use $g_0(w_i)\le C_\eta m_i\exp(\eta w_i/m_i)$ as above.
The resulting rate decreases have sum $\eta K/2$ and maximum
$O(\eta)$. On the tail of one short variable insert
$\exp((x_f-R)/4)$. The rates still lie in $[1/2,2]$, so the affine
bound of Lemma~\ref{lem:BL} gives \eqref{err} after summing over
the variables.

On a long row write $w_i=\sum_f c_f x_f$, with $0\le c_f\le1$
and $\sum_f c_f=m_i/2$. To bound $w_i<m_i/4$ insert
$\exp(\gamma(m_i/4-w_i))$ for small fixed $\gamma>0$. This increases
the rates by $\gamma c_f$. Including the constant from the insertion,
the logarithm of the product of reciprocal rates is bounded above by
\[
 -\gamma m_i/4+O(\gamma^2m_i+K)
\]
by expansion of the logarithm and $\sum_f c_f^2\le m_i/2$.
The same affine bound gives a total of $n^{O(K_0)}\e^{-cH}$ on these
tails. Elsewhere $w_i/g_0(w_i)=1-\e^{-w_i}$ changes the product by
a relative $O(K_0\e^{-H/4})$. The original mass is at most
$n^{O(K_0)}$ by the rate bound without an insertion, and $w_i\le g_0(w_i)$
allows us to restore the perimeter tails after replacement. This
proves \eqref{err} since $H/R\to\infty$.

\subsection{An analytic parameter for the long rows}\label{sec:four}

Fix short variables in the restricted range. Put
\[
 \delta_i=\Delta_i/\sqrt{m_i},\qquad
 \|\delta\|\le\sqrt{K_0\tau}=L^{102},\qquad
 G_*=\e^{-\|\delta\|^2/2}\prod_{i\in\mathcal I_{\rm l}}\sqrt{\frac{m_i}{8\pi}} .
\]
Here $\delta=(\delta_i)_{i\in\mathcal I_{\rm l}}$ records the
imbalances in the full long rows, before fixing
the short coordinates. We use Fourier variables $\xi_i$ and auxiliary
variables $\eta_i$. Multiplying the integrand by
$\exp(\sum_{i\in\mathcal I_{\rm l}}2\eta_iw_i/m_i)$ and extracting
$[\prod_{i\in\mathcal I_{\rm l}}\eta_i]$ inserts $\prod_{i\in\mathcal I_{\rm l}}(2w_i/m_i)$.
For a long letter $u$ in row $i$ set
\begin{equation}\label{zdef}
 z_u=\frac{\epsilon_u(-\delta_i+\ii\xi_i)}{\sqrt{m_i}}
               +\frac{\eta_i}{m_i}.
\end{equation}
The real shift multiplies the integrand on the slice by one, since
it is applied to the entire signed equation, including the fixed
terms. If all long letters are separate the transform is
$P_*=\prod_{u\ {\rm long}}(1-z_u)^{-1}$. Sharing an edge multiplies
this by $1+d_e$, where
\begin{equation}\label{d}
 d_e=
 \begin{cases}
 z_u z_v/(1-z_u-z_v), &e=\{u,v\}\in\mathcal E_{\rm ll},\\
 (1-z_u)\exp(z_u x_e)-1,&e\in\mathcal E_{\rm sl},\quad u\text{ long}.
 \end{cases}
\end{equation}
Indeed a shared exponential has transform $(1-z_u-z_v)^{-1}$,
whereas a fixed length contributes $\exp(z_u x_e)$. The rate-one
density of that fixed length has already been included in
$\ud\nu_{B_{\rm s}}$.

Set
\begin{equation}\label{Lpoly}
 \mathcal L(y)=
 \frac{\prod_{i\in\mathcal I_{\rm l}}(\sqrt{m_i}/2)}{(2\pi)^r}
 [\textstyle\prod_{i\in\mathcal I_{\rm l}}\eta_i]
 \int_{\|\xi\|\le L^{110}}\!
 P_*\prod_{e\in\mathcal E_{\rm sl}\cup\mathcal E_{\rm ll}}(1+y\,d_e)\ud\xi .
\end{equation}
The integral is over a bounded ball, so this is a polynomial in $y$
even for choices of sharing for which the unrestricted Fourier integral
would diverge. For each row the factor $\sqrt{m_i}/2$ combines
$m_i/2$ from the perimeter with $m_i^{-1/2}$ from coarea. Write $\mathcal L_{B_{\rm l}}$
for the expression in \eqref{Lpoly} with the product replaced by
$\prod_{e\in B_{\rm l}}(1+d_e)$. Thus $\mathcal L(1)$ uses all the edges
meeting the long rows. The next estimate concerns the whole
polynomial on a growing disc.

\begin{lemma}\label{analytic}
Uniformly in the restricted short variables,
\begin{equation}\label{bounded}
 \sup_{|y|\le \rho_n}|\mathcal L(y)|
 \le C G_*\le C'\prod_{i\in\mathcal I_{\rm l}}U_i .
\end{equation}
For $B_{\rm l}=\mathcal E_{\rm sl}\cup\mathcal E_{\rm ll}$ or $|B_{\rm l}|\le h$, the conditional long
integral with perimeter factors $w_i$ differs from $\mathcal L_{B_{\rm l}}$
by at most $\exp(-cL^{220})$ for large $n$.
\end{lemma}

\begin{proof}
\emph{Fourier inversion.}
We first justify inversion and bound the omitted frequencies for the
two stated choices of $B_{\rm l}$. Take $|\eta_i|\le L^{100}$ for every $i$.
By \eqref{zdef} the real part of every free rate lies in $[1/2,2]$.
Removing a basis of $r$ free columns changes the Gram matrix in
\eqref{gram} by at most $4r/H=o(1)$ in norm. Hence there are two
disjoint bases. Solving on the first gives a bounded integrable
density, and the remaining columns give an integrable density by the
second basis. Their convolution is continuous by translation
continuity in $L^1$. Moreover, evaluation of this convolution at any
target agrees with the integral on the strict positive slice, by
solving on the first basis and integrating the other variables.
This argument also holds for the complex rates, whose densities
are absolutely integrable. Exponential decay allows coefficient
extraction under the slice integral.

For a free column $f$ write the transform factor as
$(\lambda_f-\ii\xi^tv_f-\ii \omega_f)^{-1}$, where $\lambda_f$ is the
real part of the rate and $\omega_f=\sum_{u\in f}\Im\eta_{i(u)}/m_{i(u)}$.
Then $\sum_f|\omega_f|^2\le 2r L^{200}/H$. Writing the signed part of $1-\lambda_f$ as $-\delta^tv_f$
and using \eqref{gram} gives the quadratic bound below. We have
\[
 \sum_f(1-\lambda_f)
   =-\|\delta\|^2+\sum_{i\in\mathcal I_{\rm l}}\Re\eta_i+o(1),\qquad
 \sum_f(1-\lambda_f)^2\ll\|\delta\|^2+r L^{200}/H .
\]
For the first equality sum over all long letters and omit the fixed
ones. By \eqref{cross} the sum of the absolute values of their real
shifts, even multiplied by $R$, is
$O(L^{O(1)}(H/\sqrt n+H^{-1/2}))=o(1)$. Thus the fixed exponential
factors have modulus at most $\exp(o(1))$, and
$\prod_f\lambda_f^{-1}\le\exp(O(L^{204}))$.

To estimate the other factors, use
\[
 1+x^2/8\le(1+(x+b)^2/4)(1+b^2/4)
\]
with $x=\xi^t v_f$ and $b=\omega_f$. Extracting $\lambda_f^{-1}$ from
each free factor leaves the modulus $(1+(x+b)^2/\lambda_f^2)^{-1/2}$. The displayed
inequality bounds it by $(1+b^2/4)^{1/2}(1+x^2/8)^{-1/2}$.
By \eqref{gram},
$\sum_f(\xi^tv_f)^2\ge\|\xi\|^2/2$ and
$(\xi^tv_f)^2/8\le\|\xi\|^2/(2H)$. The chord bound for $\log(1+u)$ between
zero and $\|\xi\|^2/(2H)$ therefore gives
\[
 \left|P_*\prod_{e\in B_{\rm l}}(1+d_e)\right|
 \le \exp(O(L^{204}))
       \left(1+\frac{\|\xi\|^2}{2H}\right)^{-H/16}.
\]
This proves absolute integrability. For $\|\xi\|>L^{110}$ half of
the exponent gives a factor $\exp(-cL^{220})$, since $L^{220}=o(H)$.
The other half integrates over $\R^r$ to
\[
 (2\pi H)^{r/2}\frac{\Gamma(H/32-r/2)}{\Gamma(H/32)}
 \le C^r
\]
by polar coordinates and Stirling's formula, since $r^2=o(H)$.
Fourier inversion at zero now computes the conditional integral.
Cauchy's estimate in the $\eta_i$ and the prefactor
$\exp(O(K_0\log n))$ in \eqref{Lpoly} leave a tail of at most
$\exp(-c'L^{220})$.

\emph{The independent factors.}
We next work on $\|\xi\|\le L^{110}$, on the same polydisc in $\eta$.
Write $\phi_i=-\delta_i+\ii\xi_i$. From \eqref{zdef},
\[
 \max_u |z_u|\le L^{O(1)}/\sqrt H,\qquad
 \sum_u|z_u|^2\le L^{O(1)},\qquad
 \sum_u z_u=\sum_{i\in\mathcal I_{\rm l}}(\phi_i \delta_i+\eta_i).
\]
The vector with entries $\eta_{i(u)}/m_{i(u)}$ has squared norm
at most $rL^{200}/H$. Thus $\sum_u z_u^2$ differs from
$\sum_{i\in\mathcal I_{\rm l}}\phi_i^2$ by $O(L^{O(1)}/\sqrt H)$.
The cubic remainder in the logarithm is bounded by a constant times
$\max_u|z_u|\sum_u|z_u|^2$. As
$\phi_i \delta_i+\phi_i^2/2=-(\delta_i^2+\xi_i^2)/2$, this gives
\begin{equation}\label{gauss}
 P_*=\exp\left(\sum_{i\in\mathcal I_{\rm l}}\eta_i-\tfrac12\|\delta\|^2
             -\tfrac12\|\xi\|^2+O(L^{O(1)}/\sqrt H)\right).
\end{equation}

\emph{The signed sum.}
The coefficient of $y$ in the logarithm of the product in
\eqref{Lpoly} requires cancellation. For all higher powers a
bound by absolute values suffices. More precisely,
\begin{equation}\label{cancel}
 \left|\sum_e d_e\right|\le L^{O(1)}/\sqrt H,\qquad
 \sum_e|d_e|^2\le L^{O(1)}/H .
\end{equation}
On $\mathcal E_{\rm sl}$, formula \eqref{d} gives
$|d_e|\ll(1+R)|z_u|$ because $R\max |z_u|=o(1)$.
Using \eqref{cross} and $H^3\le n$ gives
$\sum_{\mathcal E_{\rm sl}}|d_e|\le L^{O(1)}/\sqrt H$.
This also suffices for the sum of squares on these edges.
On $\mathcal E_{\rm ll}$, replacing $d_e$ by $z_u z_v$ costs at most
$C\max_u|z_u|\sum_u |z_u|^2$ in total. The sum of $|d_e|^2$
there is $O(\max_u |z_u|^2\sum_u |z_u|^2)$.
In $\sum_{\mathcal E_{\rm ll}}z_u z_v$ the terms containing any $\eta_i$ cost
$O(L^{O(1)}/\sqrt H)$ by the squared norm bound above and
Cauchy--Schwarz. The remaining sum is
\[
 \sum_{\{u,v\}\in\mathcal E_{\rm ll}}
 \epsilon_u\epsilon_v
 \frac{\phi_{i(u)}\phi_{i(v)}}{\sqrt{m_{i(u)}m_{i(v)}}}
 =\tfrac12\phi^t M \phi .
\]
The factor $1/2$ removes the two orientations of each edge,
including loops. This is a bilinear expression in the complex
vector $\phi$. Since $\phi^t M\phi=\langle\overline\phi,M\phi\rangle$
for the Hermitian product conjugate-linear in the first variable,
the modulus of the sum is at most $\tfrac12\|M\|\|\phi\|^2$, hence
$O(L^{O(1)}(H^{-1}+n^{-1/2}))$ by the proof of \eqref{gram}.
This proves \eqref{cancel}. Taking absolute values of the summands
in this last sum would lose the estimate.

\emph{Coefficient extraction.}
By the second bound in \eqref{cancel},
$\rho_n\max_e|d_e|=o(1)$. In particular $|y\,d_e|\le1/2$ on
$|y|\le\rho_n$ for large $n$. Using the power series at zero gives
\[
 \sup_{|y|\le\rho_n}\left|\sum_e\log(1+y\,d_e)\right|
 \le \rho_n\left|\sum_e d_e\right|+C\rho_n^2\sum_e|d_e|^2=o(1),
\]
since $\rho_n/\sqrt H=n^{-3/400}$, $\rho_n^2/H=n^{-3/200}$ and
$L=n^{o(1)}$.

For the coefficient in \eqref{Lpoly}, write the integrand as
$\exp(\sum_i\eta_i)\mathcal H(\eta)$. All denominators are bounded
away from zero on the polydisc. By \eqref{gauss} and the preceding
logarithmic bound, $|\mathcal H(\eta)|\le
C\exp(-\|\delta\|^2/2-\|\xi\|^2/2)$ there. Put
$\eta_S=\prod_{i\in S}\eta_i$. Then
\[
 [\eta_{\mathcal I_{\rm l}}]\e^{\sum_i\eta_i}\mathcal H(\eta)
 =\sum_{S\subseteq\mathcal I_{\rm l}}[\eta_S]\mathcal H(\eta).
\]
Cauchy's estimate for each summand gives the extra factor
$L^{-100|S|}$. These factors sum to $(1+L^{-100})^r\le\e$.
Thus Gaussian integration in \eqref{Lpoly}
gives $C G_*$ with an absolute constant. Finally the relative error
in replacing each factor of $G_*$ by $U_i$ is
$O((1+\tau^2)/m_i+(2/3)^{m_i})$ by \eqref{eq:ustir} and its proof.
The sum over the long rows is $o(1)$, proving \eqref{bounded}.
\end{proof}

\subsection{The Taylor remainder}

\begin{proof}[Proof of Proposition~\ref{finite}]
For the fixed typical diagram form the polynomial
\begin{equation}\label{interp}
 \mathcal T(y)=\sum_{B_{\rm s}\subseteq\mathcal E_{\rm ss}}
 y^{|B_{\rm s}|}(1-y)^{s_{\rm ss}-|B_{\rm s}|}
 \int_{\text{short variables }\le R}\mathcal L(y)\ud\nu_{B_{\rm s}}.
\end{equation}
For $B\subseteq \mathcal E$, let $\widetilde W(B)$ be
the short integral here with $B_{\rm s}=B\cap\mathcal E_{\rm ss}$ and
$\mathcal L(y)$ replaced by $\mathcal L_{B\setminus\mathcal E_{\rm ss}}$.
Writing $1+y\,d_e=(1-y)+y(1+d_e)$ gives
\[
 \mathcal T(y)=\sum_{B\subseteq \mathcal E}y^{|B|}(1-y)^{|\mathcal E|-|B|}
                           \widetilde W(B).
\]
In particular $\mathcal T(1)=\widetilde W(\mathcal E)$ and
\[
 [y^j]\mathcal T(y)=\sum_{\substack{\mathcal A\subseteq \mathcal E\\ |\mathcal A|=j}}
                  \sum_{B\subseteq \mathcal A}(-1)^{j-|B|}\widetilde W(B).
\]
Indeed the choices of $\mathcal A\setminus B$ supply exactly the binomial
coefficient from $(1-y)^{|\mathcal E|-|B|}$.

By \eqref{err}, Lemma~\ref{analytic} and \eqref{shortmass},
\[
 \max\left\{|\widetilde W(\mathcal E)-\starw|,\,
       \max_{|B|\le h}|\widetilde W(B)-W(B)|\right\}
 \le \mathcal E_n+n^{O(K_0)}\exp(-c L^{220}).
\]
There are $n^{O_h(1)}$ terms through degree $h$, counting
multiplicities. The number of pairings for a fixed permutation
with at most $2K_0$ cycles is $n^{O(K_0)}$. Since
$K_0\log n\le L^{101}$, the accumulated error is smaller than
any power of $n^{-1}$. We may therefore replace $\mathcal T(1)$
by $\starw$ and the value at one of its Taylor polynomial through
degree $h$ by $S_h$.

On $|y|=\rho_n$, equations \eqref{bounded}, \eqref{shortmass} and
\eqref{interp} give
\[
 |\mathcal T(y)|\le C V_0\sum_{B_{\rm s}\subseteq\mathcal E_{\rm ss}}
           \rho_n^{|B_{\rm s}|}(1+\rho_n)^{s_{\rm ss}-|B_{\rm s}|}
          = C V_0(1+2\rho_n)^{s_{\rm ss}} .
\]
Summing Cauchy's coefficient estimates for $j>h$ bounds the remainder
at one by $2C V_0(1+2\rho_n)^{s_{\rm ss}}\rho_n^{-h-1}$ for large $n$.
By \eqref{expocost} the expectation of the sum over typical
pairings of the absolute values of these remainders is
\[
 O_h\big(n^{-1/2-(h+1)/200}\big).
\]
Adding the atypical contribution proves \eqref{truncerror}.
The normalization in \eqref{Z} multiplies this error by
$2\mathfrak b_D=O(n^{1/2})$, as claimed.
\end{proof}

%% file: characters.tex
\section{Averaging over the remaining matching}\label{sec:char}

Once the pairs in $\mathcal A$ are fixed, the weight $\nabla_{\mathcal A} W$ depends
only on the boundary permutation $\beta$ and the pairing $\varpi$
of its cycles. This lets us average over the rest of the matching
before summing over $\beta$. We first randomize the labelling
of $\sigma$. When $\beta$ has few cycles, we approximate its
conditional density relative to uniform measure by a polynomial
in short cycle counts and indicators of short arcs between the
endpoints of $\mathcal A$. The dependence on the number $p$ of poles
will enter through the coefficients of this polynomial.

We continue to work without regular markings. Let $q=|\mathcal A|$
be the number of disjoint pairs specified in $[n]$. Here and in
Section~\ref{sec:gf} we can use any fixed upper bound $h$ on $q$.
For the first two corrections we take $h=600$ in Proposition~\ref{finite}.
Write $\alpha_{\mathcal A}$ for the product of their transpositions and $\alpha'$
for a uniform matching on the other $N=n-2q$ letters. Both act as
the identity off their respective sets. Denote the irreducible
characters of $\MN_n$ by $\chi^\lambda$, their degrees by $f^\lambda$
and expectation over uniform $\beta\in\MN_n$ by $\E_0$. Define
\begin{equation}\label{bias}
 R_{\mathcal A}(\beta)=\sum_{\lambda\vdash n}\chi^\lambda(\sigma)
                    \,\E_{\alpha'}\chi^\lambda(\beta\alpha_{\mathcal A}\alpha').
\end{equation}
With the sum over $\varpi$ understood to be empty for an odd number of
cycles, we have
\begin{equation}\label{fix}
 \E_\alpha\sum_\varpi
          \sum_{\substack{\mathcal A\subseteq\alpha\\ |\mathcal A|=q}}\nabla_{\mathcal A} W
 =
 \frac{\displaystyle\E_0\sum_\varpi
              \sum_{\mathcal A:\,|\mathcal A|=q}R_{\mathcal A}(\beta)\nabla_{\mathcal A} W}
      {\displaystyle\prod_{j=0}^{q-1}(n-2j-1)} .
\end{equation}
The inner sum on the right runs over all sets of $q$ disjoint pairs.
The factor $R_{\mathcal A}$ will be held fixed throughout the difference
$\nabla_{\mathcal A} W$. In particular it is the same for $W(\varnothing)$
as for $W(\mathcal A)$.

Indeed, for fixed $\sigma$ the left side is unchanged on replacing
$\sigma$ by $\gamma\sigma\gamma^{-1}$. The bijection conjugates
$\alpha$ by the same $\gamma$ and transports the pairs in $\mathcal A$ and
$\varpi$. Thus we may take $\sigma$ uniform on its conjugacy class,
independently of $\alpha$. This step concerns the sum over $\mathcal A$,
since the individual summands need not be invariant for fixed $\mathcal A$.
For fixed $\alpha$ we have $\beta\alpha=\sigma$. The density of
$\beta$ is therefore the indicator that $\beta\alpha$ belongs to
the chosen class, divided by its uniform probability. Character
orthogonality gives the coefficient $\chi^\lambda(\sigma)$ of
$\chi^\lambda(\beta\alpha)$ in this density. Conditioning
on $\mathcal A\subseteq\alpha$ and averaging over $\alpha'$ gives \eqref{bias}.
The conditioning event has probability
$\prod_{j=0}^{q-1}(n-2j-1)^{-1}$. This proves \eqref{fix}, also with
a restriction on $K$ on both sides.

\subsection{Truncating the character sum}

For a partition $\lambda$ of $n$ put
$d(\lambda)=n-\max(\lambda_1,\lambda'_1)$. In the absence of specified
pairs the class average acts by a scalar on each irreducible
representation. Here we must first restrict the representation to
$\MN_N$. We estimate the resulting traces by writing the projections
as linear combinations of short products of transpositions.

\begin{lemma}\label{char}
Given $B_0>0$ and $h$, there is a $d_0$ such that
\begin{equation}\label{chartr}
 \sum_{d(\lambda)>d_0}
    |\chi^\lambda(\sigma)|\,
    \left|\E_{\alpha'}\chi^\lambda(\beta\alpha_{\mathcal A}\alpha')\right|
    =O(n^{-B_0})
\end{equation}
uniformly for $q\le h$, all choices of $\mathcal A$ and every $\beta$ with
at most $2K_0$ cycles.
\end{lemma}

\begin{proof}
Recall the exponent $E(\gamma)$ in the proof of
Lemma~\ref{lem:profile}. For a permutation $\gamma$ on $m$ letters,
the estimate of Larsen and Shalev \cite[Theorem~1.1(a)]{LS},
in the form given in \cite[Theorem~1.3]{TT}, reads
\[
 |\chi^\lambda(\gamma)|\le(f^\lambda)^{E(\gamma)+o(1)}
 \qquad (\lambda\vdash m).
\]
The error in the exponent is uniform in $\lambda$ and $\gamma$.
As $\sigma$ has at most $n^{o(1)}$ fixed points and no $2$-cycles,
$E(\sigma)\le1/3+o(1)$. For a matching, $E(2^{N/2})=1/2$.

Relabel so that the endpoints in $\mathcal A$ are last. In a unitary
representation $\rho^\lambda$ restrict along
$\MN_n\supset\cdots\supset\MN_N$. A path $P$ of $2q$ corner
removals from $\lambda$ to $\nu=\nu(P)$ gives one copy of
$\rho^\nu$. Let $\Pi_P$ be the corresponding orthogonal projection.
Centrality of the matching average on $\MN_N$ gives
\begin{equation}\label{path}
 \E_{\alpha'}\chi^\lambda(\beta\alpha_{\mathcal A}\alpha')
 =\sum_P \frac{\chi^\nu(2^{N/2})}{f^\nu}
             \tr\big(\rho^\lambda(\beta\alpha_{\mathcal A})\Pi_P\big).
\end{equation}
By Frobenius reciprocity, induction of $\rho^\nu$ to $\MN_n$
contains $\rho^\lambda$, so $f^\nu\ge f^\lambda N!/n!\ge n^{-2q} f^\lambda$.
Consequently
\[
 |\chi^\lambda(\sigma)|\,\frac{|\chi^\nu(2^{N/2})|}{f^\nu}
 \le n^{O_h(1)}(f^\lambda)^{-1/6+o(1)} .
\]

To estimate the trace, use the Young--Jucys--Murphy elements
$J_j=\sum_{i<j}(i\,j)$. On a summand of size $j$ the eigenvalues
of $J_j$ are the contents of the removable corners, where content
means column minus row \cite[Theorem~5.8]{VO}. For the chosen corner
of content $c$ the projection on this summand is represented by
\[
 \prod_{c'\ne c}\frac{J_j-c'}{c-c'},
\]
with $c'$ running over the other corner contents. The product along
the path represents $\Pi_P$. Indeed the $J_j$ commute, and at
each stage the preceding projections have restricted the calculation
to the chosen summand of size $j$.

Put $d=d(\lambda)$. After transposing the initial diagram if necessary,
every shape on the path has at most $d$ boxes below the first row.
Transposition here is only for counting the corners, since it
negates all contents and leaves their differences unchanged in
absolute value. If there are $u$ corners below the first row, the
corresponding rows contain at least
$1+\cdots+u$ boxes. Thus the projection at each step uses at most $\sqrt{2d}$
linear factors. Each has coefficient $\ell^1$ norm at most $2n$ in
the group algebra, since the contents are distinct integers of
absolute value less than $n$. It follows that $\Pi_P$ has a
representative of coefficient norm at most $(2n)^{C_h(1+\sqrt d)}$
supported on products of at most $C_h(1+\sqrt d)$ transpositions.
Hence the trace in \eqref{path} is a linear combination of characters
$\chi^\lambda(\gamma)$ with at most
\[
 r=2K_0+h+C_h(1+\sqrt d)
\]
cycles in $\gamma$. There are at most $n^{2h}$ paths.

For $d\le n^{1/10}$ we have $r\le n^{1/20+o(1)}$, since
$K_0=n^{o(1)}$. The cycle count bound of Teyssier and Th\'evenin
\cite[Theorem~1.7]{TT} gives
\[
 |\chi^\lambda(\gamma)|\le(f^\lambda)^{\log_n r+O(1/\log n)}
 \le (f^\lambda)^{1/20+o(1)}.
\]
Since $-1/6+1/20<-0.09$, we can now use \eqref{path} and the
bounds on the projections and the number of paths to bound the
summand in \eqref{chartr} by
\[
 n^{C'_h(1+\sqrt d)}(f^\lambda)^{-0.09}.
\]
The ballot estimate in the proof of Lemma~\ref{lem:profile} gives
$f^\lambda\ge\binom nd/(d+1)\ge(n/d)^d/(d+1)$ for $d\ge1$ in this
range. In particular the exponent of $n$ in the last bound for
the summand is at most
\[
 C'_h(1+\sqrt d)-0.081d+0.09\log_n(d+1).
\]
For $d$ larger than a constant depending on $h$ this gives a
bound $n^{-c d}$ for some absolute $c>0$.

For $d>n^{1/10}$ we use the Murnaghan--Nakayama rule. A rim hook of
given size has at most $n$ possible positions at each step, so
$|\chi^\lambda(\gamma)|\le n^r$. Now $f^\lambda\ge c_1\exp(c_2d)$
by the last dimension estimate in the proof of Lemma~\ref{lem:profile}. Since
$(K_0+1+\sqrt d)\log n=o(d)$ in this range, the bound for a summand
is $\exp(-c_3d)$ for some $c_3>0$. At each $d$ there are at most
twice as many shapes as partitions of $d$, hence $\exp(O(\sqrt d))$
for $d\ge1$. Summing the two bounds gives \eqref{chartr} on taking
$d_0$ sufficiently large.
\end{proof}

\subsection{The effect of the specified letters}

Let $\mathcal U$ consist of the $2q$ endpoints of $\mathcal A$, in a fixed order.
We can sum over sets $\mathcal A$ by placing these letters injectively and
dividing by $2^q q!$. Indeed one may order the pairs and choose an
orientation of each pair. We need to know both how the conditional
character depends on these placements and how its coefficients decay
with $n$. For a permutation $\gamma$ let $m_j(\gamma)$ denote
its number of cycles of length $j$.

For example, the standard character is the number of fixed points
minus one. Put
\[
 T=\#\{x\in \mathcal U:\beta\alpha_{\mathcal A}(x)=x\},\qquad
 C=|\beta(\mathcal U)\cap \mathcal U|,\qquad F_{\mathcal U}=\#\{x\in \mathcal U:\beta(x)=x\}.
\]
When $n-2q\ge2$,
\[
 \E_{\alpha'}\chi^{(n-1,1)}(\beta\alpha_{\mathcal A}\alpha')
 =T-1+\frac{n-4q+C-m_1(\beta)+F_{\mathcal U}}{n-2q-1}.
\]
Indeed, a point $x$ outside $\mathcal U$ can be fixed only if
$\beta^{-1}x$ is a different point outside $\mathcal U$. Of the
$n-4q+C$ points outside $\mathcal U\cup\beta(\mathcal U)$ we must therefore
exclude $m_1(\beta)-F_{\mathcal U}$. Each eligible pair occurs with
probability $1/(n-2q-1)$. This example exhibits the two kinds
of tests needed in general.

\begin{lemma}\label{letters}
Fix $q,d$ and $\theta\vdash d$, and let $\lambda=(n-d,\theta)$.
For all sufficiently large even $n$ the function
$\E_{\alpha'}\chi^\lambda(\beta\alpha_{\mathcal A}\alpha')$ is a finite linear
combination of products of the tests
\[
 m_j(\beta),\qquad
 \one_{\beta^l(a)=b}\qquad(a,b\in \mathcal U).
\]
The positive integers $j,l$ are bounded in terms of $d,q$, and $a=b$
is allowed. The list of products is independent of $n$ and of the
placement. Each coefficient $c(n)$ is a rational function of $n$ for fixed $\theta$
and a fixed pairing of the ordered endpoints. It satisfies
\begin{equation}\label{powerbound}
 c(n)=O_{d,q}\left(n^{-\max(0,\lceil d/2\rceil-q)}\right).
\end{equation}
The character $\chi^\lambda(\sigma)$ is a polynomial in the cycle
counts of lengths at most $d$. Each monomial has the form
$p^a\prod_{s\ge3}m_s(\sigma)^{b_s}$ with $a+\sum_{s\ge3}s b_s\le d$.
\end{lemma}

\begin{proof}
For any permutation $\gamma$, the stable character of shape
$(n-d,\theta)$ is a linear combination, with coefficients independent
of $n$, of the functions
\begin{equation}\label{test}
 \sum_{u_1,\ldots,u_l\ {\rm distinct}}
       \prod_{i=1}^l\one_{\gamma(u_i)=u_{\rho(i)}},
 \qquad \rho\in\MN_l,\quad 0\le l\le d .
\end{equation}
Indeed, expand the Jacobi--Trudi determinant along its first row.
In column $i+1$ the entry is $h_{n-d+i}$ and its signed cofactor is
$(-1)^i s_{\theta/(1^i)}$. This follows from the skew Jacobi--Trudi
formula, since deleting that column shifts the indices in the first
$i$ columns of the minor down by one. Equivalently,
\[
 s_{(n-d,\theta)}
 =\sum_{i=0}^{\ell(\theta)}(-1)^i h_{n-d+i}\,e_i^\perp s_\theta ,
\]
where $e_i^\perp$ is adjoint to multiplication by the elementary
symmetric function $e_i$ for the inner product in which the Schur
functions are orthonormal. The vertical strip rule gives
$e_i^\perp s_\theta=s_{\theta/(1^i)}$.
Put $l=d-i$. Under the Frobenius characteristic map the product
$h_{n-l}\,e_i^\perp s_\theta$ corresponds to induction
from the trivial character of $\MN_{n-l}$ times a fixed character
$\psi_i$ of $\MN_l$ \cite[Chapter~I, \S\S3, 5 and~7]{Mac}.
Its value at $\gamma$ is the sum of $\psi_i$ on the restrictions
of $\gamma$ to invariant $l$-subsets. Ordering each subset and
dividing by $l!$ gives the coefficient $\psi_i(\rho)/l!$ of
\eqref{test} in this induced character.
If $\rho$ has $c_j$ cycles of length $j$, the sum in \eqref{test}
equals $\prod_j j^{c_j}\fall{m_j(\gamma)}{c_j}$, with falling
factorials. Giving $m_j$ weight $j$, we see that only the term
$i=0$ can have weighted degree $d$.
It sums $\chi^\theta$ over invariant $d$-subsets.
This proves the assertion for $\sigma$, since
$m_1(\sigma)=p$ and $m_2(\sigma)=0$.

We record also a useful form of the character polynomial. For $\gamma\in\MN_d$
write $c_s=m_s(\gamma)$. For $n\ge2d$ and $\xi\in\MN_n$ we have
\begin{equation}\label{eq:gg33}
 \sum_{\theta\vdash d}\chi^\theta(\gamma)\chi^{(n-d,\theta)}(\xi)
 =\prod_{s=1}^d\left(
 \sum_{a=0}^{c_s}(-1)^{c_s-a}\binom{c_s}{a}s^a
              \fall{m_s(\xi)}a\right).
\end{equation}
This is the formula of Garsia and Goupil
\cite[Proposition~I.1, (I.5)]{GG09} after character column
orthogonality. Indeed the sum over $\theta$ selects the cycle
type of $\gamma$ and cancels the centralizer denominator.
Expanding $(sX_s-1)^{c_s}$ and replacing $X_s^a$ by the falling
factorial of $m_s(\xi)$ gives the displayed factor.

\smallskip
\noindent\emph{The operator on tuples.}
We will bound the coefficients of the tests in two steps.
The matching average gives the power of $n$ in \eqref{powerbound}.
We must then check that summing over the free letters in the trace
does not reduce this power.

Consider the permutation representation $\rho_d$ on ordered
injective $d$-tuples, with the tuples as an orthonormal basis.
This is the representation induced from the trivial representation
of the stabilizer $\MN_{n-d}$. By branching, $\lambda$ occurs
$f^\theta$ times, since the removed boxes are exactly those of
$\theta$. For the projection $P_\lambda$ onto its isotypic summand put
\[
 T_\lambda=\frac1{f^\theta}P_\lambda\,\E_{\alpha'}\rho_d(\alpha').
\]
Taking traces gives
\[
 \E_{\alpha'}\chi^\lambda(\beta\alpha_{\mathcal A}\alpha')
 =\tr\big(\rho_d(\beta\alpha_{\mathcal A})T_\lambda\big).
\]
On restriction to $\MN_N$ each constituent $\nu$ in this summand has
$e$ boxes below its first row, with $\max(0,d-2q)\le e\le d$. On
this constituent the matching average acts by
$\chi^\nu(2^{N/2})/f^\nu$. Apply \eqref{test} with $N,e$ in
place of $n,d$. An invariant subset of size $l\le e$ must
have even size and be a union of $l/2$ transpositions. This gives $O_d(n^{\lfloor e/2\rfloor})$
for the numerator. The ballot estimate gives $f^\nu\gg_d n^e$, so
the scalar is $O_d(n^{-\lceil e/2\rceil})$. Here
$\lceil e/2\rceil\ge\max(0,\lceil d/2\rceil-q)$. The projection $P_\lambda$
commutes with the matching average and annihilates the other
isotypic summands. Therefore
\[
 \|T_\lambda\|_{\op}\ll_{d,q} n^{-\max(0,\lceil d/2\rceil-q)} .
\]

\smallskip
\noindent\emph{Matrix entries.}
Since $T_\lambda$ commutes with $\MN_N$, its $I,I'$ entry depends
only on the equalities among the entries of the two tuples and the
letters of $\mathcal U$. Indeed two pairs of tuples with the same pattern are
carried into each other by a permutation fixing $\mathcal U$ pointwise.
Transporting the whole construction by a relabelling also shows that
the entry for a given pattern is independent of the placement of $\mathcal U$.

Let $r_1,r_2$ count the unnamed letters in $I,I'$ respectively,
and let $c$ count the unnamed letters common to both. We claim that
\begin{equation}\label{entry}
 |(T_\lambda)_{I,I'}|\ll_{d,q}
 n^{-(r_1+r_2-2c)/2}\|T_\lambda\|_{\op}.
\end{equation}
Fix the $c$ common letters individually. Choose the remaining free
letters in the row tuples and in the column tuples from two disjoint
sets of unused letters, each of cardinality at least $n/3$. The
resulting rectangular submatrix is constant and its side lengths
are of orders $n^{r_1-c}$ and $n^{r_2-c}$. Its norm is the modulus of
the entry times the square root of the number of entries. Compression
does not increase the norm, giving \eqref{entry}.

\smallskip
\noindent\emph{Counting the terms in the trace.}
For a fixed pattern, its matrix entry is multiplied in the trace by
the number of assignments with $I'=\beta\alpha_{\mathcal A} I$, since
\[
 \tr(\rho_d(\beta\alpha_{\mathcal A})T_\lambda)
       =\sum_I (T_\lambda)_{I,\beta\alpha_{\mathcal A} I}.
\]
Regard the free letters of this pattern as variables
and the letters of $\mathcal U$ as prescribed vertices. Draw an arrow
$\alpha_{\mathcal A}(I_j)\to I'_j$ for each coordinate, meaning that $\beta$
sends the source to the target. These arrows form a partial injection.
For the decomposition of partial permutations into paths and cycles
and a related counting argument see Hamaker and Rhoades
\cite[\S2.1 and Proposition~3.1]{HR25}. Here we keep the vertices in
$\mathcal U$ fixed and need a bound on the number of paths avoiding
them. A path disjoint from $\mathcal U$ has a source among the $r_1-c$ free
letters of $I$ alone and a sink among the $r_2-c$ of $I'$ alone.
There are no isolated free vertices, so at most
$\min(r_1-c,r_2-c)$ components are such paths.

Impose distinctness of the variables and avoidance of $\mathcal U$ by
inclusion and exclusion. We keep the symbolic arrows fixed
during this operation, even if a free vertex is identified with a
prescribed one. For example, a loop on a free vertex
remains a loop if we identify that vertex with a prescribed one.
In each quotient graph merge the targets of
equal sources and the sources of equal targets until the arrows again
form a partial injection. This preserves all assignments, since $\beta$
is a bijection. A clash of two prescribed letters gives zero. A
connected component maps into one component of the quotient, and a
directed cycle maps to a closed walk. Thus every path disjoint from
$\mathcal U$ in the quotient comes from at least one original path disjoint
from $\mathcal U$. Their number cannot increase. In this argument even
an isolated prescribed vertex is kept in the graph, so identifying
a variable with an unused letter of $\mathcal U$ does not create another
free choice.

In the resulting unrestricted count a path disjoint from $\mathcal U$
contributes $n$ and a cycle of length $j$ disjoint from $\mathcal U$ contributes
$\sum_{i\mid j}i\,m_i(\beta)$. On a component meeting $\mathcal U$ we follow
the arcs between successive prescribed vertices. Each gives a test
$\one_{\beta^l(a)=b}$, including the return to the initial vertex on a
cycle. Any initial or terminal segment is uniquely determined by
invertibility. The lengths of all arcs are bounded by the size of the
graph. If there are $a$ paths disjoint from $\mathcal U$, the
factor in the coefficient that depends on $n$ satisfies
\[
 n^a |(T_\lambda)_{I,I'}|
 \ll_{d,q} n^{a-(r_1+r_2-2c)/2}\|T_\lambda\|_{\op}
 \le \|T_\lambda\|_{\op}.
\]
Here we used \eqref{entry} and $a\le\min(r_1-c,r_2-c)$. The norm
bound now gives \eqref{powerbound}. All the partitions
used in inclusion and exclusion are partitions of a set of
bounded size, so their number and their multiplicities are
independent of $n$.

It remains to justify rationality. The entries of $P_\lambda$ are
obtained from
\[
 P_\lambda=\frac{f^\lambda}{n!}\sum_{\gamma\in\MN_n}
            \chi^\lambda(\gamma)\rho_d(\gamma).
\]
The degree $f^\lambda$ is a polynomial in $n$ by \eqref{test}
at the identity. For a fixed entry of the sum use \eqref{test}
again and record all equalities between the tuple letters and the
auxiliary letters in that formula. Each pattern has a falling
factorial number of choices for the new letters. If its arrows
are consistent, a uniform permutation realizes the resulting
$r$ distinct arrows with probability $1/\fall nr$. The entries
of the matching average are rational as well, since prescribing
$r$ disjoint pairs costs $\prod_{j=0}^{r-1}(N-2j-1)^{-1}$.
Matrix multiplication only requires summing over one more tuple,
again grouped by equality pattern. This proves the assertion
for each entry, and the preceding trace calculation preserves it.
In particular the same rational functions work for all sufficiently
large even $n$.
\end{proof}

Write $O_{\rm test}(b_n)$ for a linear combination of a fixed finite
list of products of the tests in Lemma~\ref{letters} with coefficients
$O(b_n)$ independent of $\beta$ and the placement of the names.
This estimate applies to the coefficients alone. For example,
$n^{-1}m_1(\beta)=O_{\rm test}(n^{-1})$ although
$n^{-1}m_1(\id)=1$. We will sum the tests against the entire
difference in Section~\ref{sec:gf}.

The argument from \eqref{entry} through the count of paths applies
to any operator $T$ independent of $\beta$ that commutes with
permutations of the unnamed letters and is transported equivariantly
under relabelling. In particular
\[
 \tr\bigl(\rho_d(\beta\alpha_{\mathcal A})T\bigr)
      =O_{\rm test}(\|T\|_{\op}).
\]
This estimate needs no rationality assumption on the entries of $T$.

\subsection{Returning to the conditional density}

The tail estimate following \eqref{roughtr} allows us to impose
$K\le K_0$ on the left of \eqref{fix} at a cost smaller than every
fixed negative power of $n$. On the right, under the uniform
permutation law, the sum in \eqref{roughtr} has expectation bounded by
$O_h(n^{3h+C})$ for an absolute $C$, even with all choices of
the specified pairs. Here $n^C$ bounds the exponential of a constant
times the harmonic sum in the estimate following \eqref{roughtr}.
Taking $B_0>3h+C+4$ in Lemma~\ref{char} makes the contribution
of the discarded shapes after summation $O(n^{-4})$. Increasing $B_0$
allows any fixed inverse power in this estimate. For these corrections take $d_0\ge18$,
increasing it if necessary.

Since $n$ is even, a permutation $\beta$ with paired cycles has
$\sgn\beta=1$. The permutation $\sigma$ has $\ell(\mu^*)$ cycles
and $D=2g-2+\ell(\mu^*)$, so
$\sgn(\beta\alpha_{\mathcal A}\alpha')=(-1)^{n/2}=\sgn\sigma$. Transposing
$\lambda$ therefore leaves the product of characters in \eqref{bias}
unchanged. For large $n$ the retained shapes consist of the shapes
$(n-d,\theta)$ of Lemma~\ref{letters} and their distinct transposes.
We keep the former and multiply by two. For the retained representative
$\lambda=(n-d,\theta)$, $d(\lambda)=d$ is now simply the number
of boxes below the first row. The resulting coefficients,
tests and placements have only polynomial cost, so the uniform
permutation tail following \eqref{roughtr} lets us drop $K\le K_0$
term by term. In each term we keep $\nabla_{\mathcal A} W$ intact. In
particular its alternating signs are applied to the integral alone.
The character and all of its tests use the entire set $\mathcal A$, even in
the summand $W(B)$ for a strict subset $B\subset \mathcal A$.

%% file: differences.tex
\section{Generating functions for edge differences}\label{sec:gf}

After character averaging, the rows carrying no prescribed data will
give the factor $F(z)$ of \eqref{eq:F}. The remaining rows can produce
poles at $z=1$. A pole may persist in the series for a fixed
choice of $B$. We expand the row factors while the named lengths
are still independent. Each negative Laurent coefficient in $1-z$
splits into terms that omit at least one named length. Sharing or
separating the corresponding edge gives the same integral, with
opposite signs in the difference. We first exhibit this cancellation
for one pair.

\subsection{One specified pair}

Place one named letter on each side of a single row and take their
pair as the only edge in $\mathcal A$. The names distinguish the two
sides, so summing over their two orders cancels the divisor $2$.
We sum over all side lengths, giving each
letter a factor $z$. On a cycle of length $a$
the $a$ positions of its named letter cancel the rotation divisor $a$.
With separate variables the density for the total length $w$ of one
side is therefore
\[
 \sum_{a\ge1}z^a\e^{-w}\frac{w^{a-1}}{(a-1)!}
 =z\e^{-(1-z)w}.
\]
Writing $\lambda=2(1-z)$, we obtain
\[
 M_{\rm sep}=z^2\int_0^\infty \e^{-\lambda w}g_0(w)\ud w
            =z^2\sum_{l\ge0}\frac1{(\lambda+l)^2}.
\]

If the pair shares a variable $x$, each side must have at least one
other letter. With no other letters the row is a closed component.
With only one side containing other letters their total length would
have to vanish. For fixed $x$ each side now gives the density
$z^2\e^{-(1-z)u}$ in $u=w-x>0$. Thus
\begin{align*}
 M_{\rm sh}
 &=z^4\int_{x,u>0}\e^{-x-\lambda u}g_0(x+u)\ud x\ud u\\
 &=z^4\sum_{l\ge0}
       \left(\frac1{(1+l)^2(\lambda+l)}
                  +\frac1{(1+l)(\lambda+l)^2}\right).
\end{align*}
The sums with $l\ge1$ converge locally uniformly for $|z|<3/2$.
In $M_{\rm sh}-M_{\rm sep}$ the terms with $l=0$ give
\[
 \frac{z^4-z^2+\lambda z^4}{\lambda^2}
 =-\frac{z^2(2z+1)}4 .
\]
Both the double pole and the simple pole disappear. At $z=1$ the
combined summand with $l\ge1$ is $-1/(l+1)^2$, so
\[
 (M_{\rm sh}-M_{\rm sep})(1)
   =-\frac34-\sum_{l\ge1}\frac{1}{(l+1)^2}
   =\frac14-\zeta(2).
\]
The value at one refers to the analytic continuation of the
difference. The two original integrals diverge at $z=1$. Their
terms with $l=0$ must be combined to recover the finite contribution
$-3/4$.

\subsection{The analytic factor}

Let $\mathcal U$ now denote the list of $2q$ names before they are assigned
to distinct letters. The notation $\mathcal A$ refers to the prescribed
pairing of the names and also to its image after placement.

\begin{proposition}\label{mero}
Fix a pairing $\mathcal A$ of the names and a product
$Q(\beta,\mathcal U)$ of the tests of Lemma~\ref{letters}, possibly
the empty product. There is a function $H_Q(z)$, holomorphic in
$|z|<1+\delta$ for some $\delta>0$, such that for all large $n$
\begin{equation}\label{form}
 \E_0\sum_\varpi
       \sum_{\text{injective placements of }\mathcal U}
            Q(\beta,\mathcal U)\nabla_{\mathcal A} W
 =[z^n]F(z)H_Q(z).
\end{equation}
The same $\delta$ works for a fixed finite list of tests and pairings.
\end{proposition}

We prove the proposition for all the tests at once. First we
separate the rows that carry prescribed data. We then isolate a
meromorphic term on each such row. The degree of its Laurent
coefficients in the named lengths will allow us to cancel the
poles after taking the product of the rows.

\begin{proof}
The size series includes odd as well as even sizes.
For $B\subseteq \mathcal A$ we use the definition of $W(B)$
from Section~\ref{sec:finite}, including the rule for components
without free ends.

\smallskip
\noindent\emph{Placement of the names.}
Order the rows and the two sides in each row. If the two lengths
in row $i$ are $m_i^+,m_i^-$, the weight from the uniform permutation
and the cycle pairing is
\[
 \frac{1}{2^K K!}\prod_i \frac{z^{m_i^+ + m_i^-}}{m_i^+ m_i^-}.
\]
Indeed the labellings cancel the permutation normalization, leaving
the divisors for rotating cycles, switching sides and permuting rows.
We place the names before dividing. Expand powers of $m_j(\beta)$
in falling factorials to distinguish ordered lists of distinct cycles
of bounded lengths. A distinguished cycle may itself contain names.

Call a row decorated if it contains a name or a distinguished cycle.
For $K_*$ decorated rows there are $\binom K{K_*}$ choices of their
positions, leaving divisors $2^{K_*}K_*!$ and
$2^{K-K_*}(K-K_*)!$ for the two sets of rows. Summing the undecorated rows gives $F(z)$ by \eqref{eq:cyc}
and \eqref{eq:F}. Since $K_*$ is bounded, it remains to treat the
finitely many ways to distribute the names and distinguished cycles
over the decorated rows.

On a side with names, fix their cyclic order starting with a specified
one. Its possible starting positions cancel the rotation divisor. Choose an integer
larger than all exponents and prescribed cycle lengths in the tests.
For each gap between successive names specify the number of intervening
letters up to this bound, or declare that it exceeds the bound. This
determines every test $\beta^l(a)=b$, even when the arc makes more than
one turn around a short cycle. It also decides the length requirements
on distinguished cycles with names. For a single name the gap runs
from that name back to itself.

Let $b$ count the unbounded gaps on a side with names, and let $r$
denote the minimum number of unnamed letters there. Then $r\ge b$,
and $b$ is at most the number of names. Write $a_0$ for the minimum
total length in letters. For $b>0$ there are
$\binom{j+b-1}{b-1}$ ways to add $j$ more letters. For $b=0$ the
side is fixed. In particular, whether a side contains an unnamed
letter is now fixed. So is the condition that every component
for $B$ have a free end. Neither depends on $j$.

\smallskip
\noindent\emph{Integrating the unnamed letters.}
Keep a length $x_u>0$ at every named position $u$. We first treat
these as distinct arguments of the row factors. In the final integral
the two lengths on each pair of $B$ are identified and carry a single
exponential weight. All other lengths are independent.

Let $X$ be the sum of the named lengths on a side and put $s=w-X$,
where $w$ is the common perimeter of the row. If $b>0$, the density
of the unnamed sum at $s>0$, including the size variable, is
\begin{equation}\label{side}
 z^{a_0}\e^{-s}\sum_{j\ge0}\binom{j+b-1}{b-1}
                   z^j\frac{s^{r+j-1}}{(r+j-1)!}
 =P_1(z,s)\e^{-(1-z)s}+P_2(z,s)\e^{-s}.
\end{equation}
Here $P_i$ are polynomials in $z,s$ and $\deg_s P_1\le b-1$. Indeed, set $l=r+j-1$
and extend the binomial coefficient as a polynomial in $l$ of
degree $b-1$. The factor left outside the sum is $z^{a_0-r+1}$,
whose exponent is the number of names on this side plus one.
Sum over all $l\ge0$ by applying this polynomial in
$x\partial_x$ to $\e^x$ at $x=zs$, and subtract the terms $l<r-1$.
For $b=0$ and $r>0$ the density is just
$z^{a_0}\e^{-s}s^{r-1}/(r-1)!$. If $r=0$ the side forces $w=X$
with multiplier $z^{a_0}$.

A side without names retains its rotation divisor. It contributes
$z^a\e^{-w}w^{a-1}/a!$ for prescribed length $a$ and otherwise
\begin{equation}\label{unnamed}
 \sum_{a\ge1}\frac{z^a}{a}\e^{-w}\frac{w^{a-1}}{(a-1)!}
 =\e^{-w}\frac{\e^{zw}-1}{w}.
\end{equation}
There is at most one such unrestricted side without names in a decorated
row. Its denominator cancels the numerator of $g_0(w)$.

If both sides have unnamed letters, multiply the two densities by
$g_0(w)$ and integrate over $w>\max(X_+,X_-)$, taking $X=0$ on a
side without names. If only one has unnamed letters, the other fixes
$w$, and we require $w-X>0$ on the first. When neither has unnamed
letters, keep $\delta(X_+-X_-)$ in the integral over the names.

These rules preserve linear coarea. Indeed, in each equation containing
an unnamed letter we can solve for one such variable with coefficient
$\pm1$ before convolving the rest. This variable occurs in no other
equation. In a term allowed by the component
condition the remaining equations on the names are independent, since
they are a subset of the original independent equations and have zero
coefficients on every unnamed variable. The strict inequalities retain
the convention on the coordinate walls. For $0<z<1$ the sums for an
individual $W(B)$ can first be taken by positivity. The bounds below
give finiteness and, by domination at $|z|$, absolute convergence
for $|z|<1$.

\smallskip
\noindent\emph{The possible singularity at one.}
Put $v=1-z$. A nonintegrable tail at $v=0$ requires that each side
either have unbounded gaps or be unrestricted without names.
On a decorated row of this kind at least one side has a name,
since neither side can be a distinguished cycle of bounded length.
Both sides have unnamed letters, so the row has a free end for every
$B$. Write $\ell_i$ for the number of unbounded gaps on its two sides
together. Each such gap follows a different name, hence
$1\le\ell_i\le\#\{u\in\mathcal U:i(u)=i\}$.

For this row keep the first term of \eqref{side} on a named side
and $\e^{-vw}/w$ in \eqref{unnamed} on a side without names.
Replace $g_0(w)$ by $w$ and integrate this product over the entire
interval $0<w<\infty$, using the polynomial expressions even below
$\max(X_+,X_-)$. Denote the resulting function by $L_i$. Each
named side has degree at most its number of unbounded gaps minus
one in $w-X$. The factor $w$ remains if both sides have names and
cancels otherwise. Since the integral of $w^l\e^{-2vw}$ is
$l!/(2v)^{l+1}$ for $\Re v>0$, $L_i$ is a sum of terms
\begin{equation}\label{rowpole}
 c(z)\,\e^{v(X_++X_-)}
 \frac{\prod_{u:\,i(u)=i}x_u^{e_u}}{v^{l+1}},
 \qquad l+\sum_u e_u\le \ell_i-1,
\end{equation}
where $c$ is a polynomial and $l,e_u\ge0$.
Consequently the coefficient of $v^j$ in $L_i$ is polynomial in
these named lengths of total degree at most $\ell_i+j$, and vanishes
for $j<-\ell_i$. Indeed, the exponential in \eqref{rowpole} contributes
at most $j+l+1$ to this degree.

\smallskip
\noindent\emph{An integrable bound for the continuation.}
Fix $\eta=1/8$ and write $S_i=X_++X_-$ in row $i$.
After subtracting $L_i$ wherever it occurs, each remaining
row factor is holomorphic on a neighbourhood of $|v|\le\eta$
and bounded on this disc by
\begin{equation}\label{eq:continue}
 C(1+S_i)^C\exp(3\eta S_i).
\end{equation}
We leave any delta constraints in the measure. The constant $C$
may depend on the fixed gap data.

To prove the bound split at $w_0=1+\max(X_+,X_-)$. Below $w_0$
use \eqref{side} and the identity
\[
 \e^{-w}\frac{\e^{zw}-1}{w}
   =z\int_0^1 \e^{-(1-uz)w}\ud u .
\]
There is no singularity at $w=0$. The extended integrand for $L_i$
also satisfies the bound, since its exponential is
$\exp(v(S_i-2w))$ and $|S_i-2w|\le 3S_i+2$.
These estimates include the case of a prescribed perimeter.
Above $w_0$, put $w=w_0+y$. After subtraction each term has at
least one decay factor $\e^{-w}/(1-\e^{-w})$, $\e^{-(w-X)}$
or $\e^{-w}$. The remaining factors give at most polynomial
growth times $\exp(2\eta w)$. The tail integrand is therefore
bounded by \eqref{eq:continue} times
$C(1+y)^C\e^{-(1-2\eta)y}$. This argument still works with
$\eta$ slightly enlarged, so the integrals are holomorphic on a
neighbourhood of the disc. On $|v|=\eta$ the subtracted terms
\eqref{rowpole} themselves satisfy \eqref{eq:continue}.

To bound the integral, fix any $B$ allowed by
the component condition. Denote the distinct named lengths after
identification by $y_j$. Each occurs at most twice, so
$\sum_i S_i\le2\sum_j y_j$. Including the exponential weights,
the bound for the entire integrand on the circle is
\[
 C\bigl(1+\textstyle\sum_j y_j\bigr)^C
                 \exp\bigl(-\tfrac14\textstyle\sum_j y_j\bigr).
\]
This is integrable on every remaining positive slice with its
linear coarea measure, including zero-dimensional slices.
Multiplication by $v^{2q}$ clears all poles, since the pole
order on row $i$ is at most $\ell_i$ and $\sum_i\ell_i\le2q$,
where the sum ranges over rows with a term $L_i$.
The same integrable bound then holds up to a constant on the disc
by the maximum principle. We may thus take Laurent coefficients
under the integral. By Cauchy's formula on the same circle we may
identify the arguments of the row factors belonging to each pair in
$B$ either before or after extracting the coefficient. The remaining
delta constraints stay in the measure throughout.
For compact subsets of $\Re z<1$ use the original row integrals.
All arguments $w-X$ there are nonnegative, so the same split
gives polynomial growth in the names and exponential decay in
$y=w-w_0$ on the tail. The two continuations agree on the overlap.
For $\Re z\ge1$ we have $|1-z|^2\le |z|^2-1$. Thus the two domains
cover $|z|<1+1/256$ apart from the possible pole at one.

\smallskip
\noindent\emph{Cancellation in the difference.}
Return to independent arguments $x_u$ at the named positions.
Expand the product of row factors according to the set $J$ of rows
on which $L_i$ was used. On the others take the holomorphic remainder
or the original holomorphic factor. For a negative Laurent power,
$J$ must be nonempty and the powers $j_i$ drawn from $L_i$, $i\in J$,
must satisfy $\sum_{i\in J}j_i<0$, since the other factors
contribute nonnegative powers. Individual $j_i$ can be positive. For example, two rows with
powers $-2$ and $1$ can together give a simple pole. Each $j_i$ is
bounded below by $-\ell_i$, so only finitely many choices contribute
to any fixed negative power. Every monomial from those rows has
degree at most
\[
 \sum_{i\in J}(\ell_i+j_i)
 <\sum_{i\in J} \ell_i
 \le \#\{u\in \mathcal U:i(u)\in J\}.
\]
Before any pair of lengths is identified, choose the first named
position $u$ on these rows omitted by the monomial. No factor from
a row outside $J$ uses that position. We make this choice in the
formal expansion of the row factors, before testing the component
condition for $B$ or integrating over the names.

Let $e=\{u,u'\}\in \mathcal A$. Pair $B$ with $B\cup\{e\}$ for $e\notin B$.
The convention on closed components is the same for the two terms.
Indeed the row of $u$ has a free unnamed end. When the edge
is separate, the component of $u'$ has the free end $u'$.
When shared, it meets the row of $u$. All other components are
unchanged. This reasoning also applies to a loop.

With separate lengths the unused variable $x_u$ integrates to one.
With a shared length the variable $x_{u'}$ already carries the single
exponential weight. After forgetting $x_u$, all constraints on the
remaining variables, including the coefficients in any delta equations,
are identical. More explicitly, write $y$ for all the variables
other than $x_u$ in the separate term, keeping $x_{u'}$ among
them. If $Cy=0$ lists the remaining equations, their matrix in
the separate term is $(0,C)$ and in the shared term is $C$.
The Gram determinants agree. Thus, for the common integrand
$\Phi$ including the other exponential weights and all strict
inequalities on $y$, the two contributions before their signs are
\[
 \left(\int_0^\infty\e^{-x_u}\ud x_u\right)
 \int_{y>0}\delta(Cy)\Phi(y)\ud y
 \quad\text{and}\quad
 \int_{y>0}\delta(Cy)\Phi(y)\ud y.
\]
In particular this argument does not require a density for the
marginal of $x_{u'}$. The lower limits involving $x_u$ were
removed in $L_{i(u)}$. Their corrections belong to the holomorphic
remainder, so in terms involving those corrections the row $i(u)$
would be outside $J$.

The choice of the omitted name was made before imposing any of
the equalities indexed by $B$. Hence this pairing is an involution
on the subsets of $\mathcal A$ for each monomial. The two signs in
$\nabla_{\mathcal A} W$ are opposite, so every negative Laurent coefficient
vanishes. The finite sum over the gap patterns on decorated rows gives
\eqref{form}.
\end{proof}

In particular, an error $O_{\rm test}(b_n)$ in place of $Q$ on
the left of \eqref{form} contributes $O(b_n F_n)$ after summation.
Indeed, for each fixed product $Q$ the coefficients of $H_Q$ decay
exponentially, so convolution with \eqref{eq:Fn} gives
$[z^n]F(z)H_Q(z)=O(F_n)$. The estimate uses the alternating sum
over all $B\subseteq\mathcal A$ with the same test on every term.
Taking absolute values inside that sum would remove the cancellation.

The following example shows how the cancellation works when one
equation on the named lengths remains. Put a name $a$ on one side
of the first row and a name $b$ on the other. Allow at least one
unnamed letter on each side and sum over both side lengths.
The second row has two singleton cycles $c,d$. Prescribe the
pairs $\{a,c\}$ and $\{b,d\}$. The names distinguish the rows and
the two sides of each row, cancelling the ordering divisors.

For $v=1-z$, each side of the first row contributes
$z^2\e^{-v(w-x)}$ at $w>x$. Its term $L_1$ is therefore
$z^4\e^{v(x_a+x_b)}/(4v^2)$. The second row contributes
$z^2g_0(x_c)\delta(x_c-x_d)$. Solving for $x_c=x_d=t$ has unit
Jacobian. At each of the two positions in the first row, sharing
gives $\e^{vt}$ and integrating a separate length gives $1/(1-v)$.
Thus the four terms involving $L_1$ sum with their signs to
\[
 \frac{z^6}{4v^2}\int_0^\infty \e^{-2t}g_0(t)
       \left(\e^{vt}-\frac{1}{1-v}\right)^2\ud t .
\]
The square cancels the double pole. Expanding $g_0$ and integrating
$t(t-1)^2$ against the exponentials gives the value
$\bigl(6(\zeta(4)-1)-4(\zeta(3)-1)+\zeta(2)-1\bigr)/4$ at $v=0$.
The remainder of the first row was already holomorphic there.

%% file: volume.tex
\section{The volume expansion}\label{sec:end}

Only short cycles of $\sigma$ can enter a given coefficient of
the normalized volume. Two cancellations further restrict their
contribution. The first occurs at even depth and uses all possible
choices of prescribed edges. At odd depth one position is left
over. We shall see that its length has a particularly simple
weight.

\subsection{Orders in the character expansion}\label{sec:volorders}

Work first on the whole stratum without regular markings, so
$n=2D$ and $m_{s+2}(\sigma)=N_s$. Take the truncation order $h$
fixed. By \eqref{Z} and Proposition~\ref{finite},
\[
 Z_\sigma=\sum_{q=0}^h\E_\alpha\sum_\varpi
      \sum_{\substack{\mathcal A\subseteq\alpha\\|\mathcal A|=q}}\nabla_{\mathcal A} W
      +O_h(n^{-1/2-(h+1)/200}).
\]
Apply \eqref{fix} and the truncation at the end of Section~\ref{sec:char}.
For $q=0$ the trivial character and its transpose give $2F_n$.
Consider any other term, writing $\lambda=(n-d,\theta)$ and
counting the transpose by a factor of two. By Lemma~\ref{letters}
and Proposition~\ref{mero} it is a finite sum of terms of the form
\begin{equation}\label{eq:powers}
 r(n)\,p^a\prod_{s\ge3}m_s(\sigma)^{b_s}
       [z^n]F(z)H_Q(z),\qquad a+\sum_{s\ge3}s b_s\le d .
\end{equation}
Here $r$ is rational. Including the probability of prescribing
the pairs, it is $O(n^{-w})$ for $w=\max(q,\lceil d/2\rceil)$.
The conversion from placements to unordered pairs contributes
$1/(2^q q!)$. All lists in this expansion are finite and independent
of $n$.

For every multiplier in \eqref{eq:powers},
\begin{equation}\label{eq:transferH}
 [z^n]F(z)H_Q(z)=F_n\bigl(H_Q(1)+O(n^{-1})\bigr).
\end{equation}
Indeed, $\sqrt{1-z}F(z)$ and $H_Q(z)$ are analytic on a disc of
radius greater than one. After subtraction of $H_Q(1)$ the
factor $1-z$ lowers the coefficient bound by one power of $n$.
For the model itself put $v=1-z$. By \eqref{eq:F},
\[
 \sqrt{2v}\,F(z)=\frac{\sqrt{\Gamma(1+2v)}}{\Gamma(1+v)}
              =1+O(v^2).
\]
The linear term vanishes on taking logarithms. The binomial
formula gives
$F_n=(2\pi n)^{-1/2}(1-1/(8n)+O(n^{-2}))$.
Using $D=n/2$ and Stirling's formula, we get
\[
 4\mathfrak b_D F_n=1-\frac{3}{8n}+O(n^{-2}).
\]

For later use we need the next term of the transfer formula,
\begin{equation}\label{eq:refinetransfer32}
 \frac{[z^n]F(z)H_Q(z)}{F_n}
   =H_Q(1)+\frac{H_Q'(1)}{2n}+O(n^{-2}).
\end{equation}
Indeed the ratio of the coefficients of $(1-z)^{1/2}$ and
$(1-z)^{-1/2}$ is $-1/(2n-1)$. Taylor expansion at one gives
the positive sign in \eqref{eq:refinetransfer32}. The expansion
continues in integral powers of $1/n$ to any fixed order. To see this,
each further factor of $1-z$ in the Taylor remainder gains one power
of $1/n$ by the binomial formula. More precisely, the coefficient ratio of $(1-z)^{l-1/2}$
to $(1-z)^{-1/2}$ is
$\prod_{i=1}^l\frac{1-2i}{2n+1-2i}$.
Convolution with the exponentially decreasing coefficients of the
analytic factor preserves the bound for the remainder.

Give $p$ weight one and $x_s=N_s/D$ weight $s$. Substitute
$m_{s+2}(\sigma)=nx_s/2$ in \eqref{eq:powers} and write
$b=\sum_{i\ge3}b_i$, $j=w-b$. The term divided by $F_n$ is
$O(n^{-j}(1+p)^a)$, and
\begin{equation}\label{eq:weights32}
 b\le a+\sum_{s\ge1}s b_{s+2}\le d-2b\le2j,\qquad
 q\le3j,\quad d\le6j.
\end{equation}
In particular $j\ge1$ except for the leading pair of characters
with $q=d=0$. Equality $d-2b=2j$ forces $d=2w$.
For even $d>0$ all $0\le q\le d/2$ have the same value of $w$.
The truncation contains the entire range when $h\ge d/2$.
It is their sum that gains a power of $n^{-1}$.

\smallskip
\noindent\emph{The weight of a distinguished cycle.}
We will call $H_Q(1)$ in \eqref{eq:transferH} the value of the
multiplier. It includes the sum over all placements. When the
pairs are unordered we incorporate the factor $1/(2^q q!)$, or
equivalently count each placement of unordered pairs once.
We use $O_{\rm test}$ in the sense of Section~\ref{sec:char},
before this sum is taken.

A cycle of length $s$ with a choice of starting letter has no
rotation divisor. If the opposite side of its row is unrestricted,
the row gives the series
\[
 A_s(z)=\sum_{r\ge1}\frac{U(s,r)}r z^{s+r}.
\]
For fixed $s$ this is analytic for $|z|<2$ by \eqref{eq:U}.
In the integral, a side of perimeter $t$ receives the multiplier
\[
 \Psi_z(t)=g_0(t)\frac{\e^{-(1-z)t}-\e^{-t}}t
          =\frac{\e^{-(1-z)t}-\e^{-t}}{1-\e^{-t}}
\]
from the opposite side by \eqref{unnamed}. Thus $A_s(1)=1$,
since $\Psi_1=1$ and the lengths on the chosen cycle have
probability densities. This evaluation still holds for several
fixed cycles in distinct rows, with identifications among their
lengths, provided their opposite sides are unrestricted. Indeed,
for $|1-z|\le1/8$ the multiplier is bounded by $C\e^{t/8}$,
and each independent length occurs at most twice.\par

%% file: evendepth.tex
\subsection{Cancellation at even depth}\label{sec:mixed}

We give a common notation for the two parities. Fix $d\ge1$,
$\gamma\in\MN_d$ and put $r=\lceil d/2\rceil$. For a set
$\mathcal A$ of $q$ prescribed pairs use the notation of \eqref{bias}
and put
\begin{align*}
 T_{\mathcal A,\gamma}(\beta)
 &=\sum_{\theta\vdash d}\chi^\theta(\gamma)
       \E_{\alpha'}\chi^{(n-d,\theta)}(\beta\alpha_{\mathcal A}\alpha'),\\
 p_q&=\prod_{j=0}^{q-1}(n-2j-1)^{-1}.
\end{align*}
For a fixed nonnegative integer $b$ define
\begin{equation}\label{eq:evensum}
 S_{\gamma,b}(n)=\frac1{F_n}\sum_{q=0}^b p_q\,\E_0\sum_\varpi
       \sum_{|\mathcal A|=q}T_{\mathcal A,\gamma}(\beta)
         \nabla_{\mathcal A} W,\qquad S_\gamma(n)=S_{\gamma,r}(n).
\end{equation}
Working with $T_{\mathcal A,\gamma}$ lets us replace the sum over
partitions by a trace on tuples. We begin with $d=2r$.
In this case the specified pairs will form part of a matching
of the positions.

\begin{proposition}\label{prop:even}
For each fixed integer $r\ge1$ and every $\gamma\in\MN_{2r}$,
we have $S_\gamma(n)=O_r(n^{-r-1})$.
The same bound holds with $T_{\mathcal A,\gamma}$ replaced by
$\E_{\alpha'}\chi^{(n-2r,\theta)}(\beta\alpha_{\mathcal A}\alpha')$
for any $\theta\vdash 2r$.
\end{proposition}

The second assertion follows from the first by averaging against
$\chi^\theta(\gamma)$ over $\MN_{2r}$. For each fixed $q>r$,
\eqref{powerbound} and \eqref{eq:transferH} already give the same
bound for that summand. Only the auxiliary weights $W(B)$ enter
the proposition. We use Sections~\ref{sec:char} and~\ref{sec:gf}
with $h\ge r$, independently of the cutoff in Proposition~\ref{finite}.
The full sum through $q=r$ is essential. We will use the statement at each fixed depth.

Let $V_d(n)$ be the Hilbert space on distinct ordered $d$-tuples
with its standard orthonormal basis. The letter action $\rho$
commutes with the position action $R_\gamma:x\mapsto x\circ\gamma^{-1}$.
For $\partial_i$ the map deleting the $i$th coordinate on basis vectors,
let $H_d(n)=\bigcap_i\ker \partial_i$ and let $P_d$ be its orthogonal projection.
Use $H_0=\CC$. Call the number of boxes below the first row
the depth. The decomposition below is the construction for finite
symmetric groups in Sam and Snowden \cite[Section~6.1.3]{SS15}.
Cassidy gives the formulation on distinct tuples
\cite[Definition~2.14 and (23)]{Cas}.
The operator $\sum_i\partial_i^*\partial_i$ differs from the adjacency
operator of the arrangement graph by $d\id$. Araujo and Bratten
\cite[Proposition~3.3 and Theorem~3.5]{AB17} computed the spectrum
of this graph. We give the argument to record the gap we use.
\begin{lemma}\label{lem:topdepth}
For fixed $d$ and large $n$,
\[
 H_d(n)=\bigoplus_{\theta\vdash d} [n-d,\theta]\otimes[\theta]
 \qquad\text{under }\MN_n\times\MN_d,
\]
where brackets denote Specht modules. On $H_d(n)^\perp$ the
operator $\sum_i\partial_i^*\partial_i$ is bounded below by $(n-O_d(1))\id$.
\end{lemma}
\begin{proof}
Induce from
$\MN_{n-d}\times\MN_d$ the tensor product of the trivial and regular
representations, keeping the commuting right action on the latter.
The Pieri rule \cite[Chapter~I, \S5]{Mac} adds a horizontal
strip of size $n-d$ to a partition $\theta$ of $d$. The first
row then has at least $n-d$ boxes. In case of equality the
rows below it are exactly $\theta$, by interlacing and equality
of their total sizes. The maps $\partial_i$ kill that part by
equivariance. To check the converse and record the spectral gap,
write $\Omega$ for a sum of all transpositions in the indicated group.
On tuples we have
\[
 \sum_i \partial_i^*\partial_i
 =\rho(\Omega_n)-R(\Omega_d)+\bigl(d-\tbinom{n-d}2\bigr)\id .
\]
Indeed the transpositions moving two entries cancel, those moving
no entries act trivially, and the rest replace one entry. By the content formula used in Section~\ref{sec:char}, the
sum of contents on a partition with $r$ boxes below its first row is
$\binom{n-r}2+O_d(1)$. Thus the operator on depth $r<d$ has
eigenvalues $(d-r)n+O_d(1)$, proving both claims.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:even}]
The decomposition in Lemma~\ref{lem:topdepth} gives
\begin{equation}\label{eq:jointtrace}
 T_{\mathcal A,\gamma}(\beta)
 =\tr\left(\rho(\beta\alpha_{\mathcal A})R_\gamma
                    P_d\,\E_{\alpha'}\rho(\alpha')\right).
\end{equation}
The operators used to approximate the last two factors commute
with permutations of the unnamed letters and are equivariant
under relabelling. By the observation following Lemma~\ref{letters},
the operator error gives the same order of error in test coefficients
for each fixed placement of the names. This is where we need a
bound before summation over placements.

\smallskip
\noindent\emph{Restriction to the unnamed letters.}
Let $\mathcal U$ be the $2q$ names, $N=n-2q$ and $e=d-2q$.
The smallest depth in the restriction of $H_d(n)$ to $\MN_N$
is $e$. Let $\Pi$ project onto that part of $H_d(n)$ inside $V_d(n)$.
For each injection of the names into positions take $H_e(N)$ on the
free positions. These subspaces have disjoint supports. If $Q$
projects onto their sum, we claim that
\[
 \|\Pi-Q\|_{\op}=O_d(n^{-1/2}).
\]
Indeed, $\partial_i$ kills a summand with position $i$ free.
On the remaining summands an output tuple has at most $2q$
preimages, so $\|\partial_i Q\|_{\op}\le \sqrt{2q}$.
The gap in Lemma~\ref{lem:topdepth} gives
$\|(\id-P_d)Q\|_{\op}=O_d(n^{-1/2})$, and
$P_d Q=\Pi Q$ by $\MN_N$-equivariance. The ranks agree. For a
partition $\eta$ of $e$ the multiplicity of $[N-e,\eta]$ in
the range of $\Pi$ is
\[
 \sum_{\theta\vdash d} f^\theta f^{\theta/\eta}
       =\frac{d!}{e!} f^\eta .
\]
In reaching depth $e$ the first row does not change. Branching
thus gives the sum on the left, and induction of $[\eta]$
from $\MN_e$ to $\MN_d$ gives the equality. There are $d!/e!$
injections of the names, giving the same multiplicity in $Q$.
The restrictions of $\Pi$ and $Q$ to each other's ranges are
adjoint and have the same smallest singular value. Hence
$\|(\id-Q)\Pi\|_{\op}$ has the same bound as
$\|(\id-\Pi)Q\|_{\op}$, proving the claim.

On $[N-e,\eta]$ the matching scalar has expansion
\[
 n^{-e/2}\frac{(e-1)!!\,\chi^\eta(2^{e/2})}{f^\eta}
                  +O_d(n^{-e/2-1}).
\]
For $e=0$ the scalar is one. Otherwise, in the first-row expansion
of the character the leading term counts $\binom{N/2}{e/2}$
invariant sets of size $e$. All smaller sets have size at most
$e-2$ since the permutation is a matching. The dimension is
$f^\eta\binom Ne+O_d(N^{e-1})$. These facts give the formula,
since $N=n-O_d(1)$. All greater depths in the restriction have
scalar $O_d(n^{-e/2-1})$ by the same count.

Let $J_e$ be the sum of the depth $e$ isotypic projections for
$\MN_N$ on $V_d(n)$, weighted by the displayed leading constants.
It has bounded norm. Thus
\[
 P_d\,\E_{\alpha'}\rho(\alpha')
       =n^{-e/2}J_e Q+O_{\op}(n^{-e/2-1/2}),
\]
first using $\Pi$ and then replacing it by $Q$.
On each placement $J_e Q$ projects the free positions onto
$H_e(N)$ and then sums over all matchings of these positions.
Indeed the class sum of matchings acts on $[\eta]$ by
$(e-1)!!\,\chi^\eta(2^{e/2})/f^\eta$. This is a sum with
one term per matching, including the empty matching for $e=0$.

\smallskip
\noindent\emph{Centring the free coordinates.}
Let $I$ extend a function on distinct $e$-tuples of the $N$
letters by zero to all $e$-tuples. On the latter space take $K$
to be the tensor product of the projections onto mean-zero
functions in each coordinate. Then
\[
 \|I^* K I-P_e\|_{\op}=O_e(N^{-1}),
\]
where $P_e$ acts on $V_e(N)$. This is exact when $e=0$.
On $H_e(N)$ the zero extension has all coordinate sums zero,
so the compression acts as the identity. For $u\perp H_e(N)$,
put $B=\sum_i\partial_i^*\partial_i$ and
$f_i=\partial_i B^{-1}u$, taking the inverse on the complement.
Lemma~\ref{lem:topdepth} gives
\[
 u=\sum_i\partial_i^* f_i,\qquad
 \sum_i\|f_i\|^2=\langle B^{-1}u,u\rangle
                    \le\frac{\|u\|^2}{N-O_e(1)} .
\]
Extend $f_i$ by zero on repeated $(e-1)$-tuples and ignore
coordinate $i$ to obtain $g_i$ on all $e$-tuples. We have $Kg_i=0$
and $\|I\partial_i^*f_i-g_i\|^2=(e-1)\|f_i\|^2$, counting possible
coincidences at $i$. It follows that
\[
 \langle I^*KIu,u\rangle=\|KIu\|^2
        \le e(e-1)\sum_i\|f_i\|^2\ll_e N^{-1}\|u\|^2.
\]
Positivity and self-adjointness give the estimate. We may therefore
use the kernel $\prod_{j\ {\rm free}}(\one_{x_j=y_j}-1/N)$
on distinct free tuples.

\smallskip
\noindent\emph{Matchings of the positions.}
Each placement of the names gives $q$ pairs of positions.
Together with a matching of the free positions they form a matching
$\tau$ of all $d$ positions. Conversely, $\tau$, a subset
$E\subseteq\tau$ of $q$ edges and an injection of letters into the
endpoints of $E$ recover the prescribed pairs, their positions and
the free matching. In particular there is no further divisor.
The two counts agree since
\[
 \frac{\fall n{2q}}{2^q q!}\,\frac{d!}{e!}(e-1)!!
   =(d-1)!!\binom rq\fall n{2q}.
\]
The factor $p_q n^{-e/2}$ is $n^{-r}(1+O_d(n^{-1}))$ for every
$E$. With this factor the operator replacement in
\eqref{eq:jointtrace} has error $O_{\rm test}(n^{-r-1/2})$.

Put $\pi=\gamma\tau$. Write $x$ for the initial tuple and $y$
for the tuple just after applying the kernel. The trace requires
\[
 x_{\pi(j)}=\beta y_j\quad(1\le j\le d),\qquad
 y_j=x_j\quad(j\text{ named}).
\]
Indeed $\alpha_{\mathcal A}$ interchanges the prescribed letters
and the position matching interchanges the free entries.
The first equation determines $y$ from $x$. Once the named
equations hold, the free $y_j$ are distinct and outside $\mathcal U$,
by bijectivity. In expanding the product kernel, a choice of
$-1/N$ at a free position $j$ removes the equation
$x_{\pi(j)}=\beta x_j$. Call this a cut.

A cycle with $k>0$ cuts splits into $k$ paths, including isolated
positions. If it contains a name, at least one path has a
prescribed letter. At most $k-1$ paths then have an unrestricted
initial letter. Including the cut factors this costs an extra
$O_{\rm test}(n^{-1})$, by the path count in Lemma~\ref{letters}.
An uncut cycle without names contributes a short cycle test
and costs no positive power of $n$ in its coefficients.

Suppose now that no cut cycle contains a name, and let $k$ be the
total number of cuts. The paths contribute $n^k$ times the exact
injective count on the uncut cycles, up to $O_{\rm test}(n^{k-1})$
for $k>0$. Indeed, first allow all coincidences involving the paths.
Each initial letter is then free. A coincidence between paths or
with a retained cycle or a fixed letter removes a free choice.
A coincidence within a path closes a walk of bounded length, giving
a cycle test in place of a free choice. Further identifications
cannot increase the number of free paths, as in the quotient
argument of Lemma~\ref{letters}. Inclusion and exclusion proves
the estimate.

It follows that at leading order a cycle with a name must be
uncut. A cycle of length $s$ without a name can either remain
uncut or disappear with total coefficient
$\sum_{k=1}^s\binom sk(-1)^k=-1$, since $n/N=1+O_d(n^{-1})$.
For the retained cycles we keep the joint injective count, using
falling factorials for repeated lengths.

\smallskip
\noindent\emph{Pairing the retained cycles.}
Now sum over placements in the uniform permutation model.
The cycles of $\pi$ are distinguished by their position sets.
Each retained cycle has a starting letter, cancelling its rotation
divisor. A pair of them used as one row has weight one before
the length integral, including when the lengths agree. This is
the placement count of Proposition~\ref{mero} with both sides
distinguished.

Fix the pairs of retained cycles that form rows together.
Each other retained cycle has an unrestricted opposite side.
A cycle of length $s$ without names and outside the fixed pairs
can disappear with coefficient $-1$ or have an unrestricted
opposite side with multiplier $A_s(1)=1$. These choices cancel.
For a cycle carrying a name with unrestricted opposite side,
$\Psi_1(t)=1$ removes the dependence of this row on the length
at the name. Toggling its prescribed edge in the difference
therefore gives identical integrals with opposite signs.
Indeed, this row has a free end. The component of the other
endpoint has that endpoint free before sharing, and meets this
row after sharing. The rule on closed components is unchanged.
The remaining coarea matrices are $(0,C)$ and $C$, exactly as in
the proof of Proposition~\ref{mero}.

These evaluations at one are valid term by term here. All retained
cycles have bounded lengths in letters. For $|1-z|\le 1/8$ the
unrestricted opposite sides give factors bounded by $C\e^{t/8}$.
Each independent length occurs at most twice. On each remaining
linear slice the integrand is therefore bounded by a polynomial
times $\exp(-3\sum x_i/4)$, using $g_0(t)\ll1+t$ on the internal
rows. As in Section~\ref{sec:finite}, the retained constraints have
full row rank whenever the component condition is satisfied.

Only perfect pairings of all the cycles of $\pi$ remain. An odd
number of cycles therefore gives no contribution. Otherwise
fix one such pairing. For each $E\subseteq\tau$ its multiplier
is $\nabla_E W$ on this finite diagram. Summing over $q$ now gives
\[
 \sum_{E\subseteq\tau}\nabla_E W=W(\tau)=0.
\]
Every position belongs to a pair of $\tau$ and $d>0$, so the
last equality uses the auxiliary convention of
Section~\ref{sec:finite}. The geometric weight at a full matching
does not enter this equality.

Thus $S_\gamma(n)$ is $O_d(n^{-r-1/2})$.
On the other hand before any operator replacements, the rational
coefficients of Lemma~\ref{letters}, including $p_q$, are
$O_d(n^{-r})$. By \eqref{eq:transferH} the same left side has
the form $a n^{-r}+O_d(n^{-r-1})$, with $a$ independent of $n$.
Consequently $a=0$, which proves the proposition.
\end{proof}

\smallskip
\noindent\emph{Four positions.}
For example, take $\gamma=(1\,2\,3)(4)$.
For each of the three matchings $\tau$ the permutation $\gamma\tau$
has a three-cycle and a singleton, giving just one row.
Write $i$ for the edge
inside the three-cycle and $c$ for the edge joining the two
cycles. With $W_0=U(3,1)=3(\zeta(4)-1)$ and
$W_i=W(\{i\})$, we obtain
\[
 \begin{array}{c|rrrr}
 E & \varnothing & \{i\} & \{c\} & \{i,c\}\\ \hline
 \nabla_E W & W_0 & W_i-W_0 & -W_0 & W_0-W_i .
 \end{array}
\]
Sharing $c$ alone forces the two other lengths to sum to zero.
Sharing $i$ alone gives perimeter $t=2x+y$ on the three-cycle,
and hence
\[
 W_i=\int_0^\infty g_0(t)\e^{-2t}(\e^{t/2}-1)\ud t
     =\sum_{k\ge0}\left(\frac1{(k+3/2)^2}-\frac1{(k+2)^2}\right)
     =2\zeta(2)-3 .
\]
For both edges the component has no free end, so $W(\tau)=0$
by the auxiliary convention of Section~\ref{sec:finite}.

The four entries sum to zero. This case accounts for the
cancellation of $p\,m_3(\sigma)$ in the first correction. For $\gamma=\id$
on four positions, $\pi=\tau$ has two cycles of length two.
Again the sum over subsets is essential. In contrast, at depth
six the types $(3,3)$ and $(3,1,1,1)$ both give an odd
permutation $\pi$ and hence an odd number of cycles. In these
two cases no pairing survives for any subset.

%% file: odddepth.tex
\subsection{One unmatched position}\label{sec:odd32}

Throughout the remaining calculations let $z$ increase to one
through real values and put $v=1-z$. Let $E,E'$ be independent
exponentials of rate one. Independently let $G_l$ be the sum
of $l$ such variables, with $G_0=0$. We use
\begin{equation}\label{eq:psiexp}
 \Psi_z(t)=\e^{-vt}+O(v\e^{-t/2}),\qquad
 \E\e^{-G_l/2}=(2/3)^l .
\end{equation}
Indeed, the difference in the first estimate is
$(\e^{-vt}-1)/(\e^t-1)$. For $x\ge0$ put
\begin{align}
 L_z(x)&=\sum_{l\ge0}z^l\,\E\big[
 \Psi_z(x+G_l+2E)-\Psi_z(x+G_l+E+E')\big]\notag\\
 &=\e^{-vx}\frac{1+v}{2v}
   \left(\frac1{1+2v}-\frac1{(1+v)^2}\right)+O(v\e^{-x/2})
   =O(v).\label{eq:gap}
\end{align}
The geometric sum uses $1-z/(1+v)=2v/(1+v)$.
The estimate is uniform in $x$. Summing over the gap before
passing to the limit will be important below.

Let $d=2r-1$ with $r\ge1$, and fix $\gamma\in\MN_d$.
The sum $S_\gamma(n)$ in \eqref{eq:evensum} runs through
$q=r$. Its last term has $2q=d+1$ names for $d$ positions.
At least one name must be omitted. At leading order exactly one
is omitted. This term must be kept along with the terms at smaller
$q$ in which all names are used.

A matching $\tau$ of all but one position fixes the remaining
position $u$. Pair the cycles of $\pi=\gamma\tau$ in all possible
ways. For each pairing give the two ends of each edge of $\tau$
the same length $x_e$ and give $u$ length $t$. Let $C$ take the
differences of the perimeters in the paired cycles, and let $w_a$
be their common perimeter in row $a$. We integrate with the coarea
convention of Section~\ref{sec:diag} over strictly positive lengths.
Set $J(\tau,\varpi)=0$ if a component has no free end.
Otherwise the sole free end $u$ and a spanning tree give full
row rank, and we define
\[
 J(\tau,\varpi)=
 \int \delta\big(C(x,t)\big)\prod_a g_0(w_a)
           \e^{-t/2}\ud t\prod_{e\in\tau}\e^{-x_e}\ud x_e .
\]

\begin{proposition}\label{prop:odd32}
For $\gamma\in\MN_d$,
\[
 S_\gamma(n)=-n^{-r}\sum_{\tau,\varpi}J(\tau,\varpi)
                           +O_d(n^{-r-1}).
\]
In particular the displayed coefficient vanishes if
$\sgn(\gamma)(-1)^{r-1}=1$.
\end{proposition}

\begin{proof}
We follow the trace calculation in Proposition~\ref{prop:even}.
The residual matching now has two leading depths. We describe
both, since retaining only the smallest one changes the answer.

\smallskip
\noindent\emph{The two projections.}
Put $s=2q$, $N=n-s$ and $e=d-s$. If $e\ge1$, on the restriction
to $\MN_N$ the leading matching scalars at depths $e,e+1$ are
$n^{-(e+1)/2}$ times
\[
 -e!!\,\frac{\chi^\eta(2^{(e-1)/2},1)}{f^\eta},
 \qquad
 e!!\,\frac{\chi^\eta(2^{(e+1)/2})}{f^\eta},
\]
respectively, with $\eta$ a partition of the corresponding depth.
The first-row expansion at odd depth has no invariant set of size
$e$. The first negative cofactor evaluates to
$-\binom{N/2}{(e-1)/2}\chi^\eta(2^{(e-1)/2},1)$ by branching.
The even calculation is the one in Proposition~\ref{prop:even}.
All errors and all deeper scalars cost one further power of $n^{-1}$.
The second space is absent for $s=0$. For $e=-1$ only the second
space occurs at leading order, with the trivial scalar one.

For each space that occurs we use the following placements.
At depth $e$ place all $s$ names, and at depth $e+1$ place all
but one, using only unnamed letters on the remaining positions.
On those positions use $H_e(N)$ and $H_{e+1}(N)$, respectively.
The first approximation is justified as at even depth. For the
second, a branching path deletes one first-row box and $s-1$
boxes below it. For large $n$ the first-row deletion may occur
at any of the $s$ steps. The multiplicity at $\eta\vdash e+1$ is
\[
 s\sum_{\theta\vdash d} f^\theta f^{\theta/\eta}
       =s\frac{d!}{(e+1)!} f^\eta .
\]
This is also the multiplicity in the placement space, including
$e=-1$. If $Q$ projects onto that space, deleting a fixed coordinate
still gives $\|\partial_iQ\|_{\op}\le\sqrt{s}$. Indeed free-coordinate
deletions vanish on each summand, and each remaining output has at
most $s$ preimages. To specify the target of the approximation,
let $\Pi_{e+1}$ project onto the entire depth-$(e+1)$ part of
$V_d(n)$ under $\MN_N$. We have $\Pi_{e+1}Q=Q$ by construction,
and $\Pi_{e+1}$ commutes with $P_d$. Thus the target is
$P_d\Pi_{e+1}$, orthogonal to the depth-$e$ part when present.
The gap and equal-rank argument of
Lemma~\ref{lem:topdepth} and Proposition~\ref{prop:even} gives
projection error $O_d(n^{-1/2})$.

The two class sums on the free positions are thus the negative sum
of matchings leaving one free position and the positive sum of
perfect matchings. Both have the common factor $n^{-r}$ after
multiplication by $p_q$, up to relative error $O_d(n^{-1})$.
The operator and centring errors contribute
$O_{\rm test}(n^{-r-1/2})$ by \eqref{eq:jointtrace} and the
test-coefficient bound following Lemma~\ref{letters}.

\smallskip
\noindent\emph{The traces.}
Fix $\tau$ and a subset $\mathcal J$ of its $r-1$ ordinary pairs. In the
negative sum these are the named pairs and $u$ is free. In the
positive sum there is one further named pair $\{x_u,a_\circ\}$ whose
letter $a_\circ$ is omitted from the tuple. Thus $q=|\mathcal J|$ and $q=|\mathcal J|+1$
respectively. In either case injection into these distinguished
slots recovers the prescribed pairs, their placement and the
free matching uniquely. The roles of $x_u,a_\circ$ are ordered by
the omission. There is no rotation factor.

With all names placed the cutting rule is exactly as at even depth.
With $a_\circ$ omitted the equation at $u$ is $x_{\pi(u)}=\beta a_\circ$.
The other equations are $x_{\pi(j)}=\beta y_j$, with
$y_j=x_j$ at the other named positions. The images before $\beta$
of the placed names exhaust the names except $x_u$. Accordingly
the free equations must also exclude $x_{\pi(j)}=\beta x_u$.
This is automatic at uncut positions by distinctness. On a cut
in an unnamed cycle the forbidden value fixes a path origin, which
costs a power of $n^{-1}$. On an ordinary named cycle a cut already
costs that power. The cycle containing $u$ becomes a chain from
$a_\circ$ through $x_{\pi(u)}$ to $x_u$. With $k>0$ cuts it has $k+1$
paths, of which at least two have prescribed endpoints. Thus
at most $k-1$ origins are free. The path estimate of
Lemma~\ref{letters} again discards these terms. The forbidden equalities for distinct
free indices are disjoint, since the targets $x_{\pi(j)}$ are
distinct. Impose each equality before expanding the injectivity
conditions. It fixes a path endpoint, and subsequent identifications
cannot create a new free path. The loss therefore holds term by
term in the tests of Lemma~\ref{letters}.

Every other cycle without names can disappear with coefficient
$-1$ or be retained injectively. In the positive sum the uncut
chain has an arbitrary gap of $l\ge0$ letters from $x_u$ back
to $a_\circ$. No other retained position can lie in the gap, since the other
cycles are complete and disjoint. These are the only changes to the
calculation at even depth. The resulting injective counts are
finite linear combinations of the tests in Lemma~\ref{letters}.
Indeed each path left by the uncut equations has a prescribed
endpoint. We can therefore apply \eqref{eq:transferH} to the
grouped multiplier before computing its limit along the real axis.

\smallskip
\noindent\emph{Summation over the gap.}
All evaluations at one refer to integrated finite differences.
We keep each gap sum together until its limit has been justified.
If the chain has an unrestricted opposite side, toggle its extra
pair first. For fixed other lengths of total $a$ on the chain,
the gap sum gives $L_z(a)=O(1-z)$ by \eqref{eq:gap}, apart from
a bounded power of $z$. The opposite side has a free end and
the toggle does not change the component test. The other integrals
are bounded as in Proposition~\ref{prop:even}.

If the chain is paired internally, the perimeter $t$ of the extra
pair and gap is at most the opposite perimeter. The latter is at
most twice the sum of the other independent lengths. Write $y$
for the gap alone. Summing its densities for positive gap sizes gives
\[
 \sum_{\ell\ge1} z^\ell\e^{-y}\frac{y^{\ell-1}}{(\ell-1)!}
      =z\e^{-(1-z)y},\qquad y>0.
\]
Including the empty gap gives $\delta_0(\ud y)+\ud y$ at $z=1$
on the nonnegative half-line. Let $x$ be the contribution of
the extra pair, so that $t=x+y$. Before testing for closed
components, the densities of $t$ for a shared and a separate
pair are respectively
\[
 \tfrac12\e^{-t/2}+\int_0^t\tfrac12\e^{-x/2}\ud x
      =1-\tfrac12\e^{-t/2},\qquad
 t\e^{-t}+\int_0^t x\e^{-x}\ud x=1-\e^{-t}.
\]
For $0\le z\le1$ these bounded functions dominate the corresponding
convolutions. This justifies evaluation at one by domination. More
explicitly, eliminate $t$ with coefficient one in the chain
equation. The other rows have full rank whenever the component
test holds, and the remaining slice integral is bounded by a
polynomial times the product exponential density. The zero-gap
shared term is tested for a closed component separately, before
eliminating any variable. A forced zero perimeter contributes nothing.

We may now cancel a disappearing cycle against an unrestricted
opposite side using $A_s(1)=1$ for a cycle of length $s$.
A named cycle other than the chain with unrestricted opposite
side gives zero by toggling its incident prescribed edge, since
$\Psi_1=1$. These cancellations also apply in the negative sum.
They leave precisely the internal pairings of the cycles of $\pi$.

For each such pairing sum over $\mathcal J$ at fixed gap. In
the positive sum the extra pair $a$ remains prescribed. In
particular, writing $T$ for the ordinary pairs, the identity is
\[
 \sum_{\mathcal J\subseteq T}\nabla_{\mathcal J\cup\{a\}}W
                  =W(T\cup\{a\})-W(T).
\]
The negative sum shares all ordinary pairs and leaves the single density
$-\e^{-t}$. In the positive sum all ordinary pairs are shared and
we take the difference between sharing and separating the extra
pair. Any component missing the distinguished cycle now has no
free end. In the component of $u$, sharing the extra pair
at gap zero also leaves no free end and is excluded. This removes
the summand $\tfrac12\e^{-t/2}$ in the first convolution. The
two densities are now $1-\e^{-t/2}$ and $1-\e^{-t}$.
The combined density is therefore $-\e^{-t/2}$. This gives the
claimed integral with no normalizing factor of $1/2$.
The original test coefficients are rational in $n$ and
\eqref{eq:transferH} gives a remainder $O_d(n^{-r-1})$ once the
leading coefficient is identified. Finally an even permutation
of an odd number of positions has an odd number of cycles.
\end{proof}

%% file: orders.tex
\subsection{The polynomials in the expansion}\label{sec:weight32}

Recall how the indices enter \eqref{eq:powers}. Depth $d$ and
the number $q$ of prescribed pairs give the exponent
$w=\max(q,\lceil d/2\rceil)$. On replacing the $b$ cycle
counts of lengths at least three by densities we gain $b$
powers of $n$. The first possible order is therefore $j=w-b$.
For clarity we set $x_s=N_s/D$ even for $s$ absent from the
signature, in which case $x_s=0$.

\begin{proposition}\label{lem:weight32}
There are universal polynomials $P_j$ of weight at most $2j-1$
in $p,x_1,\ldots,x_{2j-1}$ such that for each fixed $m\ge2$,
\begin{equation}\label{eq:allorders32}
 \frac{\Vol\mathcal C(\mu)}{M(\mu)}
 =1+\sum_{j=1}^m\frac{P_j}{D^j}
   +O_m\left(\frac{(1+p)^{2m}}{D^{m+1}}\right),
 \qquad \mathcal C=\QQ\ \text{or}\ \NN .
\end{equation}
For $j\ge3$ the degree in $p$ alone is at most $2j-2$.
The polynomials are independent of the pole bound $P_0$.
They are uniquely determined by requiring the expansion for
every fixed nonnegative integer $p$.
\end{proposition}

\begin{proof}
Set $J=m+1$ and use $h=200J$ in Proposition~\ref{finite}.
Take $B_0>3h+C+J+1$ in Section~\ref{sec:char}, increasing
$d_0$ to at least $6J$. The two errors after division by $F_n$
are $O_m(n^{-J-1/200})$ and $O_m(n^{-J-1/2})$.
For instance, $m=2$ requires only $h=600$.
For $j>J$ the finite list in \eqref{eq:powers} gives a total of
$O_m((1+p)^{2J+2}/n^{J+1})$ by \eqref{eq:weights32}, since
$(1+p)^2=o(n)$. For $j\le J$ expand the rational factor and
the transfer quotient through $n^{-J}$ after including the
factor $n^b$. The sum of their errors is $O_m((1+p)^{2J}/n^{J+1})$.
The prefactor $4\mathfrak b_D F_n$ has an expansion to the same
precision by Stirling's formula. Thus at order $n^{-j}$ the weight
is at most $2j$, and terms carried over from smaller orders have
weight at most $2j-2$. The lists at each order stabilize by the
bounds on $q,d$ in \eqref{eq:weights32}. In particular their
coefficients do not depend on $m$.

To reach weight $2j$ one must have $d=2b+2j>0$. For each
$\theta$ first sum over $q=0,\ldots,d/2$ and only then multiply
by the signature character. Proposition~\ref{prop:even} gives
$O_d(n^{-d/2-1})$ for the summed multiplier, and each larger
$q$ already costs this power. Thus the coefficient of weight
$2j$ vanishes. For example, after summation the terms with
signature factors $p^4$ and $p^3m_3(\sigma)$ have sizes at most
$O(p^4/n^3)$ and $O(p^3m_3(\sigma)/n^4)$, respectively.

At weight $2j-1$ the same reasoning excludes $d=2b+2j$,
leaving only $d=2b+2j-1$. This exhausts the size available
in \eqref{eq:powers}. Only the leading cofactor of the character
can enter. Choosing its invariant subset, the signature monomial
for cycle type $\lambda$ has coefficient given by
\begin{equation}\label{eq:signature32}
 \frac{p^a}{a!}\prod_{i\ge3}\frac{N_{i-2}^{b_i}}{b_i!}
             \,\chi^\theta(\lambda)
\end{equation}
with $\lambda$ having $a$ fixed points and $b_i$ cycles of
length $i$. Thus the corresponding multiplier summed over $\theta$
is the trace in Proposition~\ref{prop:odd32}.

For the pure power $p^{2j-1}$ one has $\gamma=\id$. The cycles
of $\gamma\tau$ are the singleton and the $j-1$ matched pairs.
For odd $j$ they cannot be paired. For even $j\ge4$ any pairing
has a row missing the singleton. Its edges are internal to that
row, so it is a closed component. This proves the degree bound
in $p$ for $j\ge3$. Since $0\le x_s\le2/(s+2)$, the term at
$j=J$ is $O_m((1+p)^{2m}/n^{m+1})$. All the preceding errors
are smaller because $1+p=n^{o(1)}$. Now set $n=2D$ and
apply Lemma~\ref{a:rough} for the component and the marks.

\smallskip
\noindent\emph{Uniqueness.}
For each order the finite list of tests and their multipliers
is independent of $P_0$. A single bounded range of pole counts
would not suffice to determine the coefficients. For instance,
adding $p(p-1)$ to $P_3$ is undetectable on $0\le p\le1$.
Now fix any nonnegative integer $p$.
For a given $j$, prescribe
positive $y_s$ for $1\le s<2j$ with $\sum_s(s+2)y_s<2$.
Choose counts $N_s$ within bounded distance of $Ty_s$ and fill
the remaining weight with
\[
 N_{2j}=\left\lfloor
   \frac{T(2-\sum_s(s+2)y_s)}{2j+2}\right\rfloor
\]
zeros of order $2j$. Increase $N_1$ by at most three to make
$\sum_s sN_s-p$ divisible by four. Then $g\to\infty$, $D/T\to1$
and $x_s\to y_s$ for $s<2j$. For large $T$ these strata are
nonempty by Masur and Smillie \cite[p.~290]{MS93}. At the first order where two
families of polynomials differ, multiplication of the difference
of the expansions by $D^j$ shows that the two coefficients agree
on this open set, for every fixed nonnegative integer $p$.
Hence they agree identically.
\end{proof}

%% file: highest.tex
\subsection{The terms of highest weight}\label{sec:highest}

The density $\e^{-t/2}$ in Proposition~\ref{prop:odd32} has a
geometric interpretation. Give the unmatched position a partner
at a new simple pole. The resulting integral is an ordinary
volume integral in a dimension independent of the original genus.

\begin{proposition}\label{prop:highest}
Fix $j\ge1$ and let $a,\nu_1,\nu_2,\ldots$ be nonnegative integers
with $a+\sum_{s\ge1}s \nu_s=2j-1$. Put $B=\sum_s \nu_s$, $r=j+B$.
Let $\lambda$ have $\nu_s$ zeros of order $s$ and $a+1$ simple poles,
all labelled. Then
\begin{equation}\label{eq:highest}
 \left[p^a\prod_s x_s^{\nu_s}\right]P_j
 =-\frac{\mathfrak a_r\,\Vol\QQ(\lambda)}
           {2^r a!\prod_s \nu_s!}\prod_s(s+2)^{\nu_s}.
\end{equation}
The volume is taken to be zero if the genus $(j-a+1)/2$ is
not a nonnegative integer or the stratum is empty.
\end{proposition}
\begin{proof}
The indices in \eqref{eq:signature32} count cycle lengths.
Here $\nu_s$ counts zeros of order $s$, so $\nu_s=b_{s+2}$. At the
indicated weight only depth $d=2r-1$ remains. Take $\gamma$
with $a$ fixed points and $\nu_s$ cycles of length $s+2$.
Extend it to $\widehat\gamma$ by adjoining a fixed point $\ast$.
For a matching $\tau$ leaving $u$ unmatched set
$\widehat\alpha=\tau(u\,\ast)$, extending $\tau$ to fix $\ast$.
This is a bijection onto all perfect matchings on the enlarged set.
In $\widehat\gamma\widehat\alpha$ the new letter $\ast$ follows
$u$ and precedes $\gamma(u)$. All other arrows of $\gamma\tau$
are unchanged. Thus the boundary cycles and their pairings
correspond bijectively.

The new edge occurs twice on the same side of a single row.
It is a loop in the row graph, so the connected components do
not change. Before the insertion $u$ is the only free end.
The requirement that every component contain a free end is
therefore precisely connectedness of the new graph. In a connected
graph the new column $\pm2\mathbf e_i$ together with a spanning
tree gives full row rank.

If $y$ is the new length, $t=2y$ preserves the perimeter equations,
their common widths and strict positivity. In the delta integral,
$\e^{-t/2}\ud t=2\e^{-y}\ud y$. The factor two supplies the
lattice index in \eqref{eq:I}, giving $J(\tau,\varpi)=I(\widehat{\DD})$,
also when both vanish. The sum of orders is $2j-2a-2$, which
gives the stated genus, and the dimension is $r$. A diagram
with positive weight constructs a surface by Lemma~\ref{lem:index},
so an invalid genus or an empty stratum gives no contribution.

By \eqref{eq:raw},
\[
 \sum_{\tau,\varpi}J(\tau,\varpi)
    =\mathfrak a_r\,\Vol\QQ(\lambda)\prod_s(s+2)^{\nu_s}.
\]
The pole $\ast$ already has its label, so no factor $a+1$ occurs.
Now apply \eqref{eq:signature32} and Proposition~\ref{prop:odd32}.
The powers of $D$ combine as $n^{-r}D^B=2^{-r}D^{-j}$.
Terms carried over from lower orders have weight at most $2j-2$.
This proves \eqref{eq:highest}.
\end{proof}

Conversely the highest weights determine the volumes of all
labelled strata with a simple pole. Indeed, suppose $\lambda$
has genus $h$, $m\ge1$ poles and $\nu_s$ zeros of order $s$,
with no regular markings. Set $j=2h-2+m$ and $r=j+\sum_s \nu_s$.
Then $m-1+\sum_s s \nu_s=2j-1$. Since
$M(\lambda)\prod_s(s+2)^{\nu_s}=4\cdot 2^{2r}/\pi$,
\eqref{eq:highest} becomes
\[
 \frac{\Vol\QQ(\lambda)}{M(\lambda)}
 =-\frac{\pi(m-1)!\prod_s \nu_s!}{2\Gamma(r)}
   \left[p^{m-1}\prod_s x_s^{\nu_s}\right]P_{2h-2+m}.
\]
The order of the expansion needed here depends only on the
genus and the number of poles. For a signature with $k$ regular
markings apply this formula after forgetting them. Restoring
the markings multiplies both the volume and $M$ by $2^k$.

The realization theorem of Masur and Smillie determines when
the volume in \eqref{eq:highest} is positive.

\begin{corollary}\label{cor:support}
Let $j\ge2$ and $a+\sum_s s\nu_s=2j-1$. Then
\begin{equation}\label{eq:support}
 \left[p^a\prod_s x_s^{\nu_s}\right]P_j\ne0
 \quad\Longleftrightarrow\quad
 a\le j+1,\qquad a\equiv j+1\pmod 2 .
\end{equation}
Every nonzero coefficient at this weight is negative. The largest
dimension in \eqref{eq:highest} with nonzero contribution is
$3j-1$ for odd $j$ and $3j-2$ for even $j$.
\end{corollary}
\begin{proof}
The two conditions say precisely that $(j-a+1)/2$ is a
nonnegative integer. The signature contains a simple pole.
The only exceptional data with a pole in
\cite[p.~290, conditions (a)--(c)]{MS93} are $(1,-1)$, which
would give $j=1$. Thus the stratum is nonempty and its volume
is positive whenever the two conditions hold. This proves
\eqref{eq:support} and the sign. Finally,
$r=j+\sum_s\nu_s\le3j-1-a$, with equality when all zeros are
simple. The smallest allowed $a$ is zero for odd $j$ and one
for even $j$.
\end{proof}

In particular $P_j$ has weight exactly $2j-1$ for $j\ge2$.
The largest order of zero occurring in $P_j$ is $2j-1$ for
odd $j\ge3$ and $2j-2$ for even $j\ge2$. In the latter case the
congruence in \eqref{eq:support} excludes $x_{2j-1}$.
The extremal terms $x_{2j-1}$ for $j=2h-1$ and $p x_{2j-2}$
for $j=2h$ correspond respectively to $(4h-3,-1)$ and
$(4h-2,-1^2)$.

For explicit one-cylinder representatives in each connected
component see Zorich \cite{ZorJS}. Here we need a choice of
boundary words for which the equation and its rank can be read
off directly. The following construction works in both cases. Take the
cycle at the zero to begin with $a,\ell_1,a'$ and follow this by
the $h-1$ blocks $b_i,c_i,b'_i,c'_i$ in increasing order of $i$.
In the even case insert $\ell_2$ just after $a'$. Pair each
primed letter with its mate and each $\ell_i$ with a separate pole.
Writing $x$ for the length at $a$, $t_i$ for that at $\ell_i$
and $Y$ for the sum of the $2(h-1)$ lengths in the blocks, the two
boundary words have perimeters $x+2t_1$ and $x+2Y$ in the odd case,
and $x+2t_1$ and $x+2Y+2t_2$ in the even case. The single equation
has rank one and admits positive lengths in either case, since
$h\ge2$ in the odd case.

%% file: oneedge.tex
\section{Volume coefficients and the remainder}\label{sec:coeff32}

Our calculations use $Z_\sigma/(2F_n)$ until we restore the
factor $4\mathfrak b_D F_n$. We compute the first correction,
the terms of weight three, the quadratic term in $p$ and the
remaining term involving double zeros. The calculation for the identity at even depth then gives
the leading powers of $p$ in the third and fourth coefficients.
We use the odd-stratum formula of Zhang and Zhao to identify
the remaining terms of weight at most two in $P_2$.

\subsection{The contribution of one edge}\label{sec:oneedge}

For $j=1$ in \eqref{eq:weights32} all positive even depths
cancel at their leading order. The only possible odd depths
are one and three. Indeed $3b\le d\le2b+2$, and for $d=3$
one must have $b=1$ with a single three-cycle. In
Proposition~\ref{prop:odd32} this type forces $t+x=x$, so it
gives zero. In depth one the singleton has no partner. Thus
only $d=0,q=1$ remains. We record also the depth-one calculation
as an example of summation over a gap.

\smallskip
\noindent\emph{Depth one.}
Write $X=m_1(\beta)$. Without a prescribed pair
the average of the standard character is $-(X-1)/(n-1)$,
and the multiplier of $X-1$ is $A_1-1$, zero at one.
With the pair $\{a,b\}$ prescribed, the formula preceding
Lemma~\ref{letters} gives the average
\[
 T+O_{\rm test}(n^{-1}),\qquad
 T=\one_{\beta a=b}+\one_{\beta b=a}.
\]
The factor $T$ chooses a consecutive ordered pair on a cycle.
Summing over the unordered pair and the remaining letters gives
$z^2 L_z(0)$ for the difference. Its limit is zero by \eqref{eq:gap}.

\smallskip
\noindent\emph{Depth zero.}
Here the test equals one. First order the two names.
On the same side, with the first name as origin, the second
has $l+1$ possible positions on a cycle of length $l+2$.
The multiplier is
\begin{align*}
 &z^2\sum_{l\ge0}(l+1)z^l
   \E\big[\Psi_z(2E+G_l)-\Psi_z(E+E'+G_l)\big]\\
 &\hspace{12mm}=\frac{z^2(1+v)^2}{4v^2}
      \left(\frac1{1+2v}-\frac1{(1+v)^2}\right)+O(v).
\end{align*}
By \eqref{eq:psiexp} the error is summable even with the
factor $l+1$. The limit is $1/4$. On opposite sides of the
same row the names distinguish the sides. The calculation of
$M_{\rm sh}-M_{\rm sep}$ at the start of Section~\ref{sec:gf}
gives $1/4-\zeta(2)$.

In different rows the multiplier for a row with one named
letter of length $x$ is
\[
 K_z(x)=z\sum_{l\ge0}z^l\E\Psi_z(x+G_l)
       =\frac{z(1+v)}{2v}\e^{-vx}+O(v\e^{-x/2}).
\]
The difference has multiplier $\operatorname{Var}(K_z(E))$.
Since $|(\e^{-vE}-1)/v|\le E$, the centred variable tends
to $-(E-1)/2$ in $L^2$. The limit is again $1/4$.
Dividing the three ordered contributions by two for the
unordered pair gives
\[
 \frac12\left(\frac14+\frac14-\zeta(2)+\frac14\right)
       =\frac38-\frac{\zeta(2)}2 .
\]

It follows from the expansion of $4\mathfrak b_D F_n$ that the
first correction is $-\zeta(2)/(2n)$. In the notation of
\eqref{eq:allorders32}, $P_1=-\pi^2/24$.

\subsection{The terms of weights three and five}\label{sec:mixed32}

At weight three the genus condition in Proposition~\ref{prop:highest}
leaves only $p^3,px_2,px_1^2$. The same proposition at weight five
gives the term $p^4x_1$ which will determine the size of the
remainder. The volumes in the table are those of Goujard
\cite[Appendix~A]{GouVol}, with all singularities labelled.
The first two were also computed in Section~\ref{sec:diag}.
\[
\begin{array}{c|c|c|c|c}
 j&\text{monomial}&\lambda&\Vol\QQ(\lambda)&\text{coefficient in }P_j\\ \hline
 2&p^3&(-1^4)&2\pi^2&-\pi^2/96\\
 2&px_2&(2,-1^2)&4\pi^2/3&-\pi^2/12\\
 2&px_1^2&(1^2,-1^2)&\pi^4/3&-9\pi^4/512\\
 3&p^4x_1&(1,-1^5)&\pi^4&-3\pi^4/2048
\end{array}
\]
For instance, in the last row $r=4$. The simple zero has three
germs, and the four fixed points before insertion contribute the
divisor $4!$. Thus the coefficient is
$-3\mathfrak a_4\pi^4/(2^4\,4!)=-3\pi^4/2048$.

We will also need the coefficient of $x_5$ when comparing two
signatures. We record the whole part of weight five in $P_3$.
The pole exponent is $4$, $2$ or $0$. The remaining weight is
therefore $1$, $3$ or $5$, and its partitions give respectively
one, three and seven monomials. Writing $P_3^{[5]}$ for their
sum, we obtain from \eqref{eq:highest} and the labelled volumes
in \cite[Appendix~A]{GouVol}
\begin{equation}\label{eq:weightfive}
\begin{aligned}
 -\frac{P_3^{[5]}}{\pi^4}
 ={}&\frac{3p^4x_1}{2048}
 +p^2\left(\frac{25x_3}{1536}+\frac{9x_1x_2}{128}
                  +\frac{99\pi^2 x_1^3}{16384}\right)\\
 &+\frac{49 x_5}{2880}+\frac{9x_1x_4}{80}
    +\frac{25x_2x_3}{288}+\frac{9 x_1x_2^2}{32}\\
 &+\frac{\pi^2}{2048}\left(75x_1^2x_3+153x_1^3x_2\right)
       +\frac{7047\pi^4 x_1^5}{2621440}.
\end{aligned}
\end{equation}
For example, the last monomial comes from $\QQ_2(1^5,-1)$.
Its volume is $29\pi^8/840$. Here $r=8$, and the five simple
zeros give the factor $3^5/5!$ in \eqref{eq:highest}.

For the next calculations we record the first two entries
before conversion from $n$ to $D$. By \eqref{eq:signature32}
the coefficient of $p^3/n^2$ in $Z_\sigma/(2F_n)$ is
$-\zeta(2)/4$, including the divisor $3!$. The mixed term
$pN_2$ has no divisor. Its multiplier satisfies
\[
 S_{(4,1)}(n)=-4\zeta(2)n^{-3}+O(n^{-4}),
\]
where the subscript denotes cycle type. The monomial $x_2$
alone has weight two, so its coefficient still requires a
calculation beyond the leading trace.

%% file: pole.tex
\subsection{The quadratic pole term}\label{sec:quadraticpole}

We compute the coefficient of $p^2/n^2$ without a factor from any
zero count. Only depths two through four can contribute, by
\eqref{eq:powers}. Proposition~\ref{prop:even} eliminates depth four.
At depth three the first two cofactors in the first-row expansion
give
\[
 f^\theta\left(\frac{\fall p3}{6}-\frac{\fall p2}{2}\right)
\]
up to terms of degree at most one in $p$. Here
$\sum_{\eta\vdash2,\,\eta\subset\theta}f^\eta=f^\theta$ by branching.
The coefficient of $p^2$ is therefore $-6$ times that of $p^3$
at this depth, giving $3\zeta(2)/2$.

At depth two the coefficient of $p^2$ is $f^\theta/2$. We leave the
factor $1/2$ outside the calculation. The two boundary characters,
for $\theta=(2),(1,1)$ respectively, are
\[
 \binom x2+y-x,\qquad \binom x2-y-x+1,
\]
where $x,y$ count fixed points and two-cycles. By \eqref{eq:gg33}
with $\gamma=\id$ their sum is
$\mathrm{Ch}_2(x)=\fall x2-2x+1$.

\smallskip
\noindent\emph{The conditional averages.}
Here $X=m_1(\beta)$, $Y=m_2(\beta)$, $S$ is the set of $2q$ named
letters and $U$ its complement. Let $Y_U$ count the
two-cycles of $\beta$ wholly in $U$. A two-cycle with $j$ named endpoints
contributes $1-j+\binom j2$ to $Y_U$. Hence the following expression is a test in the sense of Section~10.
\[
 Y_U=Y-\sum_{a\in S}\big(\one_{\beta^2a=a}-\one_{\beta a=a}\big)
       +\tfrac12\sum_{\substack{a,b\in S\\a\ne b}}\one_{\beta a=b}\one_{\beta b=a}.
\]
For each $e=\{a,b\}\in\mathcal A$ put
\[
 T_e=\one_{\beta a=b}+\one_{\beta b=a},\qquad
 T=\sum_{e\in\mathcal A}T_e .
\]
The coefficients of $p_q\E_{\alpha'}\mathrm{Ch}_2(m_1(\beta\alpha_{\mathcal A}\alpha'))$
through order $n^{-2}$ are as follows, with error $O_{\rm test}(n^{-3})$.
\[
 \begin{array}{c|c|c}
 q&n^{-1}&n^{-2}\\ \hline
 0&2Y-1&\mathrm{Ch}_2(X)+2(2Y-1)\\
 1&\fall T2&3\fall T2-2TX+(2Y_U-1)\\
 2&0&\fall T2
 \end{array}
\]
For $q=0$ the two matching scalars are $1/(n-3)$ and $-1/(n-1)$,
by evaluating the two characters at a matching and at the identity.

For $q=1,2$ put $\xi=\beta\alpha_{\mathcal A}\alpha'$ and
$V_{\rm fix}=\#\{u\in U:\xi u=u\}$. Then $m_1(\xi)=T+V_{\rm fix}$.
For example, take $\beta=(1\,2)(3\,4\,5\,6\,7\,8)$ and prescribe
the pair $\{1,2\}$. Each of the six letters in $U$ is fixed by
$\xi$ with probability $1/5$, although none is fixed by $\beta$.

There are $m=n-4q+C-X+F_S$ nonloop arrows of $\beta$ with both
ends in $U$, where $C=|S\cap\beta S|$ and $F_S$ counts the fixed
points of $\beta$ in $S$. Each such arrow supplies one fixed point
when its ends are matched. Let $R$ count successions of two
such arrows. A first arrow fails to extend precisely when the
next one enters $S$, so
\[
 R=m-\sum_{b\in S}\one_{\beta^{-1}b\in U}\one_{\beta^{-2}b\in U}
   =m+O_{\rm test}(1).
\]
The indicators expand into arc tests by taking complements.
Among ordered pairs of arrows, $m+2R-2Y_U$ overlap, by
coincidence or succession in either order, with reversals
counted only once. Reversals are the only distinct overlapping
arrows that can both supply fixed points. With $N=n-2q$ this gives
\[
 \E V_{\rm fix}=\frac{m}{N-1},\qquad
 \E\fall{V_{\rm fix}}2=\frac{m^2-3n+O_{\rm test}(1)}{(N-1)(N-3)}
              +\frac{2Y_U}{N-1}.
\]
Consequently $\E \mathrm{Ch}_2(V_{\rm fix})=(2Y_U-1)/n+O_{\rm test}(n^{-2})$.
Use $\mathrm{Ch}_2(T+V_{\rm fix})=\fall T2+2T(V_{\rm fix}-1)+\mathrm{Ch}_2(V_{\rm fix})$. For $q=1$,
$TF_S=0$ and $T(C-1)=\fall T2$. This proves the table on
multiplying by $p_q$.

\smallskip
\noindent\emph{Transfer of the first column of coefficients.}
We use the exponentials $E,E'$ and gap lengths $G_l$ of
Section~\ref{sec:odd32}. Put $k(t)=\tfrac12\e^{-t/2}$, the
density of $2E$. The multiplier of $2Y-1$ is $A_2(z)-1$.
For $q=1$ the factor $\fall T2$ distinguishes a rooted transposition,
so its multiplier is
\[
 z^2\E\big[\Psi_z(2E)-\Psi_z(E+E')\big].
\]
Both vanish at one. This also disposes of their multiples in the
last column. Their sum in the middle column is
$H(z)=z^2\E\Psi_z(2E)-1$. Apply \eqref{eq:refinetransfer32}. Since $\partial_z\Psi_z(t)|_{z=1}=g_0(t)$, we get
\begin{equation}\label{eq:polederivative}
 \frac{H'(1)}2=1+\frac14\int_0^\infty g_0(t)\e^{-t/2}\ud t
              =1+\frac34\zeta(2).
\end{equation}

\smallskip
\noindent\emph{Two ordered fixed points.}
At $q=2$ expand $\fall T2=\sum_e\fall{T_e}2+\sum_{e\ne f}T_eT_f$.
First combine the three terms
\[
 \mathrm{Ch}_2(X),\qquad -2TX,\qquad \sum_{e\ne f}T_eT_f .
\]
An occurrence of $T_e$ distinguishes two consecutive letters.
With $l$ other letters on their cycle, the shared and separate
perimeters are $2E+G_l$ and $E+E'+G_l$. Denote the difference of
their densities, summed with weights $z^{l+2}$ over $l\ge0$, by
$h_z(t)$. Writing $v=1-z$, its Laplace transform is
\[
 \int_0^\infty\e^{-ut}h_z(t)\ud t
 =\frac{z^2u^2}{(1+2u)(1+u)(u+v)}\qquad(u>0).
\]
Thus $h_z$ tends to $h_1(t)=\e^{-t}-k(t)$ in
$L^2(g_0(t)\ud t)$ as $z$ increases to one. Indeed partial fractions
give two exponentials of rates $1,1/2$ with continuous coefficients
and a term $O(v^2)\e^{-vt}$ whose squared norm is $O(v^2)$.

In separate rows $\mathrm{Ch}_2(X)$ gives $(A_1(1)-1)^2=0$. The terms
containing $T_e$ in separate rows vanish by \eqref{eq:gap}.
When both consecutive pairs lie on the same cycle, their order
distinguishes a starting point and there are two independent gaps.
By \eqref{eq:psiexp} their difference gives
\[
 z^4\left(\frac{1+v}{2v}\right)^2
 \left(\frac1{1+2v}-\frac1{(1+v)^2}\right)^2+O(v),
\]
which tends to zero. The error is summable over both gaps by the
exponential bound in \eqref{eq:psiexp}.

On opposite sides of one row each singleton has density $\e^{-t}$
at one and each consecutive pair gives $h_1(t)$. The ordered
choices distinguish the two sides. For two consecutive pairs,
sharing both when both gaps are zero would leave no free end.
Removing precisely that case, the three terms together give
\[
 \int_0^\infty g_0(t)
   \left((\e^{-t}-h_1(t))^2-k(t)^2\right)\ud t=0.
\]

\smallskip
\noindent\emph{A rooted transposition and an arbitrary edge.}
The remaining terms are $2Y_U-1$ for $q=1$ and
$\sum_e\fall{T_e}2$ for $q=2$. The factor $2Y_U$ distinguishes a
rooted transposition $e$ disjoint from the prescribed edge $f$.
In the same placements for $q=2$, the factor $\fall{T_e}2$
chooses its root. The two differences add to
\[
 \nabla_{\{f\}} W+\nabla_{\{e,f\}} W=W(\{e,f\})-W(\{e\}).
\]
Thus $e$ is shared in both terms. When $f$ avoids its row,
the multiplier of this row is $z^2\E\Psi_z(2E)$, tending to one.
Writing $H_{\rm edge}$ for the full one-edge multiplier without
this row, these placements and the subtraction in $2Y_U-1$ give
$(z^2\E\Psi_z(2E)-1)H_{\rm edge}(z)\to0$, since the grouped
multiplier is regular at one.

Suppose both ends of $f$ lie opposite $e$. Order them temporarily.
With $l$ other letters on that side, there are $l+1$ placements
after rotation. Before removing the closed component, the Laplace
transform of their perimeter difference at one is
\[
 \sum_{l\ge0}\frac{l+1}{(1+u)^l}
 \left(\frac1{1+2u}-\frac1{(1+u)^2}\right)=\frac1{1+2u}
 \qquad(u>0).
\]
The densities can be integrated against $g_0 k$ separately at
one since $g_0(t)k(t)\ll\e^{-t/4}$ and the gap transforms are
geometrically summable. The difference has density $k$. Removing
the shared case $l=0$ subtracts exactly $k$, giving zero before
division by two.

Finally let just one end of $f$ lie opposite $e$, which determines
the two roles of the ends. With $K_z$ as in
Section~\ref{sec:oneedge}, the multiplier is
$\operatorname{Cov}(B_z(E),K_z(E))$, where
\[
 B_z(x)=z^3\sum_{l\ge0}z^l\E\big[(g_0 k)(x+G_l)\big].
\]
The gap laws at one sum to a unit atom at zero and Lebesgue measure.
Hence $B_z$ increases to the bounded function
\[
 B_1(x)=(g_0 k)(x)+\int_x^\infty(g_0 k)(t)\ud t.
\]
The centred $K_z(E)$ tends to $-(E-1)/2$ in $L^2$. Using
$\int_0^t(x-1)\e^{-x}\ud x=-t\e^{-t}$, the covariance tends to
\begin{align*}
 -\frac12\int_0^\infty(x-1)\e^{-x}B_1(x)\ud x
 &=\frac14\int_0^\infty g_0(t)\e^{-3t/2}\ud t
 =\frac34\zeta(2)-1.
\end{align*}
Together with \eqref{eq:polederivative} this gives $3\zeta(2)/2$.
Restoring the factor $1/2$ at depth two and adding depth three,
the coefficient of $p^2/n^2$ in $Z_\sigma/(2F_n)$ is
\[
 \frac34\zeta(2)+\frac32\zeta(2)=\frac94\zeta(2).
\]
The preceding order is independent of the signature, so
$4\mathfrak b_D F_n$ leaves this coefficient unchanged.
Since $n=2D$, the coefficient of $p^2/D^2$ in the normalized
volume is $9\pi^2/96$.

%% file: fourth.tex
\subsection{The four-cycle at the next order}\label{sec:fourth32}

Write $b_\circ$ for the coefficient of the monomial $x_2$
in $P_2$. The cancellation at depth four removes the leading term
of the four-cycle trace. At the next order its derivative and
the terms with an additional pair have to be evaluated together.

\begin{lemma}\label{lem:four32}
For $\gamma=(1\,2\,3\,4)$ we have
$S_{\gamma,3}(n)=4\zeta(2)n^{-3}+O(n^{-4})$.
\end{lemma}

\begin{proof}
Since we need one order beyond the even-depth cancellation,
we include $q=3$ in \eqref{eq:evensum}. Formula~\eqref{eq:gg33}
for a four-cycle gives $4m_4(\xi)-1$ at
$\xi=\beta\alpha_{\mathcal A}\alpha'$. The first term counts
four-cycles with a choice of starting letter.
We first give the finite calculation of the tests, then evaluate
their multipliers. All integrations use the auxiliary convention
on components without a free end.

\smallskip
\noindent\emph{The tests.}
Write $C[w]$ for a specified rooted cycle of $\beta$ and $O[w]$
for a specified string of successive letters with no condition
on the successor of the last letter. All slots in a product
must be distinct. A dot denotes an ordinary letter. Each pair symbol
(such as $x,y,b$ or $a$) occurs twice in a fully written product
and specifies a pair of distinct slots,
with one difference for that pair. Thus $C[x]C[x.]$ selects a
fixed point and a rooted transposition and takes the difference
on the two marked slots. Write $C_s$ for a rooted cycle of $s$
ordinary letters and $D_s=C_s-1$. Products refer to joint
placements, including when a factor is repeated. Within an explicit
product the two occurrences of the same symbol always belong to the
same pair. In particular $C[x.]C[x.]$ has one pair. When a whole
product containing complete pairs is repeated, rename those pairs
in each copy. For example $C[xx]^2=C[xx]C[yy]$ has two pairs.
With $m=m_1(\beta)$ we have $C_1^2=\fall m2$ and
$D_1^2=\fall m2-2m+1$. At $m=1$ the latter is $-1$, whereas
the ordinary square of $m-1$ is zero.
Two open strings either lie on separate cycles with one gap each
or form a single cycle with two gaps. The gaps have arbitrary
nonnegative lengths. The slots distinguish the starting points.
After eliminating unnamed endpoints of open strings, the remaining
counts are finite linear combinations of the tests of
Lemma~\ref{letters}. One excludes intermediate visits
to the names along each string. Rooted cycles avoiding the
names are then counted by falling factorials. An open singleton
imposes no arrow constraint.

Write $\mathcal H(P;z)$ for the multiplier of a linear combination
$P$ of these tests, with all placements included as in \eqref{form}.
The letters $P,P^+$ below denote combinations of tests.
Their multipliers enter the expansion of $S_{\gamma,3}$.
All coefficients include the divisor $2^q q!$ for the unordered
pairs. At order $n^{-2}$ the tests sum to
\[
 P=D_4+2D_1^2D_2+4D_1 C[x]C[x.]
             +2C[x.x.]+2C[x]C[xy]C[y]+C[xyxy].
\]
Write $P^+$ for the same expression with two additional open
singletons $O[a]O[a]$ forming one further pair. At order $n^{-3}$
the sum is $6P+P^+/2+R_1+R_2+R_3+R_4$, where
\begin{align*}
 R_1={}&4D_1D_3+2D_2^2+4D_1C[x](C[x.]+C[x])+4C[x]C[x..]\\
       &+2C[x.x.]+4C[xx.]+2C[x.]C[x.]+4C[x]C[xy]C[y]+2C[xyxy],\\
 R_2={}&-4D_1(C[x]+C[x.])O[x]-4C[x]C[xy]O[y]-4C[x]C[y]O[xy],\\
 R_3={}&-8D_1O[x..x]-4C_2O[x.x]
           -4C[x](O[y.xy]+O[yx.y])\\
       &-4C[x.]O[yxy]+2O[x.x]O[y.y]+2O[yxy]O[bxb],\\
 R_4={}&-4O[xyxy]+4D_1O[xy]O[y.x]+4C[x]O[yb]O[bxy].
\end{align*}

The columns below separate the contributions by the number $q$
of prescribed pairs. The first line counts placements before
the constant subtraction. The last two count distinct tests
after collection.\footnote{The files \texttt{checks/volaudit2\_fourth.py}
and \texttt{checks/reviewer381/four\_tests.py} reproduce the rational coefficients.}
\[
\begin{array}{c|rrrr|r}
 q&0&1&2&3&\text{total}\\ \hline
 \text{initial placements}&10&66&338&1306&1720\\
 \text{nonzero tests at }n^{-2}&7&3&2&0&12\\
 \text{nonzero tests at }n^{-3}&10&22&14&4&50
\end{array}
\]

We derive the list by eliminating unnamed letters. Fix $q$ labelled
pairs with ordered ends. For a rooted four-cycle place any subset
of its four slots injectively among the $2q$ names. Partition
the remaining slots into pairs and singletons. Match each pair
internally and give each singleton a new, distinct mate. If there
are $k$ new edges, write the four arrows
$\alpha(u_i)\to u_{i+1}$ cyclically, using this partial matching.
They describe a partial injection for $\beta$. Give the resulting
count factor $p_{q+k}/(2^q q!)$. Subtract $p_q/(2^q q!)$ for the
constant character, keeping all names as isolated slots in that
subtraction.

For clarity, let $N(G)$ count injective placements of the graph
of arrows, with the names fixed. An isolated unnamed vertex contributes
$n-|V(G)|+1$ times the count after its removal. If an unnamed source
$i$ has arrow $i\to j$ and no predecessor, put $G'=G-i$. Then
\[
 N(G)=N(G')-\sum_{\substack{a\in V(G')\\a\ {\rm has\ no\ successor}}}
                        N(G'+\{a\to j\}).
\]
Indeed the only possible value at $i$ is the preimage of the
letter at $j$. The subtraction prohibits its coincidence with
an existing letter. Reverse the arrows for an unnamed sink.
This leaves cycles and open strings with named endpoints, including
isolated names. Record them in the notation above and expand
the matching probability as
\[
 p_m=n^{-m}\left(\sum_{i=0}^3
 \frac{h_i(1,3,\ldots,2m-1)}{n^i}+O_m(n^{-4})\right),
\]
where $h_i$ is the complete homogeneous symmetric polynomial
of degree $i$. In particular $h_1=m^2$. Each free path
contributing a factor $n$ uses an additional matching pair,
so the initial $n^{-m}$ absorbs all such factors.
At most four isolated letters can be removed, since
each new mate has an incident arrow and a free path uses at least
two vertices. Let $i_k$ be the number of involutions on $k$ letters, including
the identity. The number of initial placements and partial
matchings, before the constant subtraction, is
\[
 \sum_{l=0}^{\min(4,2q)}\binom4l\fall{2q}l i_{4-l},
 \qquad (i_0,i_1,i_2,i_3,i_4)=(1,1,2,4,10).
\]
To obtain the counts in the table, expand
each $D_s$, permute the factors, rename the pairs and rotate
closed words. Keep the initial letter of each open string and
the direction of every word. Equivalently, for each renaming
of the pairs take the least cyclic rotation of each closed word,
sort the factors and keep the least resulting list in a fixed
lexicographic order. Add rational coefficients at that key before
discarding zeros.
For instance, using all four ends of two prescribed pairs in
the four slots gives the two terms $2C[x]C[xy]C[y]+C[xyxy]$
in $P$. The three matchings give the two patterns with multiplicities
two and one. The same placements with a third, unused pair give
these terms in $P^+/2$.

\smallskip
\noindent\emph{The derivative and the additional pair.}
Put $H(z)=\mathcal H(P;z)$. By Proposition~\ref{prop:even},
$H(1)=0$. The coefficient to evaluate, by
\eqref{eq:refinetransfer32}, is
\[
 \tfrac12 H'(1)+\tfrac12\mathcal H(P^+;1)
                 +\sum_{i=1}^4\mathcal H(R_i;1).
\]
In evaluating $P$ take each matching $\tau$ of the four positions,
share its two pairs, and partially pair the cycles of $\gamma\tau$.
On an unpaired cycle of size $s$ and perimeter $t$ use the factor
$z^s\Psi_z(t)-1$. This is exact before taking the limit. Indeed
expanding the sharings as a sum of differences, a cycle without a
name can be omitted with sign $-1$. For a cycle carrying a name
the constant term $-1$ gives zero by toggling its pair. In this
argument a cycle weighted by the constant has a free opposite side,
so toggling preserves the component test. This gives precisely
the displayed $P$. For $P^+$ the same rule applies with the
extra difference, allowing a cycle to face a string containing
one or both extra names. Such a cycle cannot be omitted.

The cycle sizes are $(4)$ once and $(1,1,2)$ twice. For the derivative
just one cycle must be left over and its factor becomes $s+g_0(t)$.
For $P^+$, placements avoiding all these cycles give the regular
one-edge multiplier times $H(1)=0$. If the extra names occupy
two opposite sides of two different specified cycles, at least
one other cycle is left over, so the result again vanishes.
Suppose both names face the same specified cycle, of perimeter
$t$. The two gaps have total metric length at most $t$, but they
can contain arbitrarily many letters. A single gap has measure
$\Lambda_z=\delta_0+z\e^{-(1-z)y}\ud y$ by
Section~\ref{sec:odd32}. The two gaps together have measure
\[
 \Lambda_z*\Lambda_z
 =\delta_0+\sum_{l\ge1}(l+1)z^l\e^{-y}
      \frac{y^{l-1}}{(l-1)!}\ud y
 =\delta_0+z(2+zy)\e^{-(1-z)y}\ud y .
\]
Here $*$ denotes convolution on the nonnegative half-line.
The $l+1$ choices split the letters between the two gaps.
The two names contribute density $k(t)=\e^{-t/2}/2$ when shared
and $a(t)=t\e^{-t}$ when separate. For $0\le z\le1$ the two
convolutions are bounded by their values at one, namely
\[
 (\Lambda_1*\Lambda_1*k)(t)=t+k(t),\qquad
 (\Lambda_1*\Lambda_1*a)(t)=t .
\]
Indeed $(\Lambda_1*u)(t)=1$ for $u(t)=\e^{-t}$, and the first equality
follows by integrating $k$ against $\delta_0+(2+y)\ud y$.

These bounds justify evaluation at one. For names facing distinct
specified cycles, keep the common length as a single variable
whenever it is shared. Split each gap measure into its atom and
its density. A positive gap has density at most one and can be
eliminated in its perimeter equation. An empty gap leaves that
equation in place. Discard components without a free end first.
On each remaining slice the equations have full row rank, so one
can eliminate pivot variables using a nonzero integer minor.
The specified perimeters are at most twice the sum of the original
lengths. Since $g_0(t)\le1+t$, polynomial factors are integrable
against the product exponential density on this fixed slice.

Thus a remaining exterior cycle gives zero at one. If all other
cycles are paired internally, sharing the extra pair with both
gaps empty closes its component. This removes exactly the atom's
contribution $k(t)$ from the first convolution. The two surviving
densities now agree.

There remains one end facing the specified cycle and one in a
different row. There are two orders, cancelling the divisor two.
By the centred $K_z$ calculation of Section~\ref{sec:oneedge}
the length $a$ on the first side receives weight $(1-a)/2$
in the limit. The gap on this side contributes a unit atom and
Lebesgue measure. Thus the density at $t$ is
\[
 \tfrac12(1-t)\e^{-t}+\tfrac12\int_0^t(1-a)\e^{-a}\ud a
     =\tfrac12\e^{-t}.
\]
The centred functions are bounded by $C(1+a)$, so the same
domination applies. Combining with half the derivative gives
\[
 \tfrac12(s+g_0(t))+\tfrac12\e^{-t}g_0(t)
  =s/2+g_0(t)-t/2
\]
on the lone remaining cycle, since $(1-\e^{-t})g_0(t)=t$.
For $(1,1,2)$ only the pairing of the singletons permits positive
lengths. The resulting total is
\begin{align*}
 &\int_0^\infty \tfrac t4\e^{-t/2}(2+g_0(t)-t/2)\ud t
   +2\int_0^\infty u(t)^2g_0(t)(1+g_0(2t)-t)\ud t\\
 &\hspace{15mm}=\tfrac72\zeta(3)+2(\zeta(2)-1)+2J,\\
 J&=\int_0^\infty \frac{t^2\e^{-2t}(1+\e^{-2t})}
                             {(1-\e^{-t})(1-\e^{-2t})}\ud t
   =2\zeta(2)-\tfrac{15}4\zeta(3)+2 .
\end{align*}
Indeed, after removing $t^2$, the coefficient of $\e^{-mt}$ in
the last integrand is $m-1$ for even $m\ge2$ and $m-2$ for odd
$m\ge3$.

\smallskip
\noindent\emph{The terms with no more than one open end per edge.}
In the remaining calculations put
\[
 \mathcal I(\phi)=\int_0^\infty g_0(t)\phi(t)\ud t,\qquad
 c(t)=\tfrac12t^2u(t).
\]
Keep $a,k$ as above and use juxtaposition for pointwise products. In $R_1$ any cycle facing an unrestricted
side vanishes at one, by centring for $D_s$ and by toggling at
a named letter otherwise. Thus only pairs of cycles contribute.
The terms $4D_1D_3+2D_2^2$ give $\mathcal I(4uc+2a^2)$.
For $4C[x]C[x..]$ sharing would force two lengths to vanish,
giving $-4\mathcal I(uc)$. For $C[x.]C[x.]$ the shared density is
\[
 \int_0^t \e^{-x-2(t-x)}\ud x=u-u^2 .
\]
Consequently
\[
 \mathcal H(R_1;1)=2\mathcal I(u-u^2).
\]

In $R_2$ a single open string facing an unrestricted side gives
$K_z(t)$, apart from a bounded power of $z$, where $t$ is the
sum of the lengths of its prescribed letters. A difference in
one of its letters removes any constant, so we can use the
limit $(1-t)/2$ after subtracting $\E K_z(E)$. A difference in each of two letters
kills this affine function. The bounds following \eqref{eq:psiexp}
justify the limits against the remaining exponential densities.
Thus only a pairing of the two fixed cycles contributes. Indeed
if a fixed cycle faces an unrestricted side, its limit is zero
after centring or toggling. If the open string also faces an
unrestricted side, first remove the constant part of $K_z$ by
the difference on an incident edge. Otherwise its gap already
has bounded length for fixed letters.

For $D_1 C[x]O[x]$ the paired cycles fix the length at $t$,
giving density $u^2(1-t)/2$ including the open-string difference.
For $D_1 C[x.]O[x]$ the length runs from $0$ to $t$, giving
$u^2(t-t^2/2)/2$. For $C[x]C[xy]O[y]$ sharing $x$ precludes
positive lengths, leaving the negative of this second contribution.
The two differences in $C[x]C[y]O[xy]$ give zero. Hence
\[
 \mathcal H(R_2;1)=-2\mathcal I\big(u^2(1-t)\big).
\]

\smallskip
\noindent\emph{One internal pair in an open string.}
In $R_3$ a string $O[xx]$ gives the difference density $h=u-k$
at one, as in the quadratic pole calculation. An extra ordinary
letter convolves it with $u$. Put $d=u*h$, $e=u*d$.
The convergence in $L^2(g_0(t)\ud t)$ also holds after convolution,
since $g_0(t+s)\ll(1+s)g_0(t)$. A string facing an unrestricted
side gives zero by \eqref{eq:gap}. If two strings lie on the same
cycle, the two gaps give a factor $O((1-z)^{-2})$ in the exponential
term of \eqref{eq:psiexp}. Each internal pair contributes
\[
 (1+2v)^{-1}-(1+v)^{-2}=O(v^2),\qquad v=1-z.
\]
The error in \eqref{eq:psiexp} is summable over the two gaps and
tends to zero. Thus we need only pair the two strings or the
string and the fixed cycle on opposite sides.

The first two terms of $R_3$ give $\mathcal I(-8ue-4ad)$.
The next two strings opposite $C[x]$ cannot share $x$ with it,
so together they give $8\mathcal I(ue)$. In $C[x.]O[yxy]$,
separating $x$ gives density $ad$ and sharing it gives
\[
 \int_0^t \e^{-x}u(t-x)h(t-x)\ud x=(u*(uh))(t).
\]
For $O[x.x]O[y.y]$ we obtain $d^2$. In $O[yxy]O[bxb]$
the separate density $d^2$ cancels this term. The shared density
is $u*(h^2-k^2)$, since sharing both internal pairs at zero
gaps as well would close the component. This subtraction is made
before passing to the limit. The shared integrals converge by
the same weighted $L^2$ bound and Cauchy--Schwarz, integrating
the common exponential length last. It follows that
\begin{align*}
 \mathcal H(R_3;1)
 &=2\mathcal I\big(u*(h^2-k^2-2uh)\big)\\
 &=-2\mathcal I(u*u^2)=-2\mathcal I(u-u^2).
\end{align*}
This cancels $R_1$ exactly.

\smallskip
\noindent\emph{Two crossing pairs.}
For the single string $O[xyxy]$, fix the two slots of the $y$
pair. The difference in $x$ summed over its gap gives
\eqref{eq:gap} uniformly in the sum of the two fixed lengths.
The difference in $y$ therefore still gives $O(v)$.
For the last two terms write $S=C[x]$, $A=O[yb]$,
$B=O[bxy]$. If $S$ is present, the separate term of the
$x$ difference cancels the term with an ordinary singleton
and an ordinary middle letter in $B$. Thus $x$ is shared when
$S$ is present. The subtraction in $D_1$ omits $S$ entirely,
leaving the same exponential variable at the middle of $B$.

Suppose $S$ is paired with one of the two strings on a separate
cycle. Its metric gap length is bounded by the singleton length. The other
string faces an unrestricted side. Both differences in $y,b$
act on its $K_z$ factor, so the affine limit again gives zero.
More explicitly, keep the two lengths on the bounded side fixed
and integrate the separate copies at the unrestricted side
when the corresponding pair is not shared. The double difference
of $K_z$ tends to zero and is bounded by a polynomial in these
lengths. This bound is integrable also at gap zero by coarea.
In fact only $A$ can face $S$ in this case. If $B$ faces $S$,
alone or on the same cycle as $A$, the shared length $x$
already fills the opposite perimeter, precluding positivity.

In all other placements of $A,B$ the singleton contributes the
factor $z\Psi_z(x)-1$ after the subtraction. We check that
the integral on the two strings, after both differences, stays
bounded at $z=1$ with this factor removed. In separate rows the
differences can be centred in each $K_z$ factor, since a constant
in either factor is killed by toggling. On the same cycle the
two internal differences give $O(v^4)$ against the two-gap
factor $O(v^{-2})$ as before.

Finally suppose $A,B$ face each other. If exactly one gap
is zero, the fixed perimeter bounds the other gap, whose
summed density is at most one. If both gaps are zero, solve
the perimeter equation for $x$ with coefficient one. There
is no positive solution when both crossing pairs are shared.
Otherwise the remaining exponential densities integrate any
polynomial in the lengths, including the value of $x$ so obtained.
For two positive gaps, condition on $x$ and on the four slots of the two
crossing pairs before sharing. Write $X,Y$ for their two side
sums, including $x$ on the second side. Apart from a common
power of $z$ the integral is
\[
 \e^{v(X+Y)}\int_{\max(X,Y)}^\infty g_0(t)\e^{-2vt}\ud t .
\]
Replacing $g_0(t)$ by $t$ and the lower limit by zero leaves
$\e^{v(X+Y)}/(4v^2)$. The error is bounded by
$C(1+X+Y)^2\e^{v(X+Y)}$ since $g_0(t)-t$ is integrable.
In the main term, integrating the two differences in $y,b$
at fixed $x$ gives
\[
 \frac{\e^{vx}}{4v^2}
 \left(\frac1{1-2v}-\frac1{(1-v)^2}\right)^2=O(v^2\e^{vx}).
\]
The remaining bound, even multiplied by $1+x$,
is integrable against all the exponential densities for
$0<v<1/8$. Since $|z\Psi_z(x)-1|\ll v(1+x)$, we obtain
$\mathcal H(R_4;1)=0$.

The cancellation can now be read off from
\begin{align*}
 \tfrac12 H'(1)+\tfrac12\mathcal H(P^+;1)
    &=6\zeta(2)-4\zeta(3)+2,\\
 \mathcal H(R_2;1)&=-2\zeta(2)+4\zeta(3)-2.
\end{align*}
Their sum is $4\zeta(2)$.
The stated error follows from rationality, \eqref{eq:refinetransfer32}
and the finiteness of the test list.
\end{proof}

For the pure $x_2$ term only depths four through six need be
considered. At depth six the leading order cancels by
Proposition~\ref{prop:even}. At depth five the first negative
cofactor gives $-\chi^\theta(4,1)N_2$ by branching. The positive
cofactor gives a multiple of $pN_2$ only. Thus the mixed trace of
Section~\ref{sec:mixed32} and Lemma~\ref{lem:four32} each contribute
$4\zeta(2)N_2/n^3$ to the pure term. The coefficient at the preceding
order has vanished, so the normalization does not change their sum.
Since $N_2/n^3=x_2/(8D^2)$, this gives
\[
 b_\circ=\frac{4\zeta(2)+4\zeta(2)}8=\frac{\pi^2}6 .
\]

%% file: quartic.tex
\subsection{The identity at even depth}\label{sec:purequartic}

The highest weight part of $P_3$ fixes the coefficient of
$p^4x_1$ but leaves open a term proportional to $p^4$.
This term comes from the trace at the identity on four
positions. We calculate the trace for any fixed even number
of positions. The same calculation will give the highest
power of $p$ in $P_4$.

Use the joint placements of Section~\ref{sec:fourth32}.
Each copy of $C,U,V$ below uses its own pair.
Thus $V$ has one pair and $V^2$ has two. Put
\[
 C=C[xx],\quad U=O[xx],\quad V=O[a]O[a],\quad
 A=D_2+C,\quad B=D_1-U.
\]
The open string $W_0=O[..]$ counts two consecutive distinct
ordinary letters. It is an intermediate count. In isolation with
no names it is $n-m_1(\beta)$. We eliminate its endpoints before
applying \eqref{form}.

\begin{lemma}\label{lem:evenidentityextra}
Let $\gamma=\id\in\MN_{2r}$, with $r\ge1$ fixed. Put
\[
 Q_r=\tfrac12 A^rV+rA^{r-1}\big(B^2-2U+(r+1)A+C\big).
\]
In the joint count we may attach a variable $\omega$ to each prescribed
pair, so that the terms with $q$ such pairs carry $\omega^q$. Thus
$C,U,V$ each carry one $\omega$, while $C_1,C_2,W_0$ carry none.
The test error is understood coefficientwise in $\omega$ before
transfer. Only integer powers of $1/n$ occur after averaging,
since each fixed count is rational in $n$. Suppressing the markers,
the joint count for
$S_{\gamma,r+1}$ is
\begin{equation}\label{eq:evenidentityextra}
 (2r-1)!!\left(\frac{A^r}{n^r}+\frac{Q_r}{n^{r+1}}\right)
   +O_{\rm test}(n^{-r-2}).
\end{equation}
\end{lemma}
\begin{proof}
Put $\xi=\beta\alpha_{\mathcal A}\alpha'$.
By \eqref{eq:gg33} the character sum is
$(2r)![w^{2r}]\e^{-w}(1+w)^{m_1(\xi)}$.
Choosing fixed points gives the following joint count before
eliminating $W_0$,
\begin{equation}\label{eq:fixedstart}
 (2r)![w^{2r}]\e^{-w}\sum_{q=0}^{r+1}\sum_{l=0}^{2r}
 \frac{p_{q+l}}{q!\,l!}
 \left(\frac V2+wU+\frac{w^2}2 C\right)^q
 \left(wW_0+\frac{w^2}2 C_2\right)^l .
\end{equation}
Indeed, a prescribed pair accounts for zero, one or two selected
fixed points. With just one selected point the arrow of $\beta$
orders its endpoints. Otherwise there is a divisor two.
Each additional pair must account for at least one selected point.

Put $\epsilon=n^{-1/2}$ and $w=s/\epsilon$ for a formal variable $s$.
Use a linear functional $\mathcal L$ in an auxiliary variable $Y$
with
\[
 \mathcal L(Y^i)=\prod_{j=1}^i(1-(2j-1)\epsilon^2)^{-1}.
\]
Thus a factor $\epsilon^2Y$ per pair gives $p_i$ upon applying
$\mathcal L$. All series below are used coefficientwise in $s$.

\smallskip
\noindent\emph{Removing the ordinary open strings.}
Give each $W_0$ weight $x=\epsilon^2Yw=\epsilon sY$. For a placement of the other factors,
delete their letters from the directed graph of $\beta$.
Choosing the $W_0$'s amounts to choosing a matching of
nonloop arrows in the remaining paths and cycles. With
\[
 \lambda=\frac{1+\sqrt{1+4x}}2,\qquad \rho=\frac{1-\lambda}{\lambda},
\]
the matching polynomials on a path and a cycle of $l$ letters,
respectively, are
\[
 \lambda^l\frac{1-\rho^{l+1}}{1-\rho},\qquad
 \lambda^l(1+\rho^l).
\]
Indeed the path polynomial satisfies $\Pi_l=\Pi_{l-1}+x\Pi_{l-2}$ with
$\Pi_0=\Pi_1=1$. For cycles one includes the closing arrow separately.
At lengths one and two the cycle polynomials are $1$ and $1+2x$,
as a loop is forbidden and a transposition gives two arrows.
The unordered choice of arrows accounts for the factorial divisor
of the $W_0$'s.

The prescribed pairs and the additional pairs with two selections
have already used two letters each. On extracting a common
factor $\lambda^n$, each of these pairs contributes $\lambda^{-2}$.
Every free cycle of length $l$ can be selected for the correction
$\rho^l$. Collecting all such selections in joint placements
gives the factor
$\exp(\sum_{l\ge1}\rho^l C_l/l)$, since selecting a cycle chooses
no root. Each marked open string is followed by one gap of unused
letters up to the next marked string, possibly itself. This gap
contributes $(1-\rho^{l+1})/(1-\rho)$ for its length $l\ge0$.

The only open strings left are $U$ and the individual letters
of $V$.

Put $Y=1+\epsilon X$. The factor $1/(1-\rho)$ is included for
each gap. Each $U$ already costs one power of $\epsilon$ and
each $V$ costs two. Since $\rho=O(\epsilon)$, the only numerator
correction through order $\epsilon^2$ is a single $U$ with gap
zero and no other open string. It closes $U$ to $C$, adding
$-\rho C$ to the unrestricted count $U$. More generally each chosen gap
of length $l$ joins two specified string ends through $l$ ordinary
letters. Thus all discarded corrections at fixed $s$-degree and
fixed $\epsilon$-order are finite sums of joint tests.

\smallskip
\noindent\emph{The formal average.}
Let $T=C+C_2=1+A$. The generating function, including $\e^{-w}$,
is therefore, through order two in $\epsilon$,
\begin{align}
 \mathcal L\bigg[\e^{-s/\epsilon}\lambda^n
  \exp\bigg(&\frac{s^2Y}{2\lambda^2}T
   +\frac{\epsilon sY}{\lambda^2(1-\rho)}(U-\rho C)
   +\frac{\epsilon^2Y}{2\lambda^2(1-\rho)^2}V
   +\rho C_1+\frac{\rho^2}2 C_2\bigg)\bigg].
 \label{eq:evenidentitygen}
\end{align}
The common factor in \eqref{eq:evenidentitygen} is regular after
$Y=1+\epsilon X$, since
$-s/\epsilon+n\log\lambda=sX-3s^2/2+O(\epsilon)$.
Each prescribed pair with $i$ selections supplies
$s^i\epsilon^{2-i}$ times a regular factor. Hence a monomial
$s^a\epsilon^b$ with $q$ prescribed pairs satisfies $a+b\ge2q$.
It follows that $q>r+1$ cannot affect $[s^{2r}]$ through order
$\epsilon^2$. Additional pairs need no upper cutoff since each
supplies at least one power of $s$.

To justify termwise averaging, put $M(s)=\mathcal L(\e^{sX})$,
where $X=(Y-1)/\epsilon$. The moment recurrence gives
\[
 (1-\epsilon^2) M'-\epsilon M
    =2s(M+2\epsilon M'+\epsilon^2 M''),\qquad M(0)=1.
\]
Indeed apply
$\mathcal L(((1-\epsilon^2)Y-1)f(Y))
 =2\epsilon^2\mathcal L(Y^2 f'(Y))$
to $\exp(s(Y-1)/\epsilon)$.
Solving for $[s^{i+1}]M$ requires division only by
$(i+1)(1-(2i+1)\epsilon^2)$, a unit. In particular all moments
of $X$ are regular, so averaging respects the order of the error.
The same recurrence gives
\[
 M(s)=\e^{s^2}\left[
 1+\epsilon\left(s+\frac83s^3\right)
   +\epsilon^2\left(\frac{11}2s^2+\frac{38}3s^4+\frac{32}9s^6\right)
   +O(\epsilon^3)\right].
\]

For clarity, the exponent inside the average in
\eqref{eq:evenidentitygen} is
$sX+s^2(A/2-1)+\epsilon L_1+\epsilon^2L_2+O(\epsilon^3)$, where
\begin{align*}
 L_1&=\tfrac12s^2 X(A-5)+s^3(7/3-A)-s(B+1),\\
 L_2&=-\tfrac32s^2X^2+s^3 X(8-2A)+s^4(5A/2-25/4)\\
    &\quad-s X(B+1)+s^2(2B+2-U+C+C_2/2)+V/2 .
\end{align*}
Expand the exponential using $1+\epsilon L_1+
\epsilon^2(L_2+L_1^2/2)$. Replacing $X^i\e^{sX}$ by $M^{(i)}(s)$
for $i=0,1,2$ gives
\[
 \e^{As^2/2}
 \left[1-\epsilon sB
  +\epsilon^2\left(\frac V2+s^2(A+B^2/2+C/2-U)
                         +\frac{s^4}4 A^2\right)\right]
  +O_{\rm test}(\epsilon^3).
\]
Apply $(2r)!\epsilon^{2r}[s^{2r}]$.
For example the term $s^4A^2/4$ gives $r(r-1)A^r$
inside $Q_r$, and $s^2 A$ adds $2rA^r$.
The resulting coefficients involve only even powers of $\epsilon$,
since the original fixed-degree calculation is rational in $n$
after removing ordinary letters. Equivalently the formal average is
invariant under $(s,\epsilon,X)\mapsto(-s,-\epsilon,-X)$.
This proves \eqref{eq:evenidentityextra}.
\end{proof}

For four positions, \eqref{eq:evenidentityextra} becomes
\begin{equation}\label{eq:identityfour}
 \frac{3A^2}{n^2}
  +\frac{\frac32 A^2 V+6A(B^2-2U+3D_2+4C)}{n^3}
  +O_{\rm test}(n^{-4}).
\end{equation}
One can check \eqref{eq:identityfour} directly from
\eqref{eq:fixedstart}. Let $v,u,c,b,t$ count the factors
$V,U,C,C_2,W_0$. Put $q=v+u+c$ and $i=4-u-2c-2b-t$.
When $i\ge0$ the coefficient is
\[
 \frac{24(-1)^i p_{q+b+t}}{2^{v+c+b}v!u!c!b!t!i!}.
\]
There are $9,19,26,29$ choices for $q=0,1,2,3$ respectively.
For $q=3$, additional pairs must contribute $W_0$ with leading
count $n$ to reach order $n^{-3}$. Their exponential cancels
$\e^{-w}$ through degree four, leaving $3C^2V/2+6CU^2$ at
that order. These are the terms of \eqref{eq:identityfour} with
three prescribed pairs.

\subsection{The largest powers of the pole count}\label{sec:largepowers}

We now evaluate the multipliers in \eqref{eq:evenidentityextra}.
For the two coefficients below, only the depth-four calculation
requires the value of the integral with two gaps on the same side.

\begin{proposition}\label{lem:quarticpure}
We have
\[
 [p^4]P_3=-\frac{3\pi^4}{2048}x_1,\qquad
 [p^6]P_4=\frac{\pi^4}{18432}.
\]
For $j\ge5$ the degree of $P_j$ in $p$ is at most $2j-3$.
Consequently the remainder in \eqref{eq:allorders32} is
$O_m((1+p)^{2m-1}/D^{m+1})$ for fixed $m\ge4$.
\end{proposition}
\begin{proof}
Write $j=r+1$, $r\ge2$. By weight the only possible monomials
of pole degree $2r$ are $p^{2r}$ and $p^{2r}x_1$.
The latter occurs at $r=2$ with the coefficient given in
\eqref{eq:weightfive}. For $r\ge3$ it is excluded by
\eqref{eq:support}, since $2r>j+1$.
To compute the pure power, the only
possible depths are $2r,2r+1,2r+2$. At the last depth the leading
term cancels by Proposition~\ref{prop:even}. At depth $2r+1$ the
relevant terms of the signature character are
\[
 f^\theta\left(\binom p{2r+1}-\binom p{2r}\right)
\]
by branching. The leading trace at the identity vanishes as in
the proof of Proposition~\ref{lem:weight32}. At depth $2r$ the
signature coefficient is $f^\theta/(2r)!$. Thus only the identity
calculation of Lemma~\ref{lem:evenidentityextra} remains.
The order $n^{-r}$ already cancels, so the scalar prefactor
$4\mathfrak b_D F_n=1+O(n^{-1})$ has no effect at order $n^{-r-1}$.

\smallskip
\noindent\emph{Transpositions on separate rows.}
The factor $A=C_2+C-1$ represents a rooted transposition with
shared lengths minus the empty placement. When it faces an
unrestricted side, its multiplier is
\[
 d(z)=z^2\E\Psi_z(2E)-1.
\]
Since $d(1)=0$, both $d(z)^r$ and its first derivative vanish
at one for $r\ge2$. The derivative of $d$ itself is
\[
 d'(1)=2+\E g_0(2E)
      =2+2\sum_{l\ge0}(2l+1)^{-2}=2+\pi^2/4 .
\]
Take a product $X$ of the other tests,
using distinct names for each complete pair, and let $H_l(X;z)$ be the multiplier
with $l$ additional rooted transpositions, each shared and each
facing at least one slot of $X$. Put $H_0(X;z)=\mathcal H(X;z)$.
For $0<z<1$ we have
\[
 \mathcal H(A^k X;z)=\sum_{l=0}^k\binom kl d(z)^{k-l}H_l(X;z).
\]
Indeed, $C_2+C$ shares a rooted transposition. Two such transpositions facing each other would form a
closed component, so their auxiliary weight is zero. A transposition
facing no slot of $X$ forms its own row, with the subtraction
of the empty placement giving $d(z)$. The product on the left
is a finite linear combination of the tests in \eqref{form},
with all the prescribed differences retained. By
Proposition~\ref{mero} and induction on $k$, each $H_k(X;z)$
is regular at one. At $z=1$ only the term in which all $k$ transpositions
face slots of $X$ survives.
In particular $\mathcal H(A^r;z)=d(z)^r$. Thus the first
term of \eqref{eq:evenidentityextra} contributes nothing through
order $n^{-r-1}$ by \eqref{eq:refinetransfer32}.

\smallskip
\noindent\emph{Four positions.}
Use the notation $u,k,a,\mathcal I$ of Section~\ref{sec:fourth32}
and $h=u-k$. At one the density for $U$ on a specified side is
$h$, and that for two copies of $U$ on the same side is $h*h$ before removing closed components.
Indeed the ordered strings determine two independent gaps. The
limits against $g_0 k$ are absolutely summable before differencing
because $g_0(t)k(t)\ll\e^{-t/4}$. A factor $A$ facing an
unrestricted side cancels against its empty placement. Likewise $B$
gives zero when left alone, by $A_1(1)=1$ and \eqref{eq:gap}.
All grouped multipliers are regular at one by
Proposition~\ref{mero}. In $AB^2$ the placements with neither
or just one factor $B$ opposite the transposition give, respectively,
\[
 d(z)\mathcal H(B^2;z),\qquad
 2\bigl(\mathcal H(AB;z)-d(z)\mathcal H(B;z)\bigr)\mathcal H(B;z).
\]
Both tend to zero. Thus only two strings $U$ on the side opposite $A$
survive. When all lengths are shared and both gaps are zero,
the component is closed, so one subtracts $k*k$ on that side.
The analogous subtraction for a single string or for $C$ is $k$.
It follows that
\begin{align*}
 \mathcal H(AB^2;1)&=\mathcal I\big(k(h*h-k*k)\big),\\
 \mathcal H(AU;1)&=\mathcal I\big(k(h-k)\big),\\
 \mathcal H(A(3D_2+4C);1)&=-\mathcal I(ka).
\end{align*}
In the last line $D_2$ contributes the density $a$ opposite
the shared transposition, and $C$ contributes $-a$ after the
subtraction. Since $u*u=a$ and $u*k=2k-u$, these three lines
with coefficients $1,-2,1$ sum to zero. For instance,
$k*k$ here is the function $t\e^{-t/2}/4$, whereas
$k^2=\e^{-t}/4$.

For $A^2V$ each transposition must face one name of $V$.
For either assignment put
\[
 b(t)=g_0(t)k(t),\qquad G(x)=\int_x^\infty b(t)\ud t.
\]
Conditional on length $x$ at one name, summing its gap gives
$b(x)+G(x)$, by the unit atom and Lebesgue measure at one.
The previous exponential bound permits the limit for both names,
whether shared or separate. The difference is therefore
\[
 \operatorname{Var}\bigl(b(E)+G(E)\bigr)-\E b(E)^2,
\]
where the subtracted term excludes sharing at two zero gaps.
Since $G'=-b$, integration by parts gives
$\E[b(E)+G(E)]=G(0)$ and
$\E[2b(E)G(E)+G(E)^2]=G(0)^2$.
Thus this difference vanishes. By \eqref{eq:identityfour}
the pure $p^4$ term is zero.

\smallskip
\noindent\emph{Six or more positions.}
Each cycle or string in $X$ occupies only one side. Thus
$H_k(X;1)=0$ if $k$ exceeds the number of cycles and strings.
In $Q_r$ the factors $D_2,U,C$ occupy at most one side, and
$V,B^2$ at most two. Hence all terms vanish for $r\ge4$.
For $r=3$ only
$3A^2B^2$ can contribute. There are two assignments to the
two opposite sides, with no common pair names between them. Hence
\[
 \mathcal H(A^2B^2;1)=2\mathcal H(AB;1)^2,\qquad
 \mathcal H(AB;1)=\mathcal I(ku)-\mathcal I(k(h-k))
      =2\mathcal I(k^2)=\frac{\zeta(2)}2 .
\]
Here $h=u-k$ as above and
$\int_0^\infty g_0(t)\e^{-t}\ud t=\zeta(2)$.
By \eqref{eq:refinetransfer32} and $n=2D$,
\[
 [p^6]P_4=\frac{5!!\cdot 3\cdot \zeta(2)^2/2}{6!\,2^4}
          =\frac{\pi^4}{18432}.
\]
Finally, apply \eqref{eq:allorders32} through order $m+1$.
For $m\ge4$ the bound on $P_{m+1}$ gives the stated error,
since $(1+p)^3=o(D)$.
\end{proof}

%% file: correction.tex
\subsection{Identification of the second coefficient}

We first collect what follows from the matching calculation alone.
At the first order we found $P_1=-\pi^2/24$. Sections~\ref{sec:mixed32} and~\ref{sec:quadraticpole}
give the two highest powers of $p$ in $P_2$. The genus condition
in Proposition~\ref{prop:highest} excludes $p^2x_1$, so the
quadratic coefficient cannot depend on the zeros. It follows
from Proposition~\ref{lem:weight32} that
\begin{equation}\label{eq:poleonly}
 \frac{\Vol\mathcal C(\mu)}{M(\mu)}
 =1-\frac{\pi^2}{24D}-\frac{\pi^2(p^3-9p^2)}{96D^2}
     +O\left(\frac{1+p}{D^2}\right).
\end{equation}
Moreover the terms $x_3,x_1^3,x_1x_2$ have vanished. By
Section~\ref{sec:mixed32} and Lemma~\ref{lem:four32},
\begin{equation}\label{eq:independent32}
 P_2=G(p,x_1)-\frac{\pi^2}{12}(p-2)x_2
\end{equation}
for a polynomial $G$ independent of the signature. The factor
$p-2$ combines the two terms obtained at depths four and five.
In addition the coefficient of $px_1^2$ is known from
\eqref{eq:highest}. Thus the only undetermined terms in $G$ are
multiples of $1,x_1,x_1^2,p,px_1$.

\begin{proof}[Proof of Theorem~\ref{th:volume}]
We identify these five coefficients using the odd-stratum theorem of Zhang and Zhao
\cite[Theorem~1.1, (1.2)--(1.3)]{ZZ}. Both calculations count labelled singularities with the
anti-invariant period lattice and the same product $M$.
Their second coefficient is $\mathcal P(p,x_1,0)$
in the notation of \eqref{eq:Fsecond}. On odd strata they obtain
a remainder $O_B((1+p)^6/D^3)$ for $p\le B\log(D+1)$.

Put $Q(p,x)=G(p,x)-\mathcal P(p,x,0)$. By the preceding
calculation $Q(p,x)=Q_0(x)+pQ_1(x)$ with $\deg Q_0\le2$ and
$\deg Q_1\le1$. We need just three distinct values of $x$ for
$p=0$ and two for $p=1$.

For either $p$ and $0<x<2/3$, choose counts of simple and triple zeros within bounded distance of $Tx$ and
$T(2-3x)/5$ respectively as $T\to\infty$. Increase the first
count by at most three so that $N_1+3N_3-p$ is divisible by four.
We have $2D=3N_1+5N_3+p$, so $D/T\to1$, $g\to\infty$ and
$x_1\to x$. For large $T$ these signatures are realized by
Masur and Smillie \cite[p.~290]{MS93}.

Apply both expansions to the full labelled strata. Subtract the
common terms of orders one and $D^{-1}$, multiply by $D^2$,
and take the limit. Since $x_2=0$, this gives
$Q(p,x)=0$. Taking $x=1/6,1/3,1/2$ at $p=0$ first gives
$Q_0=0$. Taking $x=1/6,1/3$ at $p=1$ then gives $Q_1=0$.
Consequently
\eqref{eq:independent32} gives $P_2=\mathcal P(p,x_1,x_2)$.
The uniform remainder in \eqref{eq:mainvol} and the assertions
for markings and components follow from \eqref{eq:allorders32} with $m=2$.
\end{proof}

The highest weight calculation and the vanishing in
Proposition~\ref{lem:quarticpure} locate the first term beyond
Theorem~\ref{th:volume} that can grow as the fourth power of $p$.
Write $R(\mu)=\Vol\mathcal C(\mu)/M(\mu)$.

\begin{corollary}\label{cor:quartic}
In the range of Theorem~\ref{th:volume}, put
\[
 E(\mu)=R(\mu)-1+\frac{\pi^2}{24D}
                         -\frac{\mathcal P(p,x_1,x_2)}{D^2}.
\]
Then
\begin{equation}\label{eq:quartic}
 E(\mu)=-\frac{3\pi^4p^4 x_1}{2048 D^3}
                  +O\left(\frac{(1+p)^3}{D^3}\right).
\end{equation}
If $p\to\infty$, then $D^3 E(\mu)/p^4\to0$ if and only if
$x_1\to0$. On principal strata with $p\to\infty$ the limit is
$-\pi^4/1024$.
\end{corollary}
\begin{proof}
Apply \eqref{eq:allorders32} with $m=3$. By
Proposition~\ref{lem:quarticpure} all terms of $P_3$ other than
$-3\pi^4p^4 x_1/2048$ are $O((1+p)^3)$, and
$(1+p)^6/D^4=o((1+p)^3/D^3)$. This gives \eqref{eq:quartic}.
On principal strata $3x_1=2-p/D$. Both assertions follow by
dividing by $p^4/D^3$.
\end{proof}

Thus no smaller power of $1+p$ suffices in \eqref{eq:mainvol}
for all subpolynomial pole ranges. As a check, the principal
limit agrees with Zhang and Zhao \cite[(9.24)]{ZZ}.
Writing $m_j(p)$ for their coefficients of $g^{-j}$, the change
$g^{-1}=6/(D+6-2p)$ gives
$216[p^4]m_3+144[p^3]m_2=-\pi^4/1024$.
The shift of $x_1$ from $2/3$ in the second correction has
degree at most two in $p$ at order $D^{-3}$.

\subsection{Changes of the signature}\label{sec:ratio32}

The first comparison follows from \eqref{eq:poleonly}, but
even the numerical values of the coefficients there are
unnecessary. We may choose
$\QQ$ or $\NN$ independently for each signature. Throughout this section both signatures are in the range of
Theorem~\ref{th:volume}. Use primes for the parameters of $\nu$
and write $\Delta=D'-D$, $h=p'-p$.
In the comparisons below the implied constants may depend on the
fixed bounds for the changes under consideration, or on the
comparison constants when only $D'\asymp D$ is assumed.

\begin{corollary}\label{cor:adjacent}
If $D'\asymp D$, then $R(\nu)/R(\mu)=1+O(D^{-1})$.
If $\Delta$ and $h$ are bounded, then
\begin{equation}\label{eq:adjacent}
 \frac{R(\nu)}{R(\mu)}
    =1+O\left(\frac{(1+p)^2}{D^2}\right).
\end{equation}
\end{corollary}
\begin{proof}
By Proposition~\ref{lem:weight32}, $P_2$ has weight at most three,
so $P_2=a p^3+O((1+p)^2)$ with a universal constant $a$.
Here $x_s\le2/(s+2)$, and the coefficient of $p^3$ has weight
zero. Section~\ref{sec:oneedge} shows that $P_1$ is constant.
The error for $m=2$ in \eqref{eq:allorders32} is absorbed by
$O((1+p)^2/D^2)$ since $(1+p)^2=o(D)$. In particular
$R(\mu)=1+O(D^{-1})$, proving the first assertion. For the second,
the first-order terms differ by $O(D^{-2})$ and
\[
 \left|\frac{(p')^3}{(D')^2}-\frac{p^3}{D^2}\right|
 \ll\frac{(1+p)^2}{D^2}+\frac{(1+p)^3}{D^3}.
\]
Division by $R(\mu)$ proves \eqref{eq:adjacent} without any
assumption on the changes in the zero counts.
\end{proof}

For a local surgery we can keep the coefficient of $D^{-2}$.
Both $D$ and $D'$ are measured after forgetting regular points.
For instance, if two double zeros become regular points,
the full dimension drops by two but $\Delta=-4$.

\begin{corollary}\label{cor:ratio32}
Assume that $\Delta,h,N'_1-N_1,N'_2-N_2$ are bounded. Then
\begin{align*}
 \frac{R(\nu)}{R(\mu)}
 &=1+\frac{\pi^2\Delta/24
        +\mathcal P(p+h,x_1,x_2)-\mathcal P(p,x_1,x_2)}{D^2}
     +O\left(\frac{(1+p)^3}{D^3}\right).
\end{align*}
\end{corollary}
\begin{proof}
Use \eqref{eq:quartic} for both signatures. The two quartic
terms differ by $O((1+p)^3/D^3)$ since $h$ is bounded and
$x'_1-x_1=O(D^{-1})$. Replacing $x'_1,x'_2$ by $x_1,x_2$ in
the second correction costs $O((1+p)/D^3)$. Replacing $(D')^{-2}$
there by $D^{-2}$ costs $O((1+p)^3/D^3)$. The first correction
changes by $\pi^2\Delta/(24D^2)+O(D^{-3})$. Dividing the resulting
difference by $R(\mu)=1+O(D^{-1})$ preserves the stated error.
When $h=0$, the coefficient simplifies to $\pi^2\Delta/24$.
To obtain this case without the comparison with odd strata,
use \eqref{eq:allorders32} with $m=3$. In \eqref{eq:independent32}
the terms of $G$ depending on $x_1$ have pole degree at most
one, and the calculation of $[p^4]P_3$ is independent of $G$.
\end{proof}

There is a further cancellation when the pole count is preserved.
For the third correction to the ratio it suffices to know the
first two volume corrections, provided the first five zero counts
change by bounded amounts. We keep the dependence on the fifth
count explicit.

\begin{corollary}\label{cor:ratiosame}
Suppose $p'=p$ and write $\delta_s=N'_s-N_s$. Assume that
$\Delta$ and $\delta_1,\ldots,\delta_4$ are bounded.
Put $c=\pi^2/24$, $P=\mathcal P(p,x_1,x_2)$ and
$u_s=\delta_s-\Delta x_s$. With derivatives taken at
$(p,x_1,x_2)$, let
\[
 B=c^2\Delta-c\Delta^2-2\Delta P+
         u_1\partial_{x_1}\mathcal P+u_2\partial_{x_2}\mathcal P .
\]
Then
\begin{equation}\label{eq:ratiosame}
\begin{aligned}
 \frac{R(\nu)}{R(\mu)}
 &=1+\frac{c\Delta}{D^2}+\frac{B}{D^3}
   -\frac{49\pi^4\delta_5}{2880D^4}\\
 &\quad-\frac{3\pi^4p^4}{2048D^4}(\delta_1-4\Delta x_1)
   +O\left(\frac{(1+p)^3}{D^4}\right).
\end{aligned}
\end{equation}
In particular the error after the first three terms is
$O((1+p)^4/D^4)$ if and only if $\delta_5=O((1+p)^4)$.
\end{corollary}
\begin{proof}
Use \eqref{eq:allorders32} through order four. The coefficient of $x_5$
in \eqref{eq:weightfive} comes from the signature $(5,-1)$.
More explicitly, \eqref{eq:highest} gives
\[
 [x_5]P_3=-\frac{7\mathfrak a_4}{16}\Vol\QQ_2(5,-1)
 =-\frac{7\mathfrak a_4}{16}\frac{28\pi^4}{135}
 =-\frac{49\pi^4}{2880},
\]
using \cite[Appendix~A]{GouVol}. By weight and
Proposition~\ref{lem:quarticpure} we can thus write
\[
 P_3=-\frac{49\pi^4 x_5}{2880}-\frac{3\pi^4 p^4 x_1}{2048}+H,
\]
where $H$ involves only $p,x_1,\ldots,x_4$ and has degree
at most three in $p$. For $s\le4$ we have
$x'_s-x_s=u_s/(D+\Delta)$, so the terms from $H$ differ
by $O((1+p)^3/D^4)$. For the two explicit terms use
\begin{align*}
 \frac{N'_5}{(D')^4}-\frac{N_5}{D^4}
    &=\frac{\delta_5}{D^4}+O(D^{-4}),\\
 \frac{N'_1}{(D')^4}-\frac{N_1}{D^4}
    &=\frac{\delta_1-4\Delta x_1}{D^4}+O(D^{-5}).
\end{align*}
The different errors reflect that $\delta_5$ may be of order $D$.

In $P_4$ the terms involving $x_s$ with $s\ge5$ have pole
degree at most two. The remaining terms after division by the
fourth power of the dimension change by $O((1+p)^6/D^5)$.
These errors and the truncation error $O((1+p)^8/D^5)$ are
absorbed since $(1+p)^5=o(D)$.
The first two volume corrections contribute
$c\Delta/D^2+(B-c^2\Delta)/D^3+O((1+p)^3/D^4)$
to $R(\nu)-R(\mu)$ by Taylor expansion. Multiplication by
$1/R(\mu)=1+c/D+O((1+p)^3/D^2)$ supplies $c^2\Delta/D^3$
and preserves the stated error. The criterion follows since
the coefficient of $\delta_5$ is nonzero.
\end{proof}

The following example, suggested in a report on an earlier draft,
illustrates the role of $\delta_5$ in \eqref{eq:ratiosame}.
For $1\le m\le t$ put
\[
 \mu_t=(6^{2t}),\qquad
 \nu_{t,m}=(6^{2t-2m},5^m,7^m).
\]
Both signatures have $g=3t+1$ and $D=8t$. The first two coefficients
agree, and the third changes by exactly $-49\pi^4m/(2880D)$.
The fourth changes by $O(m/D)$, since each density changes by
at most $2m/D$. Expanding through order four and dividing gives,
uniformly in $m$,
\[
 D^4\left(\frac{R(\nu_{t,m})}{R(\mu_t)}-1\right)
 =-\frac{49\pi^4}{2880}m+O(m/D).
\]
Taking $m=t$ gives a difference of order $D^{-3}$. Holding $m$
fixed gives a difference of order $D^{-4}$, with a leading
coefficient that grows linearly in $m$.

Even when $\delta_5=0$, the fourth power of $1+p$ in the
three-term error cannot be reduced. In a principal stratum replace
four simple zeros by two double zeros. Then $\Delta=-2$ and
$\delta_1=-4$. As $p\to\infty$ in the allowed range, $x_1\to2/3$,
so the error multiplied by $D^4/p^4$ tends to $-\pi^4/512$.

\smallskip
\noindent\emph{Changes at higher orders.}
One can also see why the counts of triple and quadruple zeros
matter. We give the argument for any order. For $j\ge2$ put
\[
 L_j=\begin{cases}2j-1& j\text{ odd},\\2j-2& j\text{ even},\end{cases}
 \qquad
 R_{<j}(\mu)=1+\sum_{i=1}^{j-1}D^{-i}P_i(p,x_1,\ldots,x_{2i-1}).
\]
Fix $j\ge3$. Suppose $p'=p$ and $D/2\le D'\le2D$.
Write $w=1+p$ and $a=2j-L_j$. For $1\le s\le L_j$ put
\[
 e_s=2j-1-s,\qquad
 f_s=\begin{cases}
 e_s& e_s\le j+1\ \text{and}\ s\equiv j\pmod 2,\\
 e_s-1&\text{otherwise},
 \end{cases}
 \qquad b_j=2j-2-\mathbf1_{\{j\ge5\}} .
\]
The effect of changing the signature satisfies
\[
 D^{j+1}\left|\frac{R(\nu)}{R(\mu)}
              -\frac{R_{<j}(\nu)}{R_{<j}(\mu)}\right|
 \ll_j w^a+|\Delta|w^{b_j}+\sum_{s=1}^{L_j}|\delta_s|w^{f_s}.
\]
Thus for $j=3$ the five weights are $w^4,w^2,w^2,1,1$.
If $|\Delta|$ and the indicated $|\delta_s|$ are bounded by $B_*$,
the two ratios differ by $O_{j,B_*}(w^{b_j}/D^{j+1})$.

To see this, expand through order $j+1$. By \eqref{eq:support},
$P_j$ uses only densities through $x_{L_j}$. The only monomial
containing $x_s$ that can have pole degree $e_s$ is $p^{e_s}x_s$.
Its presence is exactly the first case in the definition of $f_s$.
Together with Proposition~\ref{lem:quarticpure} this gives, on
$0\le x_s\le2/(s+2)$,
\[
 |P_j|\ll_j w^{b_j},\qquad
 |\partial_{x_s}P_j|\ll_j w^{f_s},\qquad
 x'_s-x_s=\frac{\delta_s-\Delta x_s}{D'}.
\]
Since $f_s\le b_j$, the mean value theorem proves the bound
for the difference at order $j$, including the change in $D^{-j}$.
In $P_{j+1}$ a term containing a higher density has pole degree
at most $a$. All other terms at this order contribute at most
\[
 O_j\left(\frac{w^{2j}}D\left(|\Delta|+\sum_{s=1}^{L_j}|\delta_s|\right)\right)
\]
after multiplication by $D^{j+1}$. The scaled remainder in
\eqref{eq:allorders32} is $O_j(w^{2j+2}/D)$. These estimates
suffice since $w=D^{o(1)}$.

For the division put $A=R_{<j}$ and $T=R-A$. Then
\[
 \frac{R(\nu)}{R(\mu)}-\frac{A(\nu)}{A(\mu)}
 =\frac{T(\nu)-T(\mu)}{R(\mu)}
 -\frac{T(\mu)(A(\nu)-A(\mu))}{R(\mu)A(\mu)}.
\]
Since $P_1$ is constant, the same argument at the lower orders
gives $|A(\nu)-A(\mu)|\ll_j (|\Delta|+\sum_{s=1}^{L_j}|\delta_s|)/D^2$.
Also $T(\mu)\ll_j w^{b_j}/D^j$. This proves the estimate.

\smallskip
\noindent\emph{The first omitted count.}
The following example adapts a construction suggested in a report.
The term $w^a$ is needed even when $\Delta$ and all the listed
changes vanish. To test the powers of $w$ we take a pole bound
allowing $p=\lfloor\log h\rfloor$. Put $k=j+1$ and $s=L_j+1$.
Consider
\[
 \mu=(1^p,(2k)^{2h},-1^p),\qquad
 \nu=(1^p,s^h,(4k-s)^h,-1^p).
\]
Both have genus $kh+1$ and dimension $(2k+2)h+2p$.
All coefficients through order $j$ agree. At order $k$ the only
density that changes among those of weight at most $2k-1$ is
$x_s$. Its coefficient has leading term $c p^a$, where
$c=[p^a x_s]P_k<0$ by \eqref{eq:support}. Indeed $s+a=2k-1$
and $a$ is one for odd $j$ and two for even $j$. Thus
\[
 \frac{D^k}{p^a}\left(\frac{R(\nu)}{R(\mu)}-1\right)
 \longrightarrow\frac c{2k+2}.
\]

\smallskip
\noindent\emph{The individual weights.}
For $L_{j-1}<s\le L_j$ the power $f_s$ is also necessary.
The same argument works for all five indices when $j=3$.
Fix an integer $b\ge0$ and set
\begin{align*}
 \mu&=(1^{4bh+p},(2j)^{2h},-1^p),\\
 \nu&=(1^{4bh+p},s^h,(4j-s)^h,-1^p).
\end{align*}
The genus is $(j+b)h+1$ and $D=(2j+2+6b)h+2p$ on both sides.
Only $N_s$ changes among the counts through $L_j$.
By the division formula above,
\[
 \frac{D^{j+1}}{hp^{f_s}}
 \left(\frac{R(\nu)}{R(\mu)}-\frac{A(\nu)}{A(\mu)}\right)
 =\frac{D(P_j(\nu)-P_j(\mu))}{hp^{f_s}}+o(1).
\]
Here $P_j(\mu)$ denotes evaluation at the densities of $\mu$.
For $s\equiv j\bmod 2$ the limit is $[p^{e_s}x_s]P_j<0$.
In the other cases under consideration $s\ge2$ and $f_s=e_s-1$.
Only one unit of weight remains after $p^{f_s}x_s$, so the limit is
\[
 [p^{f_s}x_s]P_j+\frac{4b}{2j+2+6b}[p^{f_s}x_s x_1]P_j .
\]
The last coefficient is negative by \eqref{eq:support}.
Thus at most one value of $b$ gives zero.

%% file: deletion.tex
\section{Deleting a cylinder}\label{sec:geometry}

The boundary permutation records whether each end of a cylinder consists of a single saddle loop. The two families in Theorem~\ref{th:config} also impose conditions on the complement of the cylinder. Deleting the cylinder gives an exact expression for the contribution of these families in terms of volumes in the preceding genus.

Suppose that $\mu=\mu^*$. To obtain $\mu^{ij}$, choose two distinct
zeros of positive orders $d_i,d_j$ and reduce each order by two.
Write $\mu^i$ for the signature obtained by reducing a single order
$d_i\ge3$ by four. The second family in $\Cb$ requires $d_i\ge5$.
Write $c_{3,4}$ for the contribution of cylinders satisfying the
same conditions except that the common base has order three or four.
This contribution is disjoint from both $\Cb$ and the pockets.

For the dimension and volume comparisons take $g\ge6$, so the
residual genus is at least five. For either residual signature $\nu$
let $r_\nu$ count the new regular points. Keeping every label gives
\[
 \dim_{\CC}\QQ(\nu)=D-2,\qquad
 D_\nu:=\dim_{\CC}\QQ(\nu^*)=D-2-r_\nu,\qquad 0\le r_\nu\le2.
\]
For instance, reducing two double zeros gives $r_\nu=2$.
The radial integral for the residual diagram uses $D-2$. The error
in Theorem~\ref{th:volume} uses $D_\nu$. Put
\[
 A_D=(D-1)(D-2),\quad P_+=\{i:d_i>0\},\quad P_5=\{i:d_i\ge5\}.
\]

\begin{proposition}\label{prop:exact}
For $g\ge6$ the sums over all components with their labelled volumes
satisfy
\begin{align}
 \sum_{\mathcal C}\Cb(\mathcal C)\Vol\mathcal C
 &=\sum_{\substack{i<j\\i,j\in P_+}}\frac{2d_i d_j}{A_D}\Vol\QQ(\mu^{ij})\nonumber\\
 &\quad+\sum_{i\in P_5}
     \frac{(d_i-2)(d_i-1)}{A_D}\Vol\QQ(\mu^i),\label{eq:surg}\\
 \sum_{\mathcal C}c_{3,4}(\mathcal C)\Vol\mathcal C
 &=\sum_{i:\,d_i\in\{3,4\}}
     \frac{(d_i-2)(d_i-1)}{A_D}\Vol\QQ(\mu^i).\label{eq:lowtrace}
\end{align}
\end{proposition}

Each volume on the right is the volume of the whole residual stratum.
Summing over components allows us to count gluings without identifying
the component of the resulting surface. The coefficients agree with
the calculation leading to \cite[(6)--(7)]{AD} and, for $p\ge3$,
with the parallelogram and figure-eight surgeries of Rafi and Zorich
\cite[Propositions~6.4 and~6.1]{RZ}. Their Proposition~6.1 includes
bases of order at least three. Their Corollary~6.3 assumes order at
least five. The count below includes $p=0,1,2$ and strata with a
hyperelliptic component.

\subsection{A test for the two families}
\begin{samepage}A grid surface may have parallel saddle connections that cease to be parallel under deformation. We therefore specify the selection on every surface. A cylinder of circumference $w$ belongs to $\mathscr B$ if it satisfies the following three conditions.
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
 \item Each boundary circle consists of a single saddle loop traversed once. The loops are distinct. Their base points are either two distinct zeros of positive order, possibly of equal order, or a single zero of order at least five.
 \item The complement of the closed cylinder is connected and has nontrivial linear holonomy.
 \item Every parallel saddle connection other than the two loops has length strictly greater than $3w$.
\end{enumerate}
\end{samepage}
Define $\mathscr L$ by replacing the base point condition in (i)
with the requirement that the two loops have a common base of order
three or four. Conditions (ii) and (iii) remain in force.
All three conditions are invariant under the linear action and
scaling. In (iii) only ratios of parallel lengths occur. The threshold
three exceeds both the largest possible length ratio in a rigid
collection and the bound on the integer correction in
Lemma~\ref{lem:erase}.

\begin{lemma}\label{lem:selector}
On almost every surface for the stratum measure, the tests
$\mathscr B$ and $\mathscr L$ select precisely the cylinders defining
$\Cb$ and $c_{3,4}$, respectively. For every continuous
$f_*:[0,1]\to[0,1]$, Remark~\ref{rem:testing} applies to
\[
 b(S,Z)=\one_{\mathscr T}(S,Z)\,f_*(u_Z),\qquad
 \mathscr T\in\{\mathscr B,\mathscr L\}.
\]
\end{lemma}
\begin{proof}
To see measurability explicitly, use the boundary descriptions in
the proof of Proposition~\ref{prop:areaformula}. On each subdivision
the orders and the connectivity test are combinatorial. The linear
holonomy on a finite set of generators of the complement is given
by products of the signs of the side identifications. Condition
(iii) excludes a countable union of Borel events, one for each
other saddle connection, by testing the determinant of its vector
with the circumference vector and comparing their lengths. Thus
both weighted transforms are Borel, including on periodic surfaces.

\emph{Generic parallelism.}
In a countable atlas of period coordinates consider all integral
relative classes on the orientation cover with nonzero period
functionals. They include all lifts of saddle connections. For each
pair the determinant of their holonomy vectors is a real homogeneous
polynomial. Unless it vanishes identically, its zero set is null,
also on the fixed-area slice by radial disintegration. If it vanishes
identically, the two nonzero complex-linear functionals are real
multiples of one another. Otherwise they would either have a nonreal
constant ratio or map the period space onto $\CC^2$. Off the union
of the exceptional sets every parallel collection is therefore rigid.
By Masur and Zorich \cite[Proposition~1, p.~5]{MZ} it is homologous in
the sense of the orientation cover and the possible length ratios
are $1,2$ and $1/2$.

\emph{The complement.}
On such a surface, (iii) says exactly that the two loops form the
entire maximal collection. By (ii), cutting along them gives one
cylinder and one quadratic piece. At distinct base points the
quadratic piece has two boundary components, each consisting of
one saddle loop. Removing the angle $\pi$ used by the cylinder
leaves angles $(d_i+1)\pi$ and $(d_j+1)\pi$ on the quadratic side. At a common base the
two cylinder corners each occupy angle $\pi$. Each intervening
sector has angle a positive multiple of $\pi$, so the two angles
are $(a_1+1)\pi,(a_2+1)\pi$ with $a_1+a_2=d_i-2$. The boundary
passes from the first loop to the second across one sector and
returns across the other. Thus both loops lie on one boundary
component. These are the graphs of local types $-2.2$ and $-2.1$,
respectively, in \cite[Figure~5 and Appendix~A]{RZ}. Conversely a
maximal configuration of either type satisfies the corresponding
test, since every parallel saddle connection would belong to the
collection.

\emph{Stability of the tests.}
Fix a cylinder on a generic surface. Nearby surfaces may be
nongeneric. Each saddle connection persists under small deformations.
Choose small sectors about its two endpoint germs and cover the
intervening compact segment by a chain of regular flat discs. In a
common development the straight segment between the perturbed
endpoints still passes through these discs in order and meets the
endpoints in the chosen sectors.

In a given cylinder direction on the generic surface, all saddle connections remain parallel because their period ratios are fixed. Their cyclic order and the angles between them persist, since these angles are integer multiples of $\pi$. Cut along the entire graph of these saddle connections, keeping the side of each edge that borders the cylinder. The same component of the cut surface is still an annulus without interior singularities, with straight boundary and angle $\pi$ on the annular side at each corner. Its double is a flat torus, on which the two seams are disjoint closed geodesics. Thus the annulus is a flat cylinder. It is maximal because both boundaries contain singularities. Its area and circumference vary continuously. Gluing back the other cuts preserves the topology and linear holonomy of its complement. This proves stability of (i) and (ii), including their
failure. The sign of each gluing is locally constant.

For (iii), follow the cylinder direction continuously and consider the finitely many outgoing germs in that direction at the singularities. A germ that starts a saddle connection retains its first segment and endpoint by rigidity. For any other germ, the ray is regular on each compact subinterval away from its origin. Under a sufficiently small deformation the ray still avoids singularities up to distance $3w$, with the circumference measured on the deformed surface. Indeed, we can follow the original ray up to length $4w$, first in its initial sector and then in regular charts. If both ends are single loops, rigidity excludes any other parallel connection of length exactly $3w$ on the generic surface. Thus (iii) is stable as well.

For any finite collection, the continued cylinders remain distinct. Parallel cylinders occupy distinct annuli of the cut surface, even if they share boundary edges. Distinct directions stay distinct by continuity. The contributions of this finite collection vary continuously for both $b$ and $1-b$. Each of the two transforms on a nearby surface dominates the corresponding finite sum. Taking the supremum over finite collections on the original surface gives the two lower semicontinuity assertions.
\end{proof}

\subsection{The deleted diagram and its lattice}

Residual diagrams retain the labels of the reduced zeros.
In particular a vertex of order zero has two germs and contributes
a rotation factor of two. We use \eqref{eq:raw} with the full
dimension, as justified in Section~\ref{sec:diag}.

The boundary word at $u$ has length one precisely when
$\sigma\alpha(u)=u$, or equivalently when $\alpha$ pairs $u$ with
its immediate predecessor $v$ in the vertex cycle. Under either
test a selected row uses two disjoint consecutive pairs
$v_1,u_1$ and $v_2,u_2$. The two singleton cycles $u_1,u_2$ are
paired to form the row. Delete these four letters from $\sigma$,
their two edges from $\alpha$, and the row from the cylinder pairing.
We denote the remaining data by primes. Figure~\ref{fig:delete} shows
how the vertex cycles change. The remaining letters keep their names,
so the residual vertex permutation is fixed once the positions of the
pairs are fixed.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \cx/\rad/\n/\a in {0/.75/3/30,2.8/.75/4/45,7.7/1.03/7/38.57}{
  \begin{scope}[shift={(\cx,0)}]
   \draw[ink!65] (0,0) circle (\rad);
   \foreach \i in {1,...,\n} {
    \fill[ink] ({\a+360*\i/\n}:\rad) circle(1.9pt);
   }
   \draw[accent,line width=2.1pt] (\a:\rad) arc[start angle=\a,delta angle={360/\n},radius=\rad];
   \foreach \i in {0,1} \fill[accent] ({\a+360*\i/\n}:\rad) circle(2.4pt);
   \ifnum\n=7
    \draw[accent,line width=2.1pt] ({\a+1080/7}:\rad) arc[start angle={\a+1080/7},delta angle={360/7},radius=\rad];
    \foreach \i in {3,4} \fill[accent] ({\a+360*\i/7}:\rad) circle(2.4pt);
   \fi
   \draw[link,-{Stealth[length=4pt]},line width=.8pt] (-32:\rad) arc[start angle=-32,end angle=-5,radius=\rad];
  \end{scope}
 }
 \node[accent] at (150:1.11) {$u_1$};
 \node[accent] at (30:1.11) {$v_1$};
 \node[accent] at ($(2.8,0)+(135:1.10)$) {$u_2$};
 \node[accent] at ($(2.8,0)+(45:1.10)$) {$v_2$};
 \foreach \ang/\lab in {38.57/v_1,90/u_1,192.86/v_2,244.28/u_2}{
   \node[accent] at ($(7.7,0)+(\ang:1.39)$) {$\lab$};
 }
 \draw[ink!30] (5,-1.35)--(5,1.35);
 \node at (1.4,-1.88) {$(1,2)\longmapsto(-1,0)$};
 \node at (7.7,-1.88) {$5\longmapsto1$};
\end{tikzpicture}\par\smallskip
\parbox{.91\linewidth}{\small\refstepcounter{figure}\label{fig:delete}\textbf{Figure \thefigure.} Arrows give the cyclic order of the germs at a zero. Erase the two highlighted pairs. At two distinct zeros of orders one and two there are $3\cdot4=12$ choices. At one zero of order five there are $7\cdot4/2=14$, since the two pairs are unordered.}
\end{minipage}
\end{center}

Erasing $v_1,v_2$ from the other words of $\beta$ gives the cycles
of $\beta'=\sigma'\alpha'$. Indeed $\beta(v_a)=\sigma(u_a)$, so
following $\beta$ through $v_a$ skips the deleted pair in the cycle
of $\sigma$. This also works when one pair immediately follows the
other. A word could disappear only if it consisted of a single
$v_a$, requiring valency two, or of $v_1,v_2$ alone, requiring a
common vertex of valency four. Both tests exclude these cases.
In particular, the common vertices of valency five and six retain
one and two letters, respectively. The surviving words correspond
bijectively to the residual words and retain their pairing.

The row graph of the complement in (ii) is $G'$. Indeed, the remaining cylinders meet across the undeleted edges, and paths can avoid the vertices. A closed walk in $G'$ can be realized by joining the corresponding edge interiors through the open cylinders. Conversely, any loop in the regular part of the complement can be moved off the vertices and made transverse to the edges. Its linear holonomy is the product of the changes of sign along the resulting walk. Lemma~\ref{lem:index} therefore identifies (ii) with connectedness of $G'$ and full row rank of $A'$.

It remains to compare the marked trace with the volume integral of the residual diagram. The bound in (iii) allows us to translate the remaining lengths into the positive cone of that diagram.

\begin{lemma}\label{lem:erase}
Fix two disjoint consecutive pairs at the bases allowed by
$\mathscr B$ or $\mathscr L$. Deletion gives a bijection between
diagrams admitting a metric for which the indicated row passes
the corresponding test and admissible residual diagrams. For each
admissible residual diagram $\DD'$, the marked limits with and
without the restriction (iii) are both equal, before division by
rotations, to
\begin{equation}\label{eq:erase}
 \zeta(2)\,I(\DD').
\end{equation}
\end{lemma}
\begin{proof}
Let $t$ be the perimeter of the distinguished cylinder and $x'$ the vector of remaining lengths. Each deleted edge has length $t$. The other perimeter equations read
\[
 A'x'=-t r,\qquad r=s_1\mathbf e_{j_1}+s_2\mathbf e_{j_2},\qquad s_a\in\{1,-1\},
\]
where $j_a,s_a$ specify the row and side containing the predecessor $v_a$.

Under (ii) there is an integral vector $z$ satisfying $A'z=-r$ and $\|z\|_\infty\le2$. To construct it, change row signs so that the columns of a spanning tree are differences, as in Lemma~\ref{lem:index}, and apply the same changes to $-r$. If the two target signs are opposite, a signed path in the tree gives the solution. If the signs agree, full rank provides a column with two like signs. Choose its coefficient to be one or minus one to match the target signs. The remaining vector is a sum of two differences, each realized by a tree path. No tree edge occurs more than twice. This construction also covers coincident endpoints and loops.

On a surface given by a horizontal diagram, (iii) requires $x'_e>3t$ for every remaining edge. Hence $x'-tz$ is a strictly positive solution of $A'y=0$. Conversely, in an admissible residual diagram, any $y>0$ with $A'y=0$ gives lengths $x'=y+tz$ satisfying (iii) for all sufficiently small positive $t$. The reconstructed graph is connected. Its matrix has full row rank, since the residual rows are independent on the residual columns and the new equation involves only the two added lengths. This proves admissibility. Taking $t=1$ and using $z$ together with two unit lengths gives an integral solution, without a positivity requirement. Hence the width step of the new row is one. The reconstruction is unique at the prescribed positions because $\sigma$ is fixed and the surviving words retain their pairing.

For the marked trace, solve $x_1-x_2=0$ and $x_1=t$ for the two
added coordinates. The absolute Jacobian is one. The substitution
$x'=y+tz$ leaves an integral over $\ker A'$ with coarea divisor
$\sqrt{\det(A'A'^t)}$. The restricted and unrestricted domains
are given respectively by
\[
 y_e>t(3-z_e)\quad\text{and}\quad y_e>-tz_e
 \qquad\text{for every remaining edge }e.
\]
For $0<t<1$ both require $y_e>-2$, so the sum of the negative
parts is bounded by $2D$. On either domain the integrand is bounded
by $C_{\DD}(1+\|y\|_1)^K\e^{-\|y\|_1}$. Since the residual kernel
contains a strictly positive vector, its coordinate walls have
measure zero. Both indicators tend almost everywhere to the
indicator of the residual positive cone. There the integrand tends
to $\e^{-\sum_e y_e}\prod_j g_0(w_j'(y))$. Dominated convergence
therefore gives the same integral for both traces.

At each fixed positive integral width $r_0$ the same substitution
translates the lattice by $r_0z$. The residual kernel contains a
positive vector, so no coordinate vanishes identically on it. The
moving walls $y_e=sr_0(3-z_e)$ therefore have negligible limiting
grid mass in the scaled variables. The $O_{\DD}(r_0^{-2})$ bound
for the unrestricted summand in the proof of
Proposition~\ref{prop:areaformula} also bounds the restricted one.
Both incidence matrices have image of index two. Since the width step is one, the only
remaining factor is $\zeta(2)$, as claimed in \eqref{eq:erase}.
\end{proof}

We record how the restriction enters the area formula. Write
$I_i^{\mathscr T}$, $\mathscr T=\mathscr B,\mathscr L$, for the
trace obtained by inserting
$\one_{\{x'_e>3t\ {\rm for\ all\ remaining\ edges}\}}$ in
\eqref{eq:mark} \emph{before} the right limit. Set it to zero if the
diagram is inadmissible or if its boundary or complement fails
the test $\mathscr T$. The proof of
Lemma~\ref{lem:erase} gives zero if the residual positive cone is
empty and $\zeta(2)I(\DD')$ otherwise. In particular,
$0\le I_i^{\mathscr B}+I_i^{\mathscr L}\le I_i$ since the tests are
disjoint. By Lemma~\ref{lem:selector}
and Remark~\ref{rem:testing}, the selected and complementary
counts both converge. Subtracting the count for $\mathscr B$ from
\eqref{eq:areaformula} gives
\begin{equation}\label{eq:tracedifference}
 \frac{1}{M(\mu)}\sum_{\mathcal C}
 \bigl(\cA(\mathcal C)-\Cb(\mathcal C)\bigr)\Vol\mathcal C
 =\frac{3\mathfrak b_D}{\pi^2}\E_\alpha\sum_\varpi\sum_i (I_i-I_i^{\mathscr B}).
\end{equation}
The sum on the left is over all components.

A small example explains why the positivity test is needed.
In $\QQ_2(5,-1)$ take
\[
 \sigma=(1\,2\,3\,4\,5\,6\,7)(8),\qquad
 \alpha=(1\,2)(3\,4)(5\,7)(6\,8).
\]
Pair $(1\,3\,5)$ with $(6\,8\,7)$
and $(2)$ with $(4)$. In the order of edges just given,
\[
 A=\begin{pmatrix}1&1&0&-2\\1&-1&0&0\end{pmatrix},\qquad
 x=(t,t,c,t),\qquad (w_1,w_2)=(c+2t,t).
\]
The second cylinder satisfies (i) and (ii). Deleting it leaves
the matrix $(0,-2)$, of full row rank, yet its kernel contains
no strictly positive vector. The fourth edge has length $t$,
so (iii) fails. We have $q_2=1$, and the Jacobian divisor two
cancels the lattice index. Consequently
\[
 I_2=\zeta(2)\lim_{t\downarrow0}\e^{-t}
     \int_0^\infty f(c+2t)\ud c=\zeta(2)^2,
 \qquad I_2^{\mathscr B}=0 .
\]

The obstruction persists in every genus $g\ge2$. Put $m=2g-4$,
add $m$ pairs $(u_j\,v_j)$ to the matching and use the boundary
permutation
\[
 \beta=(1\,3\,5\,u_1\ldots u_m)(6\,8\,7\,v_1\ldots v_m)(2)(4)
\]
with the same pairing of words. In $\sigma=\beta\alpha$ the steps
$5\to6$ and $7\to1$ of the old cycle each acquire $m$ intervening
letters, alternating between the $u$'s and $v$'s. Since $m$ is even,
the endpoints stay the same. The letter $8$ remains fixed, giving
$\QQ_g(4g-3,-1)$. Each new edge has zero column and an independent
length $z_j>0$. Thus
\[
 I_2=\zeta(2)\int_{\R_{>0}^{m+1}} f\Big(c+\sum_j z_j\Big)
                  \ud c\,\ud z
     =\zeta(2)(m+1)\zeta(m+2),\qquad I_2^{\mathscr B}=0 .
\]
Indeed the simplex density at sum $s$ is $s^m/m!$, while the
fourth edge is still forced to vanish after deletion. For large
$g$ we have $t_0=0$ throughout \eqref{eq:rangeH}. Nevertheless
\eqref{eq:disc} fails for the letters $U$ in the first word, since
$N(U,U)=0$ and $|U|/n\to1/2$. This is why we will use the
discrepancy condition in comparing the two traces.

\begin{proof}[Proof of Proposition~\ref{prop:exact}]
Apply Lemma~\ref{lem:selector} with $f_*=1$ and unfold by \eqref{eq:unfold}. By Remark~\ref{rem:testing}, the selected arithmetic numerator converges to the geometric numerator with the same normalization as for the full area constant. For fixed positions of the two pairs, \eqref{eq:erase} and the residual volume formula \eqref{eq:raw} give a contribution of
\[
 \frac3{\pi^2}\zeta(2)\frac{\mathfrak a_{D-2}}{\mathfrak a_D}
 \frac{\prod_l\kappa'_l}{\prod_l\kappa_l}
 =\frac2{A_D}\frac{\prod_l\kappa'_l}{\prod_l\kappa_l}
\]
times the labelled residual volume. Here $\mathfrak a_{D-2}/\mathfrak a_D=4/A_D$ and $3\zeta(2)/\pi^2=1/2$.
Both sides use sums over matchings before taking expectations.
The ratio of the rotation group orders converts one sum to the other.
In particular we keep the label of a reduced zero, even if its new
order coincides with another entry.

For $i<j$ there are $\kappa_i\kappa_j$ choices of the pairs.
Multiplying by the preceding factor gives $2d_i d_j/A_D$. At a
single zero the first consecutive pair rules out three possible
starting positions for the second. Forgetting their order leaves
$\kappa_i(\kappa_i-3)/2$ choices. The singleton letters and their
predecessors recover the unordered pair uniquely. A split with
equal complementary gaps has only $\kappa_i/2$ placements, in
agreement with the half weight in \cite[Remark~6.2]{RZ}. There is
no further automorphism factor since we count letters before dividing
by rotations.

As $\kappa'_i=\kappa_i-4$, the coefficient is
$(d_i-1)(d_i-2)/A_D$ for every $d_i\ge3$. Orders three and four
give five and nine choices, respectively. The residual vertex is
a labelled pole in the first case and a labelled regular point in
the second. Summing separately for the two tests gives
\eqref{eq:surg} and \eqref{eq:lowtrace}.
\end{proof}

\subsection{Pockets}\label{sec:pockets}

There is a second deletion in which the genus stays the same. One
end of the cylinder is folded onto a segment joining two distinct
simple poles. Each interior point of the segment occurs twice
on the boundary circle. The opposite end is a single saddle loop
at a zero of positive order. We require the complement of the
closed cylinder to be connected with nontrivial linear holonomy
and the segment and loop to form a maximal collection of homologous
saddle connections. Write $c_{\mathrm{poc}}$ for the area constant
of these pockets, counting each cylinder once.

The pocket on the sphere occurs in the calculation of Athreya,
Eskin and Zorich \cite[Theorem~4.5]{AEZsphere}. For arbitrary
genus the coefficient below agrees with Rafi and Zorich
\cite[Proposition~7.1 and Corollary~7.3]{RZ} in their range of
parameters. Their Proposition~7.1 assumes at least five simple
poles. We give the count in our normalization, including the
cases of two, three and four poles in large genus. The proof will
also identify the individual summands that we can remove from
\eqref{eq:tracedifference}.

For $p\ge2$ and $i\in P_+$ let $\nu_i$ be obtained by removing
two specified simple poles and replacing $d_i$ by $d_i-2$.
The volume is independent of the chosen pair of labels. We keep
the label at $i$, including when $d_i=1$ or $2$. The full
dimension is $D-2$, and forgetting a new regular point decreases
it by one more when $d_i=2$.

\begin{proposition}\label{prop:pocket}
For $g\ge6$, without regular markings and with
$p\ge2$,
\begin{equation}\label{eq:pocketsum}
 \sum_{\mathcal C} c_{\mathrm{poc}}(\mathcal C)\Vol\mathcal C
 =\frac{p(p-1)}{4A_D}\sum_{i\in P_+}d_i\Vol\QQ(\nu_i).
\end{equation}
For $p<2$ the pocket contribution is zero.
\end{proposition}

\begin{proof}
Use the two boundary conditions just described in place of (i)
and keep (ii) and (iii), exempting the segment and loop in (iii).
Call the resulting test $\mathscr P$. It is Borel by the boundary
description in Lemma~\ref{lem:selector}. On a generic surface
the segment has length $w/2$ and the loop has length $w$, where
$w$ is the circumference. Any further parallel saddle connection
would be homologous to them and have length at most $2w$.
Thus the test detects exactly the pockets almost everywhere.
In the deformation argument of Lemma~\ref{lem:selector} the two
occurrences of the segment persist on the same boundary circle.
The test of the complement and the control of the other rays
up to length $3w$ are unchanged. Consequently
Remark~\ref{rem:testing} applies to the indicator of $\mathscr P$.

On a grid surface a pair of pole letters matched to each other
forms a two-letter word, since $\sigma$ fixes both. The opposite
word is a singleton $u$ matched to its predecessor $v$ at $i$.
Erase the two pole letters, the consecutive pair $v,u$ and this
row. The word containing $v$ survives because $\kappa_i\ge3$.
As in Lemma~\ref{lem:erase}, the surviving words are in bijection
with the residual words, and (ii) is equivalent to connectedness
and full row rank of the residual diagram. The data are recovered
uniquely at the fixed positions.

Write $x$ for the length of the segment and $y$ for the length
of the loop. At width $t$ the equations are
\[
 2x=y=t,\qquad A'x'=-t r,
\]
where $r$ is a signed unit vector for the side containing $v$.
Under (ii) the path construction of Lemma~\ref{lem:erase}, with
two identical targets, gives an integer solution of $A'z_0=-2r$
with $\|z_0\|_\infty\le2$. Put $z=z_0/2$. If (iii) holds,
$x'-tz$ is strictly positive in $\ker A'$. Conversely, given any
strictly positive $a\in\ker A'$, the lengths $x'=a+tz$ satisfy
(iii) for small $t>0$. The graph obtained by insertion is connected
through the edge of length $y$, and the new equation has a pivot
in the column of $x$. Thus admissible residual diagrams correspond
precisely to diagrams supporting this test at the prescribed positions.

Write $h$ for the distinguished row. Integral lengths require even
width, and at width two the correction $z_0$ is integral. Hence
$q_h=2$. The equations $2x-y=0$, $y=t$ have absolute determinant
two in $x,y$. In the coordinates $x'=a+tz$, the unrestricted
trace uses $a_e>-tz_e$ and the restricted trace uses
$a_e>t(3-z_e)$. On either domain for $0<t<1$ the negative parts
of $a_e$ are at most one. The integrand is bounded by
$C_{\DD}(1+\|a\|_1)^K\e^{-\|a\|_1}$, and the coordinate walls
are null in $\ker A'$ because it contains a strictly positive
vector. Both limits therefore give the same residual integral.
At fixed even integral width the substitution translates the
lattice by an integral vector. The moving walls have zero limiting
grid mass and the unrestricted summable width bound applies, as
in Lemma~\ref{lem:erase}. We have proved, whenever the residual
diagram is admissible,
\begin{equation}\label{eq:pockettrace}
 I_h^{\mathscr P}=I_h
 =\frac{\zeta(2)}{q_h}\,\frac12 I(\DD')
 =\frac{\zeta(2)}4 I(\DD').
\end{equation}
Here $I_h^{\mathscr P}$ denotes the limit restricted by the test.
It is zero when the diagram does not support the test. In
particular
$I_h^{\mathscr B}+I_h^{\mathscr L}+I_h^{\mathscr P}\le I_h$
for every row, since the three boundary conditions are disjoint.

For each unordered pair of poles we have $\kappa_i$ choices of
the consecutive pair at $i$. The rotation groups at the poles
are trivial. By \eqref{eq:unfold} and \eqref{eq:raw}, the factor
multiplying the labelled residual volume per pair of poles is
\[
 \kappa_i\,\frac3{\pi^2}\,\frac{\zeta(2)}4\,
 \frac{\mathfrak a_{D-2}}{\mathfrak a_D}\,
 \frac{d_i}{\kappa_i}
 =\frac{d_i}{2A_D}.
\]
Summation proves \eqref{eq:pocketsum}.
\end{proof}

The positivity condition matters for a folded end as well.
In $\QQ_1(3,-1^3)$ take
\[
 \sigma=(0)(1)(2)(3\,4\,5\,6\,7),\qquad
 \alpha=(0\,1)(2\,3)(4\,7)(5\,6).
\]
Pair $(0\,1)$ with $(6)$ and $(2\,4\,3)$ with $(5\,7)$.
At first width $t$ the lengths in matching order are
$(t/2,t/2,c,t)$, with $c>0$. The residual diagram is connected
and its matrix $(2,0)$ has full row rank, but its kernel has no
strictly positive vector. The second edge has length $t/2$, so
the test fails. In the full diagram $q_1=2$, and the two
equations together with the width constraint have Jacobian
divisor four. Hence
\[
 I_1=\frac{\zeta(2)}4\lim_{t\downarrow0}\e^{-t}
 \int_0^\infty f(c+t)\ud c=\frac{\zeta(2)^2}4,
 \qquad I_1^{\mathscr P}=0 .
\]

\subsection{Two further contributions to the trace}\label{sec:addtraces}

The first correction to the area constant involves two further
parts of the sum in \eqref{eq:areaformula}. We compute them directly
on diagrams. This avoids the need to define a selector on arbitrary
surfaces for each part separately.
In both cases a row $h$ pairs a word of two distinct edges with a
singleton at a positive zero $j$. Write $u$ for the length of that
loop. The two edges belong to one of the following diagrams.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item At a double zero $i$ take
$\sigma=(1\,2\,3\,4)$ and $\alpha=(1\,2)(3\,4)$, up to cyclic
renaming. The words are $(1\,3),(2),(4)$. Pair the singletons
with each other in a row $b$. The two loops have lengths $x,z$,
so the equations are $x=z$, $x+z=u$. We take the traces of
\emph{both} $b$ and $h$.
\item At two simple zeros $i<i'$ take
$\sigma=(1\,2\,3)(4\,5\,6)$ and
$\alpha=(1\,4)(2\,6)(3\,5)$, up to cyclic renaming at each vertex.
In matching order let the lengths be $x,y,z$. Of the three words
$(1\,5),(2\,4),(3\,6)$ choose $(1\,5)$ for $h$, renaming if needed.
Pair the other two in a row $b$. The equations are
$x+y=z+y$, $x+z=u$. We take only the trace of $h$.
\end{enumerate}
\begin{center}
\begin{minipage}{.95\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \a/\w in {0/2.25,6.5/3.65}{
  \begin{scope}[shift={(\a,0)}]
   \fill[link!5] (0,0) rectangle (4.5,.94);
   \draw[ink,dashed] (0,0)--(0,.94) (4.5,0)--(4.5,.94);
   \draw[ink,thick] (0,0)--node[below]{$u$}(4.5,0);
   \draw[accent,line width=1pt] (0,.94)--node[above]{$x$}(2.25,.94);
   \draw[link,line width=1pt] (2.25,.94)--node[above]{$z$}(4.5,.94);
   \foreach \x in {0,4.5}{
    \fill[ink] (\x,0) circle(1.5pt);
    \fill[ink] (\x,.94) circle(1.5pt);
   }
   \fill[ink] (2.25,.94) circle(1.5pt);
   \node at (2.25,.47) {$h$};
   \begin{scope}[shift={({(4.5-\w)/2},2.03)}]
    \fill[ink!4] (0,0) rectangle (\w,.94);
    \draw[ink,dashed] (0,0)--(0,.94) (\w,0)--(\w,.94);
    \draw[accent,line width=1pt] (0,.94)--node[above]{$x$}(2.25,.94);
    \draw[link,line width=1pt] (0,0)--node[below]{$z$}(2.25,0);
    \ifdim\w pt>3pt
      \draw[ink,thick] (2.25,.94)--node[above]{$y$}(\w,.94);
      \draw[ink,thick] (2.25,0)--node[below]{$y$}(\w,0);
    \fi
    \foreach \x in {0,2.25,\w}{
     \fill[ink] (\x,0) circle(1.5pt);
     \fill[ink] (\x,.94) circle(1.5pt);
    }
    \node at ({\w/2},.47) {$b$};
   \end{scope}
  \end{scope}
 }
 \draw[ink!35] (5.5,-.29)--(5.5,3.28);
\end{tikzpicture}\par\smallskip
\raggedright\small\refstepcounter{figure}\label{fig:tworows}%
\textbf{Figure \thefigure.}
The two rows at a double zero (left) and at two simple zeros
(right). Equal letters indicate occurrences of the same edge.
The other occurrence of $u$ lies in a surviving row. In both
diagrams $x=z=u/2$. On the right the shared length $y$ can vary
independently.
\end{minipage}
\end{center}

Figure~\ref{fig:tworows} shows the two pairs of rows.
The first pattern has a thin and a thick cylinder, as in
\cite[proof of Proposition~8.6, Figure~7]{RZ}. In the second, gluing the two occurrences of
$y$ on opposite rims of $b$ gives a torus cut along a slit of length
$x=z$. The row $h$ is the thick cylinder of the torus configuration
in \cite[Figure~11]{Gou} when all zeros are simple. We use these
descriptions only to identify the diagrams. 

Let $S$ consist of $i$ in the first case and $i,i'$ in the second.
The base $j$ is outside $S$. Erase the vertices in $S$, the consecutive
pair at $j$ giving the singleton, and the two rows. The predecessor
at $j$ belongs to a word which survives, since $\kappa_j\ge3$.
The residual signature $\nu(S,j)$ has genus $g-1$, loses the entries
in $S$, and replaces $d_j$ by $d_j-2$ with its label retained. Its
full dimension is $D-2-|S|$. The dimension used in the unmarked
estimate is $D-2-|S|-\one_{d_j=2}$ and can be as small as $D-5$.
We take the indicated traces only if
the residual diagram $\DD'$ is admissible, including the existence
of a strictly positive solution.

For each row $a$ let $I_a^{(4)}$ and $I_a^{(3,3)}$ be its full trace
when taken in the respective pattern, and zero otherwise.
An indicated row $h$ determines the endpoints of its two distinct
edges, hence the set $S$ and the other row. An indicated row $b$
in (i) determines the double zero and the word $(1\,3)$, hence
also $h$. Thus there is no multiplicity for a given marked row.
A common base of order two is excluded from $\mathscr B,\mathscr L$,
and the two letters at the folded end of $\mathscr P$ belong to
the same edge. Consequently
\begin{equation}\label{eq:tracedisjoint}
 I_a^{\mathscr B}+I_a^{\mathscr L}+I_a^{\mathscr P}
     +I_a^{(4)}+I_a^{(3,3)}\le I_a .
\end{equation}

Write $A_{D,l}=\fall{D-1}{l}$, so $A_{D,2}=A_D$. For
$\rho\in\{(4),(3,3)\}$ denote the two numerators by
\[
 T_\rho=\frac{3}{\pi^2\mathfrak a_D\prod_l\kappa_l}
          \sum_{\alpha,\varpi}\sum_a I_a^\rho .
\]
Here $\rho$ records valencies, whereas $d_j$ is the order at
the exterior base.
\begin{proposition}\label{prop:addtraces}
For $g\ge6$ and $\mu=\mu^*$ we have
\begin{align}
 T_{(4)}
 &=\frac5{2A_{D,3}}\sum_{i:\,d_i=2}
       \sum_{j\in P_+\setminus\{i\}}d_j\Vol\QQ(\nu(\{i\},j)),
       \label{eq:doubletrace}\\
 T_{(3,3)}
 &=\frac{\pi^2}{3A_{D,4}}\sum_{\substack{i<i'\\d_i=d_{i'}=1}}
       \sum_{j\in P_+\setminus\{i,i'\}}d_j\Vol\QQ(\nu(\{i,i'\},j)).
       \label{eq:torustrace}
\end{align}
\end{proposition}
\begin{proof}
Fix the positions of the inserted edges. The remaining equations
are $A'x'=-u r$, where $r$ is the signed unit vector for the
predecessor at $j$. As for pockets, choose an integral $v$ with
$A'v=-2r$ and $\|v\|_\infty\le2$. In both patterns set
\[
 x=z=u/2,\qquad x'=a+(u/2)v,\qquad a\in\ker A'.
\]
In (ii) the variable $y>0$ is free. Any strictly positive $a$ gives
positive lengths for sufficiently small $u>0$. The new graph is
connected through the loop at $j$, and the two new equations are
independent on the new columns. This proves admissibility. Erasure
and insertion are inverse at the given positions since the word
containing the predecessor survives. Setting $u=2$, $a=0$ and,
in (ii), $y=1$, gives an integral kernel vector. Thus $q_b=1$ in
(i) and $q_h=2$ in both patterns.

In the columns $x,z,u$ the two equations are $x-z=0$, $x+z-u=0$.
Adjoining the width equation gives absolute determinant one for
$x=t$ in (i) and two for $u=t$ in either case. The translation of
$x'$ leaves the coarea factor for $A'$ unchanged. In the right
limit the conditions $a_e>-(u/2)v_e$ tend almost everywhere on
$\ker A'$ to strict positivity, since that kernel contains a
strictly positive vector. For $u<1$ all negative parts are at
most one. The integrand is bounded by a fixed polynomial in
$\|a\|_1$ times $\e^{-\|a\|_1}$, with an additional factor
$(1+y)\e^{-y}$ up to a constant in (ii). Dominated convergence
therefore gives the residual integral. In (i) the other new row has
limiting weight one. In (ii) the remaining factor integrates to
$\int_0^\infty \e^{-y}g_0(y)\ud y=\zeta(2)$. Including the width
steps in \eqref{eq:mark} gives
\[
 \begin{array}{c|cc}
 & I_b/I(\DD') & I_h/I(\DD')\\ \hline
 \text{(i)} & \zeta(2)&\zeta(2)/4\\
 \text{(ii)}&0&\zeta(2)^2/4 .
 \end{array}
\]
Indeed, in (ii) the variation
$(\delta x,\delta y,\delta z,\delta u,\delta x')=(1,-1,1,2,v)$
fixes the width of $b$ but changes an incident length, so
Lemma~\ref{lem:widthtest} gives the zero entry.

There are two matchings at the double zero in (i), obtained by
rotating either adjacent pairing. The opposite pairing would give a
single word. In (ii) the matching between the two triples must reverse
cyclic order, since an order-preserving matching gives a six-cycle.
There are three choices of reverse matching and each allows any of
the three two-letter words for $h$.
There are $\kappa_j$ positions at $j$ in each case. Including the
ratio of rotation orders in \eqref{eq:raw}, these counts give
\[
 2\kappa_j\frac{d_j}{4\kappa_j}=\frac{d_j}2,\qquad
 9\kappa_j\frac{d_j}{9\kappa_j}=d_j.
\]
The pair $i<i'$ is unordered. The two traces in (i) already count
the two choices of cylinder. Multiplying the row sums in the table
by these factors, by $3/\pi^2$ and by
$\mathfrak a_{D-2-|S|}/\mathfrak a_D$ (respectively $8/A_{D,3}$ and
$16/A_{D,4}$) proves both identities.
\end{proof}

%% file: threepoles.tex
\subsection{A simple zero and three poles}\label{sec:threepoles}

One further diagram determines the cubic dependence on the pole
count in the next area term. It is useful to keep this diagram
separate from the two in Figure~\ref{fig:tworows}. Its distinguished
cylinder has a single loop at each end, but deleting that cylinder
alone disconnects the diagram.

Choose a simple zero $i$ and three poles. Label their germs locally
so that $\sigma=(1\,2\,3)(4)(5)(6)$ and take
$\alpha=(1\,2)(3\,4)(5\,6)$ on these letters. Give the three edges
lengths $x,z,u$, respectively. The words are
\[
 (2),\quad (1\,3\,4),\quad (5\,6),
 \qquad\text{of perimeters}\qquad x,\quad x+2z,\quad 2u .
\]
A row $b$ pairs the last two words. A row $h$ pairs $(2)$ with a
singleton of length $y$ at a positive zero $j\ne i$. Thus
\[
 x=y,\qquad x+2z=2u .
\]
\begin{center}
\begin{minipage}{.94\linewidth}
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
 \fill[ink!4] (0,0) rectangle (5.6,1.05);
 \fill[link!6] (8,0) rectangle (10.4,1.05);
 \draw[ink,dashed] (0,0)--(0,1.05) (5.6,0)--(5.6,1.05)
                       (8,0)--(8,1.05) (10.4,0)--(10.4,1.05);
 \draw[link,thick] (0,1.05)--node[above]{$u$}(2.8,1.05)
                --node[above]{$u$}(5.6,1.05);
 \draw[accent,line width=1.1pt] (0,0)--node[below]{$x$}(2.4,0)
          (8,1.05)--node[above]{$x$}(10.4,1.05);
 \draw[ink,thick] (2.4,0)--node[below]{$z$}(4,0)--node[below]{$z$}(5.6,0)
         (8,0)--node[below]{$y$}(10.4,0);
 \foreach \t in {0,2.8,5.6} \fill[link] (\t,1.05) circle(1.9pt);
 \fill[link] (4,0) circle(1.9pt);
 \foreach \t in {0,2.4,5.6} \fill[accent] (\t,0) circle(1.9pt);
 \foreach \t in {8,10.4}{
    \fill[accent] (\t,1.05) circle(1.9pt);
    \fill[ink] (\t,0) circle(1.9pt);
 }
 \node at (2.8,.53) {$b$};
 \node at (9.2,.53) {$h$};
\end{tikzpicture}\par\smallskip
\raggedright\small\refstepcounter{figure}\label{fig:threepoles}%
\textbf{Figure \thefigure.}
Identify the vertical sides of each rectangle and glue the two
edges labelled $x$. Folding the upper rim of $b$ in half
gives the edge $u$ joining two poles. The third pole is between the occurrences
of $z$. The other occurrence of $y$ lies in a surviving row.
\end{minipage}
\end{center}
In Figure~\ref{fig:threepoles} the marked row is $h$.
Erase both rows, the simple zero, the three poles and the
consecutive pair at $j$. If $v,w$ are the consecutive letters
at $j$ with $w$ the singleton, then $\beta(v)=\sigma(w)\ne v$
since $\kappa_j\ge3$. Thus the word containing $v$ survives. Write $\lambda_{ij}$ for the
signature obtained by removing $i$ and the three specified poles
and lowering $d_j$ by two, retaining the label at $j$. Its genus
is $g$ and its full dimension is $D-4$. Its volume is independent
of the chosen pole labels.

Take the trace of $h$ only, and only when this erasure leaves an
admissible diagram. Denote the trace so selected by
$I_h^{(3,1,1,1)}$, with value zero in all other cases.
A choice of the end at $i$ determines its predecessor and the
remaining germ of the triple. Its partner determines the first
pole. The mate of the word $(1\,3\,4)$ then recovers the pair
of poles on the folded side. There is no second choice of the
end at $i$. Indeed, if both ends had this form, their triples
would be distinct and their two rows of type $b$ would be
distinct, since each such row has just one three-letter word.
Their pole sets would be disjoint by the matching. Erasing either
pattern would leave the other row of type $b$ isolated, contrary
to connectedness of the residual diagram, which also contains
other edges for $g\ge6$.

Erasing only $h$ and its two loops leaves $b$ isolated from the
nonempty remainder. Hence $\mathscr B$ fails condition (ii).
The two bases are distinct, which excludes $\mathscr L$ and
the singleton pair at a double zero. The other tests in
\eqref{eq:tracedisjoint} require a two-letter word. We may
therefore add $I_h^{(3,1,1,1)}$ to the left of that inequality. We write
$T_{(3,1,1,1)}$ for its numerator with the same normalization
as in Proposition~\ref{prop:addtraces}.

\begin{proposition}\label{prop:threepoles}
For $g\ge6$ and $\mu=\mu^*$ the numerator of this trace is
\begin{equation}\label{eq:threepoles}
 T_{(3,1,1,1)}
 =\frac{\pi^2}{2A_{D,4}}\binom p3
   \sum_{i:\,d_i=1}\ 
   \sum_{j\in P_+\setminus\{i\}}d_j\Vol\QQ(\lambda_{ij}),
\end{equation}
with value zero for $p<3$.
\end{proposition}
\begin{proof}
Fix the positions of the inserted edges. As in the proof of
Proposition~\ref{prop:addtraces}, at width $t$ the remaining
lengths $x'$ satisfy $A'x'=-tr$ for a signed unit vector $r$.
Take an integral vector $v$ with $A'v=-2r$. Then
\[
 x=y=t,\qquad u=z+t/2,\qquad x'=a+(t/2)v,\qquad a\in\ker A'.
\]
Any $z>0$ and $a>0$ give positive lengths for small positive $t$.
The edge of length $x$ joins the two new rows and that of length
$y$ attaches them to the residual diagram. The two new equations
are independent on the new columns. Thus insertion gives an
admissible diagram and is inverse to erasure at these positions.

Integral lengths require $t$ even. Taking $t=2$, $z=1$, $a=0$
gives an integral kernel vector, so $q_h=2$. The absolute
determinant of the two equations and the width constraint in
$x,y,u$ is two. After translation on the residual kernel, the
factor from the remaining new variable at $t=0$ integrates to
\[
 \int_0^\infty \e^{-2z}g_0(2z)\ud z=\frac{\zeta(2)}2 .
\]
For $0<t<1$ this part is bounded by $C(1+z)\e^{-2z}$.
On the residual kernel the same integrable majorant and null
coordinate walls as in Proposition~\ref{prop:addtraces} justify
the limit. Including the step and the determinant gives
\[
 I_h=\frac{\zeta(2)}2\cdot\frac12\cdot
      \frac{\zeta(2)}2 I(\DD')=\frac{\zeta(2)^2}{8}I(\DD').
\]

Per unordered set of three poles there are three choices for the
pole paired to the triple, three choices for its partner and
$\kappa_j$ choices of the exterior singleton. All other positions
are forced. The rotation ratio is $d_j/(3\kappa_j)$. Thus the
multiplier of the residual volume for fixed $i,j$ and pole set is
\[
 9\kappa_j\,\frac{d_j}{3\kappa_j}\,
 \frac3{\pi^2}\frac{16}{A_{D,4}}\,
 \frac{\zeta(2)^2}{8}
 =\frac{\pi^2d_j}{2A_{D,4}} .
\]
This proves \eqref{eq:threepoles}.
\end{proof}

We now identify the geometric contribution of the marked row $h$.
Let $\mathscr S_3$ select a cylinder of circumference $t$ if each
boundary is a single saddle loop traversed once, the loops are based
at distinct positive zeros $i,j$ with $d_i=1$, and the complement
of the closed cylinder has two components, both with nontrivial
linear holonomy on their regular loci. In the metric completion the side at $i$ must have
genus zero and exactly three simple poles as its only interior
singularities. Require also that every other saddle connection
parallel to the loops have length greater than $3t$. Write
$c_{\mathrm{sep},3}$ for the area constant of these cylinders.
The genera distinguish the two sides even when $d_j=1$.

\begin{corollary}\label{cor:threepoles}
For $g\ge6$ and $\mu=\mu^*$, summing over all components with
their labelled volumes gives
\[
 \sum_{\mathcal C} c_{\mathrm{sep},3}(\mathcal C)\Vol\mathcal C
 = T_{(3,1,1,1)} .
\]
\end{corollary}
\begin{proof}
The test is invariant under scaling and the linear action.
In the cut surface of Lemma~\ref{lem:selector}, record the genus,
interior singularities and holonomy signs on generators of the
regular locus of each complementary component. These are Borel
data. After regluing all cuts other than the two boundary loops
they are locally constant in the deformations of that proof.
On a generic surface any further parallel saddle connection has
length at most $2t$ by rigidity. Thus the length test on such a surface
says that the two loops form the entire parallel collection. An extra parallel connection persists
if present. If absent, continuation of the outgoing germs excludes
new ones of length at most $3t$, even along nongeneric approaches.
Taking the supremum over finite collections of cylinders proves
lower semicontinuity for both transforms as in
Lemma~\ref{lem:selector}. Hence Remark~\ref{rem:testing} applies
to $\one_{\mathscr S_3}$.

On a horizontal grid the loop at $i$ uses two of its three germs.
The remaining germ on that side must pair with one of the three
pole germs, and the other two pair together. This forces the two
remaining words on that side to form row $b$ of
Figure~\ref{fig:threepoles}. Conversely, that row gives a connected
side with one boundary circle. Including the boundary, its graph
has four vertices and three edges. Attaching the annulus leaves
Euler characteristic one, so the side has genus zero. A loop around
a pole gives nontrivial holonomy. Only the occurrence of $y$ is
removed from the surviving exterior words. The incidences and
gluing signs of all exterior edges are unchanged. Thus walks across
the surviving edges identify connectedness and nontrivial holonomy
with connectedness of $G'$ and full row rank of $A'$, as before
Lemma~\ref{lem:erase}.

For $A'x'=-tr$, the tree construction of Lemma~\ref{lem:erase}
with the same target twice gives an integral $v$ with $A'v=-2r$
and $\|v\|_\infty\le2$. In the coordinates of
Proposition~\ref{prop:threepoles} the length condition becomes
\[
 z>3t,\qquad a_e>t(3-v_e/2)\quad\text{for every exterior edge }e,
\]
since $u=z+t/2$. Thus $a$ is strictly positive in $\ker A'$.
Conversely, any such $a$ and any $z>0$ meet the restrictions for
all sufficiently small $t>0$.

If the local pattern, connectivity or rank test fails, no metric
passes the selection. If these tests hold but the residual cone
has no strictly positive point, the inequalities just proved
likewise exclude every metric. In each case the selected trace and
$I_h^{(3,1,1,1)}$ both vanish.

Assume now that the residual diagram is admissible. The restricted
and unrestricted integrals have the same limit by the majorant in
Proposition~\ref{prop:threepoles}. At fixed even integer width
$r_0$, before imposing positivity the free variables $(z,a)$
range over $\Z\times(\ker A'\cap\Z^{D-4})$, since $r_0/2$
and $(r_0/2)v$ are integral. After scaling, $t=sr_0$ and the
indicators agree off shrinking neighbourhoods of $z=0$ and
$a_e=0$. These walls are proper by residual admissibility.
The cell and tail estimates of Proposition~\ref{prop:areaformula}
give the same limit for both inner sums, namely
\[
 J_h=I(\DD')\int_0^\infty \e^{-2z}g_0(2z)\ud z
     =\tfrac12\zeta(2)I(\DD').
\]
The summable bound $O_{\DD}(r_0^{-2})$ permits summation over
even widths. This gives $\zeta(2)J_h/4=I_h^{(3,1,1,1)}$.
Unfolding by \eqref{eq:unfold} proves the identity.
\end{proof}

The positivity test cannot be dropped. Let $m=2g-1$ and take
a residual row $(u_1\,\ldots\,u_m)$, $(v_1\,\ldots\,v_m\,a\,b)$.
Pair $u_i$ with $v_i$ and $a$ with $b$. The vertex permutation
has a cycle of length $2m+1$ and fixes $b$. The matrix has only
one nonzero entry, $-2$ on $ab$. Insert Figure~\ref{fig:threepoles}
with the other occurrence of $y$ immediately before $u_1$.
The signature is $(4g-1,1,-1^4)$. The graph is connected and
the equations independent. At width $t>0$ the length of $ab$
is $t/2$, so the test always fails.

We can compute the unrestricted trace in this example. Let $s$
be the sum of the $m$ lengths of the edges $u_i v_i$. The widths
of the two unmarked rows are $2z+t$ and $s+t$. The width step
is two, and solving for $x,y,u$ and the length of $ab$ has
absolute determinant four. Thus \eqref{eq:mark} gives
\[
 I_h=\frac{\zeta(2)}4
 \int_0^\infty f(2z)\ud z
 \int_0^\infty \frac{s^{m-1}}{\Gamma(m)} f(s)\ud s
 =\frac{\zeta(2)^2}{8}\,m\zeta(m+1).
\]
Here $f(w)=w/(\e^w-1)$ decreases on the positive half-line,
so the integrand at zero width dominates the integrands at
positive widths. The selected trace is zero for every $g$.

For comparison, suppose that the ambient and both boundary strata
are nonempty and connected as in \cite[Remark~2.1]{RZ}, and that
the boundary data are admissible. The dumbbell formula of Rafi
and Zorich \cite[Proposition~5.1]{RZ} then gives the same coefficient
as \eqref{eq:threepoles}. The loop is based at a simple zero. The three
interior poles become four poles on the sphere after surgery.
Compare also \cite[Proposition~5.2]{RZ} for the fixed-genus limit.
In their notation
$g_0=0$, $k_0=D_0=d_{i_s}=1$ and $n=d_j$. Both symmetry
factors are one by \cite[(4.7), (5.2)]{RZ}, since the two genera
are zero and $g\ge6$. For example, $p\ge6$ ensures that the
exterior side retains at least three poles, sufficient here for
connectedness. The multiplier of the remaining volume is
\[
 \frac{d_j}{4}\,\frac{1}{3!}\,
 \frac{p!}{(p-3)!}\,\frac{(D-5)!}{(D-1)!}\,
 \Vol\QQ_0(-1^4)
 =\frac{\pi^2d_j}{2A_{D,4}}\binom p3 .
\]
The trace calculation identifies the summands to be removed
before we estimate the other marked rows.

%% file: omission.tex
\section{The first correction to the area constant}\label{sec:loss}

Throughout this section $\mu=\mu^*$. We first evaluate the volume
sums from Section~\ref{sec:geometry}. The two terms at order
$D^{-1}$ that depend on simple and double zeros arise from
Figure~\ref{fig:tworows} and the exclusion of common bases of
order two from $\mathscr B$. To distinguish the cubic term
in \eqref{eq:areacubic} we must also bound the trace left after
removing the configuration of Section~\ref{sec:threepoles}.
We do this in Proposition~\ref{prop:exclusion32}.

\subsection{The volume sums}

Write $N_j$ for the number of zeros of order $j$. Including
all labels at the new singularities gives
\[
 \frac{M(\mu^{ij})}{M(\mu)}=\frac{\kappa_i\kappa_j}{16d_i d_j},
 \quad
 \frac{M(\mu^i)}{M(\mu)}=\frac{\kappa_i}{16(d_i-2)},
 \quad
 \frac{M(\nu_i)}{M(\mu)}=\frac{\kappa_i}{16d_i}.
\]
The middle identity also holds for the auxiliary orders $d_i=3,4$.
The last is used only when $p\ge2$.
The two additional surgeries in Proposition~\ref{prop:addtraces}
give ratios $\kappa_j/(16d_j)$ and $9\kappa_j/(256d_j)$,
respectively. Indeed we lose the factor $4$ of the double zero or
the two factors $8/3$ of the simple zeros, and reducing $d_j$ by
two contributes $\kappa_j/(4d_j)$.

For the simple zero and three poles of Section~\ref{sec:threepoles},
\[
 \frac{M(\lambda_{ij})}{M(\mu)}
   =\frac38\cdot\frac1{2^3}\cdot\frac{\kappa_j}{4d_j}
   =\frac{3\kappa_j}{256d_j}.
\]

These six comparisons use only Corollary~\ref{cor:adjacent}
and are independent of the lower-weight terms of $P_2$.
The sharper principal-stratum calculation in the proof of
Proposition~\ref{prop:principal-varying} uses Corollary~\ref{cor:ratio32}.
The genus is $g-1$ or $g$, the dimension after forgetting
new regular points lies between $D-5$ and $D-2$, and the number
of poles changes by at most three. In genus $h$ the pole
counts are bounded by $P_0(h)+P_0(h+1)+3$, which requires no
monotonicity of $P_0$.

After division by $\Vol\QQ(\mu)$ the left sides of
\eqref{eq:surg}, \eqref{eq:lowtrace} and \eqref{eq:pocketsum}
are averages over the full stratum. All terms on the right are nonnegative, so a uniform
relative error in the volume ratios is preserved under summation.
By Lemma~\ref{a:rough} and the bound $\cA\ll D$ on each component
in the proof of Corollary~\ref{cor:upper}, the change from the
full stratum to $\NN(\mu)$ in any of these averages is
$O_a(D^{-a})$ for every fixed $a>0$. This change can be absorbed in
the relative errors below. Indeed, if the sum on the right is
nonempty its leading term is at least a constant times $D^{-2}$.
For an empty sum the corresponding contribution vanishes on
every component.

For the first sum the numerator after removing the common factor
$1/(16A_D)$ is
\begin{align*}
 &2\sum_{\substack{i<j\\i,j\in P_+}}\kappa_i\kappa_j+
  \sum_{i\in P_5}\kappa_i(\kappa_i-3)\\
 &\qquad=(2D-p)^2-3(2D-p)-4N_2-10N_3-18N_4 .
\end{align*}
Indeed $\sum_{i\in P_+}\kappa_i=2D-p$ and $\kappa_i(\kappa_i-3)$
takes the values $0,4,10,18$ in orders one through four. Thus
\begin{align}
 \Cb(\NN(\mu))
 &=\frac{(2D-p)^2-3(2D-p)-4N_2-10N_3-18N_4}{16A_D}
 \left(1+O\!\left(\frac{(1+p)^2}{D^2}\right)\right)
 \label{eq:bbracket}\\
 &=\frac14-\frac{p}{4D}+O(D^{-1}).\label{eq:blinear}
\end{align}
Here $N_2+N_3+N_4=O(D)$ and $1+p=D^{o(1)}$. The common bases
of orders three and four give a separate sum. For each such
base \eqref{eq:lowtrace} gives the leading term
$(d_i-1)(d_i+2)/(16A_D)$, whence
\begin{equation}\label{eq:loworders}
 c_{3,4}(\NN(\mu))
 =\frac{10N_3+18N_4}{16A_D}
    \left(1+O\!\left(\frac{(1+p)^2}{D^2}\right)\right).
\end{equation}
For pockets, each summand contributes $\kappa_i/16$ before
multiplication by $p(p-1)/(4A_D)$. We get
\begin{equation}\label{eq:pocketasymp}
 c_{\mathrm{poc}}(\NN(\mu))
 =\frac{p(p-1)(2D-p)}{64A_D}
 \left(1+O\!\left(\frac{(1+p)^2}{D^2}\right)\right).
\end{equation}

For the remaining numerators we stay on the full stratum.
The sum of $\kappa_j$ over the exterior bases is $2D-p-4$ at a
double zero and $2D-p-6$ at a pair of simple zeros. There are
$N_1(N_1-1)/2$ unordered pairs. Thus \eqref{eq:doubletrace} and
\eqref{eq:torustrace} give
\begin{align}
 \frac{T_{(4)}}{\Vol\QQ(\mu)}
 &=\frac{5N_2(2D-p-4)}{32A_{D,3}}
     \left(1+O\left(\frac{(1+p)^2}{D^2}\right)\right),
 \label{eq:doubleaverage}\\
 \frac{T_{(3,3)}}{\Vol\QQ(\mu)}
 &=\frac{3\pi^2 N_1(N_1-1)(2D-p-6)}{512A_{D,4}}
     \left(1+O\left(\frac{(1+p)^2}{D^2}\right)\right).
 \label{eq:torusaverage}
\end{align}
The counts $N_s$ in these formulae are those of the ambient
signature. For the last numerator the sum of $\kappa_j$ at the
exterior bases is $2D-p-3$. Proposition~\ref{prop:threepoles} gives
\begin{equation}\label{eq:threeaverage}
 \frac{T_{(3,1,1,1)}}{\Vol\QQ(\mu)}
 =\frac{3\pi^2\binom p3 N_1(2D-p-3)}{512A_{D,4}}
     \left(1+O\left(\frac{(1+p)^2}{D^2}\right)\right).
\end{equation}
By Corollary~\ref{cor:threepoles} the left side is the mean of
$c_{\mathrm{sep},3}$ with respect to the component volumes.
It is also $c_{\mathrm{sep},3}(\NN(\mu))$. With fewer than five
singularities both quantities vanish, since the test requires
three poles and two distinct zeros. With at least five singularities
there is no hyperelliptic component for $g\ge6$ by
\cite[Theorem~1.1]{Lan}.
The leading term for growing $p$ is of order $p^3/D^2$ when
the density of simple zeros stays bounded away from zero.

\subsection{Removing rows with two free sides}

We need a bound for the traces left after these six subtractions.
For a row $i$ put
\begin{equation}\label{eq:remainingtraces}
 R_i=I_i-I_i^{\mathscr B}-I_i^{\mathscr L}-I_i^{\mathscr P}
          -I_i^{(4)}-I_i^{(3,3)}-I_i^{(3,1,1,1)} .
\end{equation}
By \eqref{eq:tracedisjoint} and Section~\ref{sec:threepoles},
$0\le R_i\le I_i$. The estimate of
Proposition~\ref{prop:exception} loses powers of the cutoff $H$
when it sums over the lengths of short words. We shall see that
at the order where this loss matters, each affected row has a
word of length at most twelve. The decay in the imbalance in
\eqref{eq:tiltedmark} then makes the sum over the opposite words
converge.

Assume \eqref{eq:typ}. Here we use $H=L^{4000}$ in place of the
cutoff $n^{1/40}$ of Section~\ref{sec:finite}. Start with all long
rows and adjoin one short row at a time whenever each of its
two words has a letter paired to a row already present. Stop when
there is no such row. Call the rows so obtained the exterior, and
write $S$ for the remaining rows. An edge is internal to $S$ if
both letters lie in $S$. A letter in $S$ is free if its partner
lies in the exterior. Each row in $S$ has a word made up entirely
of internal letters.

One can fix any order for adjoining the rows. We use only the
two attaching edges chosen for each row at the time it enters.
At every stage the rows already present form a connected graph
and their equations have full rank on the edges between them.
This holds initially by Lemma~\ref{lem:long}. Each new row
attaches to the preceding block and has a pivot on an attaching
edge, since the preceding equations already have full rank on
the old columns. Thus any real variation satisfying the equations
in $S$ extends to the whole diagram.

We shall also need positive completions. Suppose the rows in
$S$ have a positive solution on their incident edges. In reverse
order of adjunction, complete the equation of each adjoined row.
Each side has an unassigned edge to the earlier block. Assign
positive lengths to all other unassigned incident edges, then
bring both perimeters to the same larger value using the two
reserved edges. Scale all these lengths, including those on $S$,
by a common factor to make them at most one. Lemma~\ref{lem:long}
gives a positive completion on the edges between long rows.
The same reasoning works after erasing edges incident to $S$,
provided the exterior rows survive and keep their attaching edges.
In \eqref{eq:long} the erased edges are given length zero.

\begin{lemma}\label{lem:goodmark}
If $R_i>0$ on a typical diagram, then $i\in S$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:widthtest}, $I_i>0$ requires all edges incident
to $i$ to belong to $F_i$. Thus $m_i\le2(K+1)<H$ by the
codimension of $E_i^0$. If $i$ was adjoined, choose one attaching
edge on each side. Starting with a positive solution, subtract
the common perimeter from the two selected lengths. Restore the
earlier equations on the earlier block alone using its full rank.
This gives a real vector in $E_i^0$. Any third letter on row $i$
would have kept a positive length, a contradiction.

The two words are therefore singletons on distinct edges to
earlier rows. No exterior word consists entirely of the two
predecessors to be erased, or of just one of them. Each earlier short row keeps its own attaching
edges, and a long word has more than $H/4$ letters by
\eqref{eq:balance}. Thus a common base of valency four is
impossible, as the predecessors would form a disappearing word.
A singleton cannot be based at a pole. Later rows use no edge
to $i$, since its two edges go to earlier rows. After deleting
$i$ the exterior therefore keeps its construction, and $S$ keeps
its incident edges and a positive solution. The completion
argument gives positivity. Connectedness and rank follow as well.
Indeed every component in $S$ retains a link to the exterior, and
in a row relation the vanishing of the exterior coefficients
propagates along each such link and through its component.
Lemma~\ref{lem:erase} now gives $I_i^{\mathscr B}+I_i^{\mathscr L}=I_i$,
a contradiction.
\end{proof}

\subsection{The internal edges}\label{sec:refined}

For a set $U$ of letters write $q(U)$ for the number of cycles
of $\sigma$ of length at least three contained in $U$. Denote by
$U_S$ the letters of the edges internal to $S$, and put
$t_S=|U_S|/2$. If some $R_i>0$, then $S$ is nonempty and $t_S\ge1$.
Since $q(U_S)\le\lfloor 2t_S/3\rfloor$, the integer
$t_S-q(U_S)$ is positive. It is the exponent that occurs in
the count of specifications in Lemma~\ref{lem:cost} when one
counts only the internal pairs.

\begin{lemma}\label{lem:internalcost}
If some $R_i>0$ on a typical diagram, then $t_S-q(U_S)\ge2$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:goodmark}, a row with $R_i>0$ belongs to $S$.
Suppose $t_S-q(U_S)=1$. Then $1\le t_S\le3$. We first show that
$U_S$ is a union of cycles of $\sigma$.

For $t_S=1$ the two letters cannot lie on different rows.
Both incident words would be singletons, as each row in $S$ has
a word without free letters. Then $\sigma=\beta\alpha$ would have
a two-cycle. If the two letters lie on opposite sides of one row,
one side must be a singleton and positivity forces the other to
be one as well. This gives the same contradiction. Thus the two
letters fill one side of a row and $\sigma$ fixes both.

For $t_S=3$ two cycles of length at least three exhaust $U_S$.
For $t_S=2$ a four-cycle would exhaust it as well. A three-cycle
contains a complete pair, so we may take
$\alpha|_{U_S}=(1\,2)(3\,4)$ and $(1\,2\,3)$ in $\sigma$.
If $\sigma(4)\notin U_S$, then $\beta$ fixes $2$ and a second
word contains $4,1,3,\sigma(4)$ in succession. Its last listed
letter is free. Hence the opposite word has no free letter and
must be $(2)$. This is impossible since the length at $2$ is
already present at $1$ in the longer word.

In particular $U_S$ is invariant under $\beta=\sigma\alpha$.
Each row in $S$ consists of two words on $U_S$ or one such word
opposite a wholly free word. A free singleton is based at a
positive zero outside the listed vertices, since every germ at
those vertices is already used. The possibilities for
$\beta|_{U_S}$ are given below. The last column counts matchings
on fixed letters, before the words are paired. Distinct variables
denote distinct edges.
\[
\begin{array}{c|l|r}
 \text{valencies}&\text{perimeters of the words}&\text{matchings}\\ \hline
 1,1 & 2x&1\\
 3,1 & x,\ x+2z&3\\
 4   & 2x+2z&1\\
 4   & x,\ z,\ x+z&2\\
 3,3 & 2x+2y+2z&3\\
 3,3 & x,\ z,\ x+z+2y&9\\
 3,3 & x+y,\ x+z,\ y+z&3
\end{array}
\]
Indeed a pole paired into a triple has three possible partners.
At valency four the matching is opposite or adjacent. For two
triples there is either one edge between them, with $3\cdot3$
choices of its ends, or all three edges run between them. In the
latter case the matching preserves or reverses cyclic order,
with three choices each. This gives the single six-letter word
and the three two-letter words, respectively.

In checking the list, an unmarked free word can absorb any real
change of its opposite perimeter. The exterior equations can then
be solved as above. By Lemma~\ref{lem:widthtest}, a variation fixing
the marked width and changing an incident edge excludes a positive
trace. In particular a free word on a contributing row must be a
singleton, by varying any two of its lengths oppositely.

In the erasures below at most one letter is lost in the exterior,
the partner of a free singleton. It cannot be an attaching edge.
No exterior word disappears, by construction for the adjoined rows
and by \eqref{eq:balance} for the long ones. In each erasure it
suffices to check that every surviving internal word is nonempty
and faces a wholly free word. Indeed, give positive lengths to
the remaining internal edges and distribute each perimeter over
the opposite free letters. This gives a positive completion.
Each surviving row of $S$ attaches directly to the exterior and
has a pivot on such an edge, so the residual diagram is admissible.

\emph{Lists with one word or one singleton.}
For a positive trace the word $2x$ faces a free singleton, giving
$\mathscr P$ by \eqref{eq:pockettrace}. On either longer one-word list
vary $x,z$ oppositely to exclude the mark. The words $x,x+2z$ cannot
pair together. The variation $(\delta x,\delta z)=(2,-1)$ excludes
a mark on $x+2z$.
A mark on $x$ requires a free singleton at a distinct positive zero.
Erasure leaves $2z$ facing a free side, so Lemma~\ref{lem:erase}
gives $\mathscr B$.

\emph{Lists $x,z,W$ with $W=x+z$ or $x+z+2y$.}
Neither singleton can pair with $W$. If all three face free sides,
vary $x,z$ oppositely to exclude a mark on $W$. A mark on $x$ or
$z$ again requires a free singleton at a distinct positive zero.
Erasing $x$ leaves $z$ and $W-x$ opposite free sides, both
nonempty. The case of $z$ is symmetric. The trace therefore
belongs to $\mathscr B$.

Now pair $x$ with $z$. For $W=x+z+2y$ the variation
$(\delta x,\delta y,\delta z)=(1,-1,1)$ excludes a mark on $W$.
The singleton pair has distinct bases and erasure leaves $2y$,
giving $\mathscr B$.
For $W=x+z$ both marks require a free singleton opposite $W$.
Indeed, for the mark on $x=z$, every vector in $E_i^0$ has
$x=z=0$, so the sum on the free side is zero. If it has at least
two letters, opposite variations show that each of its edges lies
outside $F_i$. Strict positivity on those edges is impossible,
contrary to Lemma~\ref{lem:widthtest}. With a free singleton we
obtain the double-zero pattern for either mark.

\emph{The list $x+y,x+z,y+z$.}
If all three face free sides, vary the two lengths in the marked word
oppositely. Otherwise rename the variables so that $x+y$ pairs with
$y+z$. The variation $(-1,1,-1)$ excludes a mark on this row.
The row of $x+z$ must face a free singleton for a positive trace,
giving the two-simple-zero pattern. In both patterns of
Figure~\ref{fig:tworows}, erasing the two rows leaves the exterior
alone. Thus in all cases the trace has been subtracted whenever it
is positive. This contradicts $R_i>0$.
\end{proof}

\subsection{The terms of order two}

Return to the full exposure in Section~\ref{sec:expose}. Put
$t=t_0$, let $U$ be the $2t$ letters of the corresponding edges,
and write $q=q(U)$. Thus $t$ counts exposed pairs, $q$ counts
cycles of length at least three, and we write $\ell_0$ for the
number of fixed letters of $\sigma$ in $U$. We have $U_S\subseteq U$. The count of
specifications depends on $t-q$, since the directed cycles
of length at least three in the arrow graph are precisely
the corresponding cycles of $\sigma$ contained in $U$.

\begin{lemma}\label{lem:internalexact}
Suppose $R_i>0$ on a typical diagram. Then $t-q\ge2$. If $t-q=2$, we have
$U=U_S$, $J_0=S$ and $t\le6$. In this case each row meeting
$U$ has a word of length at most twelve, and at most two
letters of $U$ are fixed by $\sigma$.
\end{lemma}
\begin{proof}
Put $V=U\setminus U_S$. Both $U$ and $U_S$ are unions of
pairs, so $\alpha(V)=V$. Any cycle counted by $q$ but not by
$q(U_S)$ uses at least two letters of $V$. Indeed, take $v\in V$
in such a cycle. If $\alpha(v)$ lies in the exterior, then
$\sigma(v)=\beta\alpha(v)$ also lies there and belongs to $V$.
Otherwise $v$ lies in the exterior and $\sigma^{-1}(v)=
\alpha\beta^{-1}(v)$ is paired to an exterior letter, so it
belongs to $V$. In either case the second letter differs from
$v$. Hence
\[
 q-q(U_S)\le |V|/2=t-t_S,\qquad
 t-q\ge t_S-q(U_S)\ge2
\]
by Lemma~\ref{lem:internalcost}.

If $t-q=2$, equality holds in both inequalities, so every
letter of $V$ lies in one of these cycles.
Also $t\le6$, since $q\le2t/3$. If $v\in V$ lies in the exterior,
then $\beta(v)=\sigma\alpha(v)\in U$ because $\alpha(v)\in V$.
It is still in the exterior, hence belongs to $V$. The whole word
of $v$ lies in $V$. It has length at most twelve, so its row is
short. Indeed, if the shorter word has length $a\le12$, then
\[
 m_j-48\le m_j-4a+4a^2/m_j=\Delta_j^2/m_j\le\tau.
\]
If $V$ were nonempty, take the first exterior row meeting $V$ in
the order of adjunction. Its word contained in $V$ must have a
letter paired to an earlier row. This is impossible since $V$ is closed
under $\alpha$. Thus $U=U_S$. Every row in $S$ has a word entirely
in $U_S$, and every edge between short rows is counted by $t$.
This proves the claims about $J_0$ and the shorter words.

Counting the letters of $U$ gives
$\ell_0\le2t-3q=6-t$. To exclude $\ell_0\ge3$ it remains to consider
$t=2,3$. We use the variation and erasure criteria of the preceding
proof.

For $t=2$ suppose first that there are exactly three fixed letters.
Write $(a,b)$ for the pair joining a fixed letter $a$ to the
nonfixed letter $b$. Then
$\beta(b)=a$ and $\beta(a)=\sigma(b)\notin U$.
The other two poles give a separate word $2u$. The word through
$b,a$ contains a free letter and must face $2u$, the only
remaining internal word. A variation of the edge $ab$ offset
by a free length fixes this width and excludes a positive trace.
If all four letters are fixed, the two words $2u,2z$ cannot pair
together by connectedness. Each faces a free word, and a positive
mark gives a pocket. Erasing it leaves the other word opposite
its free side.

For $t=3$, three fixed letters leave exactly one triple. All
six letters form whole vertex cycles. If each pole is paired
to the triple, there is just one word $2x+2z+2u$, which admits
a variation at fixed perimeter. Otherwise the three words are
\[
 x,\qquad x+2z,\qquad 2u
\]
as in Section~\ref{sec:threepoles}. The first two cannot pair
together since $z>0$. If all face free words, a mark on $x$ gives
$\mathscr B$ and a mark on $2u$ gives $\mathscr P$. The variation
$(\delta x,\delta z)=(2,-1)$ excludes a mark on $x+2z$.
If $x$ pairs with $2u$, the same variation with $\delta u=1$
excludes a mark on $x+2z$. The pair itself gives a pocket,
since erasure leaves $2z$ opposite a free side.
Finally, if $x+2z$ pairs with $2u$, the variation $(2,-1,0)$
in $x,z,u$ excludes a mark there. The only other mark requires
$x$ opposite a free singleton, exactly the trace in
\eqref{eq:threepoles}. Erasure of both rows leaves the exterior.
This proves $\ell_0\le2$.
\end{proof}

We can now sum over all exposed lengths without losing a power
of $H$. At the critical order we specify both words of each
remaining row. This avoids a separate choice of partners for
the specified words.

\begin{proposition}\label{prop:exclusion32}
Uniformly in the pole range of Theorem~\ref{th:volume},
\[
 0\le \E_\alpha\sum_\varpi\sum_i R_i
       \ll (1+p)^2 n^{-5/2}.
\]
\end{proposition}
\begin{proof}
We may discard atypical diagrams by Lemma~\ref{lem:many}.
As in Proposition~\ref{prop:exception}, sum the additive errors
in \eqref{eq:shortrough} and \eqref{eq:tiltedmark} over the original
pairings before exposure, and discard $t_1\ge L^{110}$. All these
errors are smaller than every inverse power of $n$.

Use the covering family in Lemma~\ref{lem:cost} at $H=L^{4000}$.
Here $t_0$ counts pairs in cycles of length at most $H$, even when
one or both cycles belong to long rows. Only after the reduction
in Lemma~\ref{lem:internalexact} at $t-q=2$ do we know that
the $t=t_0$ pairs are exactly the edges internal to $S$.
For $t\ge7$ the grouped sum in the unweighted estimate starts at
$m=3$, giving
\[
 \ll n^{-1/2}\sum_{m\ge3}(H^{18}L^C/n)^m
       \ll n^{-7/2}L^{C'}
\]
for absolute constants $C,C'$. For $1\le t\le6$, fix the exposed
word lengths and the $t$ internal pairs of positions. If the arrow
graph has $q$ cycles of length at least three and $\ell_0$ loops, the
sum of specification probabilities is at most
\begin{equation}\label{eq:internalprob}
 2n^{-t+q}(1+p)^{\ell_0}
\end{equation}
by the injection count in Lemma~\ref{lem:cost}.
For $t-q\ge3$ the number of choices of lengths and positions is
at most $H^{4t}L^{O(t)}$, and the conditional sum per specification
is $O(n^{-1/2}H^{2t}L^{O(t)})$ by \eqref{eq:pointwise} and the
subsequent averaging. Thus this part too is $O(n^{-7/2}L^{C''})$
since $1+p\ll L$.

\emph{The critical order.}
By Lemma~\ref{lem:internalexact}, the only remaining case is
$t-q=2$, $2\le t\le6$, $\ell_0\le2$. We have $J_0=S$ and $i\in S$
for every mark with $R_i>0$. There are at most $2t\le12$ rows
in $S$. Put $s=\sum_{j\in S}m_j$. Each row in $S$ has a word
of length at most twelve, so $\Delta_j^2/m_j\ge m_j-48$.
By \eqref{eq:tiltedmark}, apart from the additive errors
already summed, the sum over marks is at most
\[
 C(1+s)^{12}\e^{-cs}\prod_{j\notin S}U_j .
\]

Now expose \emph{both} words of every row of $S$, even if one
contains no internal letter. For fixed $s\le12H$ there are at
most $C(1+s)^{36}$ choices. Indeed we specify at most twenty-four
ordered word lengths, their pairing and at most twelve positions
for the ends of the $t$ internal pairs, together with their matching.
We do not choose indices among the other rows. The additional
words introduce no new internal pair. The arrows still have source
set $U$. Every contributing diagram is included by choosing an
order and origins for the words of $S$. Any repetitions in
this enumeration only increase the bound. The injection count in Lemma~\ref{lem:cost} therefore
gives \eqref{eq:internalprob} for these specifications as well.
There are $s-2t$ paths, including isolated letters, and each
specification fixes $s-t$ pairs. For each fixed choice of the ordered
lengths, word pairing, internal positions and matching of those
positions, sum over injections of letters. Since $s=O(H)=o(\sqrt n)$,
the resulting sum of probabilities is at most
\[
  2n^{s-2t+q-(s-t)}(1+p)^{\ell_0}
     \le 2n^{-2}(1+p)^2 .
\]
The factor $C(1+s)^{36}$ for the choices themselves is counted separately.

For each specification we first retain all restrictions on the
diagram.
In particular, $t_0=t$, $t_1<L^{110}$ and the specified rows are
precisely $S$. All external partners are in words of length greater
than $H$, since a further pair in words of length at most $H$
would increase $t_0$. Words of length at most $H^3$ therefore lose
fewer than $L^{110}$ letters, and longer words lose at most $12H$.
Every unexposed word survives. By the proof of \eqref{eq:stability},
the product outside $S$ is at most twice the product on the
corresponding residual pairs. For each completion first return
gives a bijection of the surviving words. Since the exposed words
are already paired among themselves, distinct remaining pairings
give distinct residual pairings.

Thus the sum of the outside products is at most twice the sum over
all pairings of the residual type, with the cutoff of $2K_0$ words.
This bound also holds for completions with no allowed pairing.
Only now do we condition on the specified pairs alone.
The remaining matching is uniform on $N=n-2s+2t$ letters.
By Lemma~\ref{lem:delete} the fixed permutation $\sigma'$ has at most
$p+2s<N^{1/30}$ letters in cycles of length at most two.
Lemma~\ref{lem:profile} bounds the type probability by $3/z_{\rho'}$
under the cutoff. By \eqref{eq:cyc} and \eqref{a:coeff} the
resulting expectation is at most $6F_N(1)\ll n^{-1/2}$.
Summing over $s$ bounds the contribution by a constant times
\[
 n^{-5/2}(1+p)^2\sum_{s\ge1}(1+s)^{48}\e^{-cs}.
\]
This proves the proposition.
\end{proof}

\newpage
\subsection{Summing the traces}

Let $R_*=\cA-\Cb-c_{\mathrm{poc}}$ in the absence of regular marks.
We first compute $R_*$, then add back the two families and the
pockets. The counts of zeros of orders three and four will cancel
in the second step.

\begin{proposition}\label{prop:sharp}
On $\NN(\mu)$ with $\mu=\mu^*$ we have
\begin{align}
 R_*&=\frac{5N_2+10N_3+18N_4}{16D^2}
       +\frac{3\pi^2 N_1(N_1-1)}{256D^3}
 \nonumber\\
 &\qquad+\frac{\pi^2 x_1p^3}{512D^2}
       +O\left(\frac{(1+p)^2}{D^2}\right),\label{eq:restbound}\\
 \cA-\Cb&=\frac{p(p-1)(2D-p)}{64A_D}+O(D^{-1}).
 \label{eq:sharpomitted}
\end{align}
\end{proposition}
\begin{proof}
Write $\langle c\rangle$ for the mean over all components with
their labelled volumes. By \eqref{eq:tracedifference} and the
definition \eqref{eq:remainingtraces},
\begin{align*}
 \langle R_*\rangle
 &=\langle c_{3,4}\rangle+
 \frac{T_{(4)}+T_{(3,3)}+T_{(3,1,1,1)}}{\Vol\QQ(\mu)}\\
 &\quad+\frac{3\mathfrak b_D}{\pi^2}\frac{M(\mu)}{\Vol\QQ(\mu)}
          \E_\alpha\sum_\varpi\sum_i R_i .
\end{align*}
The last term is $O((1+p)^2n^{-2})$ by Proposition~\ref{prop:exclusion32},
$\mathfrak b_D\ll\sqrt n$ and Lemma~\ref{a:rough}.
The mean of each geometric constant on the left and right changes
by $O_a(D^{-a})$ for every fixed $a>0$ upon restriction to $\NN(\mu)$.
This step leaves the three diagram numerators on the full stratum.
In \eqref{eq:loworders}, \eqref{eq:doubleaverage} and
\eqref{eq:torusaverage}, keeping only the leading powers of $D$
in the factors outside the zero counts costs $O((1+p)/D^2)$,
since $N_j=O(D)$. In \eqref{eq:threeaverage} use
$6\binom p3=p^3+O(p^2)$ and $N_1=Dx_1$ to get
\[
 \frac{T_{(3,1,1,1)}}{\Vol\QQ(\mu)}
 =\frac{\pi^2 x_1p^3}{512D^2}
    +O\left(\frac{p^2}{D^2}+\frac{(1+p)^4}{D^3}\right).
\]
This gives \eqref{eq:restbound} since $1+p=D^{o(1)}$. In particular $0\le R_*\ll D^{-1}$,
where the sign follows from the disjoint geometric tests.
Adding \eqref{eq:pocketasymp} gives \eqref{eq:sharpomitted}.
\end{proof}

The upper bound on $R_*$ is sharp. To see the full range, put
$x_s=N_s/D$ for $s\ge1$. The first four densities satisfy
$\sum_{s=1}^4(s+2)x_s\le2$. The leading expression for $DR_*$ in
\eqref{eq:restbound} is a convex function on this simplex. Its
values at the origin and the four nonzero vertices in order are
\[
 0,\qquad \pi^2/192,\qquad 5/32,\qquad 1/4,\qquad 3/8 .
\]
Hence $\limsup DR_*\le3/8$, with convergence to $3/8$ precisely
when $x_4\to1/3$. The family $\QQ_g(4^{g-1})$ realizes this limit.

For the total area constant we expand the two terms that were
removed. By \eqref{eq:bbracket}, \eqref{eq:pocketasymp} and
$A_D^{-1}=D^{-2}(1+3/D+O(D^{-2}))$, on $\NN(\mu)$ we obtain
\begin{align*}
 \Cb+c_{\mathrm{poc}}
 &=\frac14+\frac{p^2-9p+12}{32D}
 -\frac{4N_2+10N_3+18N_4}{16D^2}\\
 &\quad -\frac{p^3}{64D^2}
     +O\left(\frac{(1+p)^2}{D^2}\right).
\end{align*}
The cubic term here comes from $-p^2(p-1)$ in the pocket
numerator. The relative error in \eqref{eq:pocketasymp} costs
$O((1+p)^4/D^3)$ in absolute terms, which is absorbed above.
Adding \eqref{eq:restbound} leaves the coefficient
$(5-4)/16=1/16$ at $N_2/D^2$. It gives
\begin{equation}\label{eq:areaunmarked}
\begin{aligned}
 \cA(\NN(\mu))
 &=\frac14+\frac{p^2-9p+12}{32D}
 +\frac{N_2}{16D^2}
 +\frac{3\pi^2N_1(N_1-1)}{256D^3}\\
 &\quad+\left(\frac{\pi^2 x_1}{512}-\frac1{64}\right)
      \frac{p^3}{D^2}
 +O\left(\frac{(1+p)^2}{D^2}\right).
\end{aligned}
\end{equation}
Writing $N_1(N_1-1)$ instead of $N_1^2$ records the choice of
distinct zeros. The difference in \eqref{eq:areaunmarked} lies
within the stated error.
Since $0\le x_1\le2/3$, the coefficient of $p^3/D^2$ lies in
\[
 \left[-\frac1{64},\,\frac{\pi^2-12}{768}\right]\subset(-\infty,0).
\]
Thus along every sequence with $p\to\infty$ in the stated range,
the error after the first line of \eqref{eq:areaunmarked} is
negative and has magnitude comparable to $p^3/D^2$.

For holomorphic strata the correction has two sharp endpoints.
The lower one is obtained whenever both the simple and the double
zeros have vanishing density.

\begin{corollary}\label{cor:sharp32}
For $p=0$ and $\mu=\mu^*$, on the non-hyperelliptic part,
\begin{equation}\label{eq:arealower}
 \frac38\le\liminf_{g\to\infty} D(\cA-1/4)
 \le\limsup_{g\to\infty} D(\cA-1/4)\le\frac38+\frac{\pi^2}{192}.
\end{equation}
Convergence to the lower endpoint is equivalent to $x_1,x_2\to0$.
Convergence to the upper endpoint is equivalent to $x_1\to2/3$.
\end{corollary}
\begin{proof}
By \eqref{eq:areaunmarked},
\[
 D(\cA-1/4)=\frac38+\frac{x_2}{16}
                      +\frac{3\pi^2 x_1^2}{256}+o(1).
\]
On the triangle $x_1,x_2\ge0$, $3x_1+4x_2\le2$, the nonconstant
part of the polynomial is convex, with unique minimum zero at the
origin. At the other vertices it takes the values $1/32$ and
$\pi^2/192$. Convexity gives its unique maximum at $(2/3,0)$.
Compactness proves both equivalences. The signatures $(4g-4)$
and $(1^{4g-4})$ attain the two limiting values.
\end{proof}

The same bounds and equivalences hold throughout the stated pole
range if we subtract $(p^2-9p)/32$ from $D(\cA-1/4)$.

The same conclusions hold for the volume-weighted mean over the
whole stratum. Indeed, Lemma~\ref{a:rough} and the component bound
$\cA\ll D$ in the proof of Corollary~\ref{cor:upper} show that
the hyperelliptic part changes this mean by $O_A(D^{-A})$ for
every fixed $A$.

For an individual hyperelliptic component the behaviour can be
quite different. On $\QQ_g^{\rm hyp}(4g-6,2)$ the sum $L^-$ of
the nonnegative Lyapunov exponents on the anti-invariant part
is $g/2$ by \cite[Corollary~3]{EKZ}. Both orders are even, so
$L^+=L^-$ by \cite[Theorem~2(b)]{EKZ}. In the area convention
of \cite[(1.4), Theorem~2(a)]{EKZ},
\[
 \frac g2=\frac{4g-1-1/(g-1)}{24}+\frac{\pi^2}{3}\cA,\qquad
 \cA=\frac1{\pi^2}\left(g+\frac18+\frac1{8(g-1)}\right).
\]
Here $D=2g$, so $D(\cA-1/4)\sim 2g^2/\pi^2$.

%% file: principal.tex
\subsection{Principal strata with a varying number of poles}
\label{sec:principal-varying}

On a principal stratum every zero is simple. The splitting
formula of Goujard \cite[Figure~6 and Corollary~1]{Gou} then
lets us compute one more term in the area constant. We use the
form of the formula in \cite[Section~1.6, (1.26)]{DGZZ}.
Our first aim is to control the sum when the number of poles grows.

Write $m=4g-4+p=(2D-p)/3$, so $D=6g-6+2p$, and put
$V_{h,j}=\Vol\QQ_h(1^{4h-4+j},-1^j)$. Define the polynomial
\begin{equation}\label{eq:areaPoly}
\begin{aligned}
 C(p)={}&\frac{-p^3+11p^2-42p+40}{64}
   +\frac{\pi^2(p^3-15p^2+44p-34)}{768}
   +\frac{\pi^4(p-4)}{1024}.
\end{aligned}
\end{equation}

\begin{proposition}\label{prop:principal-varying}
On $\NN_g(1^m,-1^p)$, uniformly for $p\le P_0(g)$,
\begin{align}
 R_*={}&\frac{\pi^2}{192D}
 +\frac{1}{D^2}\left(
 \frac{\pi^2(11-3p)}{384}+\frac{\pi^4p}{1024}
              +\frac{\pi^2}{128}\binom p3\right)
 +O\left(\frac{(1+p)^4}{D^3}\right),\label{eq:principalrest}\\
 \cA={}&\frac14+\frac{p^2-9p+12+\pi^2/6}{32D}
       +\frac{C(p)}{D^2}+O\left(\frac{(1+p)^4}{D^3}\right).
       \label{eq:principalCA}
\end{align}
For $E_{\rm area}$ as in \eqref{eq:areamain32} and $p\to\infty$
on these strata,
\begin{equation}\label{eq:areasharp34}
 \frac{D^2 E_{\rm area}}{p^3}\longrightarrow
                   \frac{\pi^2-12}{768}.
\end{equation}
\end{proposition}

\begin{proof}
We first compute volume-weighted means on the full labelled
stratum. Here for $g\ge5$ the full stratum is already the
non-hyperelliptic part, by \cite[Theorem~1.1]{Lan} and the presence
of more than four singularities.

\smallskip
\noindent\emph{The ordered sum.}
The nonseparating term is exactly the mean of $\Cb$ by
\eqref{eq:surg}. Each side of a splitting carries one new pole.
In the splitting sum alone we use the formal values $V^{\rm form}_{0,3}=4$ and
$V^{\rm form}_{1,1}=2\pi^2/3$ of \cite[Section~1.6]{DGZZ}.
In particular the latter value counts the torus contribution.
The actual stratum $\QQ_1(1,-1)$ is empty by
\cite[p.~290]{MS93}, and its volume in \eqref{eq:highest} is zero.

Let the first side have genus $h$ and contain $a$ of the original
poles. Write
\[
 \ell=4h+a-3,\qquad d=6h+2a-4,\qquad
 \nu=d-1-\ell=2h+a-2 .
\]
We take $h\le g/2$. The other side has $m-2-\ell$ zeros and
dimension $D-2-d$.
Take $0\le a\le p$ and require both dimensions to be nonnegative.
For $(h,a)=(0,2)$ we have $\ell=-1$, $d=0$ and use the convention
$(d-1)!/\ell!=1/2$ of \cite[Section~1.6]{DGZZ}.
The ordered summand is
\begin{equation}\label{eq:ordered-principal}
 \frac18\binom pa\,\frac{\fall{m}{\ell+2}}{\fall{D-1}{d+2}}
         \frac{(d-1)!}{\ell!}
         \frac{V_{h,a+1}V_{g-h,p-a+1}}{V_{g,p}} .
\end{equation}
Indeed, choosing the original poles gives $\binom pa$. For $\ell\ge0$ and $d\ge1$
the other combinatorial factor is
\[
 \frac{m!(d-1)!(D-d-3)!}{(m-\ell-2)!\,\ell!\,(D-1)!}
 =\frac{\fall{m}{\ell+2}}{\fall{D-1}{d+2}}\frac{(d-1)!}{\ell!}.
\]
The exceptional factorial convention is applied before taking ratios.
For $h<g/2$ double this expression to count both orders. At $h=g/2$ use the ordered sum over $a$ with
no further factor. For $(h,a)=(0,2)$ the two orders together give
\[
 \frac{p(p-1)m}{4A_D}\frac{V_{g,p-1}}{V_{g,p}},
\]
the pocket in \eqref{eq:pocketsum}. It is absent for $p<2$.
The other splittings give $R_*$ exactly, since there is no
hyperelliptic component here.

\smallskip
\noindent\emph{A uniform bound for the tail.}
Write $T_{h,a}$ for \eqref{eq:ordered-principal}, doubled if
$h<g/2$. For every fixed $J\ge1$ we claim that
\begin{equation}\label{eq:principal-uniform-tail}
 \sum_{\substack{h\le g/2,\ 0\le a\le p\\2h+a-2\ge J}}T_{h,a}
       \ll_J (1+p)^{J+2}D^{-J-1}.
\end{equation}
Here and below a side must satisfy the dimension restrictions
in \cite[(1.26)]{DGZZ}. Put $N=D-m-2=2g+p-4$.
For $\nu\ge1$ the factorial factor in \eqref{eq:ordered-principal}
can be written as
\[
 \frac{\fall m2}{\fall{D-1}3}
   \frac{\binom{m-2}{\ell}}{\binom{D-4}{d-1}}
 \le \frac{C}{D\binom N{\nu}}
\]
by Vandermonde's identity, since $D-4=m-2+N$ and $d-1=\ell+\nu$. Write $r_{h,a+1}$ for the ratio
of $V_{h,a+1}$ to its model volume. The product of the two
model volumes divided by the ambient model volume is $9/(4\pi)$.
The normalized volume of the side of genus $g-h$ is uniformly bounded
by Theorem~\ref{th:volume}, as its genus is at least $g/2$ and
its pole count at most $p+1$. The ambient ratio tends to one.
It remains to bound the sum of
\[
 \frac{\binom pa}{\binom N{\nu}}\, r_{h,a+1}.
\]
For $h\ge g^{1/100}$, the ratio $r_{h,a+1}$ is bounded as well.
Indeed $\log(1+P_0(g))/\log h=o(1)$ uniformly in this range.
A single admissible envelope at genus $h$ is
$1+\max_{h\le t\le h^{100}}P_0(t)$, with integer $t$.
Now
\[
 \binom N{\nu}\ge\binom pa\binom{2g-4}{2h-2}.
\]
For any fixed $B$ the second factor is at least
$\binom{2g-4}{B}$ for all sufficiently large $g$, since
$2h-2\le g-2$. The $O(g(1+p))$ possible terms therefore
give a total smaller than any fixed inverse power.

For $h<g^{1/100}$ we use a rough bound valid also when many
poles lie on a small-genus side. For any unmarked stratum of
dimension $d$ with a singularity, \eqref{eq:volformula} gives
\[
 \Vol\QQ/M\ll\sqrt d\,(4d)^d .
\]
Indeed $f(w)\le\e^{-w/2}$, and a nonsingular minor of the
integer matrix in \eqref{eq:I} has absolute determinant at
least one. Eliminating its coordinates leaves at most $d$
integrals of $\e^{-x/2}$ on the positive half-line, so
$I\le 2^{d+1}$.
There are at most $(2d-1)!!\le(2d)^d$ pairings of the boundary
cycles for a fixed matching, and $\mathfrak b_d\ll\sqrt d$.
This bound is used only for ordinary volumes.

In this range $d\le3\nu+2$, $a\le \nu+2$ and
$\nu,4d,1+p\le D^{1/50}$ for large $g$. Using
$\binom N{\nu}\ge(N/\nu)^\nu$ and $N\asymp D$, we obtain for $\nu\ge3$
\[
 \frac{\binom pa}{\binom N{\nu}} r_{h,a+1}
 \ll (1+p)^{\nu+2}(\nu/N)^\nu\sqrt d\,(4d)^d
 \ll D^{-4\nu/5}.
\]
For the last inequality one may use $\nu/N\le D^{-1+3/100}$
for sufficiently large $g$. The exponent of $D$ in the bound is at most
\[
 (\nu+2)/50-97\nu/100+1/100+(3\nu+2)/50\le-4\nu/5 .
\]
There are $O(\nu+1)$ choices for each $\nu$.
This bound suffices for $\nu>2J+4$. In the finite range
$J\le \nu\le2J+4$, both $h$ and $a$ are bounded. Each term is then
$O_J((1+p)^{\nu+2}D^{-\nu})$, which gives
\eqref{eq:principal-uniform-tail} after restoring the factor $D^{-1}$.

\smallskip
\noindent\emph{The first three contributions.}
After removing the pocket, the terms with $\nu=0,1$ have the
following data. The last column includes the two orders and
the volume of the small side. It is to be multiplied by
$V_{g-h,p-a+1}/V_{g,p}$.
\[
\begin{array}{c|rr|c|c}
(h,a)&\ell&d&V_{h,a+1}&\text{factor}\\ \hline
(1,0)&1&2&2\pi^2/3&\pi^2\fall m3/(6A_{D,4})\\
(1,1)&2&4&\pi^4/3&\pi^4p\fall m4/(4A_{D,6})\\
(0,3)&0&2&2\pi^2&\pi^2\binom p3\fall m2/(2A_{D,4})
\end{array}
\]
In the first row the volume is formal. The two ordinary volumes
are listed in Section~\ref{sec:mixed32}. Terms with $a>p$ are omitted.
For $(h,a)=(0,3)$ the last row gives precisely
\eqref{eq:threepoles} divided by $V_{g,p}$, since both bases are
simple and their roles are distinct. At $p=0$ only the first row
contributes among the terms with $\nu\le1$ after removing the pocket. Its contribution equals
\eqref{eq:torustrace} divided by $V_{g,0}$, since the unordered
pair of simple zeros and the exterior base have $\fall m3/2$
choices. This agrees with the multiplicity of the configuration
$C_3$ in \cite[Corollary~1 and Figure~11]{Gou}.
Thus cylinders adjacent to a slit torus account for
both orders of $R_*$ in the holomorphic principal stratum.
For the remaining quotient, \eqref{eq:adjacent} gives
\[
 (3/8)^{\ell+2}2^{1-a}
       \left(1+O((1+p)^2/D^2)\right).
\]
In the first row
\[
 \frac{\fall m3}{A_{D,4}}
 =\frac{8}{27D}\left(1+\frac{11-3p}{2D}
                      +O((1+p)^2/D^2)\right).
\]
In the other rows the leading factorial terms suffice, with
relative error $O((1+p)/D)$. These evaluations and
\eqref{eq:principal-uniform-tail} with $J=2$ give
\eqref{eq:principalrest}.

\smallskip
\noindent\emph{The total area constant.}
We add back the nonseparating term and the pockets. We have
\[
 \Cb=\frac{m(m-1)}{A_D}\frac{V_{g-1,p+2}}{V_{g,p}},
 \qquad
 c_{\mathrm{poc}}=\frac{p(p-1)m}{4A_D}\frac{V_{g,p-1}}{V_{g,p}}
\]
on taking volume-weighted means, with zero understood in the
second formula for $p<2$. Use Corollary~\ref{cor:ratio32}
with $\Delta=-2$ and pole increment two in the first quotient.
Here the linear term in $p$ of \eqref{eq:Fsecond} matters.
Indeed, at fixed $x$,
\[
 \mathcal P(p+2,x,0)-\mathcal P(p,x,0)
 =\frac{\pi^2}{96}(-6p^2+24p-20)-\frac{9\pi^4}{256}x^2.
\]
We may put $x=2/3$ in this difference at a cost $O(p/D)$
since $x_1-2/3=-p/(3D)$. For the second
quotient \eqref{eq:adjacent} suffices. The coefficients of
$D^{-2}$ in the two contributions are respectively
\[
 \frac{p^2-9p+10}{16}
 -\frac{\pi^2(6p^2-24p+28)}{384}-\frac{\pi^4}{256},
 \qquad \frac{p(p-1)(6-p)}{64},
\]
with errors $O((1+p)^4/D^3)$ in the expansions.
Adding \eqref{eq:principalrest} gives \eqref{eq:principalCA}.
The polynomial in \eqref{eq:areaPoly} agrees with
$36c_2(p)+6(2p-6)c_1(p)$ in the notation of Zhang and Zhao
\cite[(10.9), (10.11)]{ZZ}, since $g^{-1}=6/(D+6-2p)$.
Finally $N_1=m$ and $N_2=0$. Subtracting the explicit terms
in \eqref{eq:areamain32}, including the factor $m(m-1)$, gives
\[
 D^2 E_{\rm area}=C(p)+\frac{\pi^2(2p+3)}{384}
                     +O((1+p)^4/D).
\]
The cubic coefficient gives \eqref{eq:areasharp34}, since
$(1+p)^4/(Dp^3)\to0$ in this range.
\end{proof}

%% file: density.tex
\section{Principal strata at small pole density}\label{sec:densratio}

We now allow $p$ to be a small fixed fraction of $g$. In this
section $c_{g,p}$ denotes the area constant of
$\QQ_g(1^{4g-4+p},-1^p)$. For $g\ge5$ the signature has more
than four singularities and hence no hyperelliptic component
\cite[Theorem~1.1]{Lan}.

Zhang and Zhao computed the expansion at fixed $p$ and the limit
of $c_{g,p}/g$ at positive pole density
\cite[Theorem~1.6 and Proposition~11.7]{ZZ}. We use their
complex asymptotic formula for the Hodge polynomial
\cite[Theorem~1.4]{ZZ}. It allows us to keep $u=p/g$ as a variable
in every coefficient. The point is to estimate a quotient of
coefficients down to $p=0$, where the saddle point reaches the
origin. The threshold $p=o(\sqrt g)$ for $c_{g,p}\to1/4$
in \cite{ZZ} concerns the unsubtracted constant. The range in
Corollary~\ref{cor:refined-density} concerns the error after
subtracting the cubic term as in \eqref{eq:areacubic}.

\begin{theorem}\label{th:density}
For some $\delta>0$ there are functions $\mathcal A_k$,
$k\ge0$, holomorphic on a common neighbourhood of $|u|\le\delta$,
such that for every fixed integer $J\ge0$,
\begin{equation}\label{eq:density-full}
 \frac{c_{g,p}}g=\sum_{k=0}^J\frac{\mathcal A_k(p/g)}{g^k}
                 +O_J(g^{-J-1})
 \qquad(0\le p\le\delta g).
\end{equation}
With $c_j(p)$ as in \cite[Theorem~1.6]{ZZ}, we have
\begin{equation}\label{eq:density-diagonals}
 \mathcal A_0(0)=0,\qquad
 c_j(p)=\sum_{k=0}^{j+1}p^{j+1-k}
              [u^{j+1-k}]\mathcal A_k(u)\qquad(j\ge0).
\end{equation}
\end{theorem}

\subsection{The splitting formula on a disc}

Use the Hodge numbers $H_{g,p}$ of \cite[Section~7.1]{ZZ}.
For $g\ge2$ their normalization is
\[
 V_{g,p}=2^{2g+1}\pi^{6g-6+2p}
   \frac{\Gamma(4g-3+p)}{\Gamma(6g-6+2p)}H_{g,p},
 \qquad \mathcal F_g(x)=\sum_{p\ge0} H_{g,p}\frac{x^p}{p!}.
\]
For $s=\sqrt{1-2x}$ with $s(0)=1$, take $\mathcal F_0''=1-s$,
$\mathcal F_0'(0)=0$ and $\mathcal F_1=(1-s-\log s)/24$. Put
\[
 \mathcal L_{g,p}(A)=
       \frac{[x^p](\mathcal F_g A)}{[x^p]\mathcal F_g}.
\]
For $g\ge3$, Goujard's splitting formula in the form
\cite[(11.6)]{ZZ} reads
\begin{equation}\label{eq:density-operator}
 \frac{c_{g,p}}g=\mathcal L_{g,p}(T_g),\qquad
 T_g=\frac{\mathcal F''_{g-1}+\sum_{h=0}^g \mathcal F'_h \mathcal F'_{g-h}}{4\pi^2 g \mathcal F_g}.
\end{equation}
The splitting sum is ordered. The term $x^2$ in $2\mathcal F'_0$ gives
$p(p-1)H_{g,p-1}$ after multiplication by $\mathcal F'_g$ and extraction
of $p![x^p]$, for $p\ge2$. This accounts for the pockets.
The value $\mathcal F'_1(0)=1/12$ accounts for the slit torus.
Thus the ordered sum includes the formal genus-zero and genus-one terms
used in \eqref{eq:ordered-principal}. No separate pocket term
is to be added.

Write $a_*=\pi^3/24$. By \cite[Theorem~1.4, (7.2) and (11.1)]{ZZ},
on a fixed closed disc about zero we have
\begin{equation}\label{eq:density-Hodge}
 \mathcal F_g=K_g\e^{g\phi} B_g,\qquad
 B_g\sim\sum_{k\ge0}g^{-k}b_k,\qquad
 b_0(0)=1,\quad \phi(0)=0,\quad \phi'(0)=48/\pi^2 .
\end{equation}
Explicitly, in the notation of their Theorem~1.4,
$\phi(x)=\chi(s)-5\log s$ and $b_k(x)=s^5D_k(s)$.
The expansion is uniform through each fixed order with an error
of the next order. On a slightly smaller disc $B_g$ stays bounded
away from zero for large $g$, and Cauchy's estimates give the
differentiated expansions. The scale in \cite[(1.7)]{ZZ} is
\[
 K_g=\frac{2^{10g-11}}{3^{4g-4}\pi^{6g-5}}
       \frac{\Gamma(6g-6)}{\Gamma(4g-3)}
 \asymp a_*^{-2g}\Gamma(2g-5/2).
\]
In particular $K_{g-1}/K_g=a_*^2/(4g^2)+O(g^{-3})$. For fixed
$h\ge1$ the quotient $K_{g-h}/K_g$ is a constant times a rational
function of $g$ of order $g^{-2h}$.

We extend the estimate in \cite[Section~11.3]{ZZ} to arbitrary
order. For $2\le h\le g-2$ the exponential factors cancel and
\[
 \left|\frac{\mathcal F'_h\mathcal F'_{g-h}}{g\mathcal F_g}\right|
 \ll g\,\frac{K_hK_{g-h}}{K_g}
 \ll\frac{g}{\binom{2g}{2h}} .
\]
The first bound includes the finitely many small genera by
\cite[(7.2)]{ZZ}. The second uses
$\Gamma(2h-5/2)\asymp(2h)!\,h^{-7/2}$ and $h(g-h)\ge g-1$.
For any fixed $M\ge2$ the sum over $M\le h\le g-M$ is therefore
$O_M(g^{2-2M})$. At each remaining endpoint $h$ or $g-h$ is
fixed, so \eqref{eq:density-Hodge} and the scale quotients give
a full expansion. The same holds for $\mathcal F''_{g-1}/(g\mathcal F_g)$.
For an error $O_J(g^{-J-1})$ take
$M\ge\max(2,\lceil(J+3)/2\rceil)$. The disc need not shrink with $M$.
This gives $T_g\sim\sum_{k\ge0}g^{-k}T_k^*$
on a fixed disc. Its first two terms are
\begin{align*}
 4\pi^2T_0^*&=2\mathcal F'_0\phi',\\
 4\pi^2T_1^*&=2\mathcal F'_0\frac{b'_0}{b_0}
             +\frac{a_*^2}4\e^{-\phi}(\phi')^2 .
\end{align*}

\subsection{An identity for the quotient of coefficients}

Set $f(x)=x\phi'(x)$ and let $r=r(u)$ be the local inverse of $f$
with $r(0)=0$. Choose $\rho>0$ so that $f$ is one-to-one and
$f'$ is nonzero on a neighbourhood of $|x|\le3\rho$ inside the
disc of the preceding expansions. Fix $0<\delta<\rho$ so small
that $r$ is holomorphic and $|r(u)|<\rho/2$ for $|u|\le2\delta$.

First, for $0\le p\le\delta g$ and $A$ holomorphic on a
neighbourhood of $|x|\le\rho$,
\begin{equation}\label{eq:density-norm}
 |\mathcal L_{g,p}(A)|\le 2\sup_{|x|\le\rho}|A(x)|.
\end{equation}
Indeed $H_{g,m+1}/H_{g,m}$ is a weighted mean of
$5g-5-j+2m$, $0\le j\le g$, with nonnegative weights
\cite[(7.2), Lemma~7.2 and the proof of Proposition~9.8]{ZZ}.
For $g\ge3$ this is at least $2g$. Thus for $0\le i\le p$,
\[
 \frac{[x^{p-i}]\mathcal F_g}{[x^p]\mathcal F_g}
   =\fall p i\frac{H_{g,p-i}}{H_{g,p}}
   \le\left(\frac p{2g}\right)^i .
\]
Cauchy's coefficient estimate for $A$ and the geometric series
with ratio $p/(2g\rho)<1/2$ give \eqref{eq:density-norm}.

For holomorphic $A$ define
\[
 H_u[A](x)=\frac{A(x)-A(r)}{f(x)-u},\qquad
 \mathcal D_{g,u}A=x\left(\frac{\rd}{\rd x}H_u[A]
                         +\frac{B'_g}{B_g}H_u[A]\right).
\]
For parameter-dependent functions the differentiation holds $u$
fixed. The singularity at $x=r$ is removable even when $r=0$,
since the divided difference of $f$ is nonzero there. When $u=p/g$ we have
the exact identity
\begin{equation}\label{eq:density-division}
 \mathcal L_{g,p}(A)=A(r)-g^{-1}
                  \mathcal L_{g,p}(\mathcal D_{g,u}A).
\end{equation}
Indeed, using $(f-u)H_u[A]=A-A(r)$ before extracting coefficients, we have
\[
 (x\partial_x-p)(\mathcal F_g H_u[A])
 =\mathcal F_g\bigl\{g(A-A(r))+\mathcal D_{g,u}A\bigr\}.
\]
Take $[x^p]$ on both sides. The left side vanishes, and dividing
the resulting equality by $g[x^p]\mathcal F_g$ gives the claim.

\begin{proof}[Proof of Theorem~\ref{th:density}]
Iterating \eqref{eq:density-division} in
\eqref{eq:density-operator} gives
\[
 \frac{c_{g,p}}g=
    \sum_{i=0}^J(-g)^{-i}(\mathcal D_{g,u}^{\,i} T_g)(r)
    +(-g)^{-J-1}\mathcal L_{g,p}
                   (\mathcal D_{g,u}^{\,J+1}T_g).
\]
For each fixed $i$, $\mathcal D_{g,u}^{\,i}T_g$ has a uniform
expansion on $|x|\le\rho$ with coefficients holomorphic in
$(x,u)$ for $|u|<2\delta$. To see this, on every circle of
radius between $\rho$ and $2\rho$ the denominator $f(x)-u$ is
bounded away from zero, uniformly for $|u|\le2\delta$.
The maximum principle gives the bound for the divided difference
on the enclosed disc. Differentiation costs a decrease of radius
by Cauchy's estimate. For $J+1$ iterations divide the interval
$[\rho,2\rho]$ into $J+1$ equal steps, starting at the larger
radius. This also bounds the remainders, with $\delta$ fixed.

By \eqref{eq:density-norm} the last term is $O_J(g^{-J-1})$.
For any given $k\le J$ only the first $k+1$ terms can enter the
coefficient of $g^{-k}$, so it is independent of the truncation.
Collecting powers of $g^{-1}$ gives \eqref{eq:density-full}, with
\[
 \mathcal A_0(u)=\frac{\mathcal F'_0(r)\phi'(r)}{2\pi^2},\qquad
 \mathcal A_1(u)=T_1^*(r)
   -r\left((H_u[T_0^*])'(r)+\frac{b'_0(r)}{b_0(r)}H_u[T_0^*](r)\right).
\]
The first formula agrees with \cite[(10.15), Proposition~11.7]{ZZ}.
At zero it gives $\mathcal A_0(0)=0$ and the second gives
$\mathcal A_1(0)=a_*^2\phi'(0)^2/(16\pi^2)=1/4$.
For example, at $p=0$ the remainder in the iteration is
identically zero because $\mathcal D_{g,0} A$ vanishes at zero.
At each fixed integer $p\ge0$, expand the coefficients at $u=0$
and compare with \cite[Theorem~1.6]{ZZ}. Uniqueness of the
expansion gives \eqref{eq:density-diagonals} at each such $p$,
hence as a polynomial identity.
\end{proof}

\subsection{The expansion in powers of the pole count}

At a fixed positive density the successive terms of
\eqref{eq:density-full} are ordered by powers of $g^{-1}$.
Expanding each coefficient at the origin gives the following
bound, which distinguishes successive powers of $p/g$ when
$p=o(g)$.

\begin{corollary}\label{cor:principal-uniform-all}
For every fixed integer $J\ge0$, uniformly for $0\le p\le\delta g$,
\[
 c_{g,p}=\sum_{j=0}^J\frac{c_j(p)}{g^j}
            +O_J\left(\frac{(1+p)^{J+2}}{g^{J+1}}\right).
\]
If $p\to\infty$ and $p=o(g)$, the remainder multiplied by
$g^{J+1}/p^{J+2}$ tends to $[p^{J+2}]c_{J+1}(p)\ne0$.
\end{corollary}
\begin{proof}
Use order $J+1$ in \eqref{eq:density-full} and multiply by $g$.
For $0\le k\le J+1$ expand $\mathcal A_k$ through degree
$J+1-k$. Its error after multiplication by $g^{1-k}$ is
$O_J(p^{J+2-k}/g^{J+1})$, uniformly by holomorphy.
Use \eqref{eq:density-diagonals} and sum. Applying the estimate
one order further gives the limit, since
$\deg c_{J+1}=J+2$ by \cite[Theorem~10.6]{ZZ}.
\end{proof}

For comparison with the geometric calculation, put $b=-\pi^2/144$.
The first corrections in \cite[(10.9) and (10.11)]{ZZ} are
\begin{align*}
 c_1(p)&=\frac{p^2-9p+12-24b}{192},\\
 c_2(p)&=-\frac{5+12b}{2304}p^3+\frac{59+180b}{2304}p^2
          -\frac{11+24b-72b^2}{128}p+\frac{23+15b-648b^2}{288}.
\end{align*}
Since $g^{-1}=6/(D+6-2p)$, the coefficient of $D^{-2}$ is
$36c_2(p)+6(2p-6)c_1(p)=C(p)$ from \eqref{eq:areaPoly}.
The errors from expanding the two denominators are
$O((1+p)^4/D^3)$, since $D\asymp g$ on this interval.
Thus \eqref{eq:principalCA} holds throughout $0\le p\le\delta g$.
With $m=(2D-p)/3$ we have
\[
 \frac{3\pi^2m(m-1)}{256D^3}
  =\frac{\pi^2}{192D}-\frac{\pi^2(2p+3)}{384D^2}
       +\frac{\pi^2p(p+3)}{768D^3}.
\]
Subtracting the explicit terms in \eqref{eq:areamain32} yields
\[
 D^2 E_{\rm area}= C(p)+\frac{\pi^2(2p+3)}{384}
                           +O\left(\frac{(1+p)^4}{D}\right).
\]
In particular \eqref{eq:areasharp34} holds whenever $p\to\infty$
and $p=o(g)$.

\subsection{The range of the refined area estimate}

The exponent two in the remainder of \eqref{eq:areacubic} is sharp. On principal strata we can determine how long
this bound persists as the pole count increases. In the following
statement $E_{\rm area}$ is defined by \eqref{eq:areamain32}, with
$N_1=m$ and $N_2=0$.

\begin{corollary}\label{cor:refined-density}
Subtract the cubic term from the error in \eqref{eq:areamain32}
and put
\[
 E_2=E_{\rm area}-\frac{(\pi^2x_1-8)p^3}{512D^2},\qquad
 \alpha_*=\frac{132-15\pi^2}{768},\qquad
 \beta_*=\frac{\pi^2}{3072}+\frac{\pi^4}{8192}.
\]
After decreasing $\delta$ if necessary, along any sequence of
principal strata with $0\le p\le\delta g$,
\begin{equation}\label{eq:refined-iff}
 E_2=O\left(\frac{(1+p)^2}{D^2}\right)
 \quad\Longleftrightarrow\quad p=O(\sqrt D).
\end{equation}
If $p\to\infty$ and $p/\sqrt D\to v<\infty$, then
\[
 \frac{D^2 E_2}{p^2}\longrightarrow \alpha_*+\beta_*v^2.
\]
\end{corollary}
\begin{proof}
Apply Corollary~\ref{cor:principal-uniform-all} with $J=3$.
In the coefficient of $D^{-2}$ the subtraction of the cubic
term leaves $\alpha_*p^2+O(1+p)$ by \eqref{eq:areaPoly}.
Before this subtraction the degree-four term at order $D^{-3}$
has coefficient
\begin{align*}
 24[p^2]c_1+144[p^3]c_2+216[p^4]c_3
 &=\frac{3b}{64}+\frac{81b^2}{32}\\
 &=-\frac{\pi^2}{3072}+\frac{\pi^4}{8192}.
\end{align*}
Indeed, $g^{-1}=6/(D+6-2p)$ and
$[p^4]c_3=(4+17b+54b^2)/4608$ by \cite[(10.12)]{ZZ}.
Since $x_1=2/3-p/(3D)$, the subtraction contributes a further
$\pi^2/1536$ to this coefficient. Expanding the denominators
on $|2p-6|/D\le1/2$ gives
\begin{equation}\label{eq:refined-two}
 E_2=\alpha_*\frac{p^2}{D^2}+\beta_*\frac{p^4}{D^3}
 +O\left(\frac{1+p}{D^2}+\frac{(1+p)^3}{D^3}
                     +\frac{(1+p)^5}{D^4}\right).
\end{equation}
This proves sufficiency and the limit. For necessity, keep the
error constant in \eqref{eq:refined-two} fixed and decrease
$\delta$ so that, for $p\ge1$, the last error is at most
$\beta_* p^4/(2D^3)$. This is possible since
$(1+p)^5/(D p^4)\le32p/D\ll\delta$.
On any subsequence with $p^2/D\to\infty$, division by $p^4/D^3$
now gives a lower bound $\beta_*/2+o(1)$ for $D^3E_2/p^4$.
Thus $D^2 E_2/(1+p)^2$ is unbounded, proving
\eqref{eq:refined-iff}.
\end{proof}

For $p\to\infty$ in the pole range of Theorem~\ref{th:area},
the limit is $\alpha_*<0$. This proves sharpness of the quadratic
power already in that range. At $p/\sqrt D\to
\sqrt{-\alpha_*/\beta_*}$ the two displayed terms of
\eqref{eq:refined-two} cancel to leading order.

\subsection{Cancellation at the critical pole count}

Put $\Theta=\pi^2/4$ and define
\begin{align*}
 P(v)&=\alpha_*v^2+\beta_*v^4,\\
 Q(v)&=\frac{\Theta^2+16\Theta-42}{64}\,v
       -\frac{33\Theta^2-38\Theta+36}{768}\,v^3
       +\frac{\Theta(3\Theta^2+\Theta-18)}{3072}\,v^5.
\end{align*}
The positive zero $v_*=\sqrt{-\alpha_*/\beta_*}$ of $P$ is simple.
Write
\[
 v=\frac p{\sqrt D},\qquad w=p-v_*\sqrt D,\qquad
 w_*=-\frac{Q(v_*)}{P'(v_*)}.
\]
Numerically, $v_*=1.17608178\ldots$ and $w_*=4.73608642\ldots$.

\begin{corollary}\label{cor:critical-window}
On the principal strata of Corollary~\ref{cor:refined-density},
if $v\to v_*$, then $E_2=O(D^{-3/2})$ if and only if $w=O(1)$.
For each fixed $L>0$, uniformly for $|w|\le L$,
\begin{equation}\label{eq:critical-affine}
 D^{3/2}E_2=P'(v_*)(w-w_*)+O_L(D^{-1/2}).
\end{equation}
More generally, along any sequence with $p\to\infty$ and
$p\le\delta g$,
\begin{equation}\label{eq:critical-shift}
 E_2=O(D^{-2})\quad\Longleftrightarrow\quad
 p=v_*\sqrt D+w_*+O(D^{-1/2}).
\end{equation}
\end{corollary}

\begin{proof}
We need one further leading coefficient from
\eqref{eq:density-diagonals}. Put $W(x)=2\mathcal F'_0(x)$.
Since $r\phi'(r)=u$, Theorem~\ref{th:density} gives
$\mathcal A_0(u)=uW(r)/(4\pi^2r)$, as in \cite[(10.15)]{ZZ}.
Lagrange inversion applied to $[u^4](W(r)/r)$ yields
\begin{equation}\label{eq:critical-fifth}
 [p^5]c_4=[u^5]\mathcal A_0(u)
 =\frac1{16\pi^2}[x^3]\left(\frac{W(x)}x\right)'\phi'(x)^{-4}
 =\frac{3\Theta^3-35\Theta^2+198\Theta-1344}{3981312}.
\end{equation}
For the last equality, write $s=\sqrt{1-2x}$. By \cite[(10.14)]{ZZ},
\[
 W(x)=\frac{(1-s)^2(1+2s)}{3}
      =x^2+x^3/3+x^4/4+x^5/4+O(x^6).
\]
To expand the phase, write $y=\kappa(X)-1$ in
\cite[(9.10)--(9.12), (10.13)]{ZZ}. Then
\[
 \beta=y+y^2+\frac{\Theta}{3}y^3+O(y^4),\qquad
 X=-\beta-\frac{\Theta}{2}\beta^2,\qquad
 a'(X)=-6\kappa(X),\quad a(0)=1.
\]
Inverting the quadratic relation gives
$\beta=-X-\Theta X^2/2-\Theta^2 X^3/2+O(X^4)$.
Substitution into $y=\beta-\beta^2+(2-\Theta/3)\beta^3+O(\beta^4)$
and integration of $a'$ give
\[
 \frac{12}{\Theta\phi'(\Theta X)}=\frac{a(X)}{\kappa(X)}
 =1-5X+\left(\frac{\Theta}{2}-1\right)X^2
       +\left(\frac{\Theta^2}{2}-\frac{\Theta}{3}-2\right)X^3
       +O(X^4).
\]

Apply Corollary~\ref{cor:principal-uniform-all} with $J=4$ for the present estimate.
We also record the re-expansion for $k=5$, where the rounding argument below uses $J=5$.
Substituting $g^{-1}=6/(D+6-2p)$ gives the coefficient of $D^{-k}$
in $c_{g,p}$ as
\[
 U_k(p)=\sum_{j=1}^k\binom{k-1}{j-1}6^j(2p-6)^{k-j}c_j(p)
 \qquad(1\le k\le5).
\]
For $0\le v\le L$, both the original remainder and the error
from expanding the denominators are $O_L((1+p)^6/D^5)=O_L(D^{-2})$.
Insert $p=v\sqrt D$ and subtract the explicit terms defining
$E_2$. Since $\deg U_k\le k+1$, the coefficient of $D^{-3/2}$ is
\[
 v\left([p]U_2+\frac{\pi^2}{192}\right)
 +v^3[p^3]U_3+v^5[p^5]U_4=Q(v).
\]
Here $U_2=C$ and the extra linear term comes from $m(m-1)$
in \eqref{eq:areamain32}. To evaluate the other two coefficients
use \eqref{eq:critical-fifth} and, with $b=-\pi^2/144$,
\[
 [p^3]c_3=-\frac{179+978b+3564b^2}{13824}
 \quad\text{by \cite[(10.12)]{ZZ}.}
\]
Combining these terms with \eqref{eq:refined-two} gives
\begin{equation}\label{eq:critical-profile}
 DE_2=P(v)+D^{-1/2}Q(v)+O_L(D^{-1})\qquad(0\le v\le L).
\end{equation}

Since $P'(v_*)=-2\alpha_*v_*>0$, near $v_*$ we have
$|P(v)|\asymp |v-v_*|$. Thus $DE_2=O(D^{-1/2})$ there
if and only if $w=O(1)$. Taylor expansion at $v_*$ now gives
\eqref{eq:critical-affine}. Finally, if $p\to\infty$ and
$E_2=O(D^{-2})$, Corollary~\ref{cor:refined-density} first bounds
$v$ and then forces each subsequential limit to equal $v_*$,
since $D^2E_2/p^2\to0$. Hence $w$ is bounded and
\eqref{eq:critical-affine} gives both directions of
\eqref{eq:critical-shift}.
\end{proof}

The shifted centre is attainable with integer parameters. For each
large integer $p$, choose $g$ nearest to
$1+\bigl((p-w_*)^2/v_*^2-2p\bigr)/6$. Then
$|D-(p-w_*)^2/v_*^2|\le3$, as required in \eqref{eq:critical-shift}.
The weaker condition $v\to v_*$ also allows much larger errors.
Take $G=6g-6$ and $p=\lfloor v_*\sqrt G+G^{1/4}\rfloor$.
Then $\sqrt D=\sqrt G+O(1)$ gives $w\sim D^{1/4}$.
By \eqref{eq:critical-profile},
$E_2\sim P'(v_*)D^{-5/4}$ along this sequence.

\subsection{Rounding the pole count}

In the construction above the genus varies with $p$.
At fixed large $g$ the real centre solves
$p-v_*\sqrt{6g-6+2p}=w_*$ and equals
\[
 \widehat p_g=w_*+v_*^2+v_*\sqrt{6g-6+2w_*+v_*^2}.
\]
Indeed, the smaller root after squaring has $p<w_*$.
The derivative of the left side is $1-v_*/\sqrt D$, which tends
to one uniformly for $p\ge0$. Thus \eqref{eq:critical-shift}
requires $|p-\widehat p_g|=O(D^{-1/2})$.
Expanding the real centre at fixed genus gives
\[
 \widehat p_g=v_*\sqrt{6g-6}+c+O(g^{-1/2}),\qquad
 c=w_*+v_*^2=6.11925478058\ldots .
\]
The following count describes the error made by rounding this centre.

\begin{corollary}\label{cor:rounding}
Let $p_g$ be a nearest integer to $\widehat p_g$, breaking ties
arbitrarily. Put $D_g=6g-6+2p_g$, $a=P'(v_*)>0$ and
$Y_g=D_g^{3/2}E_2(g,p_g)$. Fix $g_0$ sufficiently large.
Uniformly over intervals $I\subseteq\R$, as $X\to\infty$,
\[
 \#\{g_0\le g\le X:Y_g\in I\}
 =\frac{X}{a}\big|I\cap[-a/2,a/2]\big|+O(\sqrt X),
\]
where $|\cdot|$ denotes length. In particular $Y_g$ has a uniform
limiting distribution on $[-a/2,a/2]$. 
At the smaller scale, for every fixed bounded interval $I$,
\begin{equation}\label{eq:count-small}
 \#\{g_0\le g\le X:D_g^2 E_2(g,p_g)\in I\}
 =\frac{\sqrt6\,|I|}{3a}\sqrt X+o_I(\sqrt X).
\end{equation}
In particular, for every fixed $C>0$ the number of genera with
$|E_2(g,p_g)|\le C D_g^{-2}$ is asymptotic to
$2\sqrt6\,C\sqrt X/(3a)$.
\end{corollary}
\begin{proof}
The mean value theorem and \eqref{eq:critical-affine} give
\[
 Y_g=a(p_g-\widehat p_g)+O(g^{-1/2}).
\]
Group the genera by $k\le\widehat p_g<k+1$. The inverse function is
\[
 g_{\rm ctr}(y)=1+\frac16\left(\frac{(y-c)^2}{v_*^2}-2w_*-v_*^2\right).
\]
In a complete group the number with $\widehat p_g-k\in[u,v)$,
where $0\le u\le v\le1$, is
\[
 g_{\rm ctr}(k+v)-g_{\rm ctr}(k+u)+O(1)
 =(v-u)\bigl(g_{\rm ctr}(k+1)-g_{\rm ctr}(k)\bigr)+O(1).
\]
On the two halves of $[0,1)$ the rounding error has slope $-1$
and covers the two halves of $[-1/2,1/2]$. A tie affects at most
one genus in each group. Replacing $a(p_g-\widehat p_g)$ by $Y_g$
can affect membership in $I$ only within $O(1/k)$ of its endpoints.
Since $g_{\rm ctr}'(y)=O(k)$ on the group, this costs $O(1)$ genera.
There are $O(\sqrt X)$ groups, with at most $O(\sqrt X)$ genera in
the incomplete ones. Summation proves the first assertion.

For \eqref{eq:count-small} the error in the first count is as large
as the proposed main term. We need one more term in the area expansion.
Repeat the calculation of \eqref{eq:critical-profile} with $J=5$.
For $p=O(\sqrt D)$ the error in $c_{g,p}$ is $O((1+p)^7/D^6)$,
including the re-expansion of the denominators. Thus
\[
 DE_2=P(v)+D^{-1/2}Q(v)+D^{-1}R(v)+O(D^{-3/2}),
\]
where, on collecting powers and using $m=(2D-p)/3$,
\[
 R(v)=U_2(0)+\frac{\pi^2}{128}
 +v^2\left([p^2]U_3-\frac{\pi^2}{768}\right)
 +v^4[p^4]U_4+v^6[p^6]U_5 .
\]
Only the existence of this polynomial will matter.

Now group by the rounded value $k=p_g$. Write $s=g-g_{\rm ctr}(k)$.
Membership in the set in \eqref{eq:count-small} forces
$|p_g-\widehat p_g|=O_I(k^{-1})$, hence $s=O_I(1)$ by the derivative
of $g_{\rm ctr}$. Conversely, for bounded $s$ and large $k$ one has
$\widehat p_g=k+O(1/k)$, so that $p_g=k$. In this range
\[
 D=(k-w_*)^2/v_*^2+6s,\qquad
 v=v_*+\frac{w_*}{\sqrt D}-\frac{3v_*s}{D}+O(D^{-2}).
\]
As $aw_*+Q(v_*)=0$, Taylor expansion gives
\[
 D^2E_2=\kappa_*-3av_*s+O_I(k^{-1}),\qquad
 \kappa_*=(R+w_*Q'+w_*^2P''/2)(v_*).
\]

The quadratic coefficient of $g_{\rm ctr}$ is $-\beta_*/(6\alpha_*)$.
By the formulas for $\alpha_*,\beta_*$ this is a nonconstant rational
function of $\pi^2$ over the rationals. It is irrational by the
transcendence of $\pi^2$.
Weyl's theorem \cite{Weyl} gives equidistribution of $g_{\rm ctr}(k)$ modulo one.
For a bounded interval $A$ the mean number of integers in $g_{\rm ctr}(k)+A$ therefore
tends to $|A|$, by integrating the periodic sum of its indicator
over one period. Take $A=(\kappa_*-I)/(3av_*)$. Enlarging and shrinking
the interval by any fixed positive amount at its endpoints and then
letting that amount tend to zero removes the $O_I(k^{-1})$ error.
There are $v_*\sqrt{6X}+O(1)$ indices $k$ up to the last group.
The bounded range of $s$ costs only $O_I(1)$ terms at the two ends.
This proves \eqref{eq:count-small}.
\end{proof}

%% file: markings.tex
\section{Regular marked points}\label{sec:marks}

The proof of Corollary~2 in \cite[p.~157]{AD} first forgets regular
marked points when evaluating the total area constant. The distinction
matters for a prescribed configuration. In the classification of
Masur and Zorich \cite[pp.~30, 33]{MZ} the original singularities
are distinguished from the regular points that can occur on a
boundary surface. We now specify how to count configurations if
the original surface itself has regular markings.

Treat the marks as allowed endpoints of saddle connections. Cut a
cylinder along each closed leaf through a mark in its interior and
count the maximal cylinders so obtained. Use relative homology on
the orientation cover with the lifts of the marks included. In
the two families defining $\Cb$ both boundary loops must still be
based at zeros of positive order, with order at least five at a
common base. Throughout this section selection refers to $\mathscr B$.
To compute the probability that a selected cylinder survives we
first determine its area distribution.

Delecroix and Liu \cite[Theorem~1.4 and Corollary~1.5]{DL} study
the ranked areas of all horizontal cylinders, sampling holomorphic
quadratic square-tiled surfaces of genus $g$ across strata. In the
successive limits of the tile bound and the genus, the limiting
law is Poisson--Dirichlet with parameter $1/2$.
Here we sample one selected cylinder in the area-weighted
Siegel--Veech integral.

For Abelian differentials Bauer and Goujard \cite[Theorem~1]{BG}
computed the area moments for cylinder configurations. In the
quadratic setting, Goujard \cite[Appendix A, Theorem~2, (34)]{Gou}
considered configurations in a connected stratum with at least
one cylinder and a nonempty boundary stratum. The area fraction
of a distinguished cylinder has tail $(1-x)^{D-2}$.
Weighting this law by the area gives the density below. We derive
it from our count on each labelled component, since the two
families may have different frequencies on distinct underlying
unlabelled components. The labelled lifts of any one component
give the same frequencies.

\begin{lemma}\label{lem:beta}
Fix a component of genus $g\ge6$ and dimension $D$ before adding
regular markings.
If its selected constant is positive, the area fraction of a
selected cylinder in the \emph{area-weighted} Siegel--Veech
integral has distribution $\mathrm{Beta}(2,D-2)$.
\end{lemma}
\begin{proof}
For each selected horizontal row $i$ of a grid surface put
$L_1=h_i w_i$ and $L_2=N_{\rm tile}(S)-L_1$.
In the arithmetic sum with weight $h_i/w_i$ keep the factor $s^D$
and replace $\exp\{-s(L_1+L_2)\}$ by $\exp\{-s(uL_1+vL_2)\}$,
where $u,v>0$. In the proof of \eqref{eq:mark}, take $sv$ as the
common parameter and use $su$ only for the marked height sum. This
multiplies the prefactor by $v^{-D}$. At fixed width $r$ the
marked height factor now has limit
\[
 \lim_{s\downarrow0}\frac{(sv)^2\e^{-sur}}{(1-\e^{-sur})^2}
       =\left(\frac vu\right)^2\frac1{r^2}.
\]
For fixed $u,v$ the exponential decay in $sur$ still absorbs
the polynomial growth in $svr$ of the other factors. The summands
are therefore $O_{\DD,u,v}(r^{-2})$, and the selected limit is
multiplied by
\[
 u^{-2}v^{-(D-2)}.
\]
The calculation applies separately on each component. Each
diagram lies in one component. On a horizontal diagram (i) and (ii)
are combinatorial, and (iii) restricts only the edge lengths.
The restricted width limit thus applies before any summation over
residual signatures.

Normalize the weighted sum over grid surfaces and selected
rows to a probability by dividing by its value at $u=v=1$.
The denominator has a positive limit by \eqref{eq:unfold} and Lemma~\ref{lem:selector}. Set
$u=1+\lambda_1,v=1+\lambda_2$ with $\lambda_i\ge0$. The resulting
Laplace transforms give joint weak convergence of $(sL_1,sL_2)$ to
independent gamma variables of rate one and shapes $2,D-2$.
Consequently $u_Z=L_1/(L_1+L_2)$ has limiting density
$(D-1)(D-2)x(1-x)^{D-3}$ on $0<x<1$.
Lemma~\ref{lem:selector} and \eqref{eq:unfold} transfer this law
to the invariant measure on the component, by testing against
continuous functions with values in $[0,1]$.
\end{proof}

Splitting a cylinder preserves the sum of the areas of its parts. It can, however, change the base points of the boundary loops.

\begin{proposition}\label{prop:ordinary}
Let $\mathcal C$ be an unmarked component of genus $g\ge6$ and
dimension $D$,
and let $\mathcal C_k$ be its preimage after adding $k$ labelled
regular points. With these points retained as endpoints,
\begin{align}
 \cA(\mathcal C_k)&=\cA(\mathcal C),\label{eq:markstotal}\\
 \Cb(\mathcal C_k)&=\frac{(D-1)(D-2)}{(D+k-1)(D+k-2)}\,\Cb(\mathcal C).\label{eq:markscb}
\end{align}
\end{proposition}
\begin{proof}
Conditional on the unmarked surface, the points are independent
and uniformly distributed with respect to area, as in the proof
of Lemma~\ref{a:rough}. Almost surely they avoid the countably
many cylinder boundaries, and in each cylinder the interior marks
lie on distinct closed leaves. Cutting along those leaves preserves
the circumference and the sum of the areas. Conversely every marked
cylinder lies in an original cylinder, since its regular closed
leaves remain regular and closed after forgetting the marks.
Maximality makes it one of the pieces just described. Thus the
area transform is unchanged, proving \eqref{eq:markstotal}.

An interior mark leaves no subcylinder with both prescribed ends.
Thus if a cylinder belongs to either family after marking, forgetting
the marks recovers that very cylinder. Moreover a larger collection
of homologous saddle connections on the original surface would
still be present after marking. Indeed, almost surely the marks
avoid every old saddle connection, and the map on relative homology
given by enlarging the finite set of endpoints is injective by
the exact sequence of the triple. It respects the involution.
The old homology relations, including those between the two lifts
of one connection, are therefore unchanged. Removing finitely many
regular points from the complement changes neither connectedness
nor linear holonomy. The cylinder was consequently selected before
marking as well.

Conversely, take a selected cylinder on a generic unmarked surface.
There are no other saddle connections in that direction. A second
parallel cylinder would have to use the two remaining sides of the
loops for its boundaries. Its interior would be both open and closed
in the complement of the first closed cylinder. By connectedness it
would fill that complement, contrary to nontrivial linear holonomy.

Suppose the selected cylinder contains no mark. A new parallel
saddle connection joining a mark to an old singularity would place
the mark on one of finitely many separatrices. One joining distinct
marks would place the second on a trajectory through the first.
Both events have probability zero by successive conditioning, since
each trajectory is a countable union of arcs of area zero. A straight loop from one regular mark back to itself
must return with its initial tangent.
Otherwise the segment and its reversal have the same initial data,
forcing opposite velocities to agree at the regular midpoint. Such
a loop therefore lies on a closed leaf inside the only cylinder in
that direction. These assertions hold
simultaneously in the countably many cylinder directions. It follows
that a selected cylinder of area fraction $x$ survives with conditional
probability $(1-x)^k$.

Multiply the area contribution of each selected cylinder by its
survival probability. Since the terms are nonnegative, we can take
the conditional expectation term by term. When the unmarked selected
constant is positive, Lemma~\ref{lem:beta} gives the ratio of the two
selected area constants as
\[
 \frac{\int_0^1 x(1-x)^{D-3+k}\ud x}{\int_0^1 x(1-x)^{D-3}\ud x}
 =\frac{(D-1)(D-2)}{(D+k-1)(D+k-2)} .
\]
If the unmarked selected constant vanishes, both sides of \eqref{eq:markscb} are zero.
\end{proof}

The loss in the selected contribution can be seen even without a
large-genus estimate. For $k=D$ the marked proportion is at most
$(D-2)/(2(2D-1))$, since the unmarked proportion is at most one.
This excludes concentration on the two families under the endpoint
convention when arbitrary numbers of regular marks are allowed.

\begin{proof}[Proof of Theorems~\ref{th:area} and~\ref{th:config}]
Equation~\eqref{eq:areaunmarked} gives \eqref{eq:areamain32} and \eqref{eq:areacubic} for
$\mu^*$. The contributions without marks are given by
\eqref{eq:blinear}, \eqref{eq:pocketasymp} and
\eqref{eq:restbound}. Apply Proposition~\ref{prop:ordinary} to
each labelled lift of the non-hyperelliptic component. Their volumes
all acquire the factor $2^k$. Thus \eqref{eq:markstotal} extends
the area expansion, and hence Corollary~\ref{cor:sharp32}, to
arbitrary regular markings. Dividing \eqref{eq:markscb} by
\eqref{eq:markstotal} gives \eqref{eq:regintro}.

The unmarked area constant stays bounded away from zero for large
genus. Hence \eqref{eq:sharpomitted} gives an unmarked proportion
$1+O((1+p)^2/D)$ for the two families. The marking factor in
\eqref{eq:regintro} tends to one precisely when $k/D\to0$.
\end{proof}

%% file: references.tex
\clearpage
\begingroup
\linespread{1}\fontsize{10.5pt}{13.35pt}\selectfont

\endgroup